%% file: paper1.tex
\documentclass[11pt]{article}
\input{preamble}

\title{The Virasoro Gerbe and Perret Gravity I:\\ Classical Theory}
\author{Ryan Mickler\\ {\small\href{mailto:ry.mickler@gmail.com}{\texttt{ry.mickler@gmail.com}}}}
\date{28 December 2026}%
\hypersetup{pdftitle={The Virasoro Gerbe and Perret Gravity I: Classical Theory},pdfauthor={Ryan Mickler}}

\begin{document}
\maketitle

\begin{abstract}
This paper asks the question: what is the holonomy of the lifting bundle gerbe constructed from the Virasoro central extension, and what topological quantum field theory does it describe? For the loop group of a compact Lie group, the corresponding question leads to Chern--Simons theory. We compute the holonomy for the bundle of fibre frames of a closed oriented Seifert fibration, whose structure group is the group of orientation-preserving diffeomorphisms of the circle. Its logarithm is the action of a three-dimensional field theory that Perret constructed on the product of a surface with a circle. The fields of this theory, which we call Perret gravity, are a connection on the frame bundle and a fibrewise projective structure. For nonzero central charge $\charge$, a classical solution is a foliation transverse to the fibres together with a fibrewise projective structure invariant under its holonomy, and the action is $\charge/48\pi$ times the Godbillon--Vey invariant of the foliation. A global Drinfeld--Sokolov map sends the solutions to flat $\SL$-connections and identifies the action with the $\SL$ Chern--Simons action at level $\kbare=\charge/6$. If the Seifert Euler number $e$ is nonzero, every solution has an integer winding number $N\ge1$, and its action is $\pi\charge eN^2/12$. We describe the moduli space of the solutions of each winding number as a finite covering of a component of a relative representation space, and we compute the deformation cohomology and the Hessian modulo gauge. For Seifert homology spheres, the induced map of moduli spaces is a bijection onto the gauge classes of flat $\SL$-connections irreducible over $\C$, modulo conjugation by $\diag(1,-1)$. The quantum theory is the subject of a second paper.
\end{abstract}

\tableofcontents

\input{paper1/s1_intro}
\input{paper1/s2_lifting}
\input{paper1/s3_virasoro_ds}
\input{paper1/s4_gerbe_perret}
\input{paper1/s5_solutions}
\input{paper1/s6_moduli}

\input{paper1/s7_chern_simons}
\input{paper1/s8_examples}
\input{paper1/s9_homology_spheres}

\appendix
\input{paper1/app_seifert1}

\input{paper1/app_seifert2}

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}

%% file: preamble.tex
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage{booktabs,array,float}
\usepackage{xcolor}
\usepackage{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings,decorations.pathreplacing,calc,positioning}
\usepackage{tikz-cd}%
\usepackage{tcolorbox}
\tcbuselibrary{skins}
\newtcolorbox{keyresult}{enhanced,colback=white,colframe=black!55,boxrule=0.6pt,arc=1pt,left=5pt,right=5pt,top=0pt,bottom=2pt,before skip=10pt,after skip=6pt}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Diff}{\mathrm{Diff}^+(S^1)}
\newcommand{\Vir}{\mathrm{Vir}_c}
\newcommand{\vir}{\mathfrak{vir}_c}
\newcommand{\Vect}{\mathrm{Vect}(S^1)}
\newcommand{\SL}{\mathrm{SL}(2,\R)}
\newcommand{\PSL}{\mathrm{PSL}(2,\R)}
\newcommand{\borel}{\mathsf B}

\newcommand{\cP}{\mathcal P_c}
\newcommand{\cM}{\mathcal M}
\newcommand{\cL}{\mathbb L}
\newcommand{\cG}{\mathcal G}
\newcommand{\Sorb}{\Sigma^{\mathrm{orb}}}

\newcommand{\eulerchar}{\chi}
\newcommand{\eulernumber}{\operatorname{eu}}
\newcommand{\GV}{\mathrm{GV}}
\newcommand{\CS}{\mathrm{CS}}
\newcommand{\PerretAction}{\boldsymbol S}

\newcommand{\seif}{X}
\newcommand{\base}{\Sigma}
\newcommand{\frameQ}{Q}
\newcommand{\rotP}{P}
\newcommand{\liftQ}{\hat Q}
\newcommand{\canQ}{{\hat Q_{\rotP}}}
\newcommand{\rotK}{K}
\newcommand{\Pstd}{\rotP_{\mathrm{std}}}

\newcommand{\Vbun}{V}
\newcommand{\baseund}{|\base|}
\newcommand{\Mgp}[2]{M_{#1,#2}}
\newcommand{\unitT}{T^1}
\newcommand{\Hyp}{\mathbb H^2}
\newcommand{\brieskorn}{\Sigma}
\newcommand{\Teich}{\mathcal T}
\newcommand{\Diffv}{\mathrm{Diff}_{\mathrm v}(\seif)}
\newcommand{\Difffib}{\mathrm{Diff}^+_{\mathrm{fib}}(\seif)}
\newcommand{\vtorus}{\mathbb T}
\newcommand{\DiffX}{\mathrm{Diff}^+(\seif)}
\newcommand{\seifa}{\alpha}
\newcommand{\seifb}{\beta}
\newcommand{\seifnu}{\nu}
\newcommand{\seifD}{D}
\newcommand{\seifx}{x}
\newcommand{\seifsec}{\gamma}
\newcommand{\seiffib}{h}
\newcommand{\gausscurv}{\mathcal K}
\newcommand{\areaform}{dA}
\newcommand{\Lie}{\mathcal L}
\newcommand{\Pmu}{\mu}
\newcommand{\PT}{T_{\mathrm P}}
\newcommand{\Pa}{a_{\mathrm P}}
\newcommand{\PF}{F_{\mathrm P}}
\newcommand{\Pf}{f_{\mathrm P}}
\newcommand{\Pell}{\ell_{\mathrm P}}
\newcommand{\conn}{\tilde\kappa}
\newcommand{\ehres}{\kappa}
\newcommand{\proj}{b}
\newcommand{\splitting}{s}
\newcommand{\liftconn}{\hat\kappa}
\newcommand{\hatproj}{\hat b}
\newcommand{\gvform}{\eta}
\newcommand{\curv}{F}
\newcommand{\fields}{\mathfrak F}
\newcommand{\rotpart}{a}
\newcommand{\lengthform}{ds}
\newcommand{\trivform}{\rho}
\newcommand{\holrep}{\varrho}
\newcommand{\fibint}{\pi_*}
\newcommand{\gauge}{\phi}
\newcommand{\gaugeext}{\Phi}
\newcommand{\jetg}{g}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Gext}{\cG_{\mathrm{ext}}}
\newcommand{\zcen}{z}
\newcommand{\retr}{r}
\newcommand{\Nzero}{\mathcal N}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\liesplit}{\sigma}
\newcommand{\splitcoc}{\omega}

\newcommand{\gerbeconn}{\nabla}
\newcommand{\curving}{f}
\newcommand{\levelone}{\hat{\mathfrak g}^*_1}
\newcommand{\hol}{\operatorname{hol}}
\newcommand{\GFc}{\omega_c}
\newcommand{\Bc}{B_c}
\newcommand{\BT}{B}
\newcommand{\Schw}{S}
\newcommand{\coad}{D}
\newcommand{\casimir}{C}
\newcommand{\monod}{M}
\newcommand{\HN}{H}
\newcommand{\Gcov}{\widetilde{\mathrm{SL}}(2,\R)}
\newcommand{\cgen}{\mathbf c}
\newcommand{\Kir}{\Omega}
\newcommand{\lam}{\lambda}
\newcommand{\hillop}{L}
\newcommand{\hillpot}{T}
\newcommand{\wronsk}{W}
\newcommand{\rot}{R}
\newcommand{\hlie}{\mathfrak h}
\newcommand{\transl}{\tau}
\newcommand{\rtil}{r}
\newcommand{\DSmap}{\mathbf{DS}}
\newcommand{\DSlin}{\DSmap_*}
\newcommand{\DSconn}{\mathscr C}
\newcommand{\DS}{\mathrm{DS}}
\newcommand{\oper}{J}
\newcommand{\slE}{\mathrm e}
\newcommand{\slF}{\mathrm f}
\newcommand{\slH}{\mathrm h}
\newcommand{\unip}{\mathsf N}
\newcommand{\jetbun}{E}
\newcommand{\jetline}{\ell}
\newcommand{\vdens}[1]{|\Lambda_{\mathrm v}|^{#1}}
\newcommand{\omegaCS}{\omega_{\CS}}
\newcommand{\sltwo}{\mathfrak{sl}_2}
\newcommand{\kbare}{k}

\newcommand{\onshell}{\PerretAction_*}
\newcommand{\DSslice}{\mathcal S}
\newcommand{\Conn}{\mathrm{Conn}}
\newcommand{\Flat}{\mathrm{Flat}}
\newcommand{\Map}{\mathrm{Map}}
\newcommand{\Hol}{\mathrm{Hol}}
\newcommand{\jet}{j}
\newcommand{\crit}{\operatorname{crit}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\PhiR}{\Phi_{\mathrm R}}
\newcommand{\fr}{\mathfrak f}
\newcommand{\quadI}{\C_{\mathrm I}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\avg}{\operatorname{avg}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Hom}{\operatorname{Hom}}

\DeclareMathOperator{\diag}{diag}
\newcommand{\grpG}{G}
\newcommand{\extG}{\hat G}
\newcommand{\centZ}{Z}
\newcommand{\lieg}{\mathfrak g}
\newcommand{\extg}{\hat{\mathfrak g}}
\newcommand{\liez}{\mathfrak z}
\newcommand{\connA}{A}
\newcommand{\Ybase}{Y}
\newcommand{\fibprod}[1]{#1^{[2]}}
\newcommand{\fpproj}[1]{\pi_{#1}}
\newcommand{\diffmap}{\xi}
\newcommand{\trivbun}{L}
\newcommand{\trivconn}{\mathsf a}
\newcommand{\liftmap}{p}
\newcommand{\liftproj}{\hat\pi}
\newcommand{\liftdiffconn}{\vartheta}
\newcommand{\charge}{c}
\newcommand{\lev}{k}
\newcommand{\vfX}{X}
\newcommand{\vfY}{Y}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\kron}[2]{\langle #1,#2\rangle}
\newcommand{\diffeo}{f}
\newcommand{\liftmonod}{\tilde m}
\newcommand{\nlift}{u}
\newcommand{\ucoord}{\varphi}
\newcommand{\anglefn}{\varphi}
\newcommand{\Hillsp}{\mathrm{Hill}(S^1)}
\newcommand{\stdvec}[1]{e_{#1}}
\newcommand{\loopconn}{A}
\newcommand{\Kirloop}[2]{\omega^{#1}_{#2}}
\newcommand{\dens}[2]{|\Lambda|^{#2}_{#1}}
\newcommand{\circleC}{C}
\newcommand{\hilljet}[1]{\nabla^{#1}}
\newcommand{\ptrans}[1]{P_{#1}}
\newcommand{\jetmat}{U}
\newcommand{\centr}[2]{Z_{#1}(#2)}
\newcommand{\PSO}{\mathrm{PSO}(2)}
\newcommand{\projN}[1]{\proj_{#1}}
\newcommand{\projconst}{\bar\proj}
\newcommand{\constx}{x}
\newcommand{\consttau}{\tau}
\newcommand{\otype}[1]{\textup{(#1)}}
\newcommand{\seifproj}{\pi}
\newcommand{\basezero}{\base_0}
\newcommand{\surf}[1]{\Sigma_{#1}}
\newcommand{\genus}{g}
\newcommand{\nexc}{n}
\newcommand{\basept}{x_0}
\newcommand{\seifmodel}[2]{\seif(#1;#2)}
\newcommand{\fibtorus}[2]{V_{#1,#2}}
\newcommand{\solid}[1]{V_{#1}}
\newcommand{\orbchart}[1]{p_{#1}}
\newcommand{\coneroot}[1]{\zeta_{#1}}
\newcommand{\coneloop}[1]{\gamma_{#1}}%
\newcommand{\gena}[1]{u_{#1}}
\newcommand{\genb}[1]{v_{#1}}
\newcommand{\piorb}[1]{\pi_1^{\mathrm{orb}}(#1)}
\newcommand{\orbsphere}[1]{S^2(#1)}
\newcommand{\lens}[2]{L(#1,#2)}
\newcommand{\seifL}{L}
\newcommand{\nteich}{n_0}
\newcommand{\orbbun}{P}
\newcommand{\orbcov}{f}
\newcommand{\baseuniv}{\tilde\base}
\newcommand{\fuchs}{\Gamma}
\newcommand{\trigp}[1]{\Delta(#1)}
\newcommand{\modelgeom}{Y}
\newcommand{\Eucl}[1]{\mathbb E^{#1}}
\newcommand{\Nil}{\mathrm{Nil}}
\newcommand{\isoord}[1]{d_{#1}}
\newcommand{\hypframe}[1]{w(#1)}
\newcommand{\eulerclass}[1]{\mathfrak e(#1)}
\newcommand{\fibcov}[1]{\seif_{#1}}

\newcommand{\core}[1]{c_{#1}}
\newcommand{\Homeo}{\mathrm{Homeo}^+(S^1)}
\newcommand{\susp}[1]{\seif_{#1}}
\newcommand{\seifrot}[1]{\rot^{(#1)}}
\newcommand{\fibre}[1]{\seif_{#1}}
\newcommand{\fuchsconn}[1]{\conn^{(#1)}}%
\newcommand{\infgauge}{\varepsilon}
\newcommand{\covd}{\nabla}
\newcommand{\PA}{\mathcal A}
\newcommand{\PH}{H}
\newcommand{\foln}{\mathcal F}
\newcommand{\folform}{\omega}
\newcommand{\holrepbar}{\bar\holrep}
\newcommand{\psrep}{\bar\holrep}
\newcommand{\baseframe}{q_0}
\newcommand{\offdiag}[1]{\xi_{#1}}
\newcommand{\Qred}[1]{\frameQ_{#1}}
\newcommand{\Homeu}[2]{\Hom_{#1}(#2,\PSL)}

\newcommand{\hflat}[1]{\hlie_{#1}}
\newcommand{\adQ}{\operatorname{ad}\frameQ}
\newcommand{\coadQ}{\operatorname{ad}^*\frameQ}
\newcommand{\dcov}[1]{d_{#1}}
\newcommand{\defcx}{C}
\newcommand{\defd}[1]{d^{#1}}
\newcommand{\defcxs}[1]{\defcx_{[#1]}}%
\newcommand{\hess}{\mathcal Q}
\newcommand{\quotcoord}{\bar\theta}
\newcommand{\killing}{B}
\newcommand{\omegaN}[1]{\omega_{#1}}
\newcommand{\omegaWP}{\omega_{\mathrm{WP}}}
\newcommand{\fnlen}[1]{\ell_{#1}}
\newcommand{\fntw}[1]{\tau_{#1}}
\newcommand{\stratrot}[2][]{r_{#2}\if\relax\detokenize{#1}\relax\else(#1)\fi}
\newcommand{\stratn}[1][]{n'\if\relax\detokenize{#1}\relax\else_{#1}\fi}
\newcommand{\stratm}[1][]{m\if\relax\detokenize{#1}\relax\else_{#1}\fi}
\newcommand{\stratbase}[1]{\base'_{#1}}
\newcommand{\stratrep}[2]{\mathcal R_{#1}(#2)}
\newcommand{\Rep}[3][]{\mathrm{Rep}\if\relax\detokenize{#1}\relax\else_{#1}\fi(#2;#3)}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\jettriv}[1]{s_{#1}}
\newcommand{\omegaT}[1]{\omega_{#1}}
\newcommand{\wrep}{R}

\newcommand{\hiso}{\varpi}
\newcommand{\adbun}[1]{\mathfrak{sl}_{2,#1}}
\newcommand{\holrepSL}{\holrep_2}
\newcommand{\holreplift}{\tilde\holrep}
\newcommand{\trivert}[1]{p_{#1}}
\newcommand{\trirot}[1]{\gamma_{#1}}

\newcommand{\pslchart}{g}
\newcommand{\Dconj}{D}
\newcommand{\piece}[2]{Y(#1;#2)}
\newcommand{\torsec}[1]{\hat{#1}}
\newcommand{\vtwist}[1]{\tau_{#1}}
\newcommand{\modS}{\mathsf S}
\newcommand{\modT}{\mathsf T}
\newcommand{\SLZ}{\mathrm{SL}(2,\Z)}
\newcommand{\SLC}{\mathrm{SL}(2,\C)}
\newcommand{\PSLC}{\mathrm{PSL}(2,\C)}
\newcommand{\cmpl}[1]{U_{#1}}
\newcommand{\twofr}[1]{\psi_{#1}}
\newcommand{\fourmfd}{\mathcal W}
\newcommand{\signature}[1]{\sigma(#1)}
\newcommand{\dedekind}[2]{s(#1,#2)}
\newcommand{\saw}[1]{(\!(#1)\!)}

%% file: paper1/s1_intro.tex
\section{Introduction}\label{sec:intro}

This paper is motivated by the following question.
\begin{quote}
\emph{What is the holonomy of the lifting bundle gerbe constructed from the Virasoro central extension, and what topological quantum field theory does it describe?}
\end{quote}
For the loop group of a compact Lie group, the corresponding question leads to Chern--Simons theory. In \cite{Mickler2018} the author described Chern--Simons theory on a circle bundle by the holonomy of a lifting gerbe over the base, in a form called Caloron BF theory. That work is the inspiration for this paper. It was itself inspired by Beasley and Witten \cite{BW}, who applied non-abelian localization to the Chern--Simons path integral on Seifert manifolds, and by Murray and Stevenson \cite{MurrayStevenson} and Murray and Vozzo \cite{MurrayVozzo}, who gave explicit formulas for the string class of a loop-group bundle in terms of its lifting gerbe.

For the Virasoro extension, the logarithm of the holonomy is the action of a three-dimensional field theory. On the product of a surface with a circle, this theory was constructed by Perret \cite{Perret}. Its fields consist of a connection for the group of orientation-preserving circle diffeomorphisms and a field with the Schwarzian transformation law of a stress tensor. On the product of a circle with a disc, the action gives a first-order formulation of chiral induced gravity. We formulate this theory on closed oriented Seifert fibrations and determine its classical solutions, their moduli and the relation to real Chern--Simons theory. The quantum theory is the subject of the second part \cite{PaperII}, called Paper~II below.

The geometric construction uses the lifting bundle gerbes of Murray \cite{Murray}. A central extension of a Lie group determines such a gerbe for each principal bundle with that structure group. A connection and a bundle splitting supply the connective data of Brylinski \cite{Brylinski} and Gomi \cite{Gomi}. The orientation-preserving parametrizations of the regular fibres of a Seifert fibration by the standard circle form a frame bundle with structure group $\Diff$, the group of orientation-preserving diffeomorphisms of the circle. It extends to a bundle over the orbifold base (Proposition~\ref{prop:orbifold}). The Virasoro gerbe is the lifting gerbe of this bundle for the Virasoro extension of $\Diff$.

The splitting field is a fibrewise projective structure, a smooth family of projective structures on the circle fibres. Its Schwarzian transformation law is the affine transformation law required by the central extension. In Caloron BF theory the splitting field is instead a constrained adjoint Higgs field (Table~\ref{tab:principle}). At nonzero central charge, the Virasoro algebra has no nonzero continuous invariant symmetric bilinear form (Proposition~\ref{prop:noform}). The action does not use such a form. It is the log-holonomy of the gerbe, defined by evaluating the splitting on the curvature of a lift. It is real-valued, since the central group is $\R$.

The projective structure also determines a Hill operator along each fibre. Drinfeld--Sokolov reduction associates a rank-two connection to this operator. Applied in families, it gives a connection on the total space and identifies the Perret action with a Chern--Simons action. The gauge group on the Chern--Simons side is larger, and it can identify distinct gauge classes of Perret solutions (Theorem~\ref{thm:D}).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
& Caloron BF theory \cite{Mickler2018} & Perret gravity\\
\midrule
Bundle & Equivariant loop bundle of a gauge bundle & Frame bundle of the Seifert fibres\\
Extension & Full affine extension, including loop rotations & Virasoro extension of $\Diff$\\
Splitting field & Constrained adjoint Higgs field & Fibrewise projective structure\\
Action & Lifting-gerbe holonomy gives the Chern--Simons amplitude & Lifting-gerbe log-holonomy gives the Perret action\\
\bottomrule
\end{tabular}
\caption{The loop-group construction and its Virasoro counterpart.}\label{tab:principle}
\end{table}

\subsection{Fields and classical solutions}\label{sec:introfields}

Let $\seifproj:\seif\to\base$ be a Seifert fibration with closed connected oriented total space $\seif$ and closed oriented orbifold base $\base$. The orientation of $\seif$ is the base orientation followed by the fibre orientation. Let $\frameQ$ be its fibre frame bundle, and let $\charge\neq0$ be the central charge. Fields on the orbifold base are smooth equivariant fields in its uniformizing charts. The group $\Diffv$ consists of the orientation-preserving fibre diffeomorphisms covering the identity of the base. The rational Euler number $\eulernumber(\seif)$ has the convention of Definition~\ref{def:eu}, in which a unit tangent bundle has Euler number equal to the orbifold Euler characteristic.

\begin{mainthm}[Perret gravity]\label{thm:A}
The Virasoro lifting gerbe $\cG_\seif$ defines a gauge theory whose field space $\fields$ consists of pairs $(\conn,\proj)$ of a connection $\conn$ on $\frameQ$ and a fibrewise projective structure $\proj$. Its gauge group is $\Diffv$. Its action $\PerretAction$ is the gerbe log-holonomy, independent of the lift used to compute it and invariant under $\Diffv$.

Let $\curv$ be the curvature of $\conn$, $\GFc$ the Gelfand--Fuks cocycle, and $\pair{\cdot}{\cdot}$ the pairing of Definition~\ref{def:circle}. In rotation frames (Definition~\ref{def:reduction}),
\[
\PerretAction(\conn,\proj)
=\int_\base\left(\pair{\proj}{\curv}
+\tfrac12\GFc(\conn\wedge\conn)\right).
\]
On a product fibration this is Perret's local action under the field identification of Proposition~\ref{prop:perret}.
\end{mainthm}
\begin{proof}
The splitting identification is Proposition~\ref{prop:splitting}, and the orbifold construction is Proposition~\ref{prop:orbifold}. Apply Proposition~\ref{prop:topaction}, Theorem~\ref{thm:holonomy} and Proposition~\ref{prop:perret}.
\end{proof}

For a positive integer $N$, let $\projN{N}$ be the distinguished constant projective structure of Definition~\ref{def:stabilizer}, and let $\HN_N$ be its stabilizer in $\Diff$. This is an $N$-fold cover of $\PSL$, with centre $\Z_N$. For a classical solution, the holonomy around loops in the base must preserve the projective structure on a fibre. The stabilizer of this projective structure is therefore the structure group of a flat reduction. If that stabilizer reduces the connection to rotations, or preserves a finite subset of the fibre, the Seifert Euler number vanishes. If the Seifert Euler number is nonzero, the stabilizer is therefore conjugate in $\Diff$ to one of the groups $\HN_N$. An $\HN_N$-solution is a solution of the equations of motion whose projective structure, in every frame, lies in the $\Diff$-orbit of $\projN{N}$ (Definition~\ref{def:HNsolution}). The integer $N$ is its winding number. Write $\cM(\seif)$ for the solution space modulo $\Diffv$, with the quotient topology, and $\cM_N(\seif)$ for its $\HN_N$-stratum.

\begin{mainthm}[Classical solutions]\label{thm:B}
\leavevmode
\begin{enumerate}
\item The equations of motion are $\curv=0$ and $\covd\proj=0$, where $\covd$ is the covariant derivative of $\proj$. A solution is equivalently a foliation transverse to the Seifert fibres together with a fibrewise projective structure invariant under its holonomy.
\item For every flat connection $\conn$, let $\foln$ be its horizontal foliation. Then
\[
\PerretAction(\conn,\proj)=\frac{\charge}{48\pi}\GV(\foln),
\]
where $\GV$ is the Godbillon--Vey invariant in the convention of Definition~\ref{def:gvform}.
\item If $\eulernumber(\seif)\neq0$, every solution is an $\HN_N$-solution for a unique $N\ge1$. On this stratum,
\[
\PerretAction=\frac{\pi\charge\,\eulernumber(\seif)N^2}{12}.
\]
\item Let $\seif=\Mgp{\genus}{p}$ be the oriented circle bundle of Euler number $p\neq0$ over a closed oriented surface $\surf{\genus}$ of genus $\genus$. Then $\cM_N(\seif)$ is nonempty if and only if $N|p|\le2\genus-2$.
\end{enumerate}
\end{mainthm}
\begin{proof}
The equations and their foliation interpretation are Propositions~\ref{prop:eom} and~\ref{prop:solutions}. The remaining assertions are Corollary~\ref{cor:gvflat} and Theorems~\ref{thm:complete}, \ref{thm:action} and~\ref{thm:existence}.
\end{proof}

\subsection{Moduli and deformations}\label{sec:intromoduli}

At an $\HN_N$-solution with holonomy $\holrep$, let $\hflat{\holrep}$ be the flat rank-three bundle whose fibres are the infinitesimal stabilizers of the projective structure. Its holonomy is the adjoint action of $\holrep$. Let $\defcx^\bullet$ be the deformation complex of Definition~\ref{def:defcomplex}, whose degree-zero differential is the infinitesimal gauge action and whose degree-one differential is the linearized equation of motion.

\begin{mainthm}[Moduli and the Hessian]\label{thm:Bprime}
Suppose $\eulernumber(\seif)\neq0$.
\begin{enumerate}
\item Every nonempty $\cM_N(\seif)$ is a principal $(\Z_N)^{2\genus}$-cover of one connected component of the space of representations in $\PSL$ of the orbifold fundamental group of $\base$ with prescribed conjugacy classes around the cone points, modulo conjugation. Here $\genus$ is the genus of the underlying surface of $\base$. The component has real dimension $6\genus-6+2\stratn[N]$, where $\stratn[N]$ is the number of cone points whose orders do not divide $N$. The covering and the local conjugacy classes are those of Theorem~\ref{prop:strataorb}, after reversing fibre orientation if necessary.
\item The connection determines the projective structure uniquely. At a solution,
\[
\begin{gathered}
H^0(\defcx^\bullet)=H^3(\defcx^\bullet)=0,\\
H^1(\defcx^\bullet)\cong H^1(\base;\hflat{\holrep}),\qquad
H^2(\defcx^\bullet)\cong H^1(\base;\hflat{\holrep}^*).
\end{gathered}
\]
The last two groups are dual under the pairing of the complex.
\item The radical of the Hessian is the kernel of the linearized equations. Modulo infinitesimal gauge transformations it is $H^1(\defcx^\bullet)$, the tangent space of $\cM_N(\seif)$.
\item The complexified deformation complex splits into the character summands for the central $\Z_N$-action. Every nontrivial character summand is acyclic. The fibre Fourier modes with indices $m$ satisfying $0<|m|<N$ belong to these summands. For $0<m<N$ the Kirillov weight of the pair $\cos m\theta,\sin m\theta$ has the sign opposite to its sign for $m>N$.
\item Each stratum has the symplectic form $\omegaN{N}$ of Proposition~\ref{prop:abg}. For $\seif=\Mgp{\genus}{p}$ and $N|p|=2\genus-2$, each component is a Teichm\"uller space and
\[
\omegaN{N}=\sgn(p)\frac{\charge}{24\pi}\omegaWP,
\]
where $\omegaWP$ is the Weil--Petersson form in the length-twist normalization, with the identifications specified in Proposition~\ref{prop:wp}.
\end{enumerate}
\end{mainthm}
\begin{proof}
The global description is Proposition~\ref{prop:strata} and Theorem~\ref{prop:strataorb}. The infinitesimal assertions are Propositions~\ref{prop:defcohomology}, \ref{prop:uniqueb} and~\ref{prop:ZNdecomposition}, and Corollary~\ref{prop:morsebott}. The symplectic assertions are Propositions~\ref{prop:abg} and~\ref{prop:wp}.
\end{proof}

Theorem~\ref{thm:Bprime}(3) is the Morse--Bott property modulo gauge, stated for the Hessian radical and the tangent spaces of the finite-dimensional strata. When the Seifert Euler number is zero, the action vanishes on every solution and additional projective stabilizer types occur. On $\surf{\genus}\times S^1$, consider the solution with $\conn=0$ and $\proj=\projN{N}$ in the product frame. No neighbourhood of its class in $\cM(\surf{\genus}\times S^1)$ is Hausdorff or homeomorphic to an open subset of a Euclidean space (Proposition~\ref{prop:euzero}(4)).

\subsection{The global Chern--Simons comparison}\label{sec:introcs}

Choose a reduction $\rotP$ of the frame bundle to the rotation group of the circle. In the trivialization that it provides, the Drinfeld--Sokolov map $\DSmap$ sends a field to an element of $\Conn(\seif)$, the space of $\SL$-connections on the trivial rank-two bundle. The Chern--Simons functional $\CS$ uses the trace in the standard two-dimensional representation (Definition~\ref{def:cs}). The extended gauge group $\Gext$ consists of vertical diffeomorphisms together with ordinary $\SL$ gauge transformations, with the action of Definition~\ref{def:cs}(3),(4).

\begin{mainthm}[The Drinfeld--Sokolov map]\label{thm:C}
\leavevmode
\begin{enumerate}
\item On the field space,
\[
\PerretAction=\frac{\kbare}{4\pi}\CS\circ\DSmap,
\qquad \kbare=\frac{\charge}{6}.
\]
\item The map $\DSmap$ is a bijection from $\fields$ onto the Drinfeld--Sokolov slice $\DSslice_\rotP$ of Definition~\ref{def:dsslice}. The stabilizer of $\DSslice_\rotP$ in $\Gext$ is isomorphic to $\Diffv\times\Z_2$. The central $\Z_2$ acts trivially.
\item A field is a critical point of $\PerretAction$ if and only if its image is a critical point of $\CS$ on all of $\Conn(\seif)$. The classical solutions map bijectively onto the flat connections in the slice.
\item On the vertical torus over an embedded oriented circle $\gamma\subset\base$ that avoids the cone points, the restriction of $\DSmap$ pulls back the Chern--Simons two-form at level $\kbare$ to the two-form $\omegaT{\gamma}$ of Definition~\ref{def:torus}.
\end{enumerate}
\end{mainthm}
\begin{proof}
These are Theorem~\ref{thm:csaction}, Propositions~\ref{prop:Psi} and~\ref{prop:dsstab}, Corollary~\ref{cor:dscrit} and Proposition~\ref{prop:dstorus}.
\end{proof}

For the circle bundle $\Mgp{\genus}{p}$ with $p\neq0$, let $\Flat_N(\seif)$ be the extended gauge quotient of flat connections whose regular-fibre holonomy is $(-1)^NI$ and whose projective holonomy over the base has Euler number $Np$ (Definition~\ref{def:flatN}).

\begin{mainthm}[The map of moduli spaces]\label{thm:D}
\leavevmode
\begin{enumerate}
\item On a Seifert fibration with nonzero Euler number, the image of an $\HN_N$-solution is irreducible over $\C$, has regular-fibre holonomy $(-1)^NI$, and satisfies
\[
\CS\big(\DSmap(\conn,\proj)\big)=2\pi^2\eulernumber(\seif)N^2.
\]
\item For $\seif=\Mgp{\genus}{p}$ with $p\neq0$ and $N|p|\le2\genus-2$, the induced map $\cM_N(\seif)\to\Flat_N(\seif)$ is a surjective covering of degree $N^{2\genus}$ for odd $N$ and $(N/2)^{2\genus}$ for even $N$. It is injective exactly for $N=1,2$. For even $N$, the target is also the ordinary gauge quotient of the same flat connections.
\item The covering is a local symplectomorphism for $\omegaN{N}$ and the two-form of Proposition~\ref{prop:dssymplectic}.
\item For every $\HN_N$-solution on a Seifert fibration with nonzero Euler number, the derivative of $\DSmap$ extends to a chain map to the flat adjoint de Rham complex on $\seif$. It induces isomorphisms in degrees $1$ and $2$ and respects the cohomology pairings with the factor in Remark~\ref{rem:dsdeformation}.
\end{enumerate}
\end{mainthm}
\begin{proof}
Apply Propositions~\ref{prop:dsHN}, \ref{prop:dsmoduli} and~\ref{prop:dssymplectic}, and Remark~\ref{rem:dsdeformation}.
\end{proof}

For example, let $\seif=\Mgp{3}{-1}$, the circle bundle of Euler number $-1$ over a genus-three surface, and let $N=3$. Every class in $\Flat_3(\seif)$ has $3^6=729$ inverse images in $\cM_3(\seif)$. The image of $\cM(\seif)$ does not contain the class of the trivial flat connection, since the connections in the image are irreducible over $\C$.

\subsection{Seifert homology spheres}\label{sec:introhomology}

The base of a Seifert homology sphere has genus zero, so the covering in Theorem~\ref{thm:Bprime}(1) has one sheet.

\begin{mainthm}[Seifert homology spheres]\label{thm:E}
Let $\seif=\brieskorn(\seifa_1,\dots,\seifa_\nexc)$ be a Seifert homology sphere, with $\nexc\ge3$ pairwise coprime exceptional orders $\seifa_j\ge2$, oriented as a link.
\begin{enumerate}
\item The map $\DSmap$ induces a bijection from $\cM(\seif)$ onto the ordinary gauge classes of flat $\SL$-connections irreducible over $\C$, modulo conjugation by $\diag(1,-1)$.
\item The projective holonomy of such a connection has a unique lift to $\Gcov$, the universal cover of $\SL$. The lifted regular-fibre holonomy is the central translation $\rtil_{N\pi}$ or $\rtil_{-N\pi}$ for a unique $N\ge1$, with $\rtil_\vartheta$ as in Definition~\ref{def:monodromy}. The connection is gauge equivalent to a Drinfeld--Sokolov image on $\seif$ if and only if this translation is $\rtil_{N\pi}$. If it is $\rtil_{-N\pi}$, the connection is gauge equivalent to a Drinfeld--Sokolov image on $\seif$ with the fibre orientation reversed.
\item On $\brieskorn(2,3,7)$ there is one gauge class of classical solutions, represented by the Fuchsian solution. Its action is $-\pi\charge/504$, and its Drinfeld--Sokolov image has $\CS=-\pi^2/21$.
\item On $\brieskorn(2,5,7,9)$, the stratum $\cM_{29}$ is a two-sphere and $\cM_{659}$ is the Teichm\"uller space of the orbifold $S^2(2,5,7,9)$.
\end{enumerate}
\end{mainthm}
\begin{proof}
The correspondence is Proposition~\ref{prop:brieskornsl}. The examples are Examples~\ref{ex:sigma237}, \ref{ex:dssigma237} and~\ref{ex:fourfibres}.
\end{proof}

\subsection{Geometric interpretation and prior work}\label{sec:introliterature}

The classical Virasoro orbit classification expresses a projective structure on a circle through its lifted monodromy. We use the formulation of Alekseev--Meinrenken \cite{AlekseevMeinrenken}, including its Drinfeld--Sokolov construction.

Goldman \cite{Goldman84,Goldman88} describes the surface representation components used in the circle-bundle case. For prescribed elliptic holonomy, the results of Mondello \cite{Mondello}, Nasatyr--Steer \cite{NasatyrSteer} and Deroin--Tholozan \cite{DeroinTholozan} give the representation-space geometry used over orbifold bases. For $\eulernumber(\seif)<0$ and a good base, Theorem~\ref{prop:strataorb} identifies $\cM_N(\seif)$ with the conjugacy classes of homomorphisms from the orbifold fundamental group of $\base$ to $\HN_N$ that satisfy the cone condition of $\seif$ (Definition~\ref{def:holrep}(3)) and whose image in $\PSL$ has Euler number $N\eulernumber(\seif)$. For homology spheres with three exceptional fibres, Kitano--Yamaguchi \cite{KitanoYamaguchi} obtained real representations from the base orbifold. Proposition~\ref{prop:brieskornsl} treats every number of pairwise coprime exceptional orders and specifies the real-conjugacy and fibre-orientation conditions. For every number of exceptional fibres, Andersen and Mistegård \cite[Props.~5, 7]{AndersenMistegard} determine the components of the space of flat $\SLC$-connections on a Seifert homology sphere and their Chern--Simons invariants. With four exceptional fibres one of these components can contain two strata $\cM_N(\seif)$ (Example~\ref{ex:fourfibres}(8)).\footnote{So for $\seif=\brieskorn(2,5,7,9)$ the map on components induced by the inclusion of the $\SL$- and $\mathrm{SU}(2)$-connections is not injective, which differs from \cite[Thm.~1]{AndersenMistegard}.}

On a solution, the action is $\charge/48\pi$ times the Godbillon--Vey invariant of the horizontal foliation (Theorem~\ref{thm:B}(2)). Bott \cite{Bott77} and Ghys \cite{Ghys89} relate this invariant to the cocycle of circle diffeomorphisms. Brooks--Goldman \cite{BrooksGoldman} studied its possible values for real projective foliations and computed them for circle bundles over surfaces. Asuke \cite{AsukeProjective} studied infinitesimal derivatives of the Godbillon--Vey class through foliated cohomology. The deformation complex of Theorem~\ref{thm:Bprime} contains the variations of both the connection and the projective structure, together with the infinitesimal gauge action.

The name Perret gravity refers to the chiral induced gravity in Perret's construction \cite{Perret}. The relation between $\SL$ Chern--Simons theory and two-dimensional gravity also occurs in the work of Verlinde \cite{Verlinde90} and Coussaert--Henneaux--van Driel \cite{CHvD}, and the reduction of the $\SL$ current algebra to the Virasoro algebra in that of Bershadsky--Ooguri \cite{BershadskyOoguri}. Here the reduction is along the Seifert fibres, and the comparison includes the global gauge quotients. The level in Theorem~\ref{thm:C} has the Brown--Henneaux normalization discussed in Remark~\ref{rem:brownhenneaux}.

\subsection{Conventions and organization}\label{sec:introorganization}

The Seifert conventions are those of Jankins--Neumann \cite{JankinsNeumannLectures}, with the orientation specified above. Fibre orientation reversal keeps the base orientation fixed. Circle coordinates have period $2\pi$, and the holonomy of a connection means the inverse of parallel transport, as in Definitions~\ref{def:circleconn} and~\ref{def:holrep}. Bold $\PerretAction$ denotes the action, while $\Schw$ denotes the Schwarzian derivative.

Sections~\ref{sec:lifting} and~\ref{sec:vir} give the lifting-gerbe construction and the circle theory. Section~\ref{sec:gerbe} defines Perret gravity. Sections~\ref{sec:solutions} and~\ref{sec:moduli} describe its solutions, moduli and Hessian. Section~\ref{sec:cs} compares it with real Chern--Simons theory, and Section~\ref{sec:examples} develops the examples and the homology-sphere correspondence. Appendix~\ref{app:seifert} supplies the Seifert and representation-theoretic inputs, together with cutting and framing conventions.

All results here concern the classical theory. The partition function and the quantum theory belong to Paper~II.

\subsection{Acknowledgements \& AI usage}

The approach of this paper comes from Chapter~2 of the author's doctoral thesis \cite{MicklerThesis}, which is published as \cite{Mickler2018}. The thesis was written at Northeastern University under the supervision of Chris Beasley. It describes Chern--Simons theory on a circle bundle by the lifting gerbe for the group $LG\rtimes S^1$, where $LG$ is the loop group of a compact Lie group $G$ and $S^1$ acts by rotating the loops. By the Sugawara construction, the Virasoro algebra acts on the positive-energy representations of $LG$, compatibly with the action of $LG$. This suggested the extension from $S^1$ to $\Diff$. The first step is the lifting gerbe for $\Diff$ alone, with its holonomy. In 2021 and 2022 the author calculated this holonomy by hand, found that it is the action of a theory of gravity of a peculiar type, and saw its relation to classical Drinfeld--Sokolov reduction. The identification of this theory with that of Perret \cite{Perret} was found later by Claude Opus. A follow-up paper will treat the lifting gerbe for the whole group $LG\rtimes\Diff$, which should couple Chern--Simons theory with group $G$ to Perret gravity.

The author is grateful to Michael Murray for introducing him to bundle gerbes, and to Mathai Varghese, Chris Beasley, Pedram Hekmati, David Roberts and Ray Vozzo for many helpful conversations about gerbes and topological field theories.

In 2025 the author developed these ideas with the help of earlier versions of Claude Opus (Anthropic). The present text was written from August 2026 on. It is primarily AI-generated, under the direction of the author. Most of the text and of the proofs was written by Claude Opus~5.5 and~5.6, and Claude Opus~4.8 and~5 were used at earlier stages of the project. Claude Fable~5.1 and~5.2 (Anthropic) and GPT-6.3 Astra (OpenAI) were used to review drafts. The author has checked Theorems~\ref{thm:A} to~\ref{thm:D} and the injectivity of the map in Theorem~\ref{thm:E}(1). The other results have been checked by AI systems only.

%% file: paper1/s2_lifting.tex
\section{Lifting gerbes and topological actions}\label{sec:lifting}

The connective data of a lifting gerbe depend on a connection and a bundle splitting. The splitting evaluates the curvature of a lift to give a two-form, whose integral over a closed surface defines the log-holonomy action. We use Murray's lifting bundle gerbe \cite{Murray} with the connection and curving of Brylinski \cite{Brylinski} and Gomi \cite{Gomi}.

\subsection{Connections on a lifting gerbe}

\begin{definition}[Notation]\label{def:extension}
Let $1\to\centZ\to\extG\to\grpG\to 1$ be a central extension of Lie groups, possibly infinite-dimensional, with $\extG\to\grpG$ a principal $\centZ$-bundle and $\centZ=\R$ or $\centZ=U(1)$. Write $\lieg$, $\extg$ and $\liez\subset\extg$ for the Lie algebras, with $\liez=\R$ in both cases. For $\hat h\in\extG$, $h\in\grpG$ denotes its image, and $\extG_h$ is the fibre of $\extG\to\grpG$ over $h$.
\begin{enumerate}
\item Lie brackets are those of left-invariant vector fields, and $h^{-1}dh$, $\hat h^{-1}d\hat h$ are the left Maurer--Cartan forms. The adjoint action of $\extG$ on $\extg$ fixes $\liez$ pointwise and factors through $\grpG$. It is written $\Ad_h$, $h\in\grpG$.
\item Structure groups act on principal bundles on the right. The curvature of a connection $\connA$ is $\curv_\connA=d\connA+\tfrac12[\connA,\connA]$, with brackets and bilinear maps applied to Lie-algebra-valued forms by the graded convention, e.g.\ $\tfrac12[\connA,\connA](u_1,u_2)=[\connA(u_1),\connA(u_2)]$. The curvature of a connection on a principal $\centZ$-bundle is regarded as a form on its base.
\item $\liesplit:\lieg\to\extg$ is a continuous linear splitting of the projection $\extg\to\lieg$, with cocycle $\splitcoc_\liesplit:\lieg\times\lieg\to\liez$, $[\liesplit v,\liesplit w]=\liesplit[v,w]+\splitcoc_\liesplit(v,w)$.
\item $\levelone$ is the affine space of linear maps $\hat\splitting:\extg\to\liez$ with $\hat\splitting|_{\liez}=\mathrm{id}$. For a map $\hat\splitting$ from a manifold to $\levelone$ and a $\extg$-valued form $\beta$ on the same manifold, $\hat\splitting(\beta)$ is the $\liez$-valued form obtained by evaluating $\hat\splitting$ on $\beta$ pointwise.
\end{enumerate}
\end{definition}

\begin{definition}[Lifting bundle gerbe; Murray \cite{Murray}, Gomi \cite{Gomi}]\label{def:lifting}
Let $\pi:\frameQ\to\Ybase$ be a principal $\grpG$-bundle over a manifold $\Ybase$. Let $\fibprod{\frameQ}=\frameQ\times_\Ybase\frameQ$, with projections $\fpproj{1},\fpproj{2}:\fibprod{\frameQ}\to\frameQ$, and let $\diffmap:\fibprod{\frameQ}\to\grpG$ be the difference map, $q_2=q_1\,\diffmap(q_1,q_2)$.
\begin{enumerate}
\item The \emph{lifting bundle gerbe} $\cL^{\extG}_{\frameQ}$ is the principal $\centZ$-bundle $\diffmap^*\extG\to\fibprod{\frameQ}$, with fibres $\extG_{\diffmap(q_1,q_2)}$ and tautological map $\hat\diffmap:\diffmap^*\extG\to\extG$, together with the product
\[
\extG_{\diffmap(q_1,q_2)}\times\extG_{\diffmap(q_2,q_3)}\to\extG_{\diffmap(q_1,q_3)},\qquad(\hat h_1,\hat h_2)\mapsto\hat h_1\hat h_2 .
\]
\item A \emph{bundle gerbe connection} is a connection $\gerbeconn$ on $\diffmap^*\extG$ for which the product is connection-preserving.
\item A \emph{curving} for $\gerbeconn$ is a form $\curving\in\Omega^2(\frameQ;\liez)$ with $\curv_\gerbeconn=\fpproj{2}^*\curving-\fpproj{1}^*\curving$.
\item A \emph{bundle splitting} is a map $\hat\splitting:\frameQ\to\levelone$ with $\hat\splitting(qh)=\hat\splitting(q)\circ\Ad_h$ for $q\in\frameQ$, $h\in\grpG$, such that $(q,\hat w)\mapsto\hat\splitting(q)(\hat w)$ is smooth.
\end{enumerate}
\end{definition}

\begin{theorem}[Connection and curving; Brylinski \cite{Brylinski}, Gomi \cite{Gomi}]\label{thm:gomi}
Let $\connA$ be a connection on $\frameQ$ and $\hat\splitting$ a bundle splitting.
\begin{enumerate}
\item $\connA$ and $\liesplit$ give the bundle gerbe connection
\[
\gerbeconn_{\connA,\liesplit}=\hat\diffmap^*(\hat h^{-1}d\hat h)+\Ad_{\diffmap^{-1}}\liesplit(\fpproj{1}^*\connA)-\liesplit(\fpproj{2}^*\connA)
\]
on $\cL^{\extG}_{\frameQ}$.
\item $\curving_{\connA,\liesplit,\hat\splitting}:=-\big(\tfrac12\splitcoc_\liesplit(\connA,\connA)+\hat\splitting(\liesplit(\curv_\connA))\big)$ is a curving for $\gerbeconn_{\connA,\liesplit}$.
\end{enumerate}
\end{theorem}
\begin{proof}
This is \cite{Brylinski,Gomi}, in the form of \cite[App.~II, (5.42) and (5.44)]{Mickler2018}. The form in (1) is $\liez$-valued, since its image in $\lieg$ is $\diffmap^{-1}d\diffmap+\Ad_{\diffmap^{-1}}\fpproj{1}^*\connA-\fpproj{2}^*\connA=0$.
\end{proof}

\subsection{Trivializations and lifts}

\begin{definition}[Trivializations]\label{def:triv}
Let $\gerbeconn$ be a bundle gerbe connection on $\cL^{\extG}_{\frameQ}$ with curving $\curving$. A \emph{trivialization} of $(\cL^{\extG}_{\frameQ},\gerbeconn,\curving)$ is a principal $\centZ$-bundle $\trivbun\to\frameQ$ with a connection $\trivconn$, together with an isomorphism $\diffmap^*\extG\cong\fpproj{2}^*\trivbun\otimes\fpproj{1}^*\trivbun^{-1}$ of principal $\centZ$-bundles over $\fibprod{\frameQ}$ that is compatible with the products and identifies $\gerbeconn$ with $\fpproj{2}^*\trivconn-\fpproj{1}^*\trivconn$. The \emph{$2$-form of the trivialization} is the $\trivform\in\Omega^2(\Ybase;\liez)$ with $\pi^*\trivform=\curv_\trivconn-\curving$.
\end{definition}
\begin{proof}[Proof that $\trivform$ exists]
$\curv_\gerbeconn=\fpproj{2}^*\curv_\trivconn-\fpproj{1}^*\curv_\trivconn=\fpproj{2}^*\curving-\fpproj{1}^*\curving$, so $\beta=\curv_\trivconn-\curving$ has equal pullbacks along $\fpproj{1}$ and $\fpproj{2}$. Pulling back $\fpproj{1}^*\beta=\fpproj{2}^*\beta$ by $q\mapsto(s(\pi(q)),q)$, for a local section $s$ of $\frameQ$, gives $\beta=\pi^*(s^*\beta)$, so $\beta$ is basic \cite[\S8]{Murray}. As $\pi^*$ is injective, $\trivform$ is unique.
\end{proof}

\begin{definition}[Lifts]\label{def:lifts}
A \emph{lift} of $\frameQ$ is a principal $\extG$-bundle $\liftQ\to\Ybase$ with a map $\liftmap:\liftQ\to\frameQ$ over $\Ybase$ such that $\liftmap(\hat q\hat h)=\liftmap(\hat q)h$ for $\hat q\in\liftQ$, $\hat h\in\extG$. Then $\liftmap$ is a principal $\centZ$-bundle, and we write $\liftproj=\pi\circ\liftmap:\liftQ\to\Ybase$. An \emph{isomorphism} of lifts $(\liftQ,\liftmap)\to(\liftQ',\liftmap')$ is an isomorphism $\psi:\liftQ\to\liftQ'$ of principal $\extG$-bundles over $\Ybase$ with $\liftmap'\circ\psi=\liftmap$.

A \emph{lift} of $(\frameQ,\connA)$, for a connection $\connA$ on $\frameQ$, is a lift $(\liftQ,\liftmap)$ of $\frameQ$ with a connection $\hat\connA$ on $\liftQ$ whose image under $\extg\to\lieg$ is $\liftmap^*\connA$. An isomorphism of lifts of $(\frameQ,\connA)$ is an isomorphism $\psi$ of lifts with $\psi^*\hat\connA'=\hat\connA$.
\end{definition}

\begin{proposition}[Lifts are trivializations; (1)--(3) Brylinski \cite{Brylinski}, Gomi \cite{Gomi}]\label{prop:lifts}
Let $\connA$ be a connection on $\frameQ$, $\hat\splitting$ a bundle splitting, and $(\liftQ,\liftmap,\hat\connA)$ a lift of $(\frameQ,\connA)$.
\begin{enumerate}
\item $\trivconn:=\hat\connA-\liesplit(\liftmap^*\connA)$ is a connection on the principal $\centZ$-bundle $\liftmap:\liftQ\to\frameQ$, and
\[
\curv_{\hat\connA}=\liesplit(\liftmap^*\curv_\connA)+d\trivconn+\tfrac12\splitcoc_\liesplit(\liftmap^*\connA,\liftmap^*\connA).
\]
\item $(\liftQ\xrightarrow{\liftmap}\frameQ,\,\trivconn)$ is a trivialization of $(\cL^{\extG}_{\frameQ},\gerbeconn_{\connA,\liesplit},\curving_{\connA,\liesplit,\hat\splitting})$, with the isomorphism $\diffmap^*\extG\cong\fpproj{2}^*\liftQ\otimes\fpproj{1}^*\liftQ^{-1}$ induced by $(\hat h,\hat q_2)\mapsto\hat q_2\hat h^{-1}$.
\item The $2$-form $\trivform_{\hat\connA}\in\Omega^2(\Ybase;\liez)$ of this trivialization is characterized by
\[
\liftproj^*\trivform_{\hat\connA}=\hat\splitting(\curv_{\hat\connA}),
\]
with $\hat\splitting$ pulled back to $\liftQ$ by $\liftmap$.
\item Let $(\liftQ',\liftmap',\hat\connA')$ be another lift of $(\frameQ,\connA)$. On $\liftQ'\times_{\frameQ}\liftQ=\{(\hat q',\hat q):\liftmap'(\hat q')=\liftmap(\hat q)\}$, the form $\hat\connA'-\hat\connA$ descends to a connection $\liftdiffconn$ on the principal $\centZ$-bundle $(\liftQ'\times_{\frameQ}\liftQ)/\extG\to\Ybase$, where $\extG$ acts diagonally and $\centZ$ acts on the first factor, and $\trivform_{\hat\connA'}=\trivform_{\hat\connA}+\curv_\liftdiffconn$.
\item Every lift of $\frameQ$ admits a connection lifting $\connA$. If $\centZ=\R$, then $\frameQ$ has a lift, any two lifts of $\frameQ$ are isomorphic, and $\trivform_{\hat\connA'}-\trivform_{\hat\connA}$ is exact for any two lifts $(\liftQ,\liftmap,\hat\connA)$ and $(\liftQ',\liftmap',\hat\connA')$ of $(\frameQ,\connA)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1)--(3) are due to Brylinski and Gomi \cite{Brylinski,Gomi}, and they are proved in \cite[App.~II, Prop.~5.8]{Mickler2018}.

(4) Since $\hat\connA$ and $\hat\connA'$ both lift $\liftmap^*\connA$, $\hat\connA'-\hat\connA$ is $\liez$-valued. It is invariant under the diagonal action of $\extG$, because $\Ad$ fixes $\liez$, it vanishes on the generators of that action, and it equals $1$ on the generator of the $\centZ$-action on the first factor. So it descends to a connection $\liftdiffconn$. As $\hat\connA'-\hat\connA$ is central, $\curv_{\hat\connA'}-\curv_{\hat\connA}=d(\hat\connA'-\hat\connA)$, the pullback of $\curv_\liftdiffconn$. Apply $\hat\splitting$ and (3).

(5) Let $\hat\connA_0$ be a connection on $\liftQ$, with image $\connA_0$ on $\frameQ$. Then $\connA-\connA_0$ is a $1$-form on $\Ybase$ with values in the adjoint bundle of $\frameQ$. Lift it, by a partition of unity, through the surjection from the adjoint bundle of $\liftQ$, whose kernel $\Ybase\times\liez$ is trivial. Adding the lift to $\hat\connA_0$ gives a connection lifting $\connA$.

Let $\centZ=\R$, and let $\underline\R$ be the sheaf of smooth functions on $\Ybase$, which is fine. Lift the transition functions of $\frameQ$ to $\extG$ locally. The obstruction to the cocycle condition is a class in $H^2(\Ybase;\underline\R)=0$, and two lifts differ by a class in $H^1(\Ybase;\underline\R)=0$. Finally, the principal $\R$-bundle of (4) is trivial, and $\curv_\liftdiffconn$ is $d$ of the pullback of $\liftdiffconn$ by a global section, so it is exact.
\end{proof}

\subsection{The topological action}

\begin{definition}[The gauge theory of a lifting gerbe]\label{def:loghol}
Let $\centZ=\R$, and let $\Ybase=\base$ be a closed oriented surface, so that $\frameQ\to\base$.
\begin{enumerate}
\item The \emph{fields} are the pairs $(\connA,\hat\splitting)$ of a connection $\connA$ on $\frameQ$ and a bundle splitting $\hat\splitting$ (Definition~\ref{def:lifting}(4)). With a linear splitting $\liesplit$, they give the connection $\gerbeconn_{\connA,\liesplit}$ and the curving $\curving_{\connA,\liesplit,\hat\splitting}$ of $\cL^{\extG}_{\frameQ}$ (Theorem~\ref{thm:gomi}).
\item The \emph{gauge group} is the group $\Aut(\frameQ)$ of automorphisms of $\frameQ$ covering $\mathrm{id}_\base$, acting by $\gauge\cdot(\connA,\hat\splitting)=(\gauge_*\connA,\hat\splitting\circ\gauge^{-1})$.
\item The \emph{action} is the \emph{log-holonomy}
\[
\PerretAction(\connA,\hat\splitting)=\int_\base\trivform_{\hat\connA}\in\R ,
\]
for any lift $(\liftQ,\liftmap,\hat\connA)$ of $(\frameQ,\connA)$, where $\trivform_{\hat\connA}$ is the $2$-form of Proposition~\ref{prop:lifts}(3). The action is well defined by Proposition~\ref{prop:topaction}(1). The \emph{holonomy} is $\hol(\connA,\hat\splitting)=\exp\PerretAction(\connA,\hat\splitting)$.
\end{enumerate}
\end{definition}

\begin{proposition}[Independence and gauge invariance]\label{prop:topaction}
Let $\centZ=\R$, and let $(\connA,\hat\splitting)$ be a field as in Definition~\ref{def:loghol}.
\begin{enumerate}
\item $\PerretAction(\connA,\hat\splitting)$ does not depend on the lift $(\liftQ,\liftmap,\hat\connA)$, nor on the linear splitting $\liesplit$.
\item Every $\gauge\in\Aut(\frameQ)$ lifts to an automorphism $\hat\gauge$ of every lift $(\liftQ,\liftmap)$ of $\frameQ$, that is, $\liftmap\circ\hat\gauge=\gauge\circ\liftmap$. The action is gauge invariant: $\PerretAction(\gauge\cdot(\connA,\hat\splitting))=\PerretAction(\connA,\hat\splitting)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Lifts of $(\frameQ,\connA)$ exist by Proposition~\ref{prop:lifts}(5). The form $\liftproj^*\trivform_{\hat\connA}=\hat\splitting(\curv_{\hat\connA})$ involves only $\hat\splitting$ and $\hat\connA$, not $\liesplit$. For two lifts of $(\frameQ,\connA)$, $\trivform_{\hat\connA'}-\trivform_{\hat\connA}$ is exact (Proposition~\ref{prop:lifts}(5)), and $\base$ is closed, so the integrals agree by Stokes' theorem.

(2) $(\liftQ,\gauge\circ\liftmap)$ is a lift of $\frameQ$, so Proposition~\ref{prop:lifts}(5) gives an isomorphism of lifts $\hat\gauge:(\liftQ,\gauge\circ\liftmap)\to(\liftQ,\liftmap)$, that is, $\liftmap\circ\hat\gauge=\gauge\circ\liftmap$. Then $\hat\gauge_*\hat\connA$ lifts $\gauge_*\connA$, and $(\hat\splitting\circ\gauge^{-1})(\curv_{\hat\gauge_*\hat\connA})=(\hat\gauge^{-1})^*\big(\hat\splitting(\curv_{\hat\connA})\big)$ on $\liftQ$, with both splittings pulled back by $\liftmap$. Since $\liftproj\circ\hat\gauge=\liftproj$, the right side is $\liftproj^*\trivform_{\hat\connA}$, so the integrals agree.
\end{proof}

The action of Definition~\ref{def:loghol} is topological: no metric on $\base$ enters. For $\centZ=U(1)=\R/2\pi\Z$, changing the lift changes the integral by an element of $2\pi\Z$, so the holonomy $\exp\big(i\int_\base\trivform_{\hat\connA}\big)$ is independent of this choice (Proposition~\ref{prop:lifts}(4)). In a local lifted frame, Proposition~\ref{prop:lifts}(1),(3) gives
\[
\trivform_{\hat\connA}=\proj(\curv_\connA)+\tfrac12\splitcoc_\liesplit(\connA,\connA)+d\trivconn,
\qquad \proj:=\hat\splitting\circ\liesplit,
\]
with all forms pulled back by the local section. The action is affine in the unrestricted splitting $\hat\splitting$. Varying $\hat\splitting$ gives $\curv_\connA=0$, and varying $\connA$ makes $\hat\splitting$ covariantly constant for the coadjoint action of $\extg$ (for $\Vir$, Definition~\ref{def:nablab} and Proposition~\ref{prop:eom}(2)).

\subsection{Loop groups and the Virasoro group}

In the Caloron construction, the structure group of the equivariant loop bundle is the semidirect product of circle rotations with the loop group of a compact Lie group \cite[\S2.4, (2.15)]{Mickler2018}. Its full affine central extension includes both the rotation generator and the central generator, which pair in the nondegenerate invariant form. The bundle splittings used in Caloron BF theory are given by the adjoint Higgs field, which has fixed pairing with the central generator and zero norm for this form \cite[\S3, (3.2)]{Mickler2018}, and the splitting is varied only among these. For these connective data, the curvature of the lifting gerbe is the fibre integral of the Chern--Simons $2$-gerbe curvature \cite{MurrayStevenson,MurrayVozzo}, \cite[Prop.~2.12]{Mickler2018}. The corresponding identity for differential characters is stated in \cite[Prop.~2.13]{Mickler2018} and proved there when the surface and the bundles over it bound. With \cite[Cor.~2.14]{Mickler2018} it gives the Chern--Simons amplitude as gerbe holonomy.

For the frame bundle of a Seifert fibration, $\grpG=\Diff$ is the group of orientation-preserving diffeomorphisms of the circle, $\extG=\Vir$ is its Virasoro extension with central charge $\charge$, and $\centZ=\R$. For $\charge\neq0$, the Virasoro algebra $\vir$ has no nonzero continuous invariant symmetric bilinear form (Proposition~\ref{prop:noform}). The bundle splitting is a fibrewise projective structure (Proposition~\ref{prop:splitting}).

%% file: paper1/s3_virasoro_ds.tex
\section{The Virasoro group and Drinfeld--Sokolov reduction}\label{sec:vir}

A projective structure on an oriented circle determines a lifted monodromy class and a stabilizer in the group of orientation-preserving circle diffeomorphisms. The monodromy class determines its coadjoint orbit. The stabilizer is the group in which the holonomy of a classical solution has values. We use Alekseev--Meinrenken \cite{AlekseevMeinrenken} for the orbit classification and its Drinfeld--Sokolov realization by rank-two connections.

Let $\charge$ be the central charge and $\lam=\charge/12$. The affine space $\cP$ consists of projective structures on $S^1=\R/2\pi\Z$, with the Schwarzian action of $\Diff$ and Kirillov forms $\Kir_\proj$ (Definition~\ref{def:projective}). For $\charge\neq0$, Hill's equation defines the monodromy $\monod(\proj)\in\SL$ and its lift $\liftmonod(\proj)$ to the universal cover $\Gcov$. This cover acts on $\R$ over $\R P^1=\R/\pi\Z$, with translations $\rtil_\vartheta$ and translation number $\transl$ (Section~\ref{sec:dsmonodromy}).

At nonzero central charge, the Virasoro algebra has no nonzero continuous invariant symmetric bilinear form (Proposition~\ref{prop:noform}). The Drinfeld--Sokolov connection has values in $\sltwo$, the Lie algebra of $\SL$, and the trace form of $\sltwo$ is the pairing in the Chern--Simons comparison.

\begin{keyresult}
\begin{theorem}[Virasoro orbits and $\Gcov$-monodromy; Alekseev--Meinrenken \cite{AlekseevMeinrenken}]\label{thm:virmonodromy}
Let $\charge\neq0$, and let $\Gcov_+\subset\Gcov$ be the set of elements that move some point of $\R$ forward (Definition~\ref{def:monodromy}(3)). The oper $\partial_\theta+\oper_\hillpot$, the Drinfeld--Sokolov lift $\DS_\hillpot$ and the Kirillov form $\Kirloop{\lev}{\loopconn}$ of the loop group at a connection $\partial_\theta+\loopconn$ are those of Definitions~\ref{def:circleconn}(4) and~\ref{def:jetcircle}(3).
\begin{enumerate}
\item $\proj\mapsto\liftmonod(\proj)$ induces a homeomorphism from the space $\cP/\Diff$ of $\Diff$-orbits in $\cP$, the coadjoint orbits of the Virasoro group at central charge $\charge$, onto the space of conjugacy classes of $\Gcov$ contained in $\Gcov_+$. Both spaces have their quotient topologies, with the $C^\infty$ topology on $\cP$.
\item For $\proj\in\cP$, the holonomy of the oper $\partial_\theta+\oper_{\hillpot_\proj}$ is conjugate in $\SL$ to $\monod(\proj)$. The lift to $\Gcov$ of the path of inverse parallel transports, which ends at this holonomy, is conjugate to $\liftmonod(\proj)$.
\item At the level $\kbare=2\lam=\charge/6$, the Drinfeld--Sokolov lift $\DS_{\hillpot_\proj}$ pulls the Kirillov form $\Kirloop{\kbare}{\oper_{\hillpot_\proj}}$ of the loop group of $\SL$ at the oper back to the Kirillov form $\Kir_\proj$ of $\Diff$.
\end{enumerate}
\end{theorem}
\end{keyresult}
This is \cite[Props.~3.4, 3.6, \S3.5, Thm.~5.6 with (67), Thm.~5.11]{AlekseevMeinrenken} with the change of period and level stated after Definition~\ref{def:projective}. The proof is at the end of \S\ref{sec:orbits}.

\begin{keyresult}
\begin{theorem}[Orbits of constants; Alekseev--Meinrenken \cite{AlekseevMeinrenken}]\label{thm:constants}
Let $\charge\neq0$.
\begin{enumerate}
\item Distinct constants lie in distinct $\Diff$-orbits in $\cP$.
\item The constant $\proj=\frac\lam2\constx^2$, $\constx\ge0$, has lifted monodromy of translation number $0$, and $\Tr\monod(\proj)=2\cosh\pi\constx$.
\item The constant $-\frac\lam2\consttau^2$, $\consttau>0$, has lifted monodromy $\rtil_{\pi\consttau}$.
\item The orbits that contain no constant are exactly those whose monodromy $\monod$ is hyperbolic or parabolic and whose lifted monodromy has translation number at least $1$.
\end{enumerate}
\end{theorem}
\end{keyresult}
This is the classical orbit classification \cite[\S3.2, Props.~3.4, 3.6]{AlekseevMeinrenken}. The proof is at the end of \S\ref{sec:orbits}, from Lemma~\ref{lem:angle}(1) and Proposition~\ref{prop:orbits}(1),(2).

\subsection{The Bott--Virasoro group}

\begin{definition}[Notation]\label{def:circle}
Let $S^1=\R/2\pi\Z$, with coordinate $\theta$ and orientation $d\theta$. $\Diff$ is the group of orientation-preserving diffeomorphisms of $S^1$ under composition, and $\rotK=\{\rot_u\}\subset\Diff$, with $\rot_u(\theta)=\theta+u$, is the rotation subgroup, $\rotK\cong S^1$ by $\rot_u\mapsto e^{iu}$. A prime, or $\partial$, denotes $\partial_\theta$. A vector field $\vfX=\vfX(\theta)\,\partial_\theta\in\Vect$ and a quadratic differential $\proj=\proj(\theta)\,d\theta^2$ are identified with the $2\pi$-periodic functions $\vfX(\theta)$ and $\proj(\theta)$. For $2\pi$-periodic functions $v,w$, $\pair{v}{w}=\frac1{2\pi}\int_0^{2\pi}v\,w\,d\theta$.
\end{definition}

\begin{definition}[Bott--Virasoro group]\label{def:vir}
Let $\charge\in\R$ and $\lam=\charge/12$. The \emph{Bott--Thurston cocycle} \cite{Bott77} is
\[
\BT(\diffeo_1,\diffeo_2)=\int_{S^1}\log(\diffeo_1\circ\diffeo_2)'\;d\log\diffeo_2',\qquad\diffeo_1,\diffeo_2\in\Diff,
\]
and $\Bc=-\frac\charge{48\pi}\BT$. The \emph{Bott--Virasoro group} $\Vir$ is $\Diff\times\R$ with the product
\[
(\diffeo_1,t_1)(\diffeo_2,t_2)=\big(\diffeo_1\circ\diffeo_2,\;t_1+t_2+\Bc(\diffeo_1,\diffeo_2)\big).
\]
It is a central extension $1\to\R\to\Vir\to\Diff\to1$, with $\R$ embedded by $t\mapsto(\mathrm{id},t)$. We write $\vir$ for its Lie algebra and $\cgen=\frac d{dt}\big|_{t=0}(\mathrm{id},t)\in\vir$.
\end{definition}
\begin{proof}[Proof that the product is a group law]
$\BT$ is a $2$-cocycle \cite{Bott77}. Since $\log(\diffeo\circ g)'=(\log\diffeo')\circ g+\log g'$, we have $\BT(\diffeo,g)=\int_{S^1}(\log\diffeo')\circ g\;d\log g'$, and the identity $\BT(\diffeo,g)+\BT(\diffeo\circ g,h)=\BT(\diffeo,g\circ h)+\BT(g,h)$ reduces to the invariance of $\int_{S^1}$ under $\theta\mapsto h(\theta)$. Since $\BT(\mathrm{id},\diffeo)=\BT(\diffeo,\mathrm{id})=0$, $(\mathrm{id},0)$ is the unit. Since $\log(\diffeo\circ\diffeo^{-1})'=0$ gives $\BT(\diffeo,\diffeo^{-1})=0$, we have $(\diffeo,t)^{-1}=(\diffeo^{-1},-t)$.
\end{proof}

\begin{lemma}[The Lie algebras of $\Diff$ and $\Vir$; Guieu--Roger \cite{GuieuRoger}, Khesin--Wendt \cite{KhesinWendt}]\label{lem:cocycle}
\leavevmode
\begin{enumerate}
\item The Lie algebra of $\Diff$ is $\Vect$ with the bracket of left-invariant vector fields, $[\vfX,\vfY]=\vfX'\vfY-\vfX\vfY'$, which is minus the bracket of vector fields on $S^1$. The Lie algebra of $\Vir$ is $\vir=\Vect\oplus\R\cgen$, via $T_{(\mathrm{id},0)}(\Diff\times\R)=\Vect\oplus\R$, with the bracket
\[
[\vfX+t_1\cgen,\,\vfY+t_2\cgen]_{\vir}=[\vfX,\vfY]+\GFc(\vfX,\vfY)\,\cgen,\qquad\GFc(\vfX,\vfY)=-\lam\pair{\vfX'''}{\vfY}.
\]
The cocycle $\GFc$ is the \emph{Gelfand--Fuks cocycle}.
\item Rotations:
\begin{enumerate}
\item $\Bc(\rot,\diffeo)=\Bc(\diffeo,\rot)=0$ for all $\rot\in\rotK$ and $\diffeo\in\Diff$.
\item $\rot\mapsto(\rot,0)$ is a homomorphism $\rotK\to\Vir$.
\item $\GFc(\partial_\theta,\cdot)=0$.
\end{enumerate}
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The Lie algebra of $\Diff$, with the left-invariant bracket, is standard \cite{GuieuRoger,KhesinWendt}. Put $\diffeo_s=\mathrm{id}+s\vfX$ and $g_t=\mathrm{id}+t\vfY$. The formula for $\BT(\diffeo,g)$ in the proof after Definition~\ref{def:vir} gives $\partial_s\partial_t\BT(\diffeo_s,g_t)|_0=\int_{S^1}\vfX'\vfY''\,d\theta$. Antisymmetrizing,
\[
\GFc(\vfX,\vfY)=-\tfrac\charge{48\pi}\,\partial_s\partial_t\big(\BT(\diffeo_s,g_t)-\BT(g_t,\diffeo_s)\big)\big|_0=-\tfrac\charge{24\pi}\int_{S^1}\vfX'''\vfY\,d\theta=-\lam\pair{\vfX'''}{\vfY}.
\]

(2) (a) Since $(\rot\circ\diffeo)'=\diffeo'$, $\BT(\rot,\diffeo)=\int_{S^1}d\big(\frac12(\log\diffeo')^2\big)=0$. Since $\rot'=1$, $\BT(\diffeo,\rot)=0$. (b) By (a), $(\rot_1,0)(\rot_2,0)=(\rot_1\rot_2,0)$. (c) The field $\vfX=1$ has $\vfX'''=0$.
\end{proof}

\begin{proposition}[No invariant form]\label{prop:noform}
Let $\charge\neq0$. There is no nonzero symmetric bilinear form $(\cdot,\cdot)$ on $\vir$ that is continuous for the $C^\infty$ topology and invariant, that is, $([\xi_1,\xi_2],\xi_3)=(\xi_1,[\xi_2,\xi_3])$ for all $\xi_1,\xi_2,\xi_3\in\vir$.
\end{proposition}
The corresponding statement for $\Vect$ is well known (Ovsienko--Roger \cite[\S2.4]{OvsienkoRoger}).
\begin{proof}
Extend $(\cdot,\cdot)$ complex-bilinearly, and put $L_m=e^{im\theta}\partial_\theta$. By Lemma~\ref{lem:cocycle}(1),
\[
[L_k,L_m]_{\vir}=i(k-m)L_{k+m}+i\lam k^3\delta_{k+m,0}\,\cgen.
\]
Trigonometric polynomials are dense, so by continuity it suffices to show that the form vanishes on $\cgen$ and the $L_m$.

These are sums of brackets: $[L_2,L_{-2}]_{\vir}-2[L_1,L_{-1}]_{\vir}=6i\lam\,\cgen$, where $\lam\neq0$, $L_m=\frac im[L_0,L_m]_{\vir}$ for $m\neq0$, and $L_0=\frac1{2i}\big([L_1,L_{-1}]_{\vir}-i\lam\cgen\big)$. Since $\cgen$ is central, invariance gives $(\cgen,[\xi,\eta])=([\cgen,\xi],\eta)=0$, so $(\cgen,\cdot)=0$. Invariance under $L_0$ gives $(m+n)(L_m,L_n)=0$. Put $\beta_m=(L_m,L_{-m})$. Invariance on $L_k,L_m,L_{-k-m}$ gives $(k-m)\beta_{k+m}=(k+2m)\beta_k$. Taking $m=k$ gives $\beta_k=0$ for $k\neq0$, and then $m=-k$ gives $\beta_0=0$.
\end{proof}
The hypothesis $\charge\neq0$ is sharp: for $\charge=0$, the form $(\vfX+t\cgen,\vfY+s\cgen)=ts$ on $\mathfrak{vir}_0$ is invariant.

\subsection{Projective structures and the coadjoint action}

\begin{definition}[Projective structures]\label{def:projective}
\leavevmode
\begin{enumerate}
\item For a quadratic differential $\proj$, $\hatproj\in\vir^*$ is the linear functional $\hatproj(\vfX+t\cgen)=t+\pair{\proj}{\vfX}$. $\cP$ is the set of these level-one functionals ($\hatproj(\cgen)=1$), identified with the space of quadratic differentials by $\proj\mapsto\hatproj$. Its elements are the \emph{projective structures} on $S^1$.
\item Let $\diffeo\in\Diff$, $\vfX\in\Vect$, and let $\proj$ be a quadratic differential.
\begin{enumerate}
\item $\diffeo_*\vfX=(\diffeo'\vfX)\circ\diffeo^{-1}$ and $\diffeo^*\vfX=(\diffeo^{-1})_*\vfX=(\vfX\circ\diffeo)/\diffeo'$.
\item $\diffeo^*\proj=(\diffeo')^2\,\proj\circ\diffeo$.
\item The \emph{Schwarzian derivative} of $\diffeo$ is $\Schw(\diffeo)=\frac{\diffeo'''}{\diffeo'}-\frac32\big(\frac{\diffeo''}{\diffeo'}\big)^2$.
\item The \emph{Schwarzian law} is $\proj\cdot\diffeo=\diffeo^*\proj-\lam\,\Schw(\diffeo)$.
\end{enumerate}
\item The operator $\coad_\proj$ on $\Vect$ is $\coad_\proj\vfX=2\proj\vfX'+\proj'\vfX-\lam\vfX'''$. The \emph{Kirillov form} at $\proj$ is $\Kir_\proj(\vfX,\vfY)=\hatproj\big([\vfX,\vfY]_{\vir}\big)$ for $\vfX,\vfY\in\Vect\subset\vir$, where $[\cdot,\cdot]_{\vir}$ is the bracket of $\vir$ (Lemma~\ref{lem:cocycle}(1)).
\item For $\charge\neq0$, the \emph{Hill potential} of $\proj$ is $\hillpot_\proj=-\proj/2\lam$, and the \emph{Hill operator} of $\proj$ is $\hillop_\proj=\partial^2+\hillpot_\proj$ on $C^\infty(\R)$ \cite[\S2]{AlekseevMeinrenken}, with $\proj$ regarded as a $2\pi$-periodic function on $\R$. $\ker\hillop_\proj$ is its two-dimensional space of solutions. The \emph{Wronskian} of $\psi_1,\psi_2\in\ker\hillop_\proj$ is the constant $\wronsk(\psi_1,\psi_2)=\psi_1\psi_2'-\psi_2\psi_1'$.
\end{enumerate}
\end{definition}
So $\cP$ is the part of the level-one space $(\vir)^*_1$ of Definition~\ref{def:extension}(4) given by smooth $\proj$ through $\pair{\cdot}{\cdot}$. The conventions of \cite[\S\S2.2, 2.3, 3.1]{AlekseevMeinrenken} are level one, period $1$, Wronskian $-1$ and $\hillop u=u''+\hillpot u$, with the law $\hillpot\mapsto F^*\hillpot+\frac12\Schw(F)$ \cite[(15)--(17)]{AlekseevMeinrenken}. Under $\theta=2\pi x$ a density $u$ of weight $-\frac12$ (Definition~\ref{def:jetcircle}) has coefficient $(2\pi)^{-1/2}u(2\pi x)$, so their potential is $4\pi^2\hillpot_\proj(2\pi x)$, and $\wronsk$ is unchanged.

\begin{proposition}[Adjoint and coadjoint actions; Khesin--Wendt \cite{KhesinWendt}, Ovsienko--Tabachnikov \cite{OvsienkoTabachnikov}]\label{prop:coadjoint}
Let $\diffeo\in\Diff$, $t_1,t_2\in\R$, $\vfX,\vfY\in\Vect$, and let $\proj$ be a quadratic differential.
\begin{enumerate}
\item The adjoint action of $\Vir$ on $\vir$ is $\Ad_{(\diffeo,t_1)}(\vfY+t_2\cgen)=\diffeo_*\vfY+\big(t_2-\lam\pair{\Schw(\diffeo)}{\vfY}\big)\cgen$.
\item The coadjoint action $\Ad^*_{(\diffeo,t_1)}\hatproj=\hatproj\circ\Ad_{(\diffeo,t_1)^{-1}}$ preserves $\cP$ and factors through $\Diff$: $\Ad^*_{(\diffeo,t_1)}\hatproj=\widehat{\proj\cdot\diffeo^{-1}}$, equivalently $\hatproj\circ\Ad_{(\diffeo,t_1)}=\widehat{\proj\cdot\diffeo}$. The Schwarzian law is a right action of $\Diff$ on $\cP$, $(\proj\cdot\diffeo_1)\cdot\diffeo_2=\proj\cdot(\diffeo_1\circ\diffeo_2)$.
\item The infinitesimal action and the Kirillov form:
\begin{enumerate}
\item $\proj\cdot(\mathrm{id}+\epsilon\vfX)=\proj+\epsilon\,\coad_\proj\vfX+O(\epsilon^2)$ as $\epsilon\to0$.
\item $\Kir_\proj(\vfX,\vfY)=\pair{\proj}{[\vfX,\vfY]}+\GFc(\vfX,\vfY)=\pair{\coad_\proj\vfX}{\vfY}$.
\item The radical of $\Kir_\proj$ is $\ker\coad_\proj$.
\item $\coad_{\proj\cdot\diffeo}(\diffeo^*\vfX)=\diffeo^*(\coad_\proj\vfX)$.
\end{enumerate}
\item Let $\charge\neq0$, and lift $\diffeo$ to a diffeomorphism of $\R$ with $\diffeo(\theta+2\pi)=\diffeo(\theta)+2\pi$.
\begin{enumerate}
\item $\psi\mapsto(\psi\circ\diffeo)(\diffeo')^{-1/2}$ is a linear isomorphism $\ker\hillop_\proj\to\ker\hillop_{\proj\cdot\diffeo}$ that preserves the Wronskian.
\item The Hill potential transforms by the level-one law of \cite[\S2]{AlekseevMeinrenken}: $\hillpot_{\proj\cdot\diffeo}=\hillpot_\proj\cdot\diffeo$, where $\hillpot\cdot\diffeo:=(\diffeo')^2\,\hillpot\circ\diffeo+\frac12\Schw(\diffeo)$.
\item The map $\proj\mapsto\hillpot_\proj$ identifies $\cP$, compatibly with the actions of $\Diff$, with the space $\mathfrak{vir}^*_1=\Hillsp$ of \cite[\S2]{AlekseevMeinrenken} (at level one, with period $2\pi$ here and $1$ in \cite{AlekseevMeinrenken}).
\end{enumerate}
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The centre acts trivially, and the $\Diff$-part of $\Ad_{(\diffeo,t_1)}\vfY$ is $\diffeo_*\vfY$. The central part of $(\diffeo,0)(g,0)(\diffeo,0)^{-1}$ is $\Bc(\diffeo,g)+\Bc(\diffeo\circ g,\diffeo^{-1})$, since $(\diffeo,0)^{-1}=(\diffeo^{-1},0)$. Put $u=\log\diffeo'$, write $\BT(F,G)=\int_{S^1}(\log F')\circ G\,(\log G')'\,d\theta$, and substitute $\theta=\diffeo(\varphi)$ in the second term. The derivative at $g=\mathrm{id}$ along $\vfY$ is
\[
-\tfrac\charge{48\pi}\int_{S^1}\big(u\vfY''-(u'\vfY+\vfY')u'\big)\,d\theta=-\tfrac\charge{24\pi}\int_{S^1}\Schw(\diffeo)\,\vfY\,d\theta,
\]
since $\Schw(\diffeo)=u''-\frac12u'^2$.

(2) We have $\pair{\proj}{\diffeo_*\vfY}=\pair{\diffeo^*\proj}{\vfY}$ (substitute $\theta=\diffeo(\varphi)$), so (1) gives $\hatproj\circ\Ad_{(\diffeo,t_1)}=\widehat{\proj\cdot\diffeo}$. It is a right action because $\Ad$ is a homomorphism.

(3) (a) $\Schw(\mathrm{id}+\epsilon\vfX)=\epsilon\vfX'''+O(\epsilon^2)$. (b) $\pair{\proj}{\vfX'\vfY-\vfX\vfY'}=\pair{2\proj\vfX'+\proj'\vfX}{\vfY}$ by parts. (c) This follows from (b), as $\pair{\cdot}{\cdot}$ is nondegenerate. (d) Differentiate $(\proj\cdot\diffeo)\cdot\big(\diffeo^{-1}\circ(\mathrm{id}+\epsilon\vfX)\circ\diffeo\big)=\big(\proj\cdot(\mathrm{id}+\epsilon\vfX)\big)\cdot\diffeo$ at $\epsilon=0$, with $\diffeo^{-1}\circ(\mathrm{id}+\epsilon\vfX)\circ\diffeo=\mathrm{id}+\epsilon\diffeo^*\vfX+O(\epsilon^2)$.

(4) (a), (b) Put $g=\diffeo'^{-1/2}$. Then $\diffeo''g+2\diffeo'g'=0$ and $g''=-\frac12\Schw(\diffeo)\,g$. So if $\psi''+\hillpot\psi=0$, then $\phi=(\psi\circ\diffeo)\,g$ satisfies $\phi''+(\hillpot\cdot\diffeo)\,\phi=0$, and $\wronsk(\phi_1,\phi_2)=\wronsk(\psi_1,\psi_2)\circ\diffeo$, as $\diffeo'g^2=1$. The law $\hillpot_{\proj\cdot\diffeo}=\hillpot_\proj\cdot\diffeo$ is the Schwarzian law divided by $-2\lam$.

(c) The map $\proj\mapsto\hillpot_\proj=-\proj/2\lam$ is an affine bijection, as $\lam\neq0$. By (b) it sends the Schwarzian law to $\hillpot\mapsto\hillpot\cdot\diffeo$, the level-one law of \cite[\S2.3]{AlekseevMeinrenken}, which is their action of $F^{-1}$, $\hillpot\mapsto F^*\hillpot+\frac12\Schw(F)$. With $\theta=2\pi x$, as after Definition~\ref{def:projective}, this is their $\Hillsp$ at period $1$.
\end{proof}

\subsection{Opers and the reduction}\label{sec:opers}

\begin{definition}[Connections on a circle]\label{def:circleconn}
\leavevmode
\begin{enumerate}
\item $\slE=\big(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\big)$, $\slF=\big(\begin{smallmatrix}0&0\\1&0\end{smallmatrix}\big)$ and $\slH=\diag(1,-1)$ form the standard basis of $\sltwo$, acting on $\R^2$ with basis $\stdvec{1},\stdvec{2}$.
\item $\borel=\big\{\big(\begin{smallmatrix}a&b\\0&a^{-1}\end{smallmatrix}\big):a\neq0,\ b\in\R\big\}\subset\SL$ is the upper triangular subgroup, the stabilizer of the line $\R\stdvec{1}$. Its identity component is $\borel_0=\big\{\big(\begin{smallmatrix}a&b\\0&a^{-1}\end{smallmatrix}\big):a>0\big\}$, and $\borel=\{\pm I\}\times\borel_0$. $\unip=\exp(\R\,\slE)\subset\borel_0$ is the subgroup with $a=1$ \cite[Thm.~5.11]{AlekseevMeinrenken}.
\item A connection on $S^1\times\R^2$ is written $\partial_\theta+\loopconn$, with $\loopconn:S^1\to\sltwo$. The group $\Diff\ltimes C^\infty(S^1,\SL)$, with $(\diffeo_1,\jetg_1)(\diffeo_2,\jetg_2)=(\diffeo_1\circ\diffeo_2,(\jetg_1\circ\diffeo_2)\,\jetg_2)$, acts on the right by $(\partial_\theta+\loopconn)\cdot(\diffeo,\jetg)=\partial_\theta+\jetg^{-1}\big(\diffeo'\,\loopconn\circ\diffeo\big)\jetg+\jetg^{-1}\jetg'$. For $\xi:S^1\to\sltwo$, $\partial_\loopconn\xi=\xi'+[\loopconn,\xi]$ is the infinitesimal gauge transformation by $\exp(t\xi)$.
\item For $\lev\in\R$, the \emph{Kirillov form at level $\lev$} on the tangent space of the gauge orbit through $\loopconn$ is $\Kirloop{\lev}{\loopconn}(\partial_\loopconn\xi,\partial_\loopconn\eta)=\frac{\lev}{2\pi}\int_0^{2\pi}\Tr(\partial_\loopconn\xi\;\eta)\,d\theta$.
\item The \emph{holonomy} $\Hol(\partial_\theta+\loopconn)\in\SL$ is the inverse of the parallel transport of vectors once around $S^1$, from $\theta=0$.
\end{enumerate}
\end{definition}
\begin{proof}[Proof that (3) is a right action and (4) is well defined]
(3) The product is the one that makes the formula a right action, by $(\jetg_1\circ\diffeo_2)'=(\jetg_1'\circ\diffeo_2)\,\diffeo_2'$.

(4) We have $\int_0^{2\pi}\Tr(\partial_\loopconn\xi\;\eta)\,d\theta=-\int_0^{2\pi}\Tr(\xi\;\partial_\loopconn\eta)\,d\theta$. So $\Kirloop{\lev}{\loopconn}$ is skew and depends only on $\partial_\loopconn\xi$ and $\partial_\loopconn\eta$.
\end{proof}

\begin{definition}[Jets and opers on a circle; Alekseev--Meinrenken \cite{AlekseevMeinrenken}, Segal \cite{Segal91}]\label{def:jetcircle}
Let $\circleC$ be an oriented circle and $\dens{\circleC}{s}$ its bundle of densities of weight $s$.
\begin{enumerate}
\item For a density $u$ of weight $-\frac12$ defined near $x\in\circleC$, $\jet_x(u)$ is its $1$-jet at $x$, which records the value and the first derivative of $u$ at $x$, and $\jet(u)$ is the section $x\mapsto\jet_x(u)$. The \emph{jet bundle} $\jetbun_\circleC=J^1(\dens{\circleC}{-1/2})$ has the $\SL$-structure given by the frames $(\jet_x(u_1),\jet_x(u_2))$ with Wronskian $\wronsk(u_1,u_2)=u_1u_2'-u_1'u_2=-1$ \cite[\S5.3, after (64)]{AlekseevMeinrenken}. It contains the line $\jetline\cong\dens{\circleC}{1/2}$ of jets with value zero \cite[(74)]{AlekseevMeinrenken}.
\item A \emph{Hill operator} $\hillop:\Gamma(\dens{\circleC}{-1/2})\to\Gamma(\dens{\circleC}{3/2})$ reads $\hillop=\partial_\theta^2+\hillpot$ in every oriented coordinate, $\hillpot$ being its \emph{potential} \cite[\S2]{AlekseevMeinrenken}. Its \emph{Hill jet connection} $\hilljet{\hillop}$ on $\jetbun_\circleC$ is characterized by $\hillop u=0\iff\hilljet{\hillop}\jet(u)=0$ for local sections $u$ of $\dens{\circleC}{-1/2}$ \cite[Rem.~5.5]{AlekseevMeinrenken}. For $\circleC=S^1$, $\charge\neq0$ and $\proj\in\cP$, the operator $\hillop_\proj$ of Definition~\ref{def:projective}(4) has potential $\hillpot_\proj$.
\item For $\circleC=S^1$ and a function $\hillpot$ on $S^1$, the \emph{Drinfeld--Sokolov lift} of $\infgauge\in\Vect$ and the \emph{oper} $\partial_\theta+\oper_\hillpot$ are \cite[(68) and the proof of Thm.~5.6]{AlekseevMeinrenken}
\[
\DS_\hillpot(\infgauge)=\begin{pmatrix}-\frac12\infgauge'&\frac12\infgauge''+\hillpot\infgauge\\-\infgauge&\frac12\infgauge'\end{pmatrix},\qquad\oper_\hillpot=\DS_\hillpot(\partial_\theta)=\hillpot\,\slE-\slF.
\]
\end{enumerate}
\end{definition}
The weight $-\frac12$ is the one at which $\partial_\theta^2+\hillpot$ is coordinate-free, with $\hillpot$ transforming by the Schwarzian law (Proposition~\ref{prop:coadjoint}(4)(b)), and at which $\det\jetbun_\circleC=\jetline\otimes(\jetbun_\circleC/\jetline)$ is trivial, so that the Wronskian gives $\jetbun_\circleC$ its $\SL$-structure.

\begin{lemma}[Jets of solutions; Alekseev--Meinrenken \cite{AlekseevMeinrenken}, Segal \cite{Segal91}]\label{lem:dscircle}
Let $\circleC=S^1$, $\charge\neq0$ and $\proj\in\cP$, with $\hillpot=\hillpot_\proj$ and $\hillop=\hillop_\proj$.
\begin{enumerate}
\item \cite[proof of Thm.~5.6, (68)]{AlekseevMeinrenken}
\begin{enumerate}
\item $\jet(u)\mapsto(u',u)^T$ is a trivialization of $\jetbun_\circleC$ as an $\SL$-bundle, and it maps $\jetline$ to $\R\stdvec{1}$. In this trivialization $\partial_\theta\jet(u)+\oper_\hillpot\,\jet(u)=(\hillop u)\,\stdvec{1}$.
\item In this trivialization $\hilljet{\hillop}=\partial_\theta+\oper_\hillpot$.
\end{enumerate}
\item \cite[(69), Prop.~5.8]{AlekseevMeinrenken} For $\diffeo\in\Diff$, $\jet(\diffeo^*u)=\jetg_\diffeo^{-1}\big(\jet(u)\circ\diffeo\big)$, where $\diffeo^*u=(u\circ\diffeo)\diffeo'^{-1/2}$ and
\[
\jetg_\diffeo=\begin{pmatrix}\diffeo'^{-1/2}&\frac12\diffeo''\diffeo'^{-3/2}\\0&\diffeo'^{1/2}\end{pmatrix}:S^1\to\borel_0
\]
is the inverse of the matrix of \cite[Prop.~5.8]{AlekseevMeinrenken} with $F=\diffeo$. The map $\diffeo\mapsto(\diffeo,\jetg_\diffeo)$ is an injective homomorphism splitting $\Diff\ltimes C^\infty(S^1,\SL)\to\Diff$.
\item For $\infgauge\in\Vect$ and every solution $u$ of $\hillop u=0$ on $\R$, $\DS_\hillpot(\infgauge)\,\jet(u)=-\jet(\Lie_\infgauge u)$, where $\Lie_\infgauge u=\infgauge u'-\frac12\infgauge'u$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) (a) A frame with $\wronsk(u_1,u_2)=-1$ goes to $\big(\begin{smallmatrix}u_1'&u_2'\\u_1&u_2\end{smallmatrix}\big)$, of determinant $-\wronsk=1$, jets with value zero go to $\R\stdvec{1}$, and $\partial_\theta(u',u)^T+\oper_\hillpot(u',u)^T=(u''+\hillpot u,0)^T$. (b) $\hilljet{\hillop}$ and $\partial_\theta+\oper_\hillpot$ both have the jets of solutions as parallel sections, and these span $\jetbun_\circleC$ at every point.

(2) Differentiating $\diffeo^*u=(u\circ\diffeo)\diffeo'^{-1/2}$ gives $\jet(\diffeo^*u)=\jetg_\diffeo^{-1}(u'\circ\diffeo,u\circ\diffeo)^T$, and $\det\jetg_\diffeo=1$. The relation $(\diffeo_1\circ\diffeo_2)^*u=\diffeo_2^*\diffeo_1^*u$ gives $\jetg_{\diffeo_1\circ\diffeo_2}=(\jetg_{\diffeo_1}\circ\diffeo_2)\,\jetg_{\diffeo_2}$, the product of Definition~\ref{def:circleconn}(3). The map is injective, as its first component is $\diffeo$.

(3) $\DS_\hillpot(\infgauge)(u',u)^T=\big(-\frac12\infgauge'u'+(\frac12\infgauge''+\hillpot\infgauge)u,\ -\infgauge u'+\frac12\infgauge'u\big)^T$, which is $-\jet(\Lie_\infgauge u)$ when $u''=-\hillpot u$.
\end{proof}

\begin{lemma}[Vector fields act on opers; compare Drinfeld--Sokolov \cite{DrinfeldSokolov} and Alekseev--Meinrenken \cite{AlekseevMeinrenken}]\label{lem:dsalg}
Let $\charge\neq0$, $\proj\in\cP$, $\hillpot=\hillpot_\proj$ and $\infgauge,\infgauge_1,\infgauge_2\in\Vect$.
\begin{enumerate}
\item $\partial_\theta\DS_\hillpot(\infgauge)+[\oper_\hillpot,\DS_\hillpot(\infgauge)]=-\frac1{2\lam}(\coad_\proj\infgauge)\,\slE$, and
\[
[\DS_\hillpot(\infgauge_1),\DS_\hillpot(\infgauge_2)]=\DS_\hillpot([\infgauge_1,\infgauge_2])-\tfrac1{2\lam}\big(\infgauge_1\coad_\proj\infgauge_2-\infgauge_2\coad_\proj\infgauge_1\big)\,\slE,
\]
with the bracket of Lemma~\ref{lem:cocycle}(1) and $\coad_\proj$ as in Definition~\ref{def:projective}(3).
\item $\infgauge\mapsto\DS_\hillpot(\infgauge)(0)$ is a Lie algebra isomorphism from $\ker\coad_\proj$ onto the centralizer in $\sltwo$ of the holonomy of $\partial_\theta+\oper_\hillpot$.
\end{enumerate}
\end{lemma}
\begin{proof}
Compare \cite{DrinfeldSokolov} and \cite[(18) and the proof of Thm.~5.6]{AlekseevMeinrenken}.

(1) We have
\[
[\oper_\hillpot,\DS_\hillpot(\infgauge)]=\begin{pmatrix}\frac12\infgauge''&\hillpot\infgauge'\\\infgauge'&-\frac12\infgauge''\end{pmatrix}.
\]
Adding $\partial_\theta\DS_\hillpot(\infgauge)$ leaves only the $\slE$-entry $\frac12\infgauge'''+2\hillpot\infgauge'+\hillpot'\infgauge$, which is $-\frac1{2\lam}\coad_\proj\infgauge$ for $\hillpot=-\proj/2\lam$. With $[\infgauge_1,\infgauge_2]=\infgauge_1'\infgauge_2-\infgauge_1\infgauge_2'$, the matrices $[\DS_\hillpot(\infgauge_1),\DS_\hillpot(\infgauge_2)]$ and $\DS_\hillpot([\infgauge_1,\infgauge_2])$ have the same upper-left entry $\frac12(\infgauge_1\infgauge_2''-\infgauge_1''\infgauge_2)$ and the same lower-left entry $\infgauge_1\infgauge_2'-\infgauge_1'\infgauge_2$. Their upper-right entries differ by $\frac12(\infgauge_1\infgauge_2'''-\infgauge_1'''\infgauge_2)+2\hillpot(\infgauge_1\infgauge_2'-\infgauge_1'\infgauge_2)=-\frac1{2\lam}(\infgauge_1\coad_\proj\infgauge_2-\infgauge_2\coad_\proj\infgauge_1)$.

(2) For $\Lambda=\big(\begin{smallmatrix}\alpha&\gamma\\\beta&-\alpha\end{smallmatrix}\big):S^1\to\sltwo$, the matrix $\partial_\theta\Lambda+[\oper_\hillpot,\Lambda]$ has lower-left entry $\beta'-2\alpha$ and upper-left entry $\alpha'+\hillpot\beta+\gamma$. So it takes values in $\R\slE$ exactly when $\Lambda=\DS_\hillpot(-\beta)$. With (1), $\DS_\hillpot(\infgauge)$ is parallel if and only if $\coad_\proj\infgauge=0$, and every parallel section is $\DS_\hillpot(\infgauge)$ with $\infgauge=-\Lambda_{21}$. On $\ker\coad_\proj$ the bracket formula of (1) says that $\DS_\hillpot$ is a homomorphism. A parallel section over $\R$ is $2\pi$-periodic if and only if its value at $0$ commutes with the holonomy, so evaluation at $0$ maps the parallel sections over $S^1$ isomorphically onto the centralizer.
\end{proof}

\begin{theorem}[Classical Drinfeld--Sokolov reduction; Alekseev--Meinrenken \cite{AlekseevMeinrenken}, Drinfeld--Sokolov \cite{DrinfeldSokolov}, Segal \cite{Segal91}]\label{thm:classicalds}
Let $\charge\neq0$, $\proj\in\cP$ and $\hillpot=\hillpot_\proj$.
\begin{enumerate}
\item $C^\infty(S^1,\unip)$ acts freely on the connections $\partial_\theta+\loopconn$ with $\loopconn_{21}=-1$, each orbit contains exactly one oper, and $\proj\mapsto\partial_\theta+\oper_{\hillpot_\proj}$ is a bijection from $\cP$ onto the orbit space.
\item This bijection is $\Diff$-equivariant: $(\partial_\theta+\oper_\hillpot)\cdot(\diffeo,\jetg_\diffeo)=\partial_\theta+\oper_{\hillpot_{\proj\cdot\diffeo}}$, and $\infgauge\in\Vect$ acts on the opers by the infinitesimal gauge transformation $\DS_\hillpot(\infgauge)$.
\item For $\lev\in\R$ and $\vfX,\vfY\in\Vect$, $\Kirloop{\lev}{\oper_\hillpot}\big(\partial_{\oper_\hillpot}\DS_\hillpot(\vfX),\partial_{\oper_\hillpot}\DS_\hillpot(\vfY)\big)=\frac{\lev}{2\lam}\,\Kir_\proj(\vfX,\vfY)$.
\end{enumerate}
\end{theorem}
\begin{proof}
The theorem is \cite[Thm.~5.11, Prop.~5.8, Thm.~5.6 with (67)]{AlekseevMeinrenken}, \cite{DrinfeldSokolov} and \cite{Segal91}, in our normalization.

(1) For $\loopconn_{21}=-1$ and $n=\exp(\psi\slE)$, the connection $(\partial_\theta+\loopconn)\cdot n$ has $(2,1)$-entry $-1$ and upper-left entry $\loopconn_{11}+\psi$. So the action is free, and $\psi=-\loopconn_{11}$ is the only gauge transformation to an oper, with $\hillpot=\loopconn_{12}-\loopconn_{11}^2-\loopconn_{11}'$. The map $\proj\mapsto\hillpot_\proj=-\proj/2\lam$ is bijective, since $\lam\neq0$.

(2) Let $\hillop_\proj u=0$. Then $\jet(\diffeo^*u)$ is parallel for $\partial_\theta+\oper_{\hillpot_{\proj\cdot\diffeo}}$ (Proposition~\ref{prop:coadjoint}(4)(a), Lemma~\ref{lem:dscircle}(1)), and it equals $\jetg_\diffeo^{-1}(\jet(u)\circ\diffeo)$ (Lemma~\ref{lem:dscircle}(2)), which is parallel for $(\partial_\theta+\oper_\hillpot)\cdot(\diffeo,\jetg_\diffeo)$. Two connections with a common parallel frame are equal.

For the infinitesimal statement, $\proj\cdot(\mathrm{id}+t\infgauge)=\proj+t\coad_\proj\infgauge+O(t^2)$ (Proposition~\ref{prop:coadjoint}(3)(a)) moves $\oper_{\hillpot_\proj}$ by $-\frac t{2\lam}(\coad_\proj\infgauge)\,\slE=t\,\partial_{\oper_\hillpot}\DS_\hillpot(\infgauge)$ (Lemma~\ref{lem:dsalg}(1)). Equivalently, the generator of $t\mapsto(\mathrm{id}+t\infgauge,\jetg_{\mathrm{id}+t\infgauge})$ (Lemma~\ref{lem:dscircle}(2), \cite[Prop.~5.8]{AlekseevMeinrenken}) acts on $\partial_\theta+\loopconn$ as the infinitesimal gauge transformation by $\infgauge\loopconn+\frac d{dt}\big|_0\,\jetg_{\mathrm{id}+t\infgauge}$, which for $\loopconn=\oper_\hillpot$ is $\DS_\hillpot(\infgauge)$.

(3) Evaluate Definition~\ref{def:circleconn}(4) at $\xi=\DS_\hillpot(\vfX)$, $\eta=\DS_\hillpot(\vfY)$. We have $\partial_{\oper_\hillpot}\DS_\hillpot(\vfX)=-\frac1{2\lam}(\coad_\proj\vfX)\,\slE$ (Lemma~\ref{lem:dsalg}(1)) and $\Tr\big(\slE\,\DS_\hillpot(\vfY)\big)=\DS_\hillpot(\vfY)_{21}=-\vfY$. So the left side is $\frac\lev{2\lam}\pair{\coad_\proj\vfX}{\vfY}=\frac\lev{2\lam}\Kir_\proj(\vfX,\vfY)$ (Proposition~\ref{prop:coadjoint}(3)(b)).
\end{proof}

\subsection{Monodromy}\label{sec:dsmonodromy}

In Sections~\ref{sec:dsmonodromy} and~\ref{sec:orbits}, $\charge\neq0$.

\begin{definition}[Monodromy and the universal cover $\Gcov$]\label{def:monodromy}
Let $\proj\in\cP$.
\begin{enumerate}
\item A \emph{normalized lift} of $\proj$ is a pair $\nlift=(\nlift_1,\nlift_2)^T$ of elements of $\ker\hillop_\proj$ with $\wronsk(\nlift_1,\nlift_2)=-1$ \cite[Def.~3.2]{AlekseevMeinrenken}. It is unique up to the action of $\SL$. Its \emph{developing map} is $(\nlift_1:\nlift_2):\R\to\R P^1$ \cite[Def.~3.1]{AlekseevMeinrenken}. The \emph{monodromy} $\monod(\proj)\in\SL$ is defined by $\nlift(\theta+2\pi)=\monod(\proj)\,\nlift(\theta)$. It is well defined up to conjugation in $\SL$.
\item An \emph{angle function} for $\proj$ is a continuous function $\anglefn:\R\to\R$ with $\nlift=|\nlift|\,(\sin\anglefn,\cos\anglefn)^T$ for some normalized lift $\nlift$, that is, with developing map $(\sin\anglefn:\cos\anglefn)$ \cite[(23)]{AlekseevMeinrenken}.
\item $\Gcov$ is the group of diffeomorphisms of $\R$ that lift the projective transformations of $\R P^1=\R/\pi\Z$ induced by $\SL$, where $\ucoord\in\R$ stands for the point $(\sin\ucoord:\cos\ucoord)$ \cite[\S3.2]{AlekseevMeinrenken}. It is the universal cover of $\SL$ and of $\PSL$. For $\vartheta\in\R$, $\rtil_\vartheta\in\Gcov$ is the translation $\ucoord\mapsto\ucoord+\vartheta$, the class of the path $t\mapsto\exp\big(t\vartheta(\slE-\slF)\big)$, $0\le t\le1$. The element $\rtil_\pi$ generates the centre of $\Gcov$. $\Gcov_+=\{\tilde g\in\Gcov:\tilde g(\ucoord_0)>\ucoord_0\text{ for some }\ucoord_0\in\R\}$. The \emph{translation number} of $\tilde g\in\Gcov$ is $\transl(\tilde g)=\lim_{n\to\infty}\big(\tilde g^n(\ucoord)-\ucoord\big)/n\pi$ \cite{Ghys01}, \cite[(30)]{AlekseevMeinrenken}, which does not depend on $\ucoord$. In particular $\transl(\rtil_\pi)=1$.
\end{enumerate}
\end{definition}
\begin{proof}[Proof that $\monod(\proj)$ is well defined]
Two normalized lifts differ by some $A\in\SL$, as $\wronsk$ is fixed at $-1$, and $\nlift\mapsto A\nlift$ replaces $\monod(\proj)$ by $A\monod(\proj)A^{-1}$.
\end{proof}
The translation number is a conjugation invariant, and $\transl(\tilde g\,\rtil_\pi)=\transl(\tilde g)+1$ \cite{Ghys01}, \cite[(30)]{AlekseevMeinrenken}. On $\Gcov_+$ we have $\transl\ge0$: if $\tilde g\in\Gcov_+$ and $\transl(\tilde g)<0$, the $\pi$-periodic function $\tilde g(\ucoord)-\ucoord$ takes both signs, so $\tilde g$ has a fixed point, and then $\transl(\tilde g)=0$, a contradiction.

\begin{lemma}[Angle functions]\label{lem:angle}
Let $\proj\in\cP$.
\begin{enumerate}
\item If $\anglefn$ is an angle function for $\proj$, with $\nlift=|\nlift|\,(\sin\anglefn,\cos\anglefn)^T$, then $|\nlift|^2\anglefn'=1$ and $\hillpot_\proj=\anglefn'^2+\frac12\Schw(\anglefn)$ \cite[(24)]{AlekseevMeinrenken}, that is, $\proj=-\lam\big(\Schw(\anglefn)+2\anglefn'^2\big)$. Conversely, if $\anglefn:\R\to\R$ is smooth with $\anglefn'>0$ and $\proj:=-\lam\big(\Schw(\anglefn)+2\anglefn'^2\big)$ is $2\pi$-periodic, then $\anglefn'^{-1/2}(\sin\anglefn,\cos\anglefn)^T$ is a normalized lift of $\proj$, and $\anglefn$ is an angle function for $\proj$.
\item If $\anglefn$ is an angle function for $\proj$ and $\diffeo\in\Diff$ is lifted to $\R$ with $\diffeo(\theta+2\pi)=\diffeo(\theta)+2\pi$, then $\anglefn\circ\diffeo$ is an angle function for $\proj\cdot\diffeo$.
\item If $\anglefn$ is an angle function for $\proj$, then a function $\tilde\anglefn$ is an angle function for $\proj$ if and only if $\tilde\anglefn=\tilde g\circ\anglefn$ for some $\tilde g\in\Gcov$.
\item If $\anglefn$ is an angle function for $\proj$, then $\anglefn(\theta+2\pi)=\liftmonod\big(\anglefn(\theta)\big)$ for a unique $\liftmonod\in\Gcov_+$, the \emph{lifted monodromy} \cite[\S3.2]{AlekseevMeinrenken}, which lifts the projective transformation of $\monod(\proj)$. Its conjugacy class in $\Gcov$ depends only on $\proj$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) For $\nlift=r(\sin\anglefn,\cos\anglefn)^T$, $\wronsk(\nlift_1,\nlift_2)=-r^2\anglefn'$, so $\wronsk=-1$ gives $|\nlift|^2\anglefn'=1$. Put $g=\anglefn'^{-1/2}$. Then $2g'\anglefn'+g\anglefn''=0$ and $g''=-\frac12\Schw(\anglefn)\,g$, so $w=g\,e^{i\anglefn}=\nlift_2+i\nlift_1$ satisfies $w''+\big(\anglefn'^2+\frac12\Schw(\anglefn)\big)w=0$. Compare $w''+\hillpot_\proj w=0$, with $w\neq0$. The converse is the same computation \cite[(24)]{AlekseevMeinrenken}.

(2) By Proposition~\ref{prop:coadjoint}(4)(a), $\nlift\mapsto(\nlift\circ\diffeo)\diffeo'^{-1/2}$ maps normalized lifts of $\proj$ to normalized lifts of $\proj\cdot\diffeo$, with developing map $(\sin\anglefn\circ\diffeo:\cos\anglefn\circ\diffeo)$.

(3) Let $\tilde\anglefn$ be an angle function, with normalized lift $A\nlift$, $A\in\SL$, and let $\tilde g\in\Gcov$ lift the action of $A$ on $\R P^1$. Then $\tilde\anglefn$ and $\tilde g\circ\anglefn$ are continuous lifts of the same map $\R\to\R P^1=\R/\pi\Z$, so they differ by a constant $k\pi$, and $\tilde\anglefn=(\rtil_{k\pi}\tilde g)\circ\anglefn$. Conversely, each $\tilde g$ lifts the action of some $\pm A$. Then $A\nlift=s\,(\sin\tilde g\circ\anglefn,\cos\tilde g\circ\anglefn)^T$ with $s$ continuous and nowhere zero, and replacing $A$ by $-A$, again in $\SL$, makes $s>0$.

(4) $\anglefn(\cdot+2\pi)$ is an angle function for $\proj$, so (3) gives $\liftmonod$. It is unique, since two elements of $\Gcov$ that agree on the open interval $\anglefn(\R)$ are equal. $\liftmonod\in\Gcov_+$ since $\anglefn$ increases, and it lifts $\monod(\proj)$ since $\nlift(\theta+2\pi)=\monod(\proj)\nlift(\theta)$. The angle function $\tilde g\circ\anglefn$ has lifted monodromy $\tilde g\liftmonod\tilde g^{-1}$.
\end{proof}

\begin{proposition}[The oper and the monodromy]\label{prop:operhol}
Let $\proj\in\cP$, $\hillpot=\hillpot_\proj$, let $\nlift$ be a normalized lift with angle function $\anglefn$, and put $\jetmat=\big(\jet(\nlift_1)\ \jet(\nlift_2)\big)=\big(\begin{smallmatrix}\nlift_1'&\nlift_2'\\\nlift_1&\nlift_2\end{smallmatrix}\big)$. Let $\ptrans{\theta}$ be the parallel transport of $\partial_\theta+\oper_\hillpot$ from $0$ to $\theta$.
\begin{enumerate}
\item $\jetmat$ has values in $\SL$ and is parallel, that is, $\jetmat(\theta)=\ptrans{\theta}\jetmat(0)$. Moreover $\jetmat(\theta+2\pi)=\jetmat(\theta)\,\monod(\proj)^T$.
\item $\Hol(\partial_\theta+\oper_\hillpot)$ is conjugate in $\SL$ to $\monod(\proj)$. The lift to $\Gcov$ of the path $\theta\mapsto\ptrans{\theta}^{-1}$, $0\le\theta\le2\pi$, which ends at $\Hol(\partial_\theta+\oper_\hillpot)$, is conjugate to $\liftmonod$.
\item Parallel transport from $\theta$ to $0$ maps the line $\jetline_\theta$ to the line spanned by $\jetmat(0)(\slE-\slF)\,\nlift(\theta)$. The transported line, as a function of $\theta$, is the image of the developing map under the projective transformation of $\jetmat(0)(\slE-\slF)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) We have $\det\jetmat=\nlift_1'\nlift_2-\nlift_2'\nlift_1=-\wronsk(\nlift_1,\nlift_2)=1$. Jets of solutions are parallel (Lemma~\ref{lem:dscircle}(1)), so $\jetmat(\theta)=\ptrans{\theta}\jetmat(0)$. The relation $\nlift_i(\theta+2\pi)=\sum_j\monod_{ij}\nlift_j(\theta)$ gives $\jetmat(\theta+2\pi)=\jetmat(\theta)\monod^T$.

(2) For $X\in\SL$, $X^{-T}=(\slE-\slF)X(\slE-\slF)^{-1}$, and by (1) $\Hol=\ptrans{2\pi}^{-1}=\jetmat(0)\monod^{-T}\jetmat(0)^{-1}$, which is conjugate to $\monod$. For the lift, put $c(\theta)=(\slE-\slF)\jetmat(\theta)^{-1}\jetmat(0)(\slE-\slF)^{-1}$. Then $\nlift(\theta)=c(\theta)\nlift(0)$, as $\nlift^T$ is the second row of $\jetmat$, and $c(\theta+2\pi)=\monod\,c(\theta)$. The lift $\tilde c$ of $c$ to $\Gcov$ with $\tilde c(0)=1$ has $\tilde c(\theta)(\anglefn(0))=\anglefn(\theta)$ and $\tilde c(\theta+2\pi)=\tilde c(2\pi)\tilde c(\theta)$, so $\tilde c(2\pi)=\liftmonod$ (Lemma~\ref{lem:angle}(4)). Finally $\ptrans{\theta}^{-1}=\jetmat(0)\jetmat(\theta)^{-1}=g\,c(\theta)\,g^{-1}$ with $g=\jetmat(0)(\slE-\slF)$.

(3) The solution $w=\nlift_2(\theta)\nlift_1-\nlift_1(\theta)\nlift_2$ vanishes at $\theta$, so $\jet_\theta(w)$ spans $\jetline_\theta$. It is parallel, and $\jet_0(w)=\jetmat(0)\big(\nlift_2(\theta),-\nlift_1(\theta)\big)^T=\jetmat(0)(\slE-\slF)\nlift(\theta)$.
\end{proof}

\subsection{Orbits and stabilizers}\label{sec:orbits}

\begin{definition}[Stabilizers and the constants $\projN{N}$]\label{def:stabilizer}
$\Stab(\proj)\subset\Diff$ is the stabilizer of $\proj\in\cP$ under the Schwarzian law (Proposition~\ref{prop:coadjoint}(2)). For an integer $N\ge1$, $\projN{N}=-\frac\lam2N^2=-\frac{\charge N^2}{24}$ (a constant), and $\HN_N=\Stab(\projN{N})$.
\end{definition}

\begin{proposition}[Orbits; Alekseev--Meinrenken \cite{AlekseevMeinrenken}, Lazutkin--Pankratova \cite{LazutkinPankratova}, Kirillov \cite{Kirillov81}, Segal \cite{Segal81}, Witten \cite{Witten88}, Balog--Feh\'er--Palla \cite{BFP}, Goldman \cite{Goldman80}]\label{prop:orbits}
\leavevmode
\begin{enumerate}
\item The conjugacy classes of $\monod(\proj)$ in $\SL$ and of the lifted monodromy $\liftmonod$ in $\Gcov$ are constant on the $\Diff$-orbits in $\cP$.
\item An orbit contains a constant if and only if either $\transl(\liftmonod)=0$, or $\liftmonod$ is conjugate to $\rtil_{\pi\transl(\liftmonod)}$ with $\transl(\liftmonod)>0$. In the first case the constant is $\frac\lam2\constx^2$ with $\constx\ge0$, and $\Tr\monod(\proj)=2\cosh\pi\constx$. In the second case it is $-\frac\lam2\transl(\liftmonod)^2$, and $\monod(\proj)$ is elliptic if $\transl(\liftmonod)\notin\N$ and equal to $(-1)^{\transl(\liftmonod)}I$ if $\transl(\liftmonod)\in\N$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Lift $\diffeo$ with $\diffeo(\theta+2\pi)=\diffeo(\theta)+2\pi$. Then $\anglefn\circ\diffeo$ is an angle function for $\proj\cdot\diffeo$ (Lemma~\ref{lem:angle}(2)), and $\anglefn(\diffeo(\theta+2\pi))=\anglefn(\diffeo(\theta)+2\pi)=\liftmonod(\anglefn(\diffeo(\theta)))$, so $\proj\cdot\diffeo$ has the same $\liftmonod$ (Lemma~\ref{lem:angle}(4)). The normalized lift $(\nlift\circ\diffeo)\diffeo'^{-1/2}$ has the same $\monod$ (Proposition~\ref{prop:coadjoint}(4)(a)).

(2) We use Lemma~\ref{lem:angle}(1). For $-\frac\lam2\consttau^2$, $\consttau>0$, the normalized lift $(2/\consttau)^{1/2}\big(\sin\frac{\consttau\theta}2,\cos\frac{\consttau\theta}2\big)^T$ has angle function $\consttau\theta/2$, so $\liftmonod=\rtil_{\pi\consttau}$, and $\monod=\exp\big(\pi\consttau(\slE-\slF)\big)$ is the rotation by $\pi\consttau$: elliptic for $\consttau\notin\N$, and $(-1)^\consttau I$ for $\consttau\in\N$. For $\frac\lam2\constx^2$, $\constx>0$, the normalized lift $\constx^{-1/2}(e^{\constx\theta/2},e^{-\constx\theta/2})^T$ gives $\monod=\exp(\pi\constx\,\slH)$ and the bounded angle function $\arctan e^{\constx\theta}$, so $\transl=0$. For $0$, the normalized lift $(\theta,1)^T$ gives $\monod=\exp(2\pi\slE)$ and the bounded angle function $\arctan\theta$, so $\transl=0$.

These classes are pairwise distinct, by $\transl$, and by $\Tr\monod=2\cosh\pi\constx$ when $\transl=0$. They are all the classes in $\Gcov_+$ that are conjugate to a translation or have $\transl=0$. Indeed, an elliptic element is conjugate to a translation: conjugate its image to a rotation and lift the conjugator. A class with $\transl=0$ has a fixed point, since otherwise $\tilde g(\ucoord)-\ucoord$ has one sign, is $\pi$-periodic and is bounded away from $0$, so that $\transl\neq0$. So it lifts a hyperbolic element, determined by $|\Tr\monod|=2\cosh\pi\constx$ with $\constx>0$, or a parabolic one, and of the two parabolic classes only the lift of $\exp(s\slE)$, $s>0$, moves points forward. By Theorem~\ref{thm:virmonodromy}(1), each of these classes is the class of exactly one orbit, the orbit of its constant.
\end{proof}

\begin{example}[Winding one and winding three]\label{ex:oddmonodromy}
Let $\charge\neq0$. The constants of Definition~\ref{def:stabilizer} for $N=1$ and $N=3$ are $\projN{1}=-\charge/24$ and $\projN{3}=-3\charge/8$. Their Hill operators are $\partial_\theta^2+1/4$ and $\partial_\theta^2+9/4$, with kernels
\[
\ker\hillop_{\projN{1}}=\operatorname{span}_{\R}\{\sin(\theta/2),\cos(\theta/2)\},
\qquad
\ker\hillop_{\projN{3}}=\operatorname{span}_{\R}\{\sin(3\theta/2),\cos(3\theta/2)\}.
\]
Their ordinary monodromies agree, but their lifted monodromies are distinct:
\[
\monod(\projN{1})=\monod(\projN{3})=-I,\qquad
\liftmonod(\projN{1})=\rtil_\pi,\qquad
\liftmonod(\projN{3})=\rtil_{3\pi}.
\]
Consequently, $\projN{1}$ and $\projN{3}$ belong to different $\Diff$-orbits.
\end{example}
\begin{proof}
Both displayed bases change sign under $\theta\mapsto\theta+2\pi$. The normalized lifts have angle functions $\theta/2$ and $3\theta/2$, respectively. The central translations $\rtil_\pi$ and $\rtil_{3\pi}$ are distinct, so Proposition~\ref{prop:orbits}(1) excludes an orbit equivalence.
\end{proof}

\begin{definition}[Casimir and orbit types]\label{def:casimir}
\leavevmode
\begin{enumerate}
\item If the $\Diff$-orbit of $\proj\in\cP$ contains a constant $\projconst$, which is unique (Theorem~\ref{thm:constants}(1)), the \emph{Casimir} of $\proj$ is $\casimir(\proj)=\projconst$.
\item A $\Diff$-orbit in $\cP$ is of \emph{type \otype{a}} if it contains a constant $\projconst\notin\{\projN{N}\}_{N\ge1}$, of \emph{type \otype{b}} if it contains some $\projN{N}$, and of \emph{type \otype{c}} if it contains no constant (Proposition~\ref{prop:orbits}(2)).
\end{enumerate}
\end{definition}

\begin{remark}[The Casimir and the logarithm of the monodromy]\label{prop:casimirlog}
For a constant $\projconst$ with Hill potential $\hillpot=-\projconst/2\lam$, $\casimir(\projconst)=\projconst=\lam\Tr(\oper_\hillpot^2)$. This is $\lam$ times the quadratic Casimir of $\sltwo$, in the trace form, of the matrix $\oper_\hillpot$ of the oper. An orbit contains a constant if and only if its lifted monodromy is conjugate to $\exp(L)$ for some $L\in\sltwo$, where $\exp$ is the exponential map of $\Gcov$. Then $L$ is unique up to conjugation. For the constants $-\frac\lam2\consttau^2$ ($\consttau>0$), $\frac\lam2\constx^2$ ($\constx>0$) and $0$ one can take $L=\pi\consttau(\slE-\slF)$, $L=\pi\constx\,\slH$ and $L=2\pi\slE$, and in each case $\casimir(\projconst)=\frac\lam{4\pi^2}\Tr(L^2)$.
\end{remark}
\begin{proof}
$\oper_\hillpot=\big(\begin{smallmatrix}0&\hillpot\\-1&0\end{smallmatrix}\big)$ has $\oper_\hillpot^2=-\hillpot\,I$, so $\lam\Tr(\oper_\hillpot^2)=-2\lam\hillpot=\projconst$. The elements $\exp\big(\pi\consttau(\slE-\slF)\big)=\rtil_{\pi\consttau}$, $\exp(\pi\constx\,\slH)$ and $\exp(2\pi\slE)$, the last two of translation number $0$, are the lifted monodromies of the three constants (Theorem~\ref{thm:constants}(2),(3), Proposition~\ref{prop:orbits}(2)), and $(\slE-\slF)^2=-I$, $\slH^2=I$, $\slE^2=0$ give the values of $\frac\lam{4\pi^2}\Tr(L^2)$. This is the ``only if'' part of the second sentence. Conversely, $\exp(L)$ lies in the one-parameter group $\exp(tL)$, whose elements are conjugate to translations if $L$ is elliptic, and fix the lifts of the fixed points in $\R P^1$ if $L$ is hyperbolic or nilpotent, so that $\transl=0$. By Proposition~\ref{prop:orbits}(2) the orbit then contains a constant, and the classes of Theorem~\ref{thm:constants}(4) are not exponentials.

For the uniqueness, conjugate $L$ have conjugate $\exp(L)$, and $\exp(L)$, conjugate to the lifted monodromy, lies in $\Gcov_+$. An elliptic $L$ is conjugate to $s(\slE-\slF)$, with $\exp(L)$ conjugate to $\rtil_s$, so it is fixed by $\transl$: $s=\pi\transl>0$. A hyperbolic $L$ is conjugate to $s\,\slH$, $s>0$, with $\transl=0$, so it is fixed by the trace $2\cosh s$ of the image of $\exp(L)$ in $\SL$. A nilpotent $L$ has $\transl=0$ and trace $2$, and it is conjugate to $s\,\slE$ with $s>0$, since $\exp(s\slE)$ moves every point backward or fixes it for $s\le0$; these form one class. The three types are told apart by $\transl>0$, by $\transl=0$ with trace $>2$, and by $\transl=0$ with trace $2$.
\end{proof}

\begin{proposition}[Stabilizers]\label{prop:stab}
Let $\proj\in\cP$.
\begin{enumerate}
\item $\ker\coad_\proj$ is the Lie algebra of $\Stab(\proj)$. Its dimension is $1$ or $3$, and it is $3$ if and only if $\monod(\proj)=\pm I$.
\item $\monod(\proj)=\pm I$ if and only if $\proj=\projN{N}\cdot\diffeo$ for some $N\ge1$ and $\diffeo\in\Diff$. Then $N$ is unique, and every angle function for $\proj$ satisfies $\anglefn(\theta+2\pi)=\anglefn(\theta)+N\pi$, that is, the lifted monodromy of $\proj$ is $\rtil_{N\pi}$.
\item Let $N\ge1$.
\begin{enumerate}
\item \cite[Ex.~3.9]{AlekseevMeinrenken} $\HN_N=\big\{\theta\mapsto\frac2N\,\tilde g\big(\frac N2\theta\big):\tilde g\in\Gcov\big\}$, and $\tilde g\mapsto\big(\theta\mapsto\frac2N\tilde g(\frac N2\theta)\big)$ induces an isomorphism $\Gcov/\langle\rtil_{N\pi}\rangle\cong\HN_N$.
\item \cite[Ex.~3.9]{AlekseevMeinrenken} $\HN_N$ is connected, and the map $\HN_N\cong\Gcov/\langle\rtil_{N\pi}\rangle\to\Gcov/\langle\rtil_\pi\rangle=\PSL$ is an $N$-fold covering. The $N$-fold covering of circles $S^1\to\R P^1=\R/\pi\Z$, $\theta\mapsto N\theta/2$, intertwines the action of $\HN_N$ on $S^1$ with the action of $\PSL$ on $\R P^1$ through this covering of groups.
\item The Lie algebra of $\HN_N$ is $\hlie_N=\ker\coad_{\projN{N}}=\mathrm{span}\{1,\cos N\theta,\sin N\theta\}$ (as vector fields $\vfX\partial_\theta$), which is isomorphic to $\sltwo$.
\item The centre of $\HN_N$ is the group $\{\rot_{2\pi j/N}:j\in\Z\}\cong\Z_N$ of rotations through multiples of $2\pi/N$, the image of the centre $\langle\rtil_\pi\rangle$ of $\Gcov$.
\item The preimage of $\PSO$ under the covering $\HN_N\to\PSL$ of (b) is $\rotK$, and $\rotK$ is a maximal compact subgroup of $\HN_N$.
\item $\HN_1\cong\PSL$ and $\HN_2\cong\SL$. Under the first isomorphism, the action of $\HN_1$ on $S^1$ is the action of $\PSL$ on $\R P^1=\R/\pi\Z$, with $\theta=2\ucoord$.
\end{enumerate}
\item If $\projconst$ is constant and $\projconst\notin\{\projN{N}:N\ge1\}$, then $\Stab(\projconst)=\rotK$ and $\ker\coad_{\projconst}=\R\cdot1$.
\item If $\ker\coad_\proj$ contains a nowhere-vanishing vector field, then $\proj$ lies in the $\Diff$-orbit of a constant.
\item \cite[Prop.~3.8, Ex.~3.9]{AlekseevMeinrenken} Let $\liftmonod$ be the lifted monodromy of $\proj$ and $m\in\PSL$ its image. Then $\Stab(\proj)\cong\centr{\Gcov}{\liftmonod}/\langle\liftmonod\rangle$ if $\transl(\liftmonod)>0$, and $\Stab(\proj)\cong\centr{\PSL}{m}/\langle m\rangle$ if $\transl(\liftmonod)=0$, where $Z$ denotes the centralizer.
\item If the orbit of $\proj$ contains no constant, then the translation number $n=\transl(\liftmonod)$ of its lifted monodromy is a positive integer, and $\Stab(\proj)\cong\R\times\Z_n$. The preimage of $\Stab(\proj)$ in the universal cover of $\Diff$ is abelian, isomorphic to $\centr{\Gcov}{\liftmonod}\cong\Z\times\R$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) For the flow $\diffeo_t$ of $\vfX$, $\frac d{dt}(\proj\cdot\diffeo_t)=\coad_{\proj\cdot\diffeo_t}\vfX=\diffeo_t^*(\coad_\proj\vfX)$ by Proposition~\ref{prop:coadjoint}(3)(a),(d), with $\diffeo_t^*\vfX=\vfX$, so $\ker\coad_\proj$ is the Lie algebra of $\Stab(\proj)$. By Lemma~\ref{lem:dsalg}(2), $\infgauge\mapsto\DS_{\hillpot_\proj}(\infgauge)(0)$ maps $\ker\coad_\proj$ isomorphically onto the centralizer in $\sltwo$ of $\Hol(\partial_\theta+\oper_{\hillpot_\proj})$, which is conjugate to $\monod(\proj)$ (Proposition~\ref{prop:operhol}(2)). The centralizer of $A\in\SL$ is $\sltwo$ if $A=\pm I$, and the line through $A-\frac12\Tr(A)\,I$ otherwise.

(2) $\monod(\proj)=\pm I$ if and only if $\liftmonod$ is central, that is, $\liftmonod=\rtil_{N\pi}$ with $N\in\Z$, and $N\ge1$ since $\liftmonod\in\Gcov_+$ and $\rtil_{N\pi}$ with $N\le0$ moves no point forward. The constant $\projN{N}$ has the angle function $N\theta/2$, so its lifted monodromy is $\rtil_{N\pi}$, and $\proj$, $\projN{N}$ lie in one orbit by Theorem~\ref{thm:virmonodromy}(1). Conversely, for $\proj=\projN{N}\cdot\diffeo$ the angle function $\frac N2\diffeo$ gives $\liftmonod=\rtil_{N\pi}$ (Lemma~\ref{lem:angle}(2),(4)), so $\monod(\proj)=(-1)^NI$. The integer $N=\transl(\liftmonod)$ is an orbit invariant (Lemma~\ref{lem:angle}(2),(4)), and as $\rtil_{N\pi}$ is central, every angle function has lifted monodromy exactly $\rtil_{N\pi}$ (Lemma~\ref{lem:angle}(3),(4)).

(3) (a) The function $\anglefn_N=N\theta/2$ is an angle function of $\projN{N}$ (Lemma~\ref{lem:angle}(1)). Lift $\diffeo$ with $\diffeo(\theta+2\pi)=\diffeo(\theta)+2\pi$. Then $\diffeo\in\HN_N$ if and only if $\anglefn_N\circ\diffeo$ is an angle function for $\projN{N}$ (Lemma~\ref{lem:angle}(1),(2), as a projective structure is determined by any angle function), if and only if $\anglefn_N\circ\diffeo=\tilde g\circ\anglefn_N$ for some $\tilde g\in\Gcov$ (Lemma~\ref{lem:angle}(3)), that is, $\diffeo(\theta)=\frac2N\tilde g(\frac N2\theta)$. Each $\tilde g$ gives such an $\diffeo$, since $\tilde g$ commutes with $\rtil_{N\pi}$. So $\Phi:\tilde g\mapsto\diffeo$ is a homomorphism onto $\HN_N$ with kernel $\langle\rtil_{N\pi}\rangle$, as lifts of $\diffeo$ differ by $2\pi\Z$. The induced map is an isomorphism of topological groups: it is continuous, and so is its inverse, since the values of $\diffeo$ at three points with distinct images in $\R/\pi\Z$ under $\anglefn_N$ determine the projective map, and the value at one of them determines its lift $\tilde g$ modulo $\langle\rtil_{N\pi}\rangle$.

(b) $\HN_N$ is a quotient of the connected group $\Gcov$, and $\langle\rtil_{N\pi}\rangle$ has index $N$ in $\langle\rtil_\pi\rangle=\ker(\Gcov\to\PSL)$. The map $p(\theta)=N\theta/2\bmod\pi$ is well defined on $S^1$, since $p(\theta+2\pi)=p(\theta)+N\pi$, and it is $N$-to-one. For $\diffeo=\Phi(\tilde g)$, $\frac N2\diffeo(\theta)=\tilde g(\frac N2\theta)$. Since $\tilde g$ lifts the action on $\R/\pi\Z$ of its image $g\in\PSL$, reducing mod $\pi$ gives $p\circ\diffeo=g\circ p$, and $g$ is the image of $\diffeo$ under the covering.

(c) By (1) the Lie algebra is $\ker\coad_{\projN{N}}$, and $\coad_{\projN{N}}\vfX=-\lam(\vfX'''+N^2\vfX')$ has periodic kernel $\mathrm{span}\{1,\cos N\theta,\sin N\theta\}$. The parameter $\ucoord$ moves with velocity $\cos^2\ucoord$, $-\sin^2\ucoord$, $\sin2\ucoord$ under $\exp(t\slE)$, $\exp(t\slF)$, $\exp(t\slH)$. So $d\Phi(\slE-\slF)=\frac2N$, $d\Phi(\slE+\slF)=\frac2N\cos N\theta$ and $d\Phi(\slH)=\frac2N\sin N\theta$, a Lie algebra isomorphism $\sltwo\to\hlie_N$ for the bracket $\vfX'\vfY-\vfX\vfY'$.

(d) $\Phi(\rtil_\pi)=\rot_{2\pi/N}$. For a connected group $G$ and a discrete central subgroup $D$, $Z(G/D)=Z(G)/D$, since $h\mapsto ghg^{-1}h^{-1}\in D$ is continuous on $G$. With $Z(\Gcov)=\langle\rtil_\pi\rangle$ we get $Z(\HN_N)=\langle\rtil_\pi\rangle/\langle\rtil_{N\pi}\rangle\cong\Z_N$, the rotations through multiples of $2\pi/N$.

(e) The preimage of $\PSO$ in $\Gcov$ is $\{\rtil_\vartheta\}$, and $\Phi(\rtil_\vartheta)=\rot_{2\vartheta/N}$, so its image is $\rotK$. $\PSO$ is maximal compact in $\PSL$ (Cartan decomposition). If $C\supset\rotK$ is a compact subgroup of $\HN_N$, its image in $\PSL$ is a compact group containing $\PSO$, hence equal to it, so $C\subset\rotK$.

(f) For $N=1$, $\langle\rtil_\pi\rangle$ is the kernel of $\Gcov\to\PSL$, and the circle covering of (b) is the diffeomorphism $S^1\to\R P^1$, $\theta\mapsto\theta/2$. For $N=2$, $\rtil_\pi\mapsto-I$, so $\langle\rtil_{2\pi}\rangle$ is the kernel of $\Gcov\to\SL$, and $\SL$ acts on the rays of $\R^2$, with $\theta=\ucoord$.

(4) The operator $\coad_{\projconst}\vfX=2\projconst\vfX'-\lam\vfX'''$ has periodic kernel $\R\cdot1$ unless $2\projconst/\lam=-N^2$, that is, $\projconst=\projN{N}$. The group $\Stab(\projconst)\supset\rotK$ is abelian by (6) and Theorem~\ref{thm:constants}(2),(3), since $\centr{\Gcov}{\rtil_{\pi\consttau}}=\{\rtil_\vartheta\}$ for $\projconst=-\frac\lam2\consttau^2$, $\consttau\notin\N$, and $\centr{\PSL}{m}\cong\R$ for $m$ hyperbolic or parabolic. A diffeomorphism of $S^1$ that commutes with all rotations is a rotation, so $\Stab(\projconst)=\rotK$.

(5) If $\vfX$ has no zero, take $\diffeo$ with $\diffeo^{-1}(\theta)=\kappa\int_0^\theta ds/\vfX(s)$, $\kappa=2\pi/\int_0^{2\pi}ds/\vfX(s)$, so that $\diffeo^*\vfX=\kappa$. By Proposition~\ref{prop:coadjoint}(3)(d), $\coad_{\proj\cdot\diffeo}(\kappa)=\diffeo^*(\coad_\proj\vfX)=0$, and $\coad_{\proj\cdot\diffeo}(\kappa)=\kappa\,(\proj\cdot\diffeo)'$, so $\proj\cdot\diffeo$ is constant.

(6) This is \cite[Prop.~3.8, Ex.~3.9]{AlekseevMeinrenken}, whose normalized lifts, angle functions and lifted monodromies are those of Definition~\ref{def:monodromy} and Lemma~\ref{lem:angle}.

(7) By Theorem~\ref{thm:constants}(4) and its proof, $\monod(\proj)$ is hyperbolic or parabolic, and $\liftmonod$ shifts the lifts of a fixed point of $\monod(\proj)$ in $\R P^1$ by $n\pi$, where $n=\transl(\liftmonod)\ge1$ is an integer.

So $\liftmonod=\rtil_{n\pi}\exp(Y)$, with $Y\in\sltwo$ hyperbolic or nonzero nilpotent and $\exp$ that of $\Gcov$. Indeed $m$, being hyperbolic or parabolic, is the image of $\exp(Y)$ for such a $Y$, and $\exp(Y)$ fixes the lifts of the fixed points of $m$, as the path $\exp(tY)$ does. Then $\exp(Y)$ and $\rtil_{-n\pi}\liftmonod$ are lifts of $m$ that fix a common point of $\R$, and two lifts of $m$ differ by some $\rtil_{k\pi}$, which has a fixed point only for $k=0$.

$\centr{\PSL}{m}$ is the image of $\exp(\R Y)$, a copy of $\R$, as for every hyperbolic or parabolic element. Its preimage in $\Gcov$ is $\centr{\Gcov}{\liftmonod}$: an element of the preimage conjugates $\liftmonod$ to some $\liftmonod\,\rtil_{k\pi}$, and $k=0$ since $\transl$ is a conjugation invariant with $\transl(\tilde g\,\rtil_\pi)=\transl(\tilde g)+1$. So $\centr{\Gcov}{\liftmonod}=\langle\rtil_\pi\rangle\times\exp(\R Y)\cong\Z\times\R$, with $\liftmonod\mapsto(n,1)$. By (6), $\Stab(\proj)\cong(\Z\times\R)/\langle(n,1)\rangle$, and $(k,t)\mapsto(t-k/n,\;k\bmod n)$ induces an isomorphism onto $\R\times\Z_n$.

For the preimage, let $\anglefn$ be an angle function for $\proj$ with lifted monodromy $\liftmonod$ (Lemma~\ref{lem:angle}(4)). It is increasing (Lemma~\ref{lem:angle}(1)), and $\anglefn(\theta+2k\pi)=\liftmonod^k(\anglefn(\theta))$ is unbounded in both directions as $k\to\pm\infty$, since $\transl(\liftmonod)=n\ge1$, so $\anglefn$ is a bijection of $\R$. The universal cover of $\Diff$ is the group of diffeomorphisms $\tilde\diffeo$ of $\R$ with $\tilde\diffeo(\theta+2\pi)=\tilde\diffeo(\theta)+2\pi$. For a lift $\tilde\diffeo$ of $\diffeo\in\Stab(\proj)$, the angle function $\anglefn\circ\tilde\diffeo$ for $\proj\cdot\diffeo=\proj$ (Lemma~\ref{lem:angle}(2)) is $\tilde g\circ\anglefn$ for some $\tilde g\in\Gcov$ (Lemma~\ref{lem:angle}(3)), unique as $\anglefn$ is onto, and evaluating at $\theta+2\pi$ gives $\tilde g\liftmonod=\liftmonod\tilde g$. The map $\tilde\diffeo\mapsto\tilde g$ is a homomorphism, injective since $\anglefn$ is. It is onto $\centr{\Gcov}{\liftmonod}$. For $\tilde g$ in the centralizer, $\tilde\diffeo=\anglefn^{-1}\circ\tilde g\circ\anglefn$ satisfies $\tilde\diffeo(\theta+2\pi)=\tilde\diffeo(\theta)+2\pi$, so it lifts some $\diffeo\in\Diff$, and $\anglefn\circ\tilde\diffeo=\tilde g\circ\anglefn$ is an angle function both for $\proj$ (Lemma~\ref{lem:angle}(3)) and for $\proj\cdot\diffeo$ (Lemma~\ref{lem:angle}(2)). An angle function determines the projective structure (Lemma~\ref{lem:angle}(1)), so $\proj\cdot\diffeo=\proj$.
\end{proof}

Figure~\ref{fig:orbits} draws the orbits of types \otype{a} and \otype{b} with their stabilizers.

\begin{figure}[htb]\centering
\input{paper1/figs/fig_orbits_quadrant}
\caption{Orbits with a constant $\projconst=\frac\lam2\constx^2$, $\constx\in\partial\quadI$, with $\quadI$ the first quadrant (Theorem~\ref{thm:constants}, Definition~\ref{def:casimir}(2)). $\monod$, $\liftmonod$: Hill and lifted monodromy, $\transl$: translation number, $\rotK$: rotations, $\HN_N=\Stab(\projN{N})$.}
\label{fig:orbits}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:virmonodromy}]
(1) This is \cite[Props.~3.4, 3.6, (32) and \S3.5]{AlekseevMeinrenken}, with \cite{LazutkinPankratova,Kirillov81,Segal81,Witten88,BFP,Goldman80}. The two projections from the space of developing maps in \cite[(25), (32)]{AlekseevMeinrenken} are quotient maps for commuting actions. Taking both quotients gives the homeomorphism in (1). Their normalized lifts, developing maps and lifted monodromies are those of Definition~\ref{def:monodromy} and Lemma~\ref{lem:angle}, at level one through Proposition~\ref{prop:coadjoint}(4)(c) and with period $2\pi$.

(2) This is Proposition~\ref{prop:operhol}(2). It is implicit in \cite[\S5.1, (56), (65)]{AlekseevMeinrenken}.

(3) This is Theorem~\ref{thm:classicalds}(3) at $\lev=2\lam$, at the base point $\oper_{\hillpot_\proj}$. See \cite[Thm.~5.6, its proof and (67)]{AlekseevMeinrenken} with \cite[Thm.~5.11]{AlekseevMeinrenken}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:constants}]
(2), (3) The proof of Proposition~\ref{prop:orbits}(2) computes these lifted monodromies and traces from explicit normalized lifts, through Lemma~\ref{lem:angle}(1).

(1) Every constant is $\frac\lam2\constx^2$ ($\constx\ge0$) or $-\frac\lam2\consttau^2$ ($\consttau>0$), and by (2) and (3) distinct constants have non-conjugate lifted monodromies (proof of Proposition~\ref{prop:orbits}(2)). The conjugacy class is an orbit invariant (Proposition~\ref{prop:orbits}(1)).

(4) Suppose that the orbit contains no constant. By Proposition~\ref{prop:orbits}(2), $\liftmonod$ is neither conjugate to a translation nor of translation number $0$: a conjugate of $\liftmonod$ lies in $\Gcov_+$, so it is not $\rtil_\vartheta$ with $\vartheta\le0$, and $\rtil_\vartheta$ with $\vartheta>0$ is $\rtil_{\pi\transl(\liftmonod)}$. An elliptic or central element is conjugate to a translation, and $\liftmonod$ lifts the projective transformation of $\monod$, so $\monod$ is hyperbolic or parabolic. Then $\monod$ fixes a point of $\R P^1$, so $\liftmonod$ shifts its lifts by $N\pi$, as $\rtil_\pi$ is central, and $N=\transl(\liftmonod)\neq0$. Since $\liftmonod\in\Gcov_+$, $N\ge1$: for $N\le-1$ every point would move backward.

Conversely, suppose that the orbit of $\proj$ contains a constant $\projconst$. Then $\monod(\proj)$ and $\liftmonod(\proj)$ are conjugate to $\monod(\projconst)$ and $\liftmonod(\projconst)$ (Proposition~\ref{prop:orbits}(1)). If $\projconst=\frac\lam2\constx^2$, then $\transl(\liftmonod)=0$ by (2). If $\projconst=-\frac\lam2\consttau^2$, then $\monod(\projconst)=\exp\big(\pi\consttau(\slE-\slF)\big)$ is a rotation, elliptic or $\pm I$. So an orbit whose $\monod$ is hyperbolic or parabolic and whose $\transl$ is at least $1$ contains no constant.
\end{proof}

%% file: paper1/figs/fig_orbits_quadrant.tex
\begin{tikzpicture}[>=Stealth,font=\small]
\def\d{1.4}%
\fill[gray!10] (0,0) rectangle (5.2,4.9);
\node[gray!55!black] at (4.55,4.35) {$\quadI$};
\draw[line width=2pt,blue!65!black] (0,0)--(5.2,0);
\draw[line width=2pt,red!65!black] (0,0)--(0,4.9);
\draw[->] (5.2,0)--(5.8,0) node[right] {$\operatorname{Re}\constx$};
\draw[->] (0,4.9)--(0,5.5) node[above] {$\operatorname{Im}\constx=\consttau$};
\foreach \N/\val in {1/{-\frac{\charge}{24}},2/{-\frac{\charge}{6}},3/{-\frac{3\charge}{8}}}{
  \fill[white,draw=black,line width=0.8pt] (0,\d*\N) circle (3.2pt);
  \node[left=5pt] at (0,\d*\N) {$\consttau=\N$};
  \node[right=5pt] at (0,\d*\N) {$\projN{\N}=\val$};
}
\fill (0,0) circle (1.8pt);
\node[below left=2pt] at (0,0) {$\constx=0$: parabolic, $\Tr\monod=2$};
\node[align=center,blue!65!black,anchor=north] at (3.0,-0.45)
  {hyperbolic: $\constx>0$, $\projconst=\frac\lam2\constx^2$\\
   $\transl(\liftmonod)=0$, $\Tr\monod=2\cosh\pi\constx$\\
   $\Stab=\rotK$: type~\otype{a}};
\node[align=center,red!65!black,anchor=east] at (-1.65,2.1)
  {elliptic: $\constx=i\consttau$, $\consttau\notin\Z$\\
   $\projconst=-\frac\lam2\consttau^2$\\
   $\transl(\liftmonod)=\consttau$, $\Tr\monod=2\cos\pi\consttau$\\
   $\Stab=\rotK$: type~\otype{a}};
\node[align=center,anchor=east] at (-1.65,4.35)
  {$\constx=iN$: $\projconst=\projN{N}$\\
   $\monod=(-1)^NI$\\
   $\Stab=\HN_N$: type~\otype{b}};
\node[anchor=west,gray!45!black] at (-6.2,-2.25)
  {type~\otype{c}: $\monod$ hyperbolic or parabolic and $\transl(\liftmonod)\ge1$; no constant, so not on $\partial\quadI$};
\end{tikzpicture}

%% file: paper1/s4_gerbe_perret.tex
\section{The Virasoro gerbe and Perret gravity}\label{sec:gerbe}

The fibres of a Seifert fibration $\seif\to\base$ have no preferred parametrization. Their frame bundle $\frameQ$ consists of the orientation-preserving parametrizations by the standard circle and has structure group $\Diff$. A connection on $\frameQ$ and a fibrewise projective structure supply the connective data of its Virasoro lifting gerbe $\cG_\seif$. The fibrewise projective structure is the bundle splitting, and it transforms under changes of frame by the Schwarzian law (Proposition~\ref{prop:splitting}).

The fields and the action $\PerretAction$ are intrinsic to the fibration, and a reduction to rotations gives frames in which to compute the action. On a product the action agrees with that of Perret \cite{Perret}, as specified in Proposition~\ref{prop:perret}. The central charge $\charge\in\R$ is arbitrary in this section unless $\charge\neq0$ is stated.

\subsection{Frames and connections}\label{sec:frame}

In Definition~\ref{def:frame} to Lemma~\ref{prop:gauge}, $\seif$ is an oriented circle bundle over a closed oriented surface. Proposition~\ref{prop:orbifold} extends the results to Seifert fibrations over an orbifold $\Sorb$.

\begin{definition}[The frame bundle and the gauge group]\label{def:frame}
Let $\seifproj:\seif\to\base$ be an oriented circle bundle over a closed oriented surface $\base$: a fibre bundle with fibre $S^1$ and oriented fibres $\fibre{x}$, $x\in\base$. Orient $\seif$ by the base followed by the fibre, and let $\Vbun\seif=\ker d\seifproj$ be the vertical bundle.
\begin{enumerate}
\item The \emph{frame bundle} $\frameQ$ is the principal $\Diff$-bundle whose fibre $\frameQ_x$ is the space of orientation-preserving diffeomorphisms $q:S^1\to\fibre{x}$, with $\Diff$ (Definition~\ref{def:circle}) acting by precomposition. A local frame $q$ over $U\subset\base$ is a fibre coordinate $\theta=q_x^{-1}$ on $\seifproj^{-1}(U)$, and the change of frame $q\mapsto q\circ\diffeo$, with $\diffeo:U\to\Diff$, is the change of coordinate $\theta=\diffeo_x(\theta')$.
\item The \emph{gauge group} $\Aut(\frameQ)$ is the group of automorphisms of $\frameQ$ covering $\mathrm{id}_\base$. It is the group $\Diffv$ of \emph{vertical diffeomorphisms}, the diffeomorphisms $\gauge$ of $\seif$ with $\seifproj\circ\gauge=\seifproj$ that preserve the orientation of every fibre, acting by $q\mapsto\gauge\circ q$. In a local frame, $\gauge\circ q=q\circ\diffeo_q$ with $\diffeo_q:U\to\Diff$. The gauge group acts on connections and on sections of associated bundles by pushforward: the local data of $\gauge\cdot(\,\cdot\,)$ in the frame $q$ are those of $(\,\cdot\,)$ in the frame $q\circ\diffeo_q^{-1}$, and $\gauge^*=\gauge^{-1}\cdot(\,\cdot\,)$.
\end{enumerate}
\end{definition}
\begin{proof}[Proof that $\frameQ$ is a principal bundle and $\Aut(\frameQ)=\Diffv$]
$\Diff$ acts simply transitively on each $\frameQ_x$ by precomposition, and a local trivialization $\seifproj^{-1}(U)\cong U\times S^1$ of $\seif$ gives a local frame. An automorphism $\Phi$ covering $\mathrm{id}_\base$ gives $\gauge=\Phi(q)\circ q^{-1}$ on $\fibre{x}$, independent of $q\in\frameQ_x$ by equivariance, and conversely $q\mapsto\gauge\circ q$ is an automorphism. Since $\gauge_*=(\gauge^{-1})^*$ and $\gauge^{-1}\circ q=q\circ\diffeo_q^{-1}$, this gives the rule for local data in (2).
\end{proof}

\begin{proposition}[Connections on $\frameQ$]\label{prop:connections}
\leavevmode
\begin{enumerate}
\item Connections $\conn$ on $\frameQ$ correspond bijectively to Ehresmann connections $\ehres:T\seif\to\Vbun\seif$ (projections onto the vertical bundle, equivalently plane fields $\ker\ehres$ complementary to it), by $\conn_q(v)=(q^{-1})_*\big(\ehres(v)\big)\in\Vect$ for $v\in T_q\frameQ$, a vector field along $q$.
\item In a local frame with fibre coordinate $\theta$ over coordinates $(x^1,x^2)$, $\conn=\conn_i\,dx^i$ with $\conn_i=\conn_i(x,\theta)\,\partial_\theta$, and $\ehres=(d\theta+\conn_i\,dx^i)\,\partial_\theta$. Under $\theta=\diffeo_x(\theta')$, $\conn'=\Ad_{\diffeo^{-1}}\conn+\diffeo^{-1}d\diffeo$, that is, $\conn'_i=(\conn_i\circ\diffeo+\partial_i\diffeo)/\diffeo'$, with primes as in Definition~\ref{def:circle}.
\item The \emph{curvature} of $\conn$ is $\curv=d\conn+\frac12[\conn,\conn]$, with the bracket $[\vfX,\vfY]=\vfX'\vfY-\vfX\vfY'$ of Lemma~\ref{lem:cocycle}(1). In the local frame of (2), $\curv=\curv_{12}\,dx^1\wedge dx^2$ with $\curv_{12}=\partial_1\conn_2-\partial_2\conn_1+[\conn_1,\conn_2]$, and the horizontal lifts $\partial_i-\conn_i\partial_\theta$ satisfy $[\partial_1-\conn_1\partial_\theta,\,\partial_2-\conn_2\partial_\theta]=-\curv_{12}\,\partial_\theta$ as vector fields on the domain of the frame.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) A vector $v\in T_q\frameQ$ is a vector field along $q$, so $(q^{-1})_*\ehres(v)\in\Vect$. On the fundamental field $v=dq(\vfX)$ we have $\ehres(v)=v$, as $\ehres$ is the identity on $\Vbun\seif$, so $\conn_q(v)=\vfX$. Equivariance follows from $(q\circ\diffeo)^{-1}_*=(\diffeo^{-1})_*(q^{-1})_*$ and $\Ad_{\diffeo^{-1}}=(\diffeo^{-1})_*$ (Proposition~\ref{prop:coadjoint}(1)). Conversely, with $\mathrm{ev}(q,\theta)=q(\theta)$, put $\ehres\big(d\,\mathrm{ev}(v,w)\big)=dq\big(\conn_q(v)+w\big)$. This is well defined by equivariance, and it is the identity on vertical vectors.

(2) Applying (1) to the local section gives $\ehres(\partial_i)=\conn_i\partial_\theta$ and $\ehres(\partial_\theta)=\partial_\theta$. Substituting $\theta=\diffeo_x(\theta')$ gives $d\theta+\conn_i\,dx^i=\diffeo'\,(d\theta'+\conn'_i\,dx^i)$. Also $\diffeo^{-1}\partial_i\diffeo=\partial_i\diffeo/\diffeo'$ and $\Ad_{\diffeo^{-1}}\vfX=(\vfX\circ\diffeo)/\diffeo'$ (Definition~\ref{def:projective}(2)(a)).

(3) We have $\frac12[\conn,\conn](\partial_1,\partial_2)=[\conn_1,\conn_2]$ by the graded convention (Definition~\ref{def:extension}(2)). The vector-field bracket gives
\[
[\partial_1-\conn_1\partial_\theta,\partial_2-\conn_2\partial_\theta]=(\partial_2\conn_1-\partial_1\conn_2+\conn_1\conn_2'-\conn_2\conn_1')\,\partial_\theta,
\]
and $[\conn_1,\conn_2]=\conn_1'\conn_2-\conn_1\conn_2'$ (Lemma~\ref{lem:cocycle}(1)), so the coefficient is $-\curv_{12}$.
\end{proof}

\subsection{The Virasoro gerbe}\label{sec:gauge}

\begin{proposition}[Splittings are fibrewise projective structures]\label{prop:splitting}
A bundle splitting $\hat\splitting$ of $\frameQ$ with values in $\cP$ (Definition~\ref{def:lifting}(4), Definition~\ref{def:projective}(1)) is \emph{smooth} if, in every local frame $q$, the function $\proj(x,\theta)=\proj_{q_x}(\theta)$ defined by $\hat\splitting_{q_x}=\hatproj_{q_x}$ is jointly smooth in $(x,\theta)$.\footnote{Smoothness of evaluation in Definition~\ref{def:lifting}(4) alone does not imply this condition. For a bump function $\chi$ supported in $(-\frac14,\frac14)$ with $\chi(0)=1$, the function $\proj(x,\theta):=\sum_{n\ge1}\chi\big(n^2(x-\frac1n)\big)\cos n\theta$ has at most one nonzero term at each $x$. Its evaluation on $\vfX$ is smooth: the $x$-derivatives of order $j$ grow like $n^{2j}$, while the Fourier coefficients of $\vfX$ decay faster than any power. But $\proj(\frac1n,0)=1$ and $\proj(0,0)=0$, so $\proj$ is not continuous.} Smooth bundle splittings correspond bijectively, by $\hat\splitting_q=\hatproj_q$, to sections $\proj$ of $\frameQ\times_{\Diff}\cP$, the \emph{fibrewise projective structures}. Under a change of frame, $\proj_{q\circ\diffeo}=\proj_q\cdot\diffeo$ (the Schwarzian law, Definition~\ref{def:projective}(2)).
\end{proposition}
\begin{proof}
A bundle splitting with values in $\cP$ is a map $\hat\splitting:\frameQ\to\cP$ with $\hat\splitting_{q\circ\diffeo}=\hat\splitting_q\circ\Ad_{(\diffeo,0)}$ (Definition~\ref{def:lifting}(4)), as $\Ad$ factors through $\Diff$ (Definition~\ref{def:extension}(1)). By Proposition~\ref{prop:coadjoint}(2), $\hatproj\circ\Ad_{(\diffeo,0)}=\widehat{\proj\cdot\diffeo}$. So $\hat\splitting_q=\hatproj_q$ defines $\proj$ with $\proj_{q\circ\diffeo}=\proj_q\cdot\diffeo$, the equivariance of a section of $\frameQ\times_{\Diff}\cP$ for the right action of Proposition~\ref{prop:coadjoint}(2).

If $\proj(x,\theta)$ is jointly smooth, then $(q,\hat w)\mapsto\hat\splitting_q(\hat w)=t+\pair{\proj_q}{\vfX}$, for $\hat w=\vfX+t\cgen$, is smooth (Definition~\ref{def:lifting}(4)), so $\hat\splitting_q=\hatproj_q$ is a smooth bundle splitting. A section $\proj$ is smooth if and only if $\proj(x,\theta)$ is jointly smooth in every local frame over $U\subset\base$, since $C^\infty(U;C^\infty(S^1))=C^\infty(U\times S^1)$.

\end{proof}

\begin{definition}[The Virasoro gerbe]\label{def:gerbe}
The \emph{Virasoro gerbe} of $\seif$ at central charge $\charge$ is the lifting bundle gerbe $\cG_\seif=\cL^{\Vir}_{\frameQ}$ (Definition~\ref{def:lifting}) of $\frameQ$ for the central extension $1\to\R\to\Vir\to\Diff\to1$ (Definition~\ref{def:vir}), with the linear splitting $\liesplit(\vfY)=(\vfY,0)$, whose cocycle is the Gelfand--Fuks cocycle $\GFc$ (Lemma~\ref{lem:cocycle}(1)). Its \emph{connective data} are the pairs $(\conn,\proj)$ of a connection $\conn$ on $\frameQ$ and a fibrewise projective structure $\proj$ (Proposition~\ref{prop:splitting}).
\end{definition}
Here $\liez=\R\cgen$, with $\cgen$ the central generator of $\vir$ (Definition~\ref{def:vir}). Since $\centZ=\R$, Proposition~\ref{prop:lifts}(5), Definition~\ref{def:loghol} and Proposition~\ref{prop:topaction} apply. The connective data are fields $(\conn,\hat\splitting)$ of Definition~\ref{def:loghol}(1), with $\hat\splitting_q=\hatproj_q$.

\begin{lemma}[Lifts and the gauge group]\label{prop:gauge}
Let $\liftQ$ be a lift of $\frameQ$ (Definition~\ref{def:lifts}), with projection $\liftproj:\liftQ\to\base$, and for $w\in C^\infty(\base;\R)$ let $\zcen_w(\hat q)=\hat q\cdot\big(\mathrm{id},w(\liftproj(\hat q))\big)$. Passing to $\liftQ/\R=\frameQ$ gives a central extension
\[
1\to C^\infty(\base;\R)\xrightarrow{\,w\mapsto\zcen_w\,}\Aut(\liftQ)\to\Aut(\frameQ)\to1,
\]
where $\Aut(\liftQ)$ is the group of automorphisms of $\liftQ$ covering $\mathrm{id}_\base$.
\end{lemma}
\begin{proof}
An element $\hat\gauge\in\Aut(\liftQ)$ commutes with the central $\R\subset\Vir$, so it descends to an automorphism $\gauge$ of $\liftQ/\R=\frameQ$ covering $\mathrm{id}_\base$, and $\hat\gauge\mapsto\gauge$ is a homomorphism. It is surjective, since every $\gauge\in\Aut(\frameQ)$ lifts to every lift of $\frameQ$ (Proposition~\ref{prop:topaction}(2), from Proposition~\ref{prop:lifts}(5) with $\centZ=\R$).

Each $\zcen_w$ is equivariant, as $(\mathrm{id},t)$ is central, and it covers $\mathrm{id}_\frameQ$. Conversely, if $\hat\gauge$ covers $\mathrm{id}_\frameQ$, then $\hat\gauge(\hat q)=\hat q\cdot(\mathrm{id},w(\hat q))$. Equivariance and centrality give $w(\hat q\hat h)=w(\hat q)$, so $w$ is constant on the fibres of $\liftproj$, a function in $C^\infty(\base;\R)$, and $\hat\gauge=\zcen_w$. The map $w\mapsto\zcen_w$ is an injective homomorphism, since $\R$ acts freely. Its image is central: $\hat\gauge\circ\zcen_w=\zcen_w\circ\hat\gauge$, since $\hat\gauge$ is equivariant and covers $\mathrm{id}_\base$.
\end{proof}

\begin{proposition}[The frame bundle over the orbifold base]\label{prop:orbifold}
Let $\seif=\seifmodel{\genus}{(\seifa_1,\seifb_1),\allowbreak\dots,\allowbreak(\seifa_\nexc,\seifb_\nexc)}\to\Sorb$ be a Seifert fibration (Definition~\ref{def:seifert}), with the cone points $\seifx_j$, discs $\seifD_j$, orbifold charts $\tilde\seifD_j\to\seifD_j$ and roots of unity $\coneroot{j}$ of Definition~\ref{def:orbifold}, and the local rotation numbers $\seifnu_j$ of Lemma~\ref{lem:seifertlocal}. Let $\seifrot{j}=\rot_{2\pi\seifnu_j/\seifa_j}$.
\begin{enumerate}
\item The frame bundle over the regular points, with the $\Z_{\seifa_j}$-equivariant charts $\frameQ|_{\seifD_j}=(\tilde\seifD_j\times\Diff)/\Z_{\seifa_j}$, generator $(z,\diffeo)\mapsto(\coneroot{j}z,\seifrot{j}\circ\diffeo)$, is a principal $\Diff$-bundle $\frameQ$ over $\Sorb$ with isotropy $\Z_{\seifa_j}$ over $\seifx_j$ \cite{ALR}.
\item With $\fibprod{\frameQ}$ replaced by the action groupoid $\frameQ\times\Diff$, the gerbe $\cG_\seif$ is defined over $\Sorb$, and the results of Section~\ref{sec:lifting} for $\centZ=\R$ and of Definition~\ref{def:frame} to Lemma~\ref{prop:gauge} hold there, with orbifold forms and integrals. Near $\seifx_j$, the gauge transformations are the maps $\diffeo:\tilde\seifD_j\to\Diff$ with $\diffeo(\coneroot{j}z)=\seifrot{j}\diffeo(z)(\seifrot{j})^{-1}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The generator of Lemma~\ref{lem:seifertlocal}(1) maps the frame $q_z\circ\diffeo$, with $q_z(\theta)=(z,\theta)$, to $q_{\coneroot{j}z}\circ\seifrot{j}\circ\diffeo$. This commutes with precomposition, and for $z\neq0$ the circle $\{z\}\times S^1$ maps onto the regular fibre over $z^{\seifa_j}$. So the quotient over $\seifD_j\setminus\{\seifx_j\}$ is $\frameQ$ there, which gives a principal bundle over $\Sorb$ in the sense of Definition~\ref{def:orbbundle}(2) \cite{ALR}.

(2) Over the regular points, $\fibprod{\frameQ}\cong\frameQ\times\Diff$ by $(q_1,q_2)\mapsto(q_1,\diffmap(q_1,q_2))$. Over $\seifx_j$ this fails: the stabilizer in $\Diff$ of the point $[0,\diffeo]$ of $\frameQ$ over $\seifx_j$ is $\diffeo^{-1}\langle\seifrot{j}\rangle\diffeo\cong\Z_{\seifa_j}$, so the difference map $\diffmap$ is not single-valued on $\frameQ\times_{\baseund}\frameQ$. The action groupoid $\frameQ\times\Diff$, with $\diffmap(q,g)=g$, replaces $\fibprod{\frameQ}$. On a chart it is $\tilde\seifD_j\times\Diff\times\Diff$, and $\diffmap^*\Vir=\tilde\seifD_j\times\Diff\times\Vir$ is a principal $\R$-bundle of Fr\'echet manifolds over it. The generator acts by $(z,\diffeo;g)\mapsto(\coneroot{j}z,\seifrot{j}\diffeo;g)$, which preserves $\diffmap$. So $\diffmap^*\Vir$, its product and the data of Theorem~\ref{thm:gomi} are defined on the charts, as on a manifold, and they are $\Z_{\seifa_j}$-invariant when $\conn$ and $\proj$ are equivariant (Definition~\ref{def:orbbundle}(2)).

The pointwise results (Theorem~\ref{thm:gomi}, Definition~\ref{def:triv}, Proposition~\ref{prop:lifts}(1)--(4), and Definition~\ref{def:frame} to Proposition~\ref{prop:splitting}) are identities of forms, natural under bundle maps that commute with the structure group. So they hold equivariantly on the charts, and they give orbifold forms on $\base$ (Definition~\ref{def:orbbundle}(1)).

At $\seifx_j$ there is the local lift $\tilde\seifD_j\times\Vir$ with generator $(z,\hat h)\mapsto(\coneroot{j}z,(\seifrot{j},0)\hat h)$, a $\Z_{\seifa_j}$-action since $\rot\mapsto(\rot,0)$ is a homomorphism (Lemma~\ref{lem:cocycle}(2)). Any equivariant local lift, trivialized over the disc $\tilde\seifD_j$, has generator $(z,\hat h)\mapsto(\coneroot{j}z,(\seifrot{j},t(z))\hat h)$ with $\sum_{k=0}^{\seifa_j-1}t(\coneroot{j}^kz)=0$, since $\Bc$ vanishes on rotations. So $t$ is a $1$-cocycle of $\Z_{\seifa_j}$ in $C^\infty(\tilde\seifD_j)$. By averaging, $H^1(\Z_{\seifa_j};C^\infty(\tilde\seifD_j))=0$, so a central automorphism $\zcen_s$ is an equivariant isomorphism from this lift to the one above.

To glue, take a cover with $\seifx_j$ only in $\seifD_j$, so that all overlaps are regular and local lifts are isomorphic there (Proposition~\ref{prop:lifts}(5)). On triple overlaps the chosen isomorphisms differ by central automorphisms $\zcen_w$ (the kernel step in the proof of Lemma~\ref{prop:gauge}), a \v{C}ech $2$-cocycle of smooth functions. The sheaf of orbifold functions is fine, by partitions of unity averaged over $\Z_{\seifa_j}$ on the charts. So lifts exist and, with the local uniqueness above, they are unique up to isomorphism. The rest of Proposition~\ref{prop:lifts}(5) follows: connections lifting $\conn$ exist (average a local lift over $\Z_{\seifa_j}$, then glue), and the $\R$-bundle of Proposition~\ref{prop:lifts}(4) is trivial, so $\trivform_{\liftconn'}-\trivform_{\liftconn}$ is $d$ of an orbifold $1$-form.

Stokes' theorem for orbifold forms, $\int_{\seifD_j}d\beta=\oint_{\partial\seifD_j}\beta$ by Definition~\ref{def:orbbundle}(1), then gives Definition~\ref{def:loghol}, Proposition~\ref{prop:topaction} and Lemma~\ref{prop:gauge} as on a manifold, with $w$ an orbifold function. Near $\seifx_j$, a gauge transformation with $\gauge\circ q_z=q_z\circ\diffeo(z)$ commutes with the generator if and only if $\diffeo(\coneroot{j}z)\circ\seifrot{j}=\seifrot{j}\circ\diffeo(z)$. Every $\gauge\in\Diffv$ arises in this way. It maps $\seifproj^{-1}(\seifD_j)$ to itself and acts trivially on its fundamental group $\Z$, so it lifts to the finite covering $\tilde\seifD_j\times S^1$ of Lemma~\ref{lem:seifertlocal}(1). The deck group acts simply transitively on the lifts and, for $z\neq0$, on the points of $\tilde\seifD_j$ over $z^{\seifa_j}$, so exactly one lift covers the identity of $\tilde\seifD_j$. It has the form $(z,\theta)\mapsto(z,\diffeo(z)(\theta))$. Its conjugate by the generator is again a lift that covers the identity, so it commutes with the generator.
\end{proof}

From now on $\base$ denotes $\Sorb$, and $\int_\base$ the integral of orbifold forms (Definition~\ref{def:orbbundle}(1)). Seifert invariants and local models are recalled in Appendix~\ref{app:seifert}.

\subsection{Reductions}\label{sec:reductions}

The later formulas are computed in the frames of a reduction of $\frameQ$ to the rotation group.

\begin{definition}[Reductions and rotation frames]\label{def:reduction}
Let $\rotK\subset\Diff$ be the rotation group, whose elements are the rotations $\rot_u$ by the angle $u$ (Definition~\ref{def:circle}).
\begin{enumerate}
\item A \emph{reduction} is a principal $\rotK$-subbundle $\rotP\subset\frameQ$ that is $\Z_{\seifa_j}$-invariant on the charts of Proposition~\ref{prop:orbifold}. Its local sections are the \emph{rotation frames}. Two rotation frames differ by $\theta=\theta'+u(x)$.
\item Given $\rotP$, $\partial_\theta$ is the vertical vector field with $\partial_\theta|_{q(\theta)}=dq(\partial_\theta)$ for $q\in\rotP$, and the \emph{circle action} is $e^{iu}\cdot q(\theta)=q(\theta+u)$. The subgroup $\Aut(\rotP)$ of $\Aut(\frameQ)$ preserving $\rotP$ consists of the $\rot_u(y)=e^{iu(\seifproj(y))}\cdot y$ with $u\in C^\infty(\base;S^1)$, and $\rot_u\circ q=q\circ\rot_u$ for rotation frames $q$. For a connection $\conn$, $\ehres_\rotP$ is the real $1$-form with $\ehres=\ehres_\rotP\,\partial_\theta$, written $\ehres$ when $\rotP$ is fixed. In rotation frames, $\ehres=d\theta+\conn_i\,dx^i$.
\item Given $\rotP$, a connection $\conn$ is a \emph{rotation connection} if it reduces to $\rotP$. The \emph{rotation part} of any $\conn$ is $\rotpart=\avg_\theta(\conn_i)\,dx^i$ in rotation frames, where $\avg_\theta(v)=\frac1{2\pi}\int_0^{2\pi}v\,d\theta$ for a $2\pi$-periodic function $v$, applied to vector fields and quadratic differentials through Definition~\ref{def:circle}.
\item The \emph{standard reduction} $\Pstd$ of $\seifmodel{\genus}{(\seifa_j,\seifb_j)}$ is given by the circle action of Lemma~\ref{lem:seifertlocal}(2): the product frames of $\basezero\times S^1$, with $\basezero$ the complement of the discs $\seifD_j$ (Definition~\ref{def:seifert}), and the coordinates $\theta$ of the local models are rotation frames of $\Pstd$.
\end{enumerate}
\end{definition}
\begin{proof}[Proof of the claims in (2) and (4)]
(2) An element $\gauge\in\Aut(\frameQ)$ preserves $\rotP$ if and only if $\diffeo_q\in\rotK$ in rotation frames. As $\rotK$ is abelian, $\diffeo_q=\rot_{u(x)}$ does not depend on $q$, and the chart condition of Proposition~\ref{prop:orbifold}(2) makes $u$ $\Z_{\seifa_j}$-invariant, so $u\in C^\infty(\base;S^1)$. The form $\ehres_\rotP$ exists because $\partial_\theta$ spans $\Vbun\seif$.

(4) $\Pstd$ is $\Z_{\seifa_j}$-invariant: the generator maps the chart frame $q_z\circ\rot$ to $q_{\coneroot{j}z}\circ\seifrot{j}\circ\rot$ (proof of Proposition~\ref{prop:orbifold}(1)), again a rotation frame.
\end{proof}

\begin{lemma}[Reductions are fibre length forms]\label{lem:lengthforms}
\leavevmode
\begin{enumerate}
\item A \emph{fibre length form} is a section $\lengthform$ of $\Vbun^*\seif$, positive on oriented vectors, with $\int_{\fibre{x}}\lengthform=2\pi$ on every regular fibre. The map $\lengthform\mapsto\rotP_{\lengthform}=\{q:q^*\lengthform=d\theta\}$ is a bijection onto the reductions, with inverse given by $\lengthform(\partial_\theta)=1$. The map sending a reduction to its circle action is a bijection onto the fibre-preserving actions of $S^1$ on $\seif$ whose orbit maps are orientation-preserving diffeomorphisms onto the regular fibres.
\item Fibre length forms exist and form a convex set.
\item Reductions exist, and the space of reductions is contractible.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) On each fibre, the frame $q$ that sends $\theta$ to the point at $\lengthform$-length $\theta$ from a base point, given by a local section of $\seif$, has $q^*\lengthform=d\theta$. Such frames exist since $\int_{\fibre{x}}\lengthform=2\pi$, and two of them differ by a $\diffeo$ with $\diffeo^*d\theta=d\theta$, a rotation. So $\rotP_{\lengthform}$ is a $\rotK$-subbundle. On a chart $\tilde\seifD_j\times S^1$ the pulled-back $\lengthform$ is $\Z_{\seifa_j}$-invariant and, by continuity, has fibre integral $2\pi$ also at $z=0$, where the circle covers the exceptional fibre $\seifa_j$ times. So $\rotP_{\lengthform}$ extends over $z=0$ and is $\Z_{\seifa_j}$-invariant.

For the inverse, the rotation frames determine $\partial_\theta$ (Definition~\ref{def:reduction}(2)), and $\lengthform(\partial_\theta)=1$ determines $\lengthform$. The circle action is the flow of $\partial_\theta$. Conversely, the orbit maps of such an action on the regular fibres are the rotation frames of a reduction there. On a chart $\tilde\seifD_j\times S^1$ the vector field of the action lifts to an invariant vector field. Its flow is $2\pi$-periodic for $z\neq0$, and by continuity for $z=0$. The orbit maps at $z=0$ are limits of orientation-preserving diffeomorphisms of the circle, so they have degree one, and an orbit map of degree one of an action of $S^1$ on a circle is a diffeomorphism. So the reduction extends over $z=0$.

(2) Positivity and $\int_{\fibre{x}}\lengthform=2\pi$ are preserved by convex combinations, and $\Pstd$ (Definition~\ref{def:reduction}(4)) gives one fibre length form.

(3) By (1) and (2), the space of reductions is identified with a nonempty convex set.
\end{proof}

From now on we fix an arbitrary fibre length form $\lengthform$ and its reduction $\rotP$, for example $\rotP=\Pstd$ for $\seifmodel{\genus}{(\seifa_j,\seifb_j)}$. Rotation frames, $\partial_\theta$, $\ehres$ and rotation parts refer to $\rotP$. The log-holonomy $\PerretAction$ (Definition~\ref{def:loghol}(3), Proposition~\ref{prop:topaction}(1)) and the plane field $\ker\ehres$ (Lemma~\ref{lem:rotconn}(1)) do not depend on $\rotP$.

\begin{lemma}[Rotation connections]\label{lem:rotconn}
Let $\conn$ be a connection on $\frameQ$.
\begin{enumerate}
\item For another reduction $\rotP'$ with generator $\partial'_\theta$, $\ehres_{\rotP'}=\ehres_\rotP/\ehres_\rotP(\partial'_\theta)$, with $\ehres_\rotP(\partial'_\theta)>0$. The plane field $\ker\ehres$ does not depend on the reduction.
\item $\conn$ is a rotation connection if and only if $\conn_i=\rotpart_i(x)\,\partial_\theta$ in rotation frames. In that case $\ehres=d\theta+\rotpart$.
\item The rotation part $\rotpart$ is a connection on $\rotP$: under $\theta=\theta'+u(x)$, $\conn'=\conn\circ\rot_u+du\,\partial_\theta$ and $\rotpart'=\rotpart+du$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) As $\ehres$ is the identity on $\Vbun\seif$, $\partial'_\theta=\ehres(\partial'_\theta)=\ehres_\rotP(\partial'_\theta)\,\partial_\theta$, with $\ehres_\rotP(\partial'_\theta)>0$ since both generators are oriented. Then $\ehres=\ehres_\rotP\,\partial_\theta=\ehres_{\rotP'}\,\partial'_\theta=\ehres_{\rotP'}\,\ehres_\rotP(\partial'_\theta)\,\partial_\theta$ gives the formula for $\ehres_{\rotP'}$, so $\ker\ehres_{\rotP'}=\ker\ehres_\rotP=\ker\ehres$.

(2) $\conn$ reduces to $\rotP$ if and only if its local forms in rotation frames take values in $\R\partial_\theta$, the Lie algebra of $\rotK$. Then $\ehres=d\theta+\rotpart$ by Definition~\ref{def:reduction}(2).

(3) Proposition~\ref{prop:connections}(2) with $\diffeo=\rot_u$, for which $\diffeo'=1$ and $\partial_i\diffeo=\partial_iu$, gives $\conn'=\conn\circ\rot_u+du\,\partial_\theta$. As $\avg_\theta$ is translation invariant, $\rotpart'=\rotpart+du$, the law of a connection on the $\rotK$-bundle $\rotP$. On a chart the generator maps rotation frames to rotation frames, so by this law $\rotpart$ is a $\Z_{\seifa_j}$-invariant connection on $\rotP$.
\end{proof}

\begin{lemma}[The retraction onto rotations]\label{lem:reductions}
\leavevmode
\begin{enumerate}
\item There is a deformation retraction $\retr_t$ of $\Diff$ onto $\rotK$, interpolating a lift of $\diffeo$ linearly to its average translation, with $\retr_t(\rot\,\diffeo\,\rot')=\rot\,\retr_t(\diffeo)\,\rot'$ for $\rot,\rot'\in\rotK$.
\item Applied in rotation frames, $\retr_t$ is a deformation retraction of $\Aut(\frameQ)$ onto $\Aut(\rotP)$.
\item Every reduction is $\gauge(\rotP)$ for some $\gauge\in\Aut(\frameQ)$, and $\Aut(\frameQ)\cong\Aut(\rotP)\times\{\text{reductions}\}$ as spaces.
\item $\pi_0\Aut(\frameQ)=\pi_0\Aut(\rotP)=H^1(\baseund;\Z)$, with $\baseund$ the underlying surface of $\base$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Lift $\diffeo$ to $F$ with $F(\theta+2\pi)=F(\theta)+2\pi$, and put $u_F=\avg_\theta(F-\mathrm{id})$ and $\retr_t(F)=(1-t)F+t\,(\mathrm{id}+u_F)$. Then $\retr_t(F)'=(1-t)F'+t>0$, $\retr_t$ does not depend on the lift, $\retr_1(\diffeo)=\rot_{u_F}\in\rotK$, and $\retr_t$ fixes $\rotK$. The identity $u_{\rot_u\circ F\circ\rot_{u'}}=u_F+u+u'$ gives the equivariance.

(2) By the equivariance, $q\circ\retr_t(\diffeo_q)\circ q^{-1}$ does not depend on the rotation frame $q$, as $\diffeo_{q\circ\rot}=\rot^{-1}\diffeo_q\rot$. So it defines $\retr_t(\gauge)$ with $\retr_t(\gauge)\circ q=q\circ\retr_t(\diffeo_q)$, and $\retr_t$ preserves the chart condition of Proposition~\ref{prop:orbifold}(2). Thus $\retr_t(\gauge)\in\Aut(\frameQ)$, $\retr_0=\mathrm{id}$, $\retr_1(\gauge)\in\Aut(\rotP)$, and $\retr_t$ fixes $\Aut(\rotP)$.

(3) Put $\Nzero=\retr_1^{-1}(\mathrm{id})$. Every $\gauge$ is $\rot_u\circ\gauge_0$ for unique $\rot_u=\retr_1(\gauge)$ and $\gauge_0\in\Nzero$, since $\retr_1(\rot_u^{-1}\gauge)=\rot_u^{-1}\retr_1(\gauge)$. For a reduction $\rotP'$ and a rotation frame $q$ of $\rotP$, $\{g\in\Diff:q\circ g\in\rotP'\}$ is a coset $g_0\rotK$ with a unique element $g_q$ such that $\retr_1(g_q)=\mathrm{id}$, and $g_{q\circ\rot}=\rot^{-1}g_q\rot$. So $\gauge_0\circ q=q\circ g_q$ defines $\gauge_0\in\Nzero$ with $\gauge_0(\rotP)=\rotP'$. It is unique: any other is $\gauge_0\rot_u$ with $\rot_u\in\Aut(\rotP)$, and $\retr_1(\gauge_0\rot_u)=\rot_u$. The homeomorphism is $\gauge\mapsto(\retr_1(\gauge),\gauge_0(\rotP))$, with the reductions topologized as fibre length forms (Lemma~\ref{lem:lengthforms}). Its inverse is continuous because $g_q=\Phi^{-1}\circ\retr_1(\Phi^{-1})^{-1}$ for $\Phi(\theta)=\int_0^\theta q^*\lengthform'$, with $\lengthform'$ the length form of $\rotP'$.

(4) By (2), $\pi_0\Aut(\frameQ)=\pi_0\Aut(\rotP)$, and $\Aut(\rotP)\cong C^\infty(\base;S^1)$ (Definition~\ref{def:reduction}(2)) has $\pi_0=[\baseund,S^1]=H^1(\baseund;\Z)$: every class has a representative that is constant near the cone points, and two orbifold maps in one class differ by $e^{iv}$ with $v$ an orbifold function, so $e^{itv}$ joins them.
\end{proof}

\begin{proposition}[The canonical trivialization]\label{prop:canonical}
\leavevmode
\begin{enumerate}
\item The \emph{canonical lift} $\canQ=\rotP\times_\rotK\Vir$, formed with $\rot\mapsto(\rot,0)$ (Lemma~\ref{lem:cocycle}(2)), is a lift of $\frameQ$ with $\liftmap[q,(\diffeo,t)]=q\circ\diffeo$. A rotation frame $q$ gives the frame $\hat q=[q,(\mathrm{id},0)]$ of $\canQ$.
\item Every connection $\conn$ has the lift $\liesplit(\conn)$ to $\canQ$, with local form $\liesplit(\conn_i)\,dx^i$ in the frames $\hat q$. The pair $(\canQ,\liesplit(\conn))$ is the \emph{canonical trivialization} determined by $\rotP$.
\item For $\gauge\in\Aut(\frameQ)$, write $\gauge\circ q=q\circ\diffeo_q$ in rotation frames $q$. Then $\hat q\mapsto\hat q\cdot(\diffeo_q,0)$ defines a lift $\hat\gauge\in\Aut(\canQ)$. With $\Bc$ the Bott--Virasoro cocycle (Definition~\ref{def:vir}) and $\zcen_w$ as in Lemma~\ref{prop:gauge}, $\hat\gauge_1\hat\gauge_2=\widehat{\gauge_1\gauge_2}\,\zcen_{\Bc(\gauge_1,\gauge_2)}$, where $\Bc(\gauge_1,\gauge_2)(x)=\Bc\big(\diffeo_{1,q}(x),\diffeo_{2,q}(x)\big)$. This function does not depend on $q$, and it vanishes if $\gauge_1$ or $\gauge_2$ lies in $\Aut(\rotP)$.
\item Let $\charge\neq0$. The stabilizer of the canonical trivialization is the set of $\gauge\in\Aut(\frameQ)$ such that, for every connection $\conn$, $(\canQ,\hat\gauge_*\liesplit(\conn))$ and $(\canQ,\liesplit(\gauge\cdot\conn))$ are isomorphic as lifts of $(\frameQ,\gauge\cdot\conn)$ (Definition~\ref{def:lifts}). It equals $\Aut(\rotP)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The map $\rot\mapsto(\rot,0)$ is a homomorphism (Lemma~\ref{lem:cocycle}(2)), so $\rotP\times_\rotK\Vir$ is a principal $\Vir$-bundle, over $\Sorb$ since $\rotP$ is $\Z_{\seifa_j}$-invariant. The map $\liftmap[q,(\diffeo,t)]=q\circ\diffeo$ is well defined and equivariant, $\canQ/\R=\rotP\times_\rotK\Diff=\frameQ$, and $\liftmap(\hat q)=q$.

(2) Proposition~\ref{prop:coadjoint}(1) and $\Schw(\rot)=0$ give $\Ad_{(\rot,0)}\liesplit(\vfY)=\liesplit(\rot_*\vfY)$, and the Maurer--Cartan form of $x\mapsto(\rot_{u(x)},0)$ is $\liesplit(du\,\partial_\theta)$. Since $\widehat{q\circ\rot_u}=\hat q\cdot(\rot_u,0)$, the local forms $\liesplit(\conn_i)\,dx^i$ follow the law of a connection on $\canQ$ because $\conn$ follows Lemma~\ref{lem:rotconn}(3). They project to $\conn$, so $\liesplit(\conn)$ is a lift (Definition~\ref{def:lifts}).

(3) $\hat\gauge$ is well defined: $\diffeo_{q\circ\rot}=\rot^{-1}\diffeo_q\rot$ and $\Bc(\rot,\diffeo)=\Bc(\diffeo,\rot)=0$ (Lemma~\ref{lem:cocycle}(2)) give $\hat q(\rot,0)(\rot^{-1}\diffeo_q\rot,0)=\hat q(\diffeo_q,0)(\rot,0)$. It covers $\gauge$. The product formula is the group law of $\Vir$ (Definition~\ref{def:vir}), with $\diffeo_{\gauge_1\gauge_2,q}=\diffeo_{1,q}\diffeo_{2,q}$. The cocycle $\Bc$ is invariant under conjugation by rotations (substitute $\theta\mapsto\theta+u$ in $\BT$), and it vanishes when one argument is a rotation.

(4) Both connections lift $\gauge\cdot\conn$ on $\canQ$, so they differ by $\liftproj^*\liftdiffconn$ with $\liftdiffconn\in\Omega^1(\base)$ (Proposition~\ref{prop:lifts}(4)). The isomorphisms of lifts covering $\mathrm{id}_\frameQ$ are the $\zcen_w$ (Lemma~\ref{prop:gauge}), and $\zcen_w^*\liftconn=\liftconn+\liftproj^*dw$, so the lifts are isomorphic if and only if $\liftdiffconn$ is exact.

In the frames $\hat q$, Proposition~\ref{prop:coadjoint}(1) gives $\liftdiffconn=-\lam\pair{\Schw(\diffeo_q)}{\conn_i}\,dx^i+\liftdiffconn_0$, with $\liftdiffconn_0$ independent of $\conn$. If $\liftdiffconn$ is exact for every $\conn$, then $\pair{\Schw(\diffeo_q)}{\delta\conn_i}\,dx^i$ is closed for every $\delta\conn$, so $\Schw(\diffeo_q)=0$, as $\lam\neq0$. Then $\diffeo_q\in\rotK$: a lift to $\R$ with zero Schwarzian is M\"obius, and one commuting with $\theta\mapsto\theta+2\pi$ is a translation. Conversely, $\liftdiffconn=0$ for $\gauge\in\Aut(\rotP)$.
\end{proof}

\begin{remark}[No splitting]\label{rem:nonsplit}
In a local frame of $\liftQ$ over $U\subset\base$, the Lie algebra of $\Aut(\liftQ|_U)$ consists of the pairs $(\infgauge,w)$ of a vertical vector field $\infgauge$ and $w\in C^\infty(U)$, with the pointwise bracket of $\vir$, $[(\infgauge_1,w_1),(\infgauge_2,w_2)]=\big([\infgauge_1,\infgauge_2],\GFc(\infgauge_1,\infgauge_2)\big)$, where $\GFc$ is applied fibrewise. For $\charge\neq0$ the extension of Lie algebras of Lemma~\ref{prop:gauge} has no splitting by a homomorphism of Lie algebras, so the extension of groups has no smooth splitting.
\end{remark}
\begin{proof}
Over $U$, $\Aut(\liftQ|_U)=C^\infty(U,\Vir)$ with the pointwise product, by left multiplication in the frame. So its Lie algebra is $C^\infty(U,\vir)$, the pairs $(\infgauge,w)$, with the bracket of Lemma~\ref{lem:cocycle}(1) pointwise.

A splitting $\infgauge\mapsto(\infgauge,\mu(\infgauge))$, with $\mu$ linear, needs $\GFc(\infgauge_1,\infgauge_2)=\mu([\infgauge_1,\infgauge_2])$ on $U$, and a global splitting restricts to this relation. Take $\infgauge_{1,2}=\chi L_{\pm m}$, with $L_m=e^{im\theta}\partial_\theta$ (complexified) and $\chi$ a bump function on $U$. By the bracket $[L_k,L_m]_{\vir}=i(k-m)L_{k+m}+i\lam k^3\delta_{k+m,0}\,\cgen$ of the proof of Proposition~\ref{prop:noform}, $\mu(\chi^2L_0)=\frac\lam2m^2\chi^2$ for every $m\ge1$, which is impossible for $\lam\neq0$.
\end{proof}

Let $\rotpart$ be a connection on $\rotP$, for instance the rotation part of a connection on $\frameQ$, and let $\eulernumber(\seif)$ be the Euler number (Definition~\ref{def:eu}(1)). Then $\frac1{2\pi}\int_\base d\rotpart=-\eulernumber(\seif)$ by Lemma~\ref{lem:euler}(1). The lemma applies because the circle action of $\rotP$ (Definition~\ref{def:reduction}(2)) is effective and locally free, its orbits are the oriented fibres (Lemma~\ref{lem:lengthforms}(1)), and $d\theta+\rotpart$ is an $S^1$-invariant connection form for it. If $\rotP=\Pstd$ and $\rotpart=0$ on $\basezero$ in the product frames, then $\int_{\seifD_j}d\rotpart=2\pi\seifb_j/\seifa_j$ for each $j$ (Lemma~\ref{lem:euler}(2)).

\subsection{Perret gravity and the Perret action}\label{sec:action}

\begin{definition}[Perret gravity]\label{def:action}
Let $\seif\to\base$ be a Seifert fibration (Definition~\ref{def:seifert}), with frame bundle $\frameQ$ (Proposition~\ref{prop:orbifold}), and let $\charge\in\R$. \emph{Perret gravity} on $\seif$ at central charge $\charge$ is the gauge theory of Definition~\ref{def:loghol} for $\frameQ$ and $\extG=\Vir$, restricted to the smooth bundle splittings with values in $\cP$ (Proposition~\ref{prop:splitting}):
\begin{enumerate}
\item The \emph{fields} are the connective data $(\conn,\proj)$ of the Virasoro gerbe $\cG_\seif$ (Definition~\ref{def:gerbe}). They form the space $\fields=\fields(\seif)$.
\item The \emph{gauge group} is $\Aut(\frameQ)=\Diffv$, acting on $\fields$ by pushforward (Definition~\ref{def:frame}(2)).
\item The \emph{Perret action} is the log-holonomy $\PerretAction(\conn,\proj)=\int_\base\trivform_{\liftconn}$, where $(\liftQ,\liftconn)$ is any lift of $(\frameQ,\conn)$ (Definition~\ref{def:lifts}) and $\trivform_{\liftconn}$ is its $2$-form for the bundle splitting of $\proj$ (Proposition~\ref{prop:lifts}(3)). It is well defined and gauge invariant by Proposition~\ref{prop:topaction}. It is named after Perret \cite{Perret}, who found it on $\base\times S^1$ with $\base$ a disc (Proposition~\ref{prop:perret}).
\item A \emph{classical solution} is a critical point of $\PerretAction$. The set of classical solutions is $\crit(\PerretAction)\subset\fields$, and $\cM(\seif)=\crit(\PerretAction)/\Aut(\frameQ)$ is their \emph{moduli space}, with the quotient topology from the $C^\infty$ topology on the fields in orbifold charts.
\end{enumerate}
\end{definition}
The gauge group $\Aut(\frameQ)$ preserves the smooth bundle splittings with values in $\cP$, so the theory of Definition~\ref{def:loghol} restricts to them. Proposition~\ref{prop:topaction} applies over $\Sorb$ by Proposition~\ref{prop:orbifold}(2). The space $\fields$ is affine: two connections differ by a $1$-form on $\base$ with values in fibrewise vector fields, and two fibrewise projective structures by a fibrewise quadratic differential, as the Schwarzian terms cancel. By gauge invariance $\crit(\PerretAction)$ is $\Aut(\frameQ)$-invariant, so $\cM(\seif)$ is defined.

\begin{proposition}[The integrand in rotation frames]\label{prop:integrand}
Let $(\canQ,\liesplit(\conn))$ be the canonical trivialization (Proposition~\ref{prop:canonical}(2)), with $2$-form $\trivform_{\liesplit(\conn)}$ (Proposition~\ref{prop:lifts}(3)). In a rotation frame over a chart with oriented coordinates $(x^1,x^2)$, taken on an orbifold chart $\tilde\seifD_j$ near a cone point, write $\conn=\conn_i\,dx^i$ and $\curv=\curv_{12}\,dx^1\wedge dx^2$ (Proposition~\ref{prop:connections}(3)).
\begin{enumerate}
\item $\trivform_{\liesplit(\conn)}=\big(\pair{\proj}{\curv_{12}}+\GFc(\conn_1,\conn_2)\big)\,dx^1\wedge dx^2$, with $\pair{\cdot}{\cdot}$ the pairing of Definition~\ref{def:circle} and $\GFc$ the Gelfand--Fuks cocycle (Lemma~\ref{lem:cocycle}(1)).
\item In the frame, $\trivform_{\liesplit(\conn)}=\hatproj\big(d\conn+\tfrac12[\conn,\conn]_{\vir}\big)=\pair{\proj}{d\conn}+\tfrac12\Kir_\proj(\conn\wedge\conn)$, with $\hatproj$ the level-one functional of $\proj$ (Definition~\ref{def:projective}(1)) and $\Kir_\proj$ the Kirillov form (Definition~\ref{def:projective}(3)).
\end{enumerate}
\end{proposition}
\begin{proof}
(1) In the frame $\hat q$, Lemma~\ref{lem:cocycle}(1) gives
\[
\curv_{\liesplit(\conn)}=d\liesplit(\conn)+\tfrac12[\liesplit(\conn),\liesplit(\conn)]_{\vir}=\liesplit(\curv)+\tfrac12\GFc(\conn\wedge\conn)\,\cgen.
\]
Apply $\hat\splitting_q=\hatproj_q$ (Proposition~\ref{prop:splitting}) and Proposition~\ref{prop:lifts}(3), with $\hatproj(\liesplit(\curv))=\pair{\proj}{\curv}$ (Definition~\ref{def:projective}(1)) and $\frac12\GFc(\conn\wedge\conn)=\GFc(\conn_1,\conn_2)\,dx^1\wedge dx^2$ (Definition~\ref{def:extension}(2)). Near a cone point the same computation runs on $\tilde\seifD_j$, where every term is $\Z_{\seifa_j}$-invariant.

(2) The first equality is (1) before expanding, with $\conn$ read as $\liesplit(\conn)$. For the second, $\hatproj(d\conn)=\pair{\proj}{d\conn}$ and $\hatproj([\vfX,\vfY]_{\vir})=\Kir_\proj(\vfX,\vfY)$ (Definition~\ref{def:projective}(3)).
\end{proof}

\begin{keyresult}
\begin{theorem}[The action in rotation frames]\label{thm:holonomy}
In rotation frames, with the notation of Proposition~\ref{prop:integrand},
\[
\PerretAction(\conn,\proj)=\int_\base\Big(\pair{\proj}{\curv}+\tfrac12\GFc(\conn\wedge\conn)\Big).
\]
The BF term $\pair{\proj}{\curv}=\pair{\proj}{\curv_{12}}\,dx^1\wedge dx^2$ and the cocycle term $\tfrac12\GFc(\conn\wedge\conn)=\GFc(\conn_1,\conn_2)\,dx^1\wedge dx^2$ are separately invariant under changes of rotation frame.
\end{theorem}
\end{keyresult}
\begin{proof}
Under $\theta=\theta'+u(x)$ we have $\proj_{q\circ\rot_u}=\proj_q\circ\rot_u$ (Proposition~\ref{prop:splitting}, with $\Schw(\rot_u)=0$), $\curv'=\Ad_{\rot_u^{-1}}\curv=\curv\circ\rot_u$ (the curvature is tensorial, and Proposition~\ref{prop:connections}(2) applies with $\diffeo'=1$), and $\conn'=\conn\circ\rot_u+du\,\partial_\theta$ (Lemma~\ref{lem:rotconn}(3)). The pairing and $\GFc$ are invariant under translations of $\theta$, and $\GFc(\partial_\theta,\cdot)=0=\GFc(\cdot,\partial_\theta)$ (Lemma~\ref{lem:cocycle}(2) and skew-symmetry). So both terms are $2$-forms on $\base$. On a chart $\tilde\seifD_j$ the generator maps rotation frames to rotation frames, so they are orbifold $2$-forms.

The formula is Definition~\ref{def:action}(3), with the canonical trivialization (Proposition~\ref{prop:canonical}(2)) as the lift, and Proposition~\ref{prop:integrand}(1).
\end{proof}

\begin{corollary}[Rotation connections and fluxes]\label{cor:rotation}
Let $\conn=\rotpart\,\partial_\theta$ be a rotation connection with rotation part $\rotpart$ (Lemma~\ref{lem:rotconn}(2)). Computed in rotation frames, $\avg_\theta(\proj)$ (Definition~\ref{def:reduction}(3)) is a function on $\base$.
\begin{enumerate}
\item $\PerretAction(\conn,\proj)=\int_\base\avg_\theta(\proj)\,d\rotpart$.
\item If $\proj=\projconst$ is constant in rotation frames, then $\PerretAction(\conn,\proj)=-2\pi\,\eulernumber(\seif)\,\projconst$, with $\eulernumber(\seif)$ the Euler number of $\seif$ (Definition~\ref{def:eu}(1)).
\end{enumerate}
\end{corollary}
\begin{proof}
(1) In rotation frames $\conn_i=\rotpart_i(x)\,\partial_\theta$, so $[\conn_1,\conn_2]=0$, $\curv_{12}=(d\rotpart)_{12}\,\partial_\theta$, and $\GFc(\conn_1,\conn_2)=\rotpart_1\rotpart_2\,\GFc(\partial_\theta,\partial_\theta)=0$ (Lemma~\ref{lem:cocycle}(2)). Also $\pair{\proj}{\partial_\theta}=\avg_\theta(\proj)$ (Definitions~\ref{def:circle}, \ref{def:reduction}(3)), which does not change under $\theta=\theta'+u$, since $\proj$ becomes $\proj\circ\rot_u$ (Proposition~\ref{prop:splitting}). Then (1) is Theorem~\ref{thm:holonomy}.

(2) We have $\avg_\theta(\projconst)=\projconst$, and $\int_\base d\rotpart=-2\pi\,\eulernumber(\seif)$ by Lemma~\ref{lem:euler}(1), as at the end of \S\ref{sec:reductions}.
\end{proof}

\begin{example}[The Hopf bundle]\label{ex:hopfaction}
Let $\seif=\Mgp{0}{-1}\cong S^3$ be the Hopf circle bundle over $S^2$ with Euler number $-1$. Let $\conn$ be a rotation connection with rotation part $\rotpart$, and let $\proj$ be the constant $\projN{1}=-\charge/24$ (Definition~\ref{def:stabilizer}) in rotation frames. Then
\[
\int_{S^2}d\rotpart=2\pi,\qquad
\PerretAction(\conn,\projN{1})=-\frac{\pi\charge}{12}.
\]
The field $(\conn,\projN{1})$ is not a classical solution, since $d\rotpart\neq0$ and classical solutions have $\curv=0$ (Proposition~\ref{prop:eom}(2)).
\end{example}
\begin{proof}
Lemma~\ref{lem:euler}(1) gives the curvature integral, and Corollary~\ref{cor:rotation}(2) gives the action.
\end{proof}

\begin{remark}[Poisson sigma model]\label{rem:psm}
In a rotation frame, the $2$-form $\hatproj\big(d\conn+\tfrac12[\conn,\conn]_{\vir}\big)$ of Proposition~\ref{prop:integrand}(2) is $d\pair{\proj}{\conn}$ plus the Lagrangian $\langle\conn\wedge d\proj\rangle+\tfrac12\Kir_\proj(\conn\wedge\conn)$ of the Poisson sigma model \cite{CattaneoFelder01} on $\cP\subset\vir^*$ with its Lie--Poisson structure and regular cotangent bundle. The fields are the map $\proj$ and the $1$-form $\conn$. Under $\theta=\theta'+u$ the $1$-form $\pair{\proj}{\conn}$ changes by $\avg_\theta(\proj)\,du$. For a rotation connection $\conn=\rotpart\,\partial_\theta$ and a constant $\proj=\projconst$, the Lagrangian vanishes and the $2$-form is $\projconst\,d\rotpart$, whose integral is the value of Corollary~\ref{cor:rotation}(2).
\end{remark}
\begin{proof}
At $\proj\in\cP$ the tangent vectors are smooth quadratic differentials $\delta\proj$ (Definition~\ref{def:projective}(1)). The regular cotangent space consists of the covectors $\delta\proj\mapsto\pair{\delta\proj}{\vfX}$ represented by smooth vector fields $\vfX\in\Vect$. The pairing is nondegenerate, so this space is identified with $\Vect$. On these covectors the Lie--Poisson bivector is $(\vfX,\vfY)\mapsto\hatproj([\vfX,\vfY]_{\vir})=\Kir_\proj(\vfX,\vfY)$ by Definition~\ref{def:projective}(3). The local identity follows from the product rule,
\[
\pair{\proj}{d\conn}+\tfrac12\Kir_\proj(\conn\wedge\conn)=\langle\conn\wedge d\proj\rangle+\tfrac12\Kir_\proj(\conn\wedge\conn)+d\pair{\proj}{\conn},
\]
and the left side is the $2$-form of Proposition~\ref{prop:integrand}(2). Under $\theta=\theta'+u$, $\proj$ becomes $\proj\circ\rot_u$ and $\conn$ becomes $\conn\circ\rot_u+du\,\partial_\theta$ (Proposition~\ref{prop:splitting}, Lemma~\ref{lem:rotconn}(3)), so $\pair{\proj}{\conn}$ changes by $\pair{\proj}{\partial_\theta}\,du=\avg_\theta(\proj)\,du$. For $\conn=\rotpart\,\partial_\theta$ and $\proj=\projconst$ we have $d\proj=0$ and $\Kir_\proj(\partial_\theta,\partial_\theta)=0$, so the Lagrangian vanishes, and $d\pair{\proj}{\conn}=\projconst\,d\rotpart$.
\end{proof}

\subsection{Perret's theory}\label{sec:perret}

Here $\seif=\base\times S^1$, the setting of Perret \cite{Perret}, who takes $\base$ to be a disc. Sections~\ref{sec:frame}--\ref{sec:action} use that $\base$ is closed only in integrals over $\base$: in the action $\PerretAction$, whose independence of the lift (Proposition~\ref{prop:topaction}(1)) uses Stokes' theorem, and in the Euler number of Lemma~\ref{lem:euler}(1). We use the rest over a disc.

\begin{proposition}[The dictionary; Perret \cite{Perret}]\label{prop:perret}
Let $\charge\neq0$, let $\base$ be a closed oriented surface or an oriented disc, and let $\seif=\base\times S^1$ with $\rotP=\Pstd$. Identify Perret's coordinate $x$ on $S^1$ with the rotation-frame coordinate $\theta$. Perret's fields are $\Pmu=-\conn$ and $\PT=-\proj/\lam=2\hillpot_\proj$, with $\hillpot_\proj$ the Hill potential of $\proj$ (Definition~\ref{def:projective}(4)).
\begin{enumerate}
\item Under changes of frame, $\Pmu$ and $\PT$ transform by \cite[(3.7), (3.11)]{Perret}.
\item Perret's three-dimensional action \cite[(3.14), (3.17)]{Perret} is the integral over $\base$ of the $2$-form $\pair{\proj}{\curv}+\tfrac12\GFc(\conn\wedge\conn)$ of Theorem~\ref{thm:holonomy}. For closed $\base$ this integral is $\PerretAction(\conn,\proj)$.
\item The equations of motion of this three-dimensional action are $\curv=0$, from varying $\PT$, and $\covd\proj=0$, from varying $\Pmu$ \cite[(3.21)]{Perret}, where $\covd\proj$ is the covariant derivative of $\proj$ (Definition~\ref{def:nablab}). If $\base$ is a disc, the variations of $\Pmu$ vanish on $\partial\base$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) $\PT=-\proj/\lam$ and the Schwarzian law (Definition~\ref{def:projective}(2)(d)) give $\PT\mapsto(\diffeo')^2\,\PT\circ\diffeo+\Schw(\diffeo)$ under $q\mapsto q\circ\diffeo$, which is \cite[(3.11)]{Perret} with Perret's map $\PH$ equal to $\diffeo$. Also $\Pmu=-\conn$ and Proposition~\ref{prop:connections}(2) give $\Pmu_i\mapsto(\Pmu_i\circ\diffeo-\partial_i\diffeo)/\diffeo'$, which is \cite[(3.7)]{Perret} with the same $\PH$.

(2) Perret's action is $\frac\charge{48\pi}\int_\base\int_0^{2\pi}\big(2\PT(d\Pmu+\Pmu\wedge\Pmu')+\Pmu\wedge\Pmu'''\big)\,d\theta$, where $\Pmu\wedge\partial_\theta^k\Pmu=(\Pmu_1\partial_\theta^k\Pmu_2-\Pmu_2\partial_\theta^k\Pmu_1)\,dx^1\wedge dx^2$. Substituting, $d\Pmu+\Pmu\wedge\Pmu'=-\curv$ (the bracket of Lemma~\ref{lem:cocycle}(1)), and $\frac\charge{48\pi}\int_0^{2\pi}2\PT(-\curv_{12})\,d\theta=\pair{\proj}{\curv_{12}}$, since $\frac\charge{48\pi}\cdot\frac2\lam\cdot2\pi=1$. For the coefficients of $dx^1\wedge dx^2$, three integrations by parts give
\[
\frac\charge{48\pi}\int_0^{2\pi}\Pmu\wedge\Pmu'''\,d\theta=-\frac\charge{24\pi}\int_0^{2\pi}\conn_1'''\conn_2\,d\theta=\GFc(\conn_1,\conn_2).
\]
With $\rotP=\Pstd$ the product coordinate $\theta$ is a rotation frame, so the integrand is the $2$-form of Theorem~\ref{thm:holonomy}, and for closed $\base$ that theorem gives the last sentence.

(3) Varying $\PT$ gives $d\Pmu+\Pmu\wedge\Pmu'=0$, that is, $\curv=0$. Varying $\Pmu$ gives $\covd\PT+\Pmu'''=0$, the last line of \cite[(3.21)]{Perret}, where $\covd\PT=d\PT+\Pmu\PT'+2\Pmu'\PT$ \cite[(3.22)]{Perret}. Substituting, $\covd\PT+\Pmu'''=-\lam^{-1}(d\proj-\coad_\proj\conn)=-\lam^{-1}\covd\proj$ (Definitions~\ref{def:nablab}, \ref{def:projective}(3)).
\end{proof}

\begin{remark}[Perret's construction \cite{Perret}]\label{rem:perretaction}
Let $\charge\neq0$, let $\seif=\base\times S^1$ with $\base$ a disc and $\rotP=\Pstd$, and let $\hat q$ be the frame of the canonical lift $\canQ$ over the rotation frame $\theta$ (Proposition~\ref{prop:canonical}(1)). Perret's Virasoro algebra \cite[(3.1)]{Perret}, with elements $(g,n)$ of a vector field $g\,\partial_\theta$ and $n\in\R$, is isomorphic to $\vir$ by $(g,n)\mapsto-g\,\partial_\theta-\charge n\,\cgen$, where $\cgen$ is the central generator (Definition~\ref{def:vir}). This isomorphism sends Perret's connection $(\Pmu,\Pa)$ \cite[(3.8)]{Perret}, with $\Pmu$ as in Proposition~\ref{prop:perret}, to the connection $\liftconn$ on $\canQ$ with local form $\liesplit(\conn)+\trivconn\,\cgen$ in the frame $\hat q$, where $\trivconn=-\charge\,\Pa$. This $\liftconn$ is a lift of $\conn$, and the real $1$-form $\trivconn$ on $\base$ is the local form in the frame $\hat q$ of the connection of Proposition~\ref{prop:lifts}(1). With $\PT$ as in Proposition~\ref{prop:perret}, Perret's constraint \cite[(3.10)]{Perret} is the condition $\trivform_{\liftconn}=0$. If it holds, then $(\canQ,\liftconn)$ is a trivialization of the Virasoro gerbe over the disc with vanishing $2$-form (Proposition~\ref{prop:lifts}(2),(3)), and
\[
\int_\base\trivform_{\liesplit(\conn)}=-\oint_{\partial\base}\trivconn=\charge\oint_{\partial\base}\Pa.
\]
This number is the parallel transport of the connection $\trivconn$ around $\partial\base$, and it is the central term from which Perret obtains the three-dimensional action \cite[(3.12)--(3.17)]{Perret}.
\end{remark}
\begin{proof}
On functions, Perret's bracket $g_1g_2'-g_1'g_2$ \cite[(3.1)]{Perret} is minus the bracket of Lemma~\ref{lem:cocycle}(1), and three integrations by parts turn Perret's cocycle into
\[
\frac1{48\pi}\int_0^{2\pi}(g_1'''g_2-g_1g_2''')\,d\theta=\frac1{24\pi}\int_0^{2\pi}g_1'''g_2\,d\theta=-\frac1\charge\,\GFc(g_1,g_2).
\]
So the map is a Lie algebra homomorphism, and it is bijective since $\charge\neq0$. It sends Perret's field strength \cite[(3.8)]{Perret}, with components $\PF=d\Pmu+\Pmu\wedge\Pmu'$ and $\Pf=d\Pa-\frac1{48\pi}\int_0^{2\pi}\Pmu\wedge\Pmu'''\,d\theta$, to the curvature of $\liftconn$, so that in the frame $\hat q$
\[
\curv_{\liftconn}=\liesplit(-\PF)-\charge\,\Pf\,\cgen,
\]
and in particular $\curv=-\PF$. Applying $\hatproj$ (Proposition~\ref{prop:lifts}(3)), with $\proj=-\lam\PT$ and the pairing of Definition~\ref{def:circle}, gives
\[
\trivform_{\liftconn}=-\charge\Big(\Pf-\frac1{24\pi}\int_0^{2\pi}\PT\PF\,d\theta\Big).
\]
As $\charge\neq0$, $\trivform_{\liftconn}=0$ if and only if \cite[(3.10)]{Perret} holds.

By Proposition~\ref{prop:lifts}(1) and Lemma~\ref{lem:cocycle}(1),
\[
\curv_{\liftconn}=\liesplit(\curv)+\big(d\trivconn+\tfrac12\GFc(\conn\wedge\conn)\big)\cgen.
\]
Applying $\hatproj$ gives $\trivform_{\liftconn}=\trivform_{\liesplit(\conn)}+d\trivconn$, with $\trivform_{\liesplit(\conn)}$ as in Proposition~\ref{prop:integrand}(1). So $\trivform_{\liftconn}=0$ if and only if $d\trivconn=-\trivform_{\liesplit(\conn)}$, and Stokes' theorem on the disc gives $\int_\base\trivform_{\liesplit(\conn)}=-\oint_{\partial\base}\trivconn$.

Perret's central term is $\charge\oint\Pa$ \cite[(3.13)]{Perret}, and \cite[(3.14)]{Perret} is the same use of Stokes' theorem, with $\partial\base$ the boundary of $\base$:
\[
\charge\oint_{\partial\base}\Pa=\frac\charge{48\pi}\int_\base\int_0^{2\pi}\big(2\PT\PF+\Pmu\wedge\Pmu'''\big)\,d\theta.
\]
The right side is Perret's three-dimensional action \cite[(3.17)]{Perret}, which is $\int_\base\trivform_{\liesplit(\conn)}$ by Proposition~\ref{prop:perret}(2).
\end{proof}

Perret's Miura form is in Corollary~\ref{cor:miura}, Perret's solutions and their action are in Remark~\ref{rem:perretsol}, and the fibre Wilson loops are in Remark~\ref{rem:perretloops}. The reading as induced gravity is in Remark~\ref{rem:gravity}.

%% file: paper1/s5_solutions.tex
\section{Classical solutions}\label{sec:solutions}

A classical solution on a Seifert fibration $\seif\to\base$ consists of a flat connection and a parallel fibrewise projective structure (Proposition~\ref{prop:eom}(2)). Equivalently, it is a foliation transverse to the fibres together with a fibrewise projective structure invariant under its holonomy (Proposition~\ref{prop:solutions}(6)). Its gauge class is determined by the holonomy representation and the projective structure on one fibre, which the holonomy fixes (Proposition~\ref{prop:solutions}(5)).

The action on a flat field is a multiple of the Godbillon--Vey invariant of its horizontal foliation (Corollary~\ref{cor:gvflat}). If the central charge and the Seifert Euler number are nonzero, the stabilizer of the projective structure of every classical solution, in any frame, is conjugate in $\Diff$ to one of the groups $\HN_N$, the stabilizers of the constants $\projN{N}$ (Definition~\ref{def:stabilizer}, Theorem~\ref{thm:complete}). Fuchsian groups give examples (Example~\ref{ex:fuchsian}).

\subsection{Equations of motion}\label{sec:eom}

\begin{definition}[Covariant derivative of $\proj$]\label{def:nablab}
For $(\conn,\proj)\in\fields$ (Definition~\ref{def:action}(1)), $\covd\proj$ is the $1$-form on $\base$ with values in fibrewise quadratic differentials given in a local frame by $\covd\proj=d\proj-\coad_\proj\conn$, that is $\covd_i\proj=\partial_i\proj-\coad_\proj\conn_i$, where $\coad_\proj$ is the coadjoint operator (Definition~\ref{def:projective}(3)). It is the derivative of $\proj$ along the flows of the horizontal lifts $\partial_i-\conn_i\partial_\theta$ of the coordinate fields $\partial_i$, with $\proj$ transported by the Schwarzian law (Proposition~\ref{prop:coadjoint}(3)(a)).
\end{definition}
\begin{proof}[Proof of the claims]
Under $q\mapsto q\circ\diffeo$, the Schwarzian law (Proposition~\ref{prop:splitting}), the gauge law of Proposition~\ref{prop:connections}(2) and Proposition~\ref{prop:coadjoint}(3)(a),(d) give $(\covd\proj)_{q\circ\diffeo}=\diffeo^*(\covd\proj)_q$, the law of a fibrewise quadratic differential, with no Schwarzian term. So $\covd\proj$ is the covariant derivative of the section $\proj$ of the affine bundle $\frameQ\times_{\Diff}\cP$.

The time-$t$ flow of $\partial_i-\conn_i\partial_\theta$ covers that of $\partial_i$ and changes the fibre coordinate by $\theta\mapsto\theta-t\conn_i+O(t^2)$. So by Proposition~\ref{prop:coadjoint}(3)(a) the projective structure of the fibre reached at time $t$, transported back by the Schwarzian law, is $\proj+t(\partial_i\proj-\coad_\proj\conn_i)+O(t^2)$.
\end{proof}

\begin{proposition}[Equations of motion]\label{prop:eom}
Let $(\conn,\proj)\in\fields$, let $\delta\conn$ be a $1$-form on $\base$ with values in fibrewise vector fields, and let $\delta\proj$ be a fibrewise quadratic differential. Let $\PerretAction$ be the Perret action (Definition~\ref{def:action}(3)), $\curv$ the curvature of $\conn$ (Proposition~\ref{prop:connections}(3)), and $\pair{\cdot}{\cdot}$ the fibrewise pairing of Definition~\ref{def:circle}.
\begin{enumerate}
\item $\frac d{dt}\big|_{t=0}\PerretAction(\conn+t\,\delta\conn,\,\proj+t\,\delta\proj)=\int_\base\big(\pair{\delta\proj}{\curv}-\langle\covd\proj\wedge\delta\conn\rangle\big)$.
\item $(\conn,\proj)$ is a classical solution (Definition~\ref{def:action}(4)) if and only if $\curv=0$ and $\covd\proj=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) In a rotation frame, $\delta\curv=d\delta\conn+[\conn\wedge\delta\conn]$ by Proposition~\ref{prop:connections}(3). Proposition~\ref{prop:coadjoint}(3)(b) gives
\[
\pair{\proj}{[\conn\wedge\delta\conn]}+\GFc(\conn\wedge\delta\conn)
=\langle\coad_\proj\conn\wedge\delta\conn\rangle.
\]
By the product rule and Definition~\ref{def:nablab}, the variation of the integrand in Theorem~\ref{thm:holonomy} is
\[
\delta\Big(\pair{\proj}{\curv}+\tfrac12\GFc(\conn\wedge\conn)\Big)
=\pair{\delta\proj}{\curv}-\langle\covd\proj\wedge\delta\conn\rangle
+d\pair{\proj}{\delta\conn}.
\]
Under $\theta=\theta'+u(x)$, both $\proj$ and $\delta\conn$ change by composition with $\rot_u$. The Schwarzian of $\rot_u$ vanishes and the term $du\,\partial_\theta$ in the connection law has zero variation (Proposition~\ref{prop:splitting} and Lemma~\ref{lem:rotconn}(3)). Thus $\pair{\proj}{\delta\conn}$ is a global $1$-form on $\base$. Its differential integrates to zero by Stokes' theorem on the closed orbifold $\base$.

(2) Variations supported in the regular locus and nondegeneracy of the fibrewise pairing give both equations there. The smooth lifts of $\curv$ and $\covd\proj$ to each cone chart then vanish by continuity. Conversely, both equations imply that the first variation vanishes by (1).
\end{proof}

\subsection{Solutions as foliations, and the action is Godbillon--Vey}\label{sec:gv}

By Lemma~\ref{lem:pi1orb} in Appendix~\ref{app:seifert}, the orbifold fundamental group $\piorb{\base,\basept}$ is generated by the elements $\gena{i},\genb{i}$ and the loops $\coneloop{j}$ around the cone points, with the relations $\prod_i[\gena{i},\genb{i}]\,\coneloop{1}\cdots\coneloop{\nexc}=1$ and $\coneloop{j}^{\seifa_j}=1$.

\begin{definition}[Holonomy representations and the cone condition]\label{def:holrep}
Let $\seif\to\base$ be a Seifert fibration with frame bundle $\frameQ$ (Definition~\ref{def:frame}, Proposition~\ref{prop:orbifold}), and let $\basept\in\base$ be a point that is not a cone point.
\begin{enumerate}
\item Let $\conn$ be a flat connection on $\frameQ$ and $\baseframe\in\frameQ_{\basept}$. For a loop $\gamma$ at $\basept$ avoiding the cone points, $\holrep(\gamma)\in\Diff$ is defined by the condition that the horizontal lift of $\gamma$ to $\frameQ$ starting at $\baseframe$ ends at $\baseframe\circ\holrep(\gamma)^{-1}$. The resulting map $\holrep=\holrep_{\conn,\baseframe}$ on $\piorb{\base,\basept}$ (Proposition~\ref{prop:solutions}(1)) is the \emph{holonomy representation}. This is the convention of Definition~\ref{def:circleconn}, in which the holonomy is the inverse of parallel transport. The product $\gamma_1\gamma_2$ of two loops is $\gamma_1$ followed by $\gamma_2$.
\item If $\base$ is a good orbifold, with universal orbifold cover $\baseuniv$ on which $\piorb{\base,\basept}$ acts by deck transformations, the \emph{suspension} of a homomorphism $\holrep:\piorb{\base,\basept}\to\Diff$ is $(\baseuniv\times S^1)/\piorb{\base,\basept}$, with $\gamma\cdot(z,\theta)=\big(\gamma\cdot z,\holrep(\gamma)(\theta)\big)$, fibred over $\baseuniv/\piorb{\base,\basept}=\base$ and oriented by $\baseuniv$ followed by $S^1$.
\item Write $\seif=\seifmodel{\genus}{(\seifa_1,\seifb_1),\allowbreak\dots,\allowbreak(\seifa_\nexc,\seifb_\nexc)}$ (Definition~\ref{def:seifert}), take $\basept\in\basezero$, and let $\coneloop{1},\dots,\coneloop{\nexc}\in\piorb{\base,\basept}$ be the loops around the cone points of Lemma~\ref{lem:pi1orb}. A homomorphism $\holrep:\piorb{\base,\basept}\to\Diff$ satisfies the \emph{cone condition} of $\seif$ if, for every $j$, $\holrep(\coneloop{j})$ is conjugate in $\Diff$ to the cone rotation $\seifrot{j}$ of Proposition~\ref{prop:orbifold}.
\end{enumerate}
\end{definition}
The cone condition (3) depends only on the conjugacy classes of $\holrep$ and of the loops $\coneloop{j}$.

\begin{lemma}[Flat connections and foliations]\label{lem:frobenius}
Let $\conn$ be a connection on $\frameQ$, with Ehresmann connection $\ehres$ (Proposition~\ref{prop:connections}(1)) and curvature $\curv$ (Proposition~\ref{prop:connections}(3)). Then $\curv=0$ if and only if $\ker\ehres$ is tangent to a foliation of $\seif$ transverse to the fibres.
\end{lemma}
\begin{proof}
The plane field $\ker\ehres$ is spanned by the horizontal lifts $\partial_i-\conn_i\partial_\theta$ (Proposition~\ref{prop:connections}(1),(2)), so it is complementary to $\Vbun\seif$, that is, transverse to the fibres. By Proposition~\ref{prop:connections}(3), $[\partial_1-\conn_1\partial_\theta,\partial_2-\conn_2\partial_\theta]=-\curv_{12}\,\partial_\theta$, which lies in $\ker\ehres$ if and only if $\curv_{12}=0$. Apply Frobenius' theorem. Near a cone point the same argument runs in the $\Z_{\seifa_j}$-equivariant chart of Proposition~\ref{prop:orbifold}(1).
\end{proof}

\begin{proposition}[Solutions are transversely projective foliations; (1)--(2) after Ehresmann \cite{EhresmannBourbaki}, Eisenbud--Hirsch--Neumann \cite{EHN}]\label{prop:solutions}
Let $\basept$ and $\baseframe$ be as in Definition~\ref{def:holrep}, and let $\conn$ be a flat connection on $\frameQ$, with Ehresmann connection $\ehres$. For a fibrewise projective structure $\proj$ (Proposition~\ref{prop:splitting}) and $q\in\frameQ$, $\proj_q\in\cP$ denotes $\proj$ in the frame $q$. $\Aut(\frameQ)$ is the gauge group (Definition~\ref{def:frame}(2)).
\begin{enumerate}
\item $\holrep_{\conn,\baseframe}$ is a well-defined homomorphism $\piorb{\base,\basept}\to\Diff$, and it satisfies the cone condition of $\seif$ (Definition~\ref{def:holrep}(3)). In the frame $\baseframe$, $\holrep_{\conn,\baseframe}(\gamma)^{-1}$ is the holonomy along $\gamma$ of the foliation $\ker\ehres$ (Lemma~\ref{lem:frobenius}) on the fibre $\fibre{\basept}$. For $\diffeo\in\Diff$ and $\gauge\in\Aut(\frameQ)$, $\holrep_{\conn,\baseframe\circ\diffeo}=\diffeo^{-1}\holrep_{\conn,\baseframe}\diffeo$ and $\holrep_{\gauge\cdot\conn,\gauge\circ\baseframe}=\holrep_{\conn,\baseframe}$.
\item Two flat connections on $\frameQ$ lie in the same $\Aut(\frameQ)$-orbit if and only if their holonomy representations are conjugate in $\Diff$. If $\base$ is good, a homomorphism $\piorb{\base,\basept}\to\Diff$ is the holonomy representation of a flat connection on $\frameQ$ if and only if its suspension (Definition~\ref{def:holrep}(2)) is isomorphic to $\seif$ by an isomorphism of oriented Seifert fibrations covering the identity of $\base$.
\item $(\conn,\proj)$ is a classical solution if and only if $\covd\proj=0$ (Definition~\ref{def:nablab}). Such a $\proj$ is determined by $\proj_{\baseframe}$, which can be any element of $\cP$ fixed by $\holrep_{\conn,\baseframe}$ under the Schwarzian law (Definition~\ref{def:projective}(2)).
\item Along a classical solution, the $\Diff$-orbit of $\proj_q$, $q\in\frameQ_x$, does not depend on $x\in\base$.
\item The map sending a classical solution $(\conn,\proj)$ to $(\holrep_{\conn,\baseframe},\proj_{\baseframe})$ induces a bijection from the moduli space $\cM(\seif)$ (Definition~\ref{def:action}(4)) onto the set of pairs consisting of the holonomy representation $\holrep$ of a flat connection on $\frameQ$ and an element of $\cP$ fixed by $\holrep$, modulo the action of $\diffeo\in\Diff$ by conjugation, $\holrep\mapsto\diffeo^{-1}\holrep\diffeo$, on the first entry and by the Schwarzian law on the second. If $\base$ is good, this is a homeomorphism. On the right, representations have the topology of $C^\infty$ convergence on a finite generating set, $\cP$ has the $C^\infty$ topology, the pairs have the subspace topology, and the orbit space has the quotient topology.
\item The map $(\conn,\proj)\mapsto(\ker\ehres,\proj)$ is a bijection from the set of classical solutions on $\seif$ onto the set of pairs of a foliation of $\seif$ transverse to the fibres and a fibrewise projective structure invariant under the holonomy of the foliation.
\end{enumerate}
\end{proposition}
\begin{proof}
Items (1) and (2) follow Ehresmann for circle bundles \cite[\S3, pp.~157--159]{EhresmannBourbaki} and Eisenbud--Hirsch--Neumann for Seifert fibrations \cite[\S3, pp.~650--651, and Thm.~3.5, p.~653]{EHN}.

(1) Horizontal lifts satisfy $\tilde\gamma_{q\circ\diffeo}=\tilde\gamma_q\circ\diffeo$, and by flatness they depend only on the homotopy class of $\gamma$ in $\base$ minus the cone points. This gives $\holrep(\gamma_1\gamma_2)=\holrep(\gamma_1)\holrep(\gamma_2)$ and the first equivariance. Gauge transformations map horizontal lifts to horizontal lifts, which gives the second. The points of a horizontal family of frames move along the leaves of $\ker\ehres$ (Proposition~\ref{prop:connections}(1)), so the leaf through $\baseframe(\theta)$ returns at $\baseframe(\holrep(\gamma)^{-1}\theta)$.

For the cone condition, take a flat frame $\diffeo(z)$ on the uniformizing disc $\tilde\seifD_j$ (Proposition~\ref{prop:orbifold}(1)). The generator of the chart maps flat frames to flat frames, so $\seifrot{j}\diffeo(z)=\diffeo(\coneroot{j}z)\circ h$ with $h\in\Diff$ constant, and $h=\diffeo(0)^{-1}\seifrot{j}\diffeo(0)$ at $z=0$. Following the arc from $z$ to $\coneroot{j}z$ gives $\holrep(\coneloop{j})=h$ in the frame $\diffeo(z)$, and the transport from $\basept$ to that frame only conjugates it. So $\holrep(\coneloop{j})$ is conjugate to $\seifrot{j}$, the rotation by $2\pi\seifnu_j/\seifa_j$. Hence $\holrep(\coneloop{j})^{\seifa_j}=1$, so $\holrep$ is defined on $\piorb{\base,\basept}$ (Lemma~\ref{lem:pi1orb}), and the cone condition holds.

(2) After replacing $\baseframe$ by $\baseframe\circ\diffeo$, suppose that the two holonomies agree. Sending the horizontal lift for $\conn$ of each path from $\basept$ to the one for $\conn'$ with the same initial frame defines $\gauge\in\Aut(\frameQ)$ with $\gauge\cdot\conn=\conn'$. Near $\seifx_j$, $\gauge=\diffeo'\diffeo^{-1}$ for flat frames $\diffeo,\diffeo'$ on $\tilde\seifD_j$, and this is $\Z_{\seifa_j}$-equivariant because the cone holonomies agree. If $\base$ is good, the pullback of $\conn$ to $\baseuniv$ has trivial holonomy, and its leaves identify $\seif$ with the suspension. Conversely, the product foliation of $\baseuniv\times S^1$ descends to a flat connection on the suspension with holonomy $\holrep$. This is the classical statement of Proposition~\ref{prop:suspension}.

(3) By Proposition~\ref{prop:eom}(2), a solution has $\covd\proj=0$, that is, $\proj_q$ is constant along horizontal families of frames. Transport around $\gamma$ is consistent if and only if $\proj_{\baseframe}=\proj_{\baseframe\circ\holrep(\gamma)^{-1}}=\proj_{\baseframe}\cdot\holrep(\gamma)^{-1}$ (Proposition~\ref{prop:splitting}). A value of $\proj_{\baseframe}$ fixed by $\holrep_{\conn,\baseframe}$ extends by transport, also over each $\tilde\seifD_j$.

(4) $\proj_q$ is constant along horizontal families, $\proj_{q\circ\diffeo}=\proj_q\cdot\diffeo$, and $\base$ is connected.

(5) The map is well defined by the equivariances of (1), and it is onto by (3). For injectivity, let $(\conn,\proj)$ and $(\conn',\proj')$ be classical solutions with $\holrep_{\conn',\baseframe}=\diffeo^{-1}\holrep_{\conn,\baseframe}\diffeo$ and $\proj'_{\baseframe}=\proj_{\baseframe}\cdot\diffeo$. Sending the horizontal lifts for $\conn$ from $\baseframe\circ\diffeo$ to those for $\conn'$ from $\baseframe$, as in the proof of (2), defines $\gauge\in\Aut(\frameQ)$ with $\gauge\cdot\conn=\conn'$ and $\gauge\circ\baseframe\circ\diffeo=\baseframe$. So $(\gauge\cdot\proj)_{\baseframe}=\proj_{\baseframe\circ\diffeo}=\proj'_{\baseframe}$, and $\gauge\cdot\proj=\proj'$ by (3). Holonomy is continuous in the $C^\infty$ topology by dependence of solutions of the horizontal-lift equation on its coefficients. Evaluation of $\proj$ in $\baseframe$ is continuous.

For the inverse, suppose $\base$ is good. Choose a holonomy representation $\holrep_0$ of a flat connection on $\frameQ$, an element of $\cP$ fixed by $\holrep_0$, and an identification of the suspension of $\holrep_0$ with $\seif$. On a finite cover by orbifold charts, the transition maps of a nearby suspension are words in the images of the generators, so depend continuously on $\holrep$ in $C^\infty$. The cone actions can be identified continuously with the fixed actions. Indeed, for a finite-order circle diffeomorphism $h$ of order $a$ near $h_0$, choose an $h_0$-invariant length form and average its pullbacks by $1,h,\dots,h^{a-1}$. Normalize its integral to $2\pi$ and use its arc-length coordinate with a fixed origin. In this coordinate $h$ is the rotation with its prescribed rotation number. This gives conjugators near the identity and equivariant identifications on the cone charts.

To join these local identifications over $\base$, fix a rotation reduction of $\seif$ and an orbifold partition of unity subordinate to the charts. For nearby transition maps, the local images of any point lie in a common short arc of the reference fibre. Their weighted average in its length coordinate is independent of the lift of that coordinate and defines a global fibre map. On each fibre this map takes values in the same short arcs as the local identifications, so it is homotopic to them and has degree one. Its fibre derivative is a positive weighted sum of the local derivatives, so it is a fibrewise diffeomorphism. The construction is equivariant on cone charts and continuous in all derivatives. Transporting the suspended flat connection and the invariant projective structure by this map gives a local continuous inverse into $\cM(\seif)$. All these constructions also preserve smooth dependence on finite-dimensional parameters.

(6) This follows from Proposition~\ref{prop:connections}(1), which relates $\conn$ and $\ker\ehres$, Lemma~\ref{lem:frobenius} for $\curv=0$, and (3), since $\covd\proj=0$ if and only if $\proj$ is invariant under the holonomy of the foliation.
\end{proof}

For $\charge\neq0$, Proposition~\ref{prop:solutions}(6) says that the classical solutions are the foliations $\ker\ehres$ transverse to the fibres that are transversely projective \cite[Ch.~III]{Godbillon91}, \cite[\S2.2]{CLNLPT07}, with $\proj$ their transverse projective structure on the fibres. Indeed the holonomy of $\ker\ehres$ acts on the transversals $\fibre{x}$ by maps that preserve $\proj$, that is, by projective transformations in the charts of its developing map (Definition~\ref{def:monodromy}(1)). The fibre with its structure, $(\fibre{x},\proj)$, is not $\R P^1$ in general: for $\projN{N}$ the developing map is an $N$-fold covering.

For $\charge\neq0$, a classical solution $(\conn,\proj)$ is of \emph{type \otype{a}}, \emph{\otype{b}} or \emph{\otype{c}} if the orbit of $\proj_q$, which does not depend on $q\in\frameQ$ (Proposition~\ref{prop:solutions}(4)), is of that type (Definition~\ref{def:casimir}(2)). Figure~\ref{fig:soltypes} shows the three types.

\begin{figure}[htb]\centering
\input{paper1/figs/fig_soltypes}
\caption{The three types of classical solutions, for $\charge\neq0$. Filled dots are attracting and open dots repelling fixed points of the flow (in (c), the zeros of $Y$). Following a leaf once around $\gamma$ gives the holonomy of the foliation along $\gamma$, $\holrep(\gamma)^{-1}\in\Stab(\proj_{\baseframe})$ (Proposition~\ref{prop:solutions}(1),(3)). Types (a) and (c) occur only if $\eulernumber(\seif)=0$ (Theorem~\ref{thm:complete}), and all three occur on $\base\times S^1$ (Example~\ref{ex:product}(1)).}
\label{fig:soltypes}
\end{figure}

\begin{definition}[Godbillon--Vey invariant and Godbillon--Vey form; (1) Godbillon--Vey \cite{GodbillonVey}]\label{def:gvform}
\leavevmode
\begin{enumerate}
\item Let $\foln$ be a transversely orientable codimension-one foliation of $\seif$ defined by a nowhere-vanishing $1$-form $\folform$. There is a $1$-form $\gvform_\folform$ with $d\folform=\gvform_\folform\wedge\folform$. The \emph{Godbillon--Vey invariant} of $\foln$ is the number $\GV(\foln)=\int_\seif\gvform_\folform\wedge d\gvform_\folform$, which depends only on $\foln$.
\item Let $\rotP$ be a reduction (Definition~\ref{def:reduction}), with $\partial_\theta$ the generator of its circle action, and let $\ehres=\ehres_\rotP$ be the real $1$-form of a connection $\conn$ (Definition~\ref{def:reduction}(2)). The \emph{Godbillon--Vey form} of $\conn$ is $\gvform=-\Lie_{\partial_\theta}\ehres$, that is $\gvform=-\partial_\theta\conn_i\,dx^i$ in rotation frames.
\end{enumerate}
\end{definition}
\begin{proof}[Proof of the claims]
(1) In \cite[\S1, Prop., p.~92]{GodbillonVey} the invariant is the class of $-\omega_1\wedge d\omega_1$, where $d\folform=\folform\wedge\omega_1$. Since $\omega_1=-\gvform_\folform$ modulo $\folform$, $\GV(\foln)$ is minus the integral of this class over $\seif$. Our sign is that of \cite[\S1, p.~156]{Ghys89}, where the two formulas below are also given. The form $\gvform_\folform$ exists by Frobenius' theorem, since $\folform\wedge d\folform=0$. The replacements $\gvform_\folform\mapsto\gvform_\folform+g\folform$ and $\folform\mapsto h\folform$, $h>0$, change $\gvform_\folform\wedge d\gvform_\folform$ by $-d(g\,d\folform)$ and by $d(\log h\;d\gvform_\folform)$.

(2) For fixed $\rotP$, $\gvform$ is a global $1$-form: under $\theta=\theta'+u(x)$, $\conn'=\conn\circ\rot_u+du\,\partial_\theta$ (Lemma~\ref{lem:rotconn}(3)), so $\partial_\theta\conn_i$ changes only by composition with $\rot_u$. The form $\gvform$ depends on $\rotP$ (Lemma~\ref{lem:rotconn}(1)), and $\GV(\ker\ehres)$ does not.
\end{proof}
Locally the leaves of $\foln$ are the level sets $h=t$ of a function $h$, and $\folform=g\,dh$ with $g>0$, so $\gvform_\folform\equiv d\log g$ modulo $\folform$ (Figure~\ref{fig:eta}).

\begin{figure}[htb]\centering
\input{paper1/figs/fig_eta}
\caption{$\gvform$ is the logarithmic rate at which neighbouring leaves separate. $\GV\neq0$ needs $\gvform\wedge d\gvform\neq0$, and a closed $\gvform$ (transversely affine) gives $\GV=0$.}
\label{fig:eta}
\end{figure}

\begin{proposition}[The action and the Godbillon--Vey invariant]\label{prop:gv}
Let $(\conn,\proj)\in\fields$, let $\gvform$ be the Godbillon--Vey form of $\conn$ (Definition~\ref{def:gvform}(2)), and let $(x^1,x^2,\theta)$ be coordinates from a rotation frame, with $\seif$ oriented by $dx^1\wedge dx^2\wedge d\theta$. Write $\curv=\curv_{12}\,dx^1\wedge dx^2$, and read $\curv_{12}$ in (1) as the coefficient function of $\partial_\theta$.
\begin{enumerate}
\item $d\ehres-\gvform\wedge\ehres=\curv_{12}\,dx^1\wedge dx^2$. If $\curv=0$, then $d\ehres=\gvform\wedge\ehres$ and $\GV(\ker\ehres)=\int_\seif\gvform\wedge d\gvform$.
\item Let $\fibint$ be integration over the fibres, $(\fibint\beta)(\partial_1,\partial_2)=\int_0^{2\pi}\beta(\partial_1,\partial_2,\partial_\theta)\,d\theta$ for a $3$-form $\beta$ on $\seif$. Then $\frac\charge{48\pi}\fibint(\gvform\wedge d\gvform)=\frac12\GFc(\conn\wedge\conn)$, where $\GFc$ is the Gelfand--Fuks cocycle (Lemma~\ref{lem:cocycle}(1)).
\item $\PerretAction(\conn,\proj)=\int_\base\pair{\proj}{\curv}+\frac\charge{48\pi}\int_\seif\gvform\wedge d\gvform$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) In rotation frames $\ehres=d\theta+\conn_i\,dx^i$ (Definition~\ref{def:reduction}(2)) and $\gvform=-\conn_i'\,dx^i$ (Definition~\ref{def:gvform}(2)). In $d\ehres-\gvform\wedge\ehres$ the $d\theta$ terms cancel, and the coefficient of $dx^1\wedge dx^2$ is $\partial_1\conn_2-\partial_2\conn_1+\conn_1'\conn_2-\conn_1\conn_2'=\curv_{12}$, by the bracket of Lemma~\ref{lem:cocycle}(1). If $\curv=0$, then $\gvform$ is a Godbillon--Vey form for $\folform=\ehres$ (Definition~\ref{def:gvform}(1)).

(2) We have $\gvform\wedge d\gvform=-(\conn_1'\conn_2''-\conn_2'\conn_1'')\,dx^1\wedge dx^2\wedge d\theta$. Integrating by parts in $\theta$, $\fibint(\gvform\wedge d\gvform)=-4\pi\pair{\conn_1'''}{\conn_2}\,dx^1\wedge dx^2$. Now use $\GFc(\vfX,\vfY)=-\lam\pair{\vfX'''}{\vfY}$ and $\frac\charge{48\pi}\cdot4\pi=\frac\charge{12}=\lam$.

(3) This is Theorem~\ref{thm:holonomy} and (2), with $\int_\seif=\int_\base\fibint$ for orbifold forms, as $\seif$ is oriented by the base followed by the fibre.
\end{proof}

\begin{keyresult}
\begin{corollary}[The action is the Godbillon--Vey invariant; compare Bott \cite{Bott77}, Ghys \cite{Ghys89}]\label{cor:gvflat}
Let $(\conn,\proj)\in\fields$, with Ehresmann connection $\ehres$. If $\curv=0$, and in particular if $(\conn,\proj)$ is a classical solution (Proposition~\ref{prop:eom}(2)), then $\PerretAction(\conn,\proj)=\frac\charge{48\pi}\GV(\ker\ehres)$, where $\GV(\ker\ehres)$ is the Godbillon--Vey invariant (Definition~\ref{def:gvform}(1)) of the foliation $\ker\ehres$ (Lemma~\ref{lem:frobenius}).
\end{corollary}
\end{keyresult}
\begin{proof}
Compare \cite{Bott77} and \cite[\S7, p.~176]{Ghys89}. By Proposition~\ref{prop:gv}(1),(3), with $\curv=0$, $\PerretAction=\frac\charge{48\pi}\int_\seif\gvform\wedge d\gvform=\frac\charge{48\pi}\GV(\ker\ehres)$, for every $\proj$ and every reduction $\rotP$.
\end{proof}
Figure~\ref{fig:hierarchy} shows the transverse structures of codimension-one foliations, among them the transversely projective one.

\begin{figure}[htb]\centering
\input{paper1/figs/fig_hierarchy}
\caption{Transverse structures of codimension-one foliations, with $\gvform$ the $1$-form of Definition~\ref{def:gvform}(1). The transversely projective class is the smallest on which $\GV$ can be nonzero. For $\charge\neq0$ classical solutions are transversely projective (Proposition~\ref{prop:solutions}(6)). If also $\eulernumber(\seif)\neq0$, they are $\HN_N$-solutions (Theorem~\ref{thm:complete}) with Godbillon--Vey invariant $4\pi^2\eulernumber(\seif)N^2\neq0$ (Theorem~\ref{thm:action}(2)), so they are not transversely affine.}
\label{fig:hierarchy}
\end{figure}

\begin{corollary}[Perret's Miura form; Perret \cite{Perret}]\label{cor:miura}
Let $\charge\neq0$, let $\base$ be a closed oriented surface, let $\seif=\base\times S^1$ with $\rotP=\Pstd$, and let $\Pmu$ and $\PT$ be Perret's fields (Proposition~\ref{prop:perret}). Suppose $\PT=-(\Pell'+\frac12\Pell^2)$, where the function $\Pell$ is Perret's affine connection \cite[(4.2)]{Perret}.
\begin{enumerate}
\item Perret's abelian connection $\PA=\Pmu'-\Pell\,\Pmu+\Pell\,d\theta$ \cite[(4.4), (4.5)]{Perret} is $\PA=\gvform+\Pell\,\ehres$, with $\gvform$ the Godbillon--Vey form of $\conn$ (Definition~\ref{def:gvform}(2)).
\item $\PerretAction(\conn,\proj)=\frac\charge{48\pi}\int_\seif\PA\wedge d\PA$ (cf.\ \cite[(4.7)]{Perret}).
\end{enumerate}
\end{corollary}
\begin{proof}
(1) By Proposition~\ref{prop:perret}, $\Pmu'=-\conn_i'\,dx^i=\gvform$ (Definition~\ref{def:gvform}(2)), and $-\Pell\Pmu+\Pell\,d\theta=\Pell(d\theta+\conn_i\,dx^i)=\Pell\ehres$.

(2) By Proposition~\ref{prop:gv}(1), $\gvform\wedge\ehres=d\ehres-\curv_{12}\,dx^1\wedge dx^2$, $\gvform\wedge d\ehres=0$ and $\ehres\wedge d\ehres=\curv_{12}\,dx^1\wedge dx^2\wedge d\theta$. Hence
\[
\PA\wedge d\PA=\gvform\wedge d\gvform+(2\Pell'+\Pell^2)\,\curv_{12}\,dx^1\wedge dx^2\wedge d\theta+d\big(\Pell\,\gvform\wedge\ehres-2\Pell\,d\ehres\big).
\]
Here $2\Pell'+\Pell^2=-2\PT=2\proj/\lam$ (Proposition~\ref{prop:perret}) and $\frac\charge{48\pi}\cdot\frac2\lam=\frac1{2\pi}$, so the middle term gives $\int_\base\pair{\proj}{\curv}$. The exact term integrates to $0$, as $\base$ is closed. On Perret's disc it is the boundary term of \cite[(4.7)]{Perret}. Now apply Proposition~\ref{prop:gv}(3).
\end{proof}
For a real function $\Pell$, the hypothesis on $\proj$ requires the lifted monodromy of each $\proj(x,\cdot)$ to have translation number $0$, which excludes the $\HN_N$-solutions of Section~\ref{sec:HNsol}. Indeed, if $\psi$ is a positive solution of Hill's equation of $\proj(x,\cdot)$ (Definition~\ref{def:projective}(4)) with $\psi(\theta+2\pi)=e^s\psi(\theta)$, $s\in\R$, then $\Pell=2\psi'/\psi$ satisfies $\Pell'+\frac12\Pell^2=-2\hillpot_\proj=\proj/\lam$, and conversely $\psi=\exp\big(\frac12\int\Pell\,d\theta\big)$. A solution $|\nlift|\sin(\anglefn-\anglefn_0)$, with $\nlift$ a normalized lift, has no zeros only if the angle function $\anglefn$ takes values in an interval of length $\pi$ (Lemma~\ref{lem:angle}(1)). Such an angle function exists if and only if the lifted monodromy has a fixed point, that is, has translation number $0$ (Lemma~\ref{lem:angle}(4), Definition~\ref{def:monodromy}(3); cf.\ Proposition~\ref{prop:orbits}(2)). The $1$-form $\PA=\gvform+\Pell\,\ehres$ of (1) is defined in the same way on any Seifert fibration with a reduction, for any function $\Pell$ on $\seif$, possibly complex, with $\Pell'+\frac12\Pell^2=\proj/\lam$ in rotation frames. Remark~\ref{rem:perretloops} uses it on a single fibre.

\begin{proposition}[Bott--Thurston; compare Bott \cite{Bott77}, Ghys \cite{Ghys89}]\label{prop:bt}
Let $\seif\to\base$ be a circle bundle over a closed oriented surface of genus at least $1$, and let $\conn$ be a flat connection on $\frameQ$ with holonomy representation $\holrep:\pi_1(\base,\basept)\to\Diff$. Normalize $\holrep$ by an isomorphism over $\mathrm{id}_\base$ from $\seif$ to the suspension of $\holrep$ (Definition~\ref{def:holrep}(2)) that preserves the oriented fibres and maps the leaves of $\ker\ehres$ to the images of the slices $\baseuniv\times\{\theta\}$ (Proposition~\ref{prop:solutions}(2)). Regard the Bott--Thurston cocycle $\BT$ and the cocycle $\Bc$ of Definition~\ref{def:vir} as $2$-cocycles on $\Diff$ as a discrete group. Fix a $\Delta$-complex structure on $\base$ with the single vertex $\basept$, and label each edge by its class in $\pi_1(\base,\basept)$. For a $2$-simplex $\sigma$, let $g^\sigma_{01}$ and $g^\sigma_{12}$ be the labels of its edges $01$ and $12$, and let $\epsilon_\sigma=\pm1$ be its orientation sign. For a $2$-cocycle $u$ on $\pi_1(\base,\basept)$ put $\kron{u}{[\base]}=\sum_\sigma\epsilon_\sigma\,u(g^\sigma_{01},g^\sigma_{12})$, where $\sigma$ runs over the $2$-simplices. Then, for every fibrewise projective structure $\proj$:
\begin{enumerate}
\item $\PerretAction(\conn,\proj)=\kron{\holrep^*[\Bc]}{[\base]}$.
\item $\GV(\ker\ehres)=-\kron{\holrep^*[\BT]}{[\base]}$.
\end{enumerate}
\end{proposition}
\begin{proof}
Compare \cite{Bott77} and \cite[\S7, p.~176]{Ghys89}, whose cocycle is $(\diffeo_1,\diffeo_2)\mapsto\BT(\diffeo_1^{-1},\diffeo_2^{-1})$. In a $\Delta$-complex the orderings of the simplices agree on common edges, so $\sum_\sigma\epsilon_\sigma[g^\sigma_{01}|g^\sigma_{12}]$ is the cycle of the bar complex that represents the image of $[\base]$ under the classifying map of $\base$, and the sum depends only on the class of $u$.

Let $z_0\in\baseuniv$ lie over $\basept$. The action depends neither on the lift nor on the reduction (Definition~\ref{def:action}(3), Proposition~\ref{prop:topaction}(1)). The normalization gives flat frames $\tilde q(z)=[z,\cdot\,]$ over $\baseuniv$, with $\conn=0$ in them and $\tilde q(\gamma z)=\tilde q(z)\circ\holrep(\gamma)^{-1}$, so $\holrep=\holrep_{\conn,\tilde q(z_0)}$ in the convention of Definition~\ref{def:holrep}(1). Choose a reduction $\rotP$ containing $\tilde q(z_0)$ (Lemma~\ref{lem:lengthforms}(1),(2)) and, on the contractible $\baseuniv$, a global rotation frame $q_\rotP$ with $q_\rotP(z_0)=\tilde q(z_0)$. Then $q_\rotP(\gamma z)=q_\rotP(z)\circ\rot_{v_\gamma(z)}$, since both are rotation frames over the same point of $\base$. So $\diffeo=q_\rotP^{-1}\tilde q:\baseuniv\to\Diff$ has $\diffeo(z_0)=\mathrm{id}$ and $\diffeo(\gamma z)=\rot_{-v_\gamma(z)}\diffeo(z)\holrep(\gamma)^{-1}$.

Let $\hat q_\rotP=[q_\rotP,(\mathrm{id},0)]$ be the frame of the canonical lift $\canQ$ (Proposition~\ref{prop:canonical}(1),(2)), and let $\hat q'=\hat q_\rotP\cdot(\diffeo,0)$, which lies over $\tilde q$. In the frame $\hat q'$ the connection $\liesplit(\conn)$ has local form $\trivconn\,\cgen$ for a real $1$-form $\trivconn$ on $\baseuniv$, since its $\Vect$ part is $\conn$ in the frame $\tilde q$, which is $0$. So the pullback of $\trivform_{\liesplit(\conn)}$ to $\baseuniv$ is $d\trivconn$, for every $\proj$ (Proposition~\ref{prop:lifts}(3), with $\hatproj(\cgen)=1$), and $\PerretAction(\conn,\proj)=\sum_\sigma\epsilon_\sigma\int_{\tilde\sigma}d\trivconn$, with $\tilde\sigma$ the lift of $\sigma$ with vertices $z_0$, $g^\sigma_{01}z_0$, $g^\sigma_{01}g^\sigma_{12}z_0$.

By the group law (Definition~\ref{def:vir}), $\Bc(\rot,\cdot)=0$ and the homomorphism $\rot\mapsto(\rot,0)$ (Lemma~\ref{lem:cocycle}(2)),
\[
\hat q'(\gamma z)=\hat q'(z)\cdot\big(\holrep(\gamma)^{-1},-\Bc(\diffeo(z),\holrep(\gamma)^{-1})\big),\qquad\text{so}\qquad\gamma^*\trivconn=\trivconn-d\big(\Bc(\diffeo(\cdot),\holrep(\gamma)^{-1})\big).
\]
Apply Stokes' theorem on $\tilde\sigma$, with its edge $12$ written as $g^\sigma_{01}$ times the lift from $z_0$. Since $\diffeo(z_0)=\mathrm{id}$, we have $\diffeo(gz_0)=\rot\,\holrep(g)^{-1}$ with $\rot\in\rotK$. Also $\Bc(\rot h,k)=\Bc(h,k)$, because $(\rot\circ h)'=h'$ in the formula of Definition~\ref{def:vir}. Hence
\[
\int_{\partial\tilde\sigma}\trivconn=I_{01}+I_{12}-I_{02}-\Bc\big(\holrep(g^\sigma_{12})^{-1},\holrep(g^\sigma_{01})^{-1}\big),
\]
where $I_{ij}$ is the integral of $\trivconn$ along the lift from $z_0$ of the edge $ij$. Each $I_{ij}$ depends only on the edge, a $1$-simplex of the $\Delta$-complex with its orientation, so the terms $I_{ij}$ cancel in $\sum_\sigma\epsilon_\sigma$, as $[\base]$ is a cycle.

For a $2$-cocycle $u$ with $u(\mathrm{id},\mathrm{id})=0$, the cocycle identity gives $u(g,h)+u(h^{-1},g^{-1})=\psi(g)+\psi(h)-\psi(gh)$ with $\psi(g)=u(g,g^{-1})$. For $u=\Bc$ we have $\psi=0$, so $\Bc(g,h)=-\Bc(h^{-1},g^{-1})$, and $\PerretAction(\conn,\proj)=\sum_\sigma\epsilon_\sigma\Bc\big(\holrep(g^\sigma_{01}),\holrep(g^\sigma_{12})\big)$. This is (1). Then (2) follows from (1), Corollary~\ref{cor:gvflat} and $\Bc=-\frac\charge{48\pi}\BT$, for any $\charge\neq0$.
\end{proof}

\subsection{\texorpdfstring{$\HN_N$}{H\_N}-solutions and the action}\label{sec:HNsol}

\noindent\textbf{From here to the end of Section~\ref{sec:examples}, $\charge\neq0$.}

\medskip
The lifted fibre monodromy of the constant $\projN{N}$ is the translation $\rtil_{N\pi}$, with translation number $N$ (Proposition~\ref{prop:stab}(2)). If the projective structure of a classical solution lies in the orbit of $\projN{N}$ on one fibre, it does so on every fibre (Proposition~\ref{prop:solutions}(4)). For $N=1$, $\projN{1}$ is the projective structure of $\R P^1$.

\begin{definition}[$\HN_N$-solutions]\label{def:HNsolution}
Let $\charge\neq0$ and $N\ge1$, with $\projN{N}$ and $\HN_N$ as in Definition~\ref{def:stabilizer}. Let $\basept$ be as in Definition~\ref{def:holrep}. For a classical solution $(\conn,\proj)$ the following conditions are equivalent (Proposition~\ref{prop:solutions}(3),(4)):
\begin{enumerate}
\item $\proj_q$ lies in the $\Diff$-orbit of $\projN{N}$ for some $q\in\frameQ$.
\item $\proj_q$ lies in the $\Diff$-orbit of $\projN{N}$ for every $q\in\frameQ$.
\item There is a frame $\baseframe\in\frameQ_{\basept}$ with $\proj_{\baseframe}=\projN{N}$ such that $\holrep_{\conn,\baseframe}$ takes values in $\HN_N$.
\end{enumerate}
An \emph{$\HN_N$-solution} is a classical solution that satisfies them, and the integer $N$ is its \emph{winding number}. $\cM_N(\seif)\subset\cM(\seif)$ is the set of classes of $\HN_N$-solutions.
\end{definition}
\begin{proof}[Proof of the equivalence]
(1) and (2) are equivalent by Proposition~\ref{prop:solutions}(4) and $\proj_{q\circ\diffeo}=\proj_q\cdot\diffeo$ (Proposition~\ref{prop:splitting}). If (2) holds, take $\baseframe\in\frameQ_{\basept}$ with $\proj_{\baseframe}=\projN{N}$. Then $\holrep_{\conn,\baseframe}$ fixes $\projN{N}$ (Proposition~\ref{prop:solutions}(3)), so it takes values in $\Stab(\projN{N})=\HN_N$. Condition (3) implies (1) with $q=\baseframe$.
\end{proof}

\begin{example}[The Fuchsian solutions; (1) Roussarie \cite{GodbillonVey}, Ghys \cite{Ghys89}]\label{ex:fuchsian}
Let $\charge\neq0$, let $\fuchs\subset\PSL$ be a cocompact Fuchsian group, $\base=\fuchs\backslash\Hyp$ the closed hyperbolic orbifold, $z=x+iy\in\Hyp$, and $\areaform=dx\wedge dy/y^2$ its area form. Let $\hypframe{z}$ and the coordinates $(z,\theta)$ on $\unitT\Hyp=\Hyp\times\R/2\pi\Z$ be as in Lemma~\ref{lem:gammapsl}. The geodesic of $(z,\theta)$ ends at the point $\hypframe{z}\cdot\R\,(\cos\frac\theta2,-\sin\frac\theta2)^T$ of $\R P^1=\partial\Hyp$. For $N\ge1$ put
\[
\fuchsconn{N}=\frac1N\Big((1-\cos N\theta)\,\frac{dx}y-\sin N\theta\,\frac{dy}y\Big)\partial_\theta .
\]
\begin{enumerate}
\item $\fuchsconn{N}$ is flat with values in the Lie algebra $\hlie_N$ of $\HN_N$ (Proposition~\ref{prop:stab}(3)). The pair $(\fuchsconn{N},\projN{N})$ is an $\HN_N$-solution on $\Hyp\times S^1$, and the frames $\theta$ are the rotation frames of a reduction. For $N=1$, $\ker\ehres$ is the weak-stable foliation of the geodesic flow of $\Hyp$ (Figure~\ref{fig:weakstable}), and $\projN{1}$ is the projective structure of $\partial\Hyp$ on the fibres.
\item $(\fuchsconn{1},\projN{1})$ descends to an $\HN_1$-solution on $\unitT\base=\fuchs\backslash\unitT\Hyp$, oriented as in Example~\ref{ex:unittangent}. Let $\basept$ be as in Definition~\ref{def:holrep}, and identify $\piorb{\base,\basept}$ with $\fuchs$ by deck transformations. For a frame $\baseframe\in\frameQ_{\basept}$ with $\proj_{\baseframe}=\projN{1}$, the holonomy representation $\holrep_{\fuchsconn{1},\baseframe}$ of the descended solution (Definition~\ref{def:holrep}(1)) is conjugate in $\HN_1$ to the inclusion $\fuchs\subset\PSL\cong\HN_1$ (Proposition~\ref{prop:stab}(3)(f)). If $\fuchs$ lifts isomorphically to a subgroup $\fuchs_N\subset\HN_N$ along the covering $\HN_N\to\HN_1\cong\PSL$ (Proposition~\ref{prop:stab}(3)), then $(\fuchsconn{N},\projN{N})$ descends to an $\HN_N$-solution on the quotient $\fibcov{N}$ of $\Hyp\times\R/2\pi\Z$ by $\fuchs_N$. The map $(z,\theta)\mapsto(z,N\theta)$ makes $\fibcov{N}$ a fibrewise $N$-fold cyclic cover of $\unitT\base$, with $\eulernumber(\fibcov{N})=\eulerchar^{\mathrm{orb}}(\base)/N$ (Proposition~\ref{prop:XN}(3)). Distinct lifts $\fuchs_N$ give inequivalent covers of $\unitT\base$ but isomorphic Seifert fibrations $\fibcov{N}$ (Proposition~\ref{prop:XN}(4)).
\item In the frames $\theta$, the rotation part of $\fuchsconn{N}$ (Definition~\ref{def:reduction}(3)) is $\rotpart=\frac{dx}{Ny}$, and its Godbillon--Vey form is $\gvform=-\sin N\theta\,\frac{dx}y+\cos N\theta\,\frac{dy}y$. On $\fibcov{N}$, $\PerretAction(\fuchsconn{N},\projN{N})=\pi\lam N\,\eulerchar^{\mathrm{orb}}(\base)$ and $\GV(\ker\ehres)=4\pi^2N\,\eulerchar^{\mathrm{orb}}(\base)$.
\item Let $-\fibcov{N}$ be $\fibcov{N}$ with the orientation of the fibres reversed. In the frames $-\theta$, renamed $\theta$, the same solution is $\fuchsconn{N}=-\frac1N\big((1-\cos N\theta)\frac{dx}y+\sin N\theta\frac{dy}y\big)\partial_\theta$, $\proj=\projN{N}$. Then $\eulernumber(-\fibcov{N})=-\eulerchar^{\mathrm{orb}}(\base)/N$ and $\PerretAction(\fuchsconn{N},\projN{N})=-\pi\lam N\,\eulerchar^{\mathrm{orb}}(\base)$.
\end{enumerate}
\end{example}
\begin{proof}
By Lemma~\ref{lem:gammapsl}(2), the isometry $\hypframe{z}$ maps $(i,\theta)$ to $(z,\theta)$. The geodesic of $(i,\theta)$ ends at $-\cot\frac\theta2$, so the geodesic of $(z,\theta)$ ends at $x-y\cot\frac\theta2$, which is the point $\hypframe{z}\cdot\R\,(\cos\frac\theta2,-\sin\frac\theta2)^T$. The frames $\theta$ are rotation frames of the Levi-Civita reduction, which $\PSL$ preserves. On $\Hyp\times S^1$, ``solution'' means $\curv=0$ and $\covd\proj=0$ (Proposition~\ref{prop:eom}(2)).

(1) For $N=1$ this is the example of Roussarie \cite[\S2, Ex.~(iii), p.~93]{GodbillonVey}, described as the weak-stable foliation in \cite[\S1, pp.~157--158]{Ghys89} and as a suspension in \cite[\S7, pp.~176--177]{Ghys89}. In the frames $-\theta$, $\fuchsconn{1}$ is the image of $\hypframe{z}^{-1}d\hypframe{z}=\big(\begin{smallmatrix}dy/2y&dx/y\\0&-dy/2y\end{smallmatrix}\big)$ under the map $M\mapsto(M_{21}-M_{12})+(M_{21}+M_{12})\cos\theta+(M_{22}-M_{11})\sin\theta$, the infinitesimal action of $\sltwo$ on the fibre, which is a Lie algebra isomorphism $\sltwo\to\hlie_1$ for the bracket of Lemma~\ref{lem:cocycle}(1). The Maurer--Cartan equation gives $\curv=0$. The leaves are the sets where $\hypframe{z}\cdot\R(\cos\frac\theta2,-\sin\frac\theta2)^T$ is constant, the weak-stable leaves, and $\projN{1}=-\lam/2$ has the angle function $\theta/2$ (Lemma~\ref{lem:angle}(1)). The pair $(\fuchsconn{N},\projN{N})$ is the pullback of $(\fuchsconn{1},\projN{1})$ by $\theta\mapsto N\theta$: the Ehresmann forms satisfy $d(N\theta)+\fuchsconn{1}_i(N\theta)\,dx^i=N\big(d\theta+\fuchsconn{N}_i\,dx^i\big)$, and $\projN{1}\cdot(N\theta)=\projN{N}$, so $\covd\projN{N}=-\coad_{\projN{N}}\fuchsconn{N}=0$.

(2) $\fuchs_N$ preserves the pulled-back foliation, projective structure and reduction. Here $d\rotpart=\frac1N\areaform$ and $\int_\base\areaform=-2\pi\eulerchar^{\mathrm{orb}}(\base)$ (Proposition~\ref{prop:gaussbonnet}(2)), so $\eulernumber(\fibcov{N})=-\frac1{2\pi}\int_\base d\rotpart=\eulerchar^{\mathrm{orb}}(\base)/N$ (Lemma~\ref{lem:euler}(1)). The topology is Proposition~\ref{prop:XN}.

For the holonomy, $\gamma\in\fuchs$ maps the leaf of $p\in\partial\Hyp$, the unit vectors whose geodesics end at $p$, to the leaf of $\gamma p$, by (1). So the frames $\diffeo_z$ that send $s$ to the unit vector at $z$ whose geodesic ends at $e(s)=\R(\cos\frac s2,-\sin\frac s2)^T$ are flat, and $\diffeo_{\gamma z}=\diffeo_z\circ\holrep(\gamma)^{-1}$ in $\unitT\base$, with $\holrep(\gamma)=e^{-1}\gamma e$. This is the holonomy in the frame $\diffeo_{z_0}$, for $z_0\in\Hyp$ over $\basept$ (Definition~\ref{def:holrep}(1)). In the convention $\ucoord\leftrightarrow(\sin\ucoord:\cos\ucoord)$ of Definition~\ref{def:monodromy}(3), $e(s)$ is the point $\ucoord=\frac{s+\pi}2$, so $\holrep(\gamma)$ is the conjugate by $\rot_\pi\in\rotK\subset\HN_1$ of the image of $\gamma$ under $\PSL\cong\HN_1$. In the frames $\diffeo_z$, $\proj=\projN{1}$, since $\diffeo_z$ differs from the frame $\theta$ at $z$ by $e^{-1}\hypframe{z}^{-1}e\in\HN_1$. Every other frame over $\basept$ with $\proj=\projN{1}$ is $\diffeo_{z_0}\circ h$ with $h\in\HN_1$ (Proposition~\ref{prop:splitting}), with holonomy $h^{-1}\holrep h$ (Proposition~\ref{prop:solutions}(1)).

(3) $\rotpart=\avg_\theta(\fuchsconn{N}_i)\,dx^i=\frac{dx}{Ny}$. Proposition~\ref{prop:integrand}(1) with $\curv=0$ gives $\trivform_{\liesplit(\conn)}=\GFc(\fuchsconn{N}_1,\fuchsconn{N}_2)\,dx\wedge dy=-\frac{\lam N}2\,\areaform=\projN{N}\,d\rotpart$. So $\PerretAction=\pi\lam N\,\eulerchar^{\mathrm{orb}}(\base)$ and $\GV=\frac{48\pi}\charge\PerretAction=4\pi^2N\,\eulerchar^{\mathrm{orb}}(\base)$ (Corollary~\ref{cor:gvflat}). Directly, $\gvform\wedge d\gvform=-N\,\areaform\wedge d\theta$.

(4) In the frames $-\theta$, $\trivform_{\liesplit(\conn)}=\frac{\lam N}2\,\areaform$, so $\PerretAction=-\pi\lam N\,\eulerchar^{\mathrm{orb}}(\base)$.

For example, on $\unitT\surf{2}$ ($N=1$, $\eulernumber=-2$), $\PerretAction=-\pi\charge/6$ and $\GV=-8\pi^2$. On the spin bundle $\Mgp{2}{-1}$ ($N=2$, $\eulernumber=-1$), $\PerretAction=-\pi\charge/3$ and $\GV=-16\pi^2$. On $\brieskorn(2,3,7)=\unitT\orbsphere{2,3,7}$ ($N=1$, $\eulerchar^{\mathrm{orb}}=-1/42$), $\PerretAction=-\pi\charge/504$ and $\GV=-2\pi^2/21$.
\end{proof}

\begin{figure}[htb]\centering
\input{paper1/figs/fig_weakstable}
\caption{A leaf of $\ker\ehres$ for $(\fuchsconn{1},\projN{1})$ (Example~\ref{ex:fuchsian}(1)) is the set of unit vectors whose geodesics end at one point of $\partial\Hyp$, a section over $\Hyp$. The foliation is transversely projective because $\PSL$ acts on $\partial\Hyp=\R P^1$ by M\"obius transformations.}
\label{fig:weakstable}
\end{figure}

\begin{keyresult}
\begin{theorem}[Completeness]\label{thm:complete}
Let $\charge\neq0$ and $\eulernumber(\seif)\neq0$. Then every classical solution on $\seif$ is an $\HN_N$-solution for a unique $N\ge1$.
\end{theorem}
\end{keyresult}
\begin{proof}
Suppose $\proj_{\baseframe}$ lies in no orbit of a $\projN{N}$. Then $\ker\coad_{\proj_{\baseframe}}=\R Y$ for a vector field $Y$ (Proposition~\ref{prop:stab}(1),(2)). The holonomy lies in $\Stab(\proj_{\baseframe})$ (Proposition~\ref{prop:solutions}(3)), which acts on its Lie algebra $\ker\coad_{\proj_{\baseframe}}$ by pushforward, so it preserves $\R Y$.

Suppose $Y$ vanishes nowhere. Then $\proj_{\baseframe}$ lies in the orbit of a constant $\projconst\notin\{\projN{N}\}$, with $\Stab(\projconst)=\rotK$ (Proposition~\ref{prop:stab}(5),(4)). The frames with $\proj_q=\projconst$ form a principal $\rotK$-subbundle, since $\proj_{q\circ\diffeo}=\proj_q\cdot\diffeo$, with nonempty fibres over every $x$ (Proposition~\ref{prop:solutions}(4)) and $\Z_{\seifa_j}$-invariant on the charts, as $\proj$ is. This is a reduction (Definition~\ref{def:reduction}(1)), and $\conn$ reduces to it because $\covd\proj=0$. So $\conn=\rotpart\,\partial_\theta$ in its rotation frames (Lemma~\ref{lem:rotconn}(2)), $d\rotpart=0$ because $\curv=0$, and $\eulernumber(\seif)=0$ (Lemma~\ref{lem:euler}(1)).

Suppose $Y$ has zeros. There are finitely many, since the zeros of a nonzero solution of the linear third-order equation $\coad_\proj Y=0$, $\lam\neq0$, cannot accumulate, and the holonomy permutes them. The leaves of $\ker\ehres$ through them form a closed embedded surface $\Sigma'\subset\seif$ transverse to the fibres. It meets $\fibre{\basept}$ in this holonomy-invariant finite set, so it is a finite cover of $\base$. It is smooth also at the exceptional fibres, where it is the free quotient of disjoint horizontal graphs in the charts $\tilde\seifD_j\times S^1$. Lemma~\ref{lem:transverse}(3) gives $\eulernumber(\seif)=0$.

So $\eulernumber(\seif)\neq0$ forces the orbit of some $\projN{N}$, and $N$ is unique by Proposition~\ref{prop:stab}(2).
\end{proof}

\begin{lemma}[Reduction to the maximal compact subgroup]\label{lem:maxcompact}
Let $\charge\neq0$, and let $(\conn,\proj)$ be an $\HN_N$-solution.
\begin{enumerate}
\item $\Qred{\proj}=\{q\in\frameQ:\proj_q=\projN{N}\}$ is a reduction of $\frameQ$ to $\HN_N$, and $\conn$ reduces to $\Qred{\proj}$.
\item $\Qred{\proj}$ has a reduction to the rotation group $\rotK\subset\HN_N$, and every such reduction is a reduction $\rotP$ of $\frameQ$ to $\rotK$ (Definition~\ref{def:reduction}).
\item In the rotation frames of such a $\rotP$, $\proj=\projN{N}$ and $\conn=(\rotpart+\offdiag{1}\cos N\theta+\offdiag{2}\sin N\theta)\,\partial_\theta$, where $\rotpart$ is the rotation part of $\conn$ (Definition~\ref{def:reduction}(3)) and $\offdiag{1},\offdiag{2}$ are $1$-forms on the domain of the frame. A change of rotation frame $\theta=\theta'+u$ rotates the pair $(\offdiag{1},\offdiag{2})$ through the angle $-Nu$, so $\offdiag{1}\wedge\offdiag{2}$ is a $2$-form on $\base$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) $\HN_N=\Stab(\projN{N})$ and $\proj_{q\circ h}=\proj_q\cdot h$ (Proposition~\ref{prop:splitting}), so $\Qred{\proj}$ is a principal $\HN_N$-subbundle, with nonempty fibres by Definition~\ref{def:HNsolution}. Since $\covd\proj=0$, horizontal transport preserves $\Qred{\proj}$.

(2) Reductions of $\Qred{\proj}$ to $\rotK$ are sections of $\Qred{\proj}\times_{\HN_N}(\HN_N/\rotK)$, whose fibre is $\Hyp$ (Proposition~\ref{prop:stab}(3)(e)). Local sections exist, also at the cone points, where the finite local group acts by elliptic isometries with a fixed point. Glue them with weighted barycentres in $\Hyp$. A reduction of $\Qred{\proj}$ to $\rotK$ is a principal $\rotK$-subbundle of $\frameQ$, $\Z_{\seifa_j}$-invariant on the charts, that is, a reduction $\rotP$ (Definition~\ref{def:reduction}(1)).

(3) The frames of $\rotP$ lie in $\Qred{\proj}$, so $\proj=\projN{N}$ and $\conn$ takes values in $\hlie_N=\mathrm{span}\{1,\cos N\theta,\sin N\theta\}$ (Proposition~\ref{prop:stab}(3)(c)). The coefficient of $1$ is the $\theta$-average, which is the rotation part $\rotpart$. Under $\theta=\theta'+u$, $\cos N\theta=\cos Nu\cos N\theta'-\sin Nu\sin N\theta'$ and $\sin N\theta=\sin Nu\cos N\theta'+\cos Nu\sin N\theta'$, so the new coefficients are $\offdiag{1}\cos Nu+\offdiag{2}\sin Nu$ and $-\offdiag{1}\sin Nu+\offdiag{2}\cos Nu$, a rotation of determinant $1$. At the cone points the generator of $\Z_{\seifa_j}$ acts by a rotation of $\theta$ (Definition~\ref{def:reduction}(1)), so $\offdiag{1}\wedge\offdiag{2}$ is invariant there as well.
\end{proof}

\begin{keyresult}
\begin{theorem}[The action on $\HN_N$-solutions; $\GV$ compare Brooks--Goldman \cite{BrooksGoldman}, Derbez--Wang \cite{DerbezWang}]\label{thm:action}
Let $\charge\neq0$, let $(\conn,\proj)$ be an $\HN_N$-solution on a Seifert fibration $\seif$, and let $\casimir$ be the Casimir (Definition~\ref{def:casimir}(1)).
\begin{enumerate}
\item $\PerretAction(\conn,\proj)=\onshell(N):=-2\pi\,\eulernumber(\seif)\,\casimir(\projN{N})=\dfrac{\pi\charge\,\eulernumber(\seif)N^2}{12}$.
\item $\GV(\ker\ehres)=4\pi^2\eulernumber(\seif)N^2$.
\end{enumerate}
\end{theorem}
\end{keyresult}
\begin{proof}
Work in the frames of Lemma~\ref{lem:maxcompact}(3), $\conn=(\rotpart+\offdiag{1}\cos N\theta+\offdiag{2}\sin N\theta)\,\partial_\theta$. They are rotation frames of a reduction that may differ from a given one, which does not change $\PerretAction$ (Definition~\ref{def:action}(3), Proposition~\ref{prop:topaction}(1)). The bracket of Lemma~\ref{lem:cocycle}(1) has $[\cos N\theta,\sin N\theta]=-N$, and $[1,\cdot]$ has mean zero, so the $\theta$-average of $\curv_{12}=0$ is $d\rotpart=N\,\offdiag{1}\wedge\offdiag{2}$. Proposition~\ref{prop:integrand}(1) with $\curv=0$ gives
\[
\trivform_{\liesplit(\conn)}=\GFc(\conn_1,\conn_2)\,dx^1\wedge dx^2=-\frac{\lam N^3}2\,\offdiag{1}\wedge\offdiag{2}=\projN{N}\,d\rotpart,
\]
by $\GFc(\cos N\theta,\sin N\theta)=-\frac{\lam N^3}2$ and $\GFc(1,\cdot)=0$ (Lemma~\ref{lem:cocycle}(2)(c)).

(1) $\PerretAction=\projN{N}\int_\base d\rotpart=-2\pi\,\eulernumber(\seif)\,\projN{N}$ (Lemma~\ref{lem:euler}(1)), and $\casimir(\projN{N})=\projN{N}=-\charge N^2/24$ (Definition~\ref{def:casimir}(1)).

(2) By Corollary~\ref{cor:gvflat}, $\GV=\frac{48\pi}\charge\PerretAction=4\pi^2\eulernumber(\seif)N^2$. For circle bundles over surfaces of genus greater than $1$ compare \cite[proof of Thm.~5, p.~664]{BrooksGoldman}, for $N=1$ compare \cite[Lem.~2.5 and the proof of Prop.~4.1]{DerbezWang}, and for every $N$ over bases of positive genus compare \cite[Prop.~4.2]{DerbezWangCS} and \cite[Prop.~1.4]{DerbezLiuWang}.
\end{proof}

\begin{remark}[Perret's solutions; Perret \cite{Perret}]\label{rem:perretsol}
On $\seif=\base\times S^1$ with $\base$ a disc (Perret's setting, Proposition~\ref{prop:perret}), let $\PH$ be a map from $\base$ to $\Diff$, let $d$ be the differential along $\base$, and let $\Schw$ be the Schwarzian derivative (Definition~\ref{def:projective}(2)). Perret's solutions $\Pmu=-d\PH/\PH'$, $\PT=\Schw(\PH)$ \cite[\S5]{Perret} are the gauge transforms of $(\conn,\proj)=(0,0)$. On them Perret's three-dimensional action reduces to a boundary term, Polyakov's chiral induced-gravity action \cite{Polyakov87}. On the gauge transforms of $(0,\proj)$, for any $\proj\in\cP$, the action is the same boundary term. On an $\HN_N$-solution over a closed base with $\eulernumber(\seif)\neq0$, the action $\onshell(N)$ of Theorem~\ref{thm:action}(1) is not a boundary term.
\end{remark}
\begin{proof}
The change of frame $\theta=\PH(\theta')$ gives $\conn=d\PH/\PH'$ (Proposition~\ref{prop:connections}(2)) and $\proj=0\cdot\PH=-\lam\Schw(\PH)$ (the Schwarzian law), that is, $\Pmu=-d\PH/\PH'$ and $\PT=\Schw(\PH)$ (Proposition~\ref{prop:perret}). On a disc, by trivial holonomy, every pair with $\curv=0$ and $\covd\proj=0$ is a gauge transform of a pair $(0,\proj)$ with $\proj\in\cP$, as in Proposition~\ref{prop:solutions}(2),(3). Perret's solutions are the case $\proj=0$.

On the pullback $(\conn,\proj\cdot\PH)$ of $(0,\proj)$ by $\PH$, in the frame $\theta$, we have $\conn=\PH^{-1}d\PH=(\partial_i\PH/\PH')\,dx^i$ and $\curv=0$, so the $2$-form of Theorem~\ref{thm:holonomy} is $\GFc(\conn_1,\conn_2)\,dx^1\wedge dx^2$ for every $\proj$. This is the pullback by $\PH$ of the left-invariant $2$-form of $\GFc$ on $\Diff$, which is closed, since $\GFc$ is a cocycle (Lemma~\ref{lem:cocycle}(1)), and exact, since $\Diff$ retracts onto $\rotK$ (Lemma~\ref{lem:reductions}(1)). So its integral depends only on $\PH$ along $\partial\base$. It need not vanish, although the value on $(0,\proj)$ itself is $0$, because gauge invariance (Proposition~\ref{prop:topaction}(2)) needs a closed base. For $\proj=0$ the boundary term is Polyakov's chiral induced-gravity action \cite[\S5]{Perret}, \cite{Polyakov87}.

On a closed base with $\eulernumber(\seif)\neq0$, $\onshell(N)\neq0$ (Theorem~\ref{thm:action}(1)), whereas a boundary term would vanish.
\end{proof}

\subsection{Existence}

\begin{theorem}[Existence; Wood \cite{Wood71}, Goldman \cite{Goldman88}]\label{thm:existence}
Let $\charge\neq0$ and $\eulernumber(\seif)\neq0$.
\begin{enumerate}
\item If $\eulerchar^{\mathrm{orb}}(\base)\ge0$, then there are no classical solutions on $\seif$.
\item If $\eulerchar^{\mathrm{orb}}(\base)<0$, then there are $\HN_N$-solutions on $\seif$ only if $N|\eulernumber(\seif)|\le-\eulerchar^{\mathrm{orb}}(\base)$. If $\base$ has cone points, this inequality is in general not sufficient. The exact criterion for the existence of $\HN_N$-solutions is Theorem~\ref{prop:strataorb}(4). Equality $N|\eulernumber(\seif)|=-\eulerchar^{\mathrm{orb}}(\base)$ holds for the Fuchsian solutions on $\pm\unitT\base$, and on $\pm\fibcov{N}$ whenever the Fuchsian group $\fuchs$ of $\base=\fuchs\backslash\Hyp$ lifts isomorphically to a subgroup $\fuchs_N\subset\HN_N$ (Example~\ref{ex:fuchsian}(2),(4)).
\item If $\seif=\Mgp{\genus}{p}$ with $p\neq0$, then there are $\HN_N$-solutions on $\seif$ if and only if $N|p|\le2\genus-2$.
\end{enumerate}
\end{theorem}
\begin{proof}
Every solution is an $\HN_N$-solution (Theorem~\ref{thm:complete}). Let $\holrepbar$ be the image of its holonomy in $\HN_N/\Z_N=\PSL$ (Proposition~\ref{prop:stab}(3)(b),(d)).

(3) The central rotations $\Z_N\subset\rotK$ of $\HN_N$ (Proposition~\ref{prop:stab}(3)(d)) act on $\Mgp{\genus}{p}$ in the rotation frames of Lemma~\ref{lem:maxcompact}(2), and they preserve $\ker\ehres$ and $\proj$. Since the base of $\Mgp{\genus}{p}$ has no cone points, $\Mgp{\genus}{p}/(\Z_N)=\Mgp{\genus}{Np}$ (Proposition~\ref{prop:fibrequotient}(2),(3)). The solution descends to an $\HN_1$-solution on $\Mgp{\genus}{Np}$ with holonomy $\holrepbar$, and $\eulernumber(\holrepbar)=Np$ (Definition~\ref{def:euorbrep}, Proposition~\ref{prop:eurepclassical}(2)). The Milnor--Wood inequality \cite[Thm.~1.1, p.~257]{Wood71} (Theorem~\ref{thm:milnorwood}(1)) gives $N|p|\le2\genus-2$, and for $\genus=0$, $\holrepbar$ is trivial, so there are no solutions. Conversely, let $\genus\ge2$. Goldman's theorem \cite[Thm.~B(i), p.~558]{Goldman88} (Theorem~\ref{thm:goldman}(1)) gives $\holrepbar$ with $\eulernumber(\holrepbar)=Np$, and it lifts to $\HN_N$ (Lemma~\ref{lem:lifting}(3)). The suspension of the lift is a circle bundle of Euler number $p$ (Proposition~\ref{prop:eucover}(3)), that is, $\Mgp{\genus}{p}$. Take $\proj=\projN{N}$ in its frames (Proposition~\ref{prop:solutions}(2),(3)).

(1), (2) Suppose first that $\piorb{\base,\basept}$ is finite, which covers every $\eulerchar^{\mathrm{orb}}(\base)>0$, for good and bad $\base$ (Theorem~\ref{thm:badorbifolds}(1),(3)). The finite image of the holonomy fixes a point of $\HN_N/\rotK\cong\Hyp$, so it is conjugate into $\rotK$ (Proposition~\ref{prop:stab}(3)(e)). Then transporting $\baseframe\rotK$, for a frame $\baseframe$ with $\proj_{\baseframe}=\projN{N}$ in which the holonomy lies in $\rotK$, gives a reduction to which $\conn$ reduces, and $\eulernumber(\seif)=0$ as in the first case of the proof of Theorem~\ref{thm:complete}.

Otherwise $\base$ is good with $\eulerchar^{\mathrm{orb}}(\base)\le0$, and it has a closed surface cover $\orbcov$ of some degree $m$ (Theorem~\ref{thm:badorbifolds}(2),(4)). The solution pulls back to the circle bundle $\orbcov^*\seif$, with $\eulernumber(\orbcov^*\seif)=m\,\eulernumber(\seif)$ (Proposition~\ref{prop:eucover}(2)). Then (3) and the Riemann--Hurwitz formula (Proposition~\ref{prop:orbcover}(1)) give $Nm|\eulernumber(\seif)|\le-m\,\eulerchar^{\mathrm{orb}}(\base)$, and for $\eulerchar^{\mathrm{orb}}(\base)=0$ this forces $\eulernumber(\seif)=0$.

The equalities in (2) are Example~\ref{ex:fuchsian}(2),(4). The inequality is not sufficient on $\brieskorn(2,3,5,7)$, with $\eulernumber=-1/210$ and $\eulerchar^{\mathrm{orb}}=-173/210$: $N=2$ satisfies it, but $\cM_2(\seif)=\emptyset$ by Corollary~\ref{cor:homologyspheres}(2). It is sufficient, for instance, on $\brieskorn(2,3,7)=\unitT\orbsphere{2,3,7}$ (Proposition~\ref{prop:sigma237}), where it allows only $N=1$, which occurs (Example~\ref{ex:fuchsian}(2)).
\end{proof}

\begin{remark}[Classical solutions and transverse foliations; Eisenbud--Hirsch--Neumann \cite{EHN}, Jankins--Neumann \cite{JankinsNeumann}, Naimi \cite{Naimi}]\label{rem:transverseexist}
A Seifert fibration admits a classical solution if and only if it admits a foliation transverse to the fibres. Which Seifert fibrations admit such a foliation is recalled in Remark~\ref{rem:realization}.
\end{remark}
\begin{proof}
For ``only if'': the connection of a classical solution is flat, so $\ker\ehres$ is a foliation transverse to the fibres (Proposition~\ref{prop:solutions}(6), Lemma~\ref{lem:frobenius}).

For $\eulernumber=0$ both sides hold. The base is good, since over $\orbsphere{p}$, and over $\orbsphere{p,q}$ with $p<q$, the sum $\sum_j\seifb_j/\seifa_j$ is not an integer \cite[p.~438]{Scott}. By Lemma~\ref{lem:euler}(1) the curvature $d\rotpart$ of an $S^1$-invariant connection form has integral $-2\pi\eulernumber=0$, so it is exact (Proposition~\ref{prop:orbpoincare}(4)), and a flat rotation connection exists. With a constant $\projconst$ it is a classical solution (Proposition~\ref{prop:solutions}(3), Proposition~\ref{prop:stab}(4)).

Conversely, suppose that $\seif$ has a foliation transverse to the fibres. Then it has one whose holonomy preserves a projective structure on the fibres, by \cite[Thm.~3.2, p.~649, and \S4, p.~655]{EHN} if the base has positive genus and by \cite[p.~155 and Thm.~1, p.~158]{Naimi} with \cite{JankinsNeumann} if it is a sphere. Such a foliation is a classical solution (Proposition~\ref{prop:solutions}(6)).
\end{proof}

\begin{remark}[Seifert volume]\label{rem:seifertvolume}
Let $\charge\neq0$, $\eulerchar^{\mathrm{orb}}(\base)<0$ and $\eulernumber(\seif)\neq0$. On an $\HN_N$-solution on $\seif$, $|\GV(\ker\ehres)|=4\pi^2|\eulernumber(\seif)|N^2\le4\pi^2\eulerchar^{\mathrm{orb}}(\base)^2/|\eulernumber(\seif)|$ (Theorems~\ref{thm:action}(2) and~\ref{thm:existence}(2)), with equality if and only if $N|\eulernumber(\seif)|=-\eulerchar^{\mathrm{orb}}(\base)$. For circle bundles over surfaces of genus greater than $1$ the inequality is \cite[Thm.~5, p.~663]{BrooksGoldman}. Equality holds on the Fuchsian solutions of Example~\ref{ex:fuchsian}(2),(4). The bound $4\pi^2\eulerchar^{\mathrm{orb}}(\base)^2/|\eulernumber(\seif)|$ is the volume of the $\Gcov$-structure of $\seif$ (Remark~\ref{rem:seifertvolumeformula}) \cite[p.~A14, Rem.~4]{JankinsNeumannLectures}, for circle bundles \cite[p.~652]{BrooksGoldman}. It is also the Seifert volume of $\seif$, which is the maximum of $|\mathrm{Vol}(\phi)|$ \cite[\S2.5]{DerbezWang} over the representations $\phi$ of $\pi_1(\seif)$ in the identity component of $\operatorname{Isom}\Gcov$ \cite[Thm.~1.1(1)]{DerbezWangCS}. For bases of positive genus this value of the maximum is also in \cite[Rem.~4.3]{DerbezWangCS}.
\end{remark}
\begin{proof}
The bound is the volume of the $\Gcov$-structure (Remark~\ref{rem:seifertvolumeformula}).

By \cite[\S2.5, Prop.~2.9]{DerbezWang} the maximum of $|\mathrm{Vol}(\phi)|$ is that of $|\GV(\phi)|$ over the $\phi:\pi_1(\seif)\to\PSL$ with torsion Euler class, where $\GV(\phi)$ is defined in \cite[\S2.5]{DerbezWang}. It equals the Godbillon--Vey invariant of $\foln$ when $\phi$ is the holonomy of a transversely projective foliation $\foln$ \cite[Rem.~2.6]{DerbezWang}, and it is multiplicative under finite covers by \cite[Prop.~2.9]{DerbezWang} and \cite[Thm.~1.1(4)]{DerbezWangCS}. The class $\seiffib$ of a regular fibre is central in $\pi_1(\seif)$, which is a central extension of $\piorb{\base,\basept}$ by it (Lemma~\ref{lem:pi1}(2)). If $\phi(\seiffib)\neq1$, the image of $\phi$ lies in the centralizer of $\phi(\seiffib)$, a one-parameter subgroup of $\PSL$. A lift of $\phi$ to $\operatorname{Isom}\Gcov$ then has image in the preimage of this subgroup in the identity component $\Gcov\times_\Z\R$. This preimage is isomorphic to $\R\times S^1$ if $\phi(\seiffib)$ is elliptic and to $\R^2$ otherwise. The continuous cohomology of both groups vanishes in degree $3$, so $\GV(\phi)=0$. Otherwise $\phi$ factors through some $\psrep:\piorb{\base,\basept}\to\PSL$. Pass to a closed surface cover of $\base$ (Theorem~\ref{thm:badorbifolds}(2),(4)). This multiplies $\eulernumber(\psrep)$, $\eulernumber(\seif)$ and $\GV(\phi)$ by the degree (Propositions~\ref{prop:eurepclassical}(3) and~\ref{prop:eucover}(2)). If $\eulernumber(\psrep)=0$, a lift of $\phi$ to $\Gcov$ factors through the surface group, so $\GV(\phi)=0$ \cite[Lem.~2.8]{DerbezWang}. If $\eulernumber(\psrep)\neq0$, then $\seif$ and the suspension of $\psrep$, with its fibres reversed if necessary, have a common fibrewise cover over the identity of the surface, the circle bundle whose Euler number is the sign of $\eulernumber(\seif)$ (Proposition~\ref{prop:fibrequotient}(2),(3), Lemma~\ref{lem:fixedbase}(2)), and the value $4\pi^2\eulernumber(\psrep)$ on the suspension \cite[Lem.~2.5]{DerbezWang} gives $\GV(\phi)=4\pi^2\eulernumber(\psrep)^2/\eulernumber(\seif)$. Now $|\eulernumber(\psrep)|\le-\eulerchar^{\mathrm{orb}}(\base)$ (Theorem~\ref{thm:milnorwood}(2)), with equality for the Fuchsian representation (Theorem~\ref{thm:uniformization}(2), Example~\ref{ex:fuchsian}(2), Propositions~\ref{prop:suspension}(3) and~\ref{prop:eurepclassical}(2)). Its pullback to $\pi_1(\seif)$ has torsion Euler class. Indeed, on the surface cover this class is a multiple of the pullback of the fundamental class of the surface, which is Poincar\'e dual to the fibre, and the fibre has finite order in $H_1$ since $\eulernumber(\seif)\neq0$ (Proposition~\ref{prop:H1}(2)). The pullback to a finite cover is injective on rational cohomology.
\end{proof}

%% file: paper1/figs/fig_eta.tex
\begin{tikzpicture}[>=Stealth,font=\small,leaf/.style={blue!60!black,thick},gap/.style={<->,red!70!black,thick}]
\draw[leaf] plot[smooth] coordinates {(0.000,0.000) (0.089,0.013) (0.177,0.026) (0.266,0.039) (0.354,0.052) (0.443,0.064) (0.532,0.076) (0.620,0.087) (0.709,0.098) (0.797,0.107) (0.886,0.116) (0.975,0.124) (1.063,0.131) (1.152,0.137) (1.241,0.142) (1.329,0.146) (1.418,0.148) (1.506,0.150) (1.595,0.150) (1.684,0.149) (1.772,0.147) (1.861,0.144) (1.949,0.139) (2.038,0.134) (2.127,0.127) (2.215,0.120) (2.304,0.111) (2.392,0.102) (2.481,0.092) (2.570,0.081) (2.658,0.070) (2.747,0.058) (2.835,0.045) (2.924,0.032) (3.013,0.019) (3.101,0.006) (3.190,-0.007) (3.278,-0.020) (3.367,-0.034) (3.456,-0.046) (3.544,-0.059) (3.633,-0.071) (3.722,-0.082) (3.810,-0.093) (3.899,-0.103) (3.987,-0.112) (4.076,-0.121) (4.165,-0.128) (4.253,-0.134) (4.342,-0.140) (4.430,-0.144) (4.519,-0.147) (4.608,-0.149) (4.696,-0.150) (4.785,-0.150) (4.873,-0.148) (4.962,-0.145) (5.051,-0.142) (5.139,-0.137) (5.228,-0.131) (5.316,-0.123) (5.405,-0.115) (5.494,-0.107) (5.582,-0.097) (5.671,-0.086) (5.759,-0.075) (5.848,-0.063) (5.937,-0.051) (6.025,-0.038) (6.114,-0.025) (6.203,-0.012) (6.291,0.001) (6.380,0.014) (6.468,0.028) (6.557,0.041) (6.646,0.053) (6.734,0.065) (6.823,0.077) (6.911,0.088) (7.000,0.099)};
\node[blue!60!black,anchor=west] at (7.080,0.099) {$h=t$};
\draw[leaf] plot[smooth] coordinates {(0.000,0.420) (0.089,0.439) (0.177,0.459) (0.266,0.478) (0.354,0.497) (0.443,0.515) (0.532,0.533) (0.620,0.551) (0.709,0.568) (0.797,0.584) (0.886,0.600) (0.975,0.615) (1.063,0.629) (1.152,0.642) (1.241,0.654) (1.329,0.665) (1.418,0.675) (1.506,0.684) (1.595,0.692) (1.684,0.699) (1.772,0.705) (1.861,0.709) (1.949,0.713) (2.038,0.716) (2.127,0.718) (2.215,0.719) (2.304,0.719) (2.392,0.718) (2.481,0.717) (2.570,0.715) (2.658,0.712) (2.747,0.709) (2.835,0.706) (2.924,0.703) (3.013,0.699) (3.101,0.696) (3.190,0.692) (3.278,0.689) (3.367,0.686) (3.456,0.684) (3.544,0.682) (3.633,0.680) (3.722,0.680) (3.810,0.680) (3.899,0.681) (3.987,0.683) (4.076,0.686) (4.165,0.690) (4.253,0.695) (4.342,0.701) (4.430,0.709) (4.519,0.718) (4.608,0.729) (4.696,0.740) (4.785,0.753) (4.873,0.768) (4.962,0.784) (5.051,0.801) (5.139,0.819) (5.228,0.839) (5.316,0.860) (5.405,0.882) (5.494,0.905) (5.582,0.929) (5.671,0.954) (5.759,0.980) (5.848,1.007) (5.937,1.035) (6.025,1.063) (6.114,1.092) (6.203,1.121) (6.291,1.150) (6.380,1.180) (6.468,1.210) (6.557,1.240) (6.646,1.269) (6.734,1.299) (6.823,1.328) (6.911,1.357) (7.000,1.386)};
\node[blue!60!black,anchor=west] at (7.080,1.386) {$h=t+\delta$};
\draw[leaf] plot[smooth] coordinates {(0.000,0.840) (0.089,0.865) (0.177,0.891) (0.266,0.916) (0.354,0.941) (0.443,0.966) (0.532,0.991) (0.620,1.015) (0.709,1.039) (0.797,1.062) (0.886,1.084) (0.975,1.106) (1.063,1.127) (1.152,1.147) (1.241,1.166) (1.329,1.185) (1.418,1.202) (1.506,1.219) (1.595,1.234) (1.684,1.249) (1.772,1.262) (1.861,1.275) (1.949,1.287) (2.038,1.298) (2.127,1.308) (2.215,1.317) (2.304,1.326) (2.392,1.334) (2.481,1.341) (2.570,1.348) (2.658,1.355) (2.747,1.361) (2.835,1.367) (2.924,1.373) (3.013,1.380) (3.101,1.386) (3.190,1.392) (3.278,1.399) (3.367,1.406) (3.456,1.414) (3.544,1.422) (3.633,1.431) (3.722,1.441) (3.810,1.452) (3.899,1.464) (3.987,1.478) (4.076,1.492) (4.165,1.507) (4.253,1.524) (4.342,1.543) (4.430,1.563) (4.519,1.584) (4.608,1.607) (4.696,1.631) (4.785,1.657) (4.873,1.684) (4.962,1.713) (5.051,1.743) (5.139,1.775) (5.228,1.808) (5.316,1.843) (5.405,1.879) (5.494,1.917) (5.582,1.955) (5.671,1.995) (5.759,2.036) (5.848,2.078) (5.937,2.121) (6.025,2.164) (6.114,2.209) (6.203,2.254) (6.291,2.300) (6.380,2.346) (6.468,2.392) (6.557,2.439) (6.646,2.486) (6.734,2.533) (6.823,2.580) (6.911,2.626) (7.000,2.673)};
\node[blue!60!black,anchor=west] at (7.080,2.673) {$h=t+2\delta$};
\draw[gap] (1.000,0.126) -- (0.961,0.613);
\node[red!70!black,anchor=east] at (0.900,0.369) {$\delta g$};
\draw[gap] (5.900,-0.056) -- (5.756,0.979);
\node[red!70!black,anchor=west] at (5.908,0.462) {$\delta g$};
\node[anchor=north] at (3.500,-0.400) {$\ehres=g\,dh$, \quad $\gvform\equiv d\log g$ modulo $\ehres$};
\end{tikzpicture}

%% file: paper1/figs/fig_hierarchy.tex
{\small
\begin{tabular}{@{}>{\centering\arraybackslash}m{3.6cm}@{}>{\centering\arraybackslash}m{0.7cm}@{}>{\centering\arraybackslash}m{2.6cm}@{}>{\centering\arraybackslash}m{0.7cm}@{}>{\centering\arraybackslash}m{3.6cm}@{}>{\centering\arraybackslash}m{0.7cm}@{}>{\centering\arraybackslash}m{2.6cm}@{}}
defined by a closed $1$-form & $\subset$ & transversely affine & $\subset$ & transversely projective & $\subset$ & all foliations\\[4pt]
\footnotesize $\gvform=0$, so $\GV=0$; rotation holonomy (Example~\ref{ex:product}) & &
\footnotesize $d\gvform=0$, so $\GV=0$ & &
\footnotesize $\GV$ can be nonzero (Example~\ref{ex:fuchsian}); the classical solutions (Proposition~\ref{prop:solutions}(6)) & &
\footnotesize $\GV$ varies continuously \cite{Thurston72}
\end{tabular}}

%% file: paper1/figs/fig_weakstable.tex
\begin{tikzpicture}[scale=1.4,>={Stealth[length=4.6pt,width=3.6pt]}]
\draw[line width=0.6pt] (-3.900,0) -- (3.900,0) node[right] {$\partial\Hyp$};
\draw[blue!60!black!35,line width=0.4pt] (-3.450,0) -- (-3.450,3.000);
\draw[blue!60!black!35,line width=0.4pt] (-2.950,0) -- (-2.950,3.000);
\draw[blue!60!black!35,line width=0.4pt] (-2.450,0) -- (-2.450,3.000);
\draw[blue!60!black,line width=0.8pt,->] (-3.450,0.450) -- (-3.450,0.770);
\draw[blue!60!black,line width=0.8pt,->] (-3.450,1.150) -- (-3.450,1.470);
\draw[blue!60!black,line width=0.8pt,->] (-3.450,1.850) -- (-3.450,2.170);
\draw[blue!60!black,line width=0.8pt,->] (-3.450,2.550) -- (-3.450,2.870);
\draw[blue!60!black,line width=0.8pt,->] (-2.950,0.450) -- (-2.950,0.770);
\draw[blue!60!black,line width=0.8pt,->] (-2.950,1.150) -- (-2.950,1.470);
\draw[blue!60!black,line width=0.8pt,->] (-2.950,1.850) -- (-2.950,2.170);
\draw[blue!60!black,line width=0.8pt,->] (-2.950,2.550) -- (-2.950,2.870);
\draw[blue!60!black,line width=0.8pt,->] (-2.450,0.450) -- (-2.450,0.770);
\draw[blue!60!black,line width=0.8pt,->] (-2.450,1.150) -- (-2.450,1.470);
\draw[blue!60!black,line width=0.8pt,->] (-2.450,1.850) -- (-2.450,2.170);
\draw[blue!60!black,line width=0.8pt,->] (-2.450,2.550) -- (-2.450,2.870);
\node[blue!60!black] at (-2.950,3.300) {leaf of $\infty$};
\draw[red!70!black!35,line width=0.4pt] (1.200,0) arc[start angle=0,end angle=180,radius=1.550];
\draw[red!70!black!35,line width=0.4pt] (1.200,0) arc[start angle=0,end angle=180,radius=0.900];
\draw[red!70!black!35,line width=0.4pt] (1.200,0) arc[start angle=0,end angle=180,radius=0.500];
\draw[red!70!black!35,line width=0.4pt] (2.200,0) arc[start angle=0,end angle=180,radius=0.500];
\draw[red!70!black!35,line width=0.4pt] (3.400,0) arc[start angle=0,end angle=180,radius=1.100];
\draw[red!70!black!35,line width=0.4pt] (1.200,0) -- (1.200,3.000);
\draw[red!70!black,line width=0.8pt,->] (-1.755,0.655) -- (-1.620,0.945);
\draw[red!70!black,line width=0.8pt,->] (-1.005,1.405) -- (-0.715,1.540);
\draw[red!70!black,line width=0.8pt,->] (0.051,1.497) -- (0.360,1.414);
\draw[red!70!black,line width=0.8pt,->] (-0.437,0.516) -- (-0.254,0.778);
\draw[red!70!black,line width=0.8pt,->] (0.222,0.897) -- (0.540,0.924);
\draw[red!70!black,line width=0.8pt,->] (0.879,0.689) -- (1.124,0.484);
\draw[red!70!black,line width=0.8pt,->] (0.267,0.250) -- (0.427,0.527);
\draw[red!70!black,line width=0.8pt,->] (0.656,0.498) -- (0.975,0.526);
\draw[red!70!black,line width=0.8pt,->] (2.133,0.250) -- (1.973,0.527);
\draw[red!70!black,line width=0.8pt,->] (1.744,0.498) -- (1.425,0.526);
\draw[red!70!black,line width=0.8pt,->] (3.297,0.465) -- (3.162,0.755);
\draw[red!70!black,line width=0.8pt,->] (2.765,0.997) -- (2.475,1.132);
\draw[red!70!black,line width=0.8pt,->] (2.015,1.063) -- (1.706,0.980);
\draw[red!70!black,line width=0.8pt,->] (1.200,2.600) -- (1.200,2.280);
\draw[red!70!black,line width=0.8pt,->] (1.200,1.900) -- (1.200,1.580);
\draw[red!70!black,line width=0.8pt,->] (1.200,1.200) -- (1.200,0.880);
\fill[red!70!black] (1.200,0) circle (1.7pt) node[below=1pt] {$p$};
\node[red!70!black] at (2.700,3.300) {leaf of $p$};
\end{tikzpicture}

%% file: paper1/s6_moduli.tex
\section{The moduli space and the Hessian}\label{sec:moduli}

If the Seifert Euler number of $\seif$ is nonzero, every classical solution is an $\HN_N$-solution for a unique $N\ge1$ (Theorem~\ref{thm:complete}), where $\HN_N$ is the stabilizer of the constant $\projN{N}$. The moduli space $\cM(\seif)$ of solutions modulo gauge is then the disjoint union of the strata $\cM_N(\seif)$, the sets of classes of $\HN_N$-solutions. The strata are described by holonomy representations. The tangent space of a stratum is the first cohomology of the deformation complex, which is the radical of the Hessian $\hess$ of the Perret action $\PerretAction$ modulo infinitesimal gauge transformations.

The central charge $\charge$ is nonzero throughout this section. The deformation complex and the Hessian are defined also when the Seifert Euler number vanishes. That case has additional stabilizer types and is treated in Section~\ref{sec:euzero}.

\subsection{Euler numbers of representations and the strata}\label{sec:strata}

For $\eulernumber(\seif)\neq0$, a nonempty stratum $\cM_N(\seif)$ is a finite covering of a space of conjugacy classes of homomorphisms from the orbifold fundamental group $\piorb{\base}$ to $\PSL=\HN_N/\Z_N$, with Euler number and conjugacy classes at the cone points prescribed by the Seifert data. The facts on representation spaces used here are collected in Appendix~\ref{app:seifert}.

\begin{definition}[Euler numbers of representations]\label{def:eurep}
Let $\base$ be a closed oriented $2$-orbifold, let $\basept\in\base$ be a point that is not a cone point, and identify $\PSL$ with $\HN_1\subset\Diff$ (Proposition~\ref{prop:stab}(3)(f)).
\begin{enumerate}
\item If $\base$ is good, the \emph{Euler number} $\eulernumber(\holrep)\in\Q$ of a homomorphism $\holrep:\piorb{\base,\basept}\to\Homeo$ is that of Definition~\ref{def:euorbrep}.
\item If $\base$ is good, $\Homeu{e}{\piorb{\base,\basept}}$ is the set of homomorphisms $\psrep:\piorb{\base,\basept}\to\PSL$ with $\eulernumber(\psrep)=e$. The group $\PSL$ acts on it by conjugation.
\item If $\eulerchar^{\mathrm{orb}}(\base)<0$, then $\Teich(\base)$ is the Teichm\"uller space of $\base$. For a closed oriented surface $\surf{\genus}$ of genus $\genus\ge2$, $\Teich_\genus=\Teich(\surf{\genus})$.
\end{enumerate}
\end{definition}
By Definition~\ref{def:euorbrep} the Euler number does not depend on the finite manifold cover used to define it, and if the suspension of $\holrep$ is a Seifert fibration $Y$, then $\eulernumber(\holrep)=\eulernumber(Y)$ (Proposition~\ref{prop:eurepclassical}(2)). It is invariant under conjugation in $\Homeo$, and it is locally constant on $\Hom(\piorb{\base,\basept},\PSL)$, being continuous (Proposition~\ref{prop:liftedproduct}) with values in $\frac1{\operatorname{lcm}(\seifa_j)}\Z$ (Proposition~\ref{prop:eurepclassical}(1)).

\begin{lemma}[Non-elementary holonomy]\label{lem:nonelementary}
Let $\charge\neq0$, let $\seif\to\base$ be a Seifert fibration with $\eulernumber(\seif)\neq0$, and let $(\conn,\proj)$ be an $\HN_N$-solution on $\seif$ (Definition~\ref{def:HNsolution}) with holonomy representation $\holrep=\holrep_{\conn,\baseframe}$, where $\baseframe$ is a frame over a point $\basept$ that is not a cone point and $\proj_{\baseframe}=\projN{N}$ (Definitions~\ref{def:holrep}, \ref{def:stabilizer}). Let $\holrepbar$ be the image of $\holrep$ in $\HN_N/(\Z_N)=\PSL$ (Proposition~\ref{prop:stab}(3)(b),(d)).
\begin{enumerate}
\item $\holrepbar$ is non-elementary: its image fixes no point of the hyperbolic plane $\Hyp$ and no point or pair of points of $\R P^1$.
\item The image of $\holrepbar$ is Zariski dense in $\PSL$.
\item The centralizer of the image of $\holrepbar$ in $\PSL$ is trivial.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Suppose the image fixes a point of $\Hyp=\PSL/\PSO$. After conjugation, $\holrep$ takes values in $\rotK$, the preimage of $\PSO$ (Proposition~\ref{prop:stab}(3)(e)). Transporting $\baseframe\rotK$ gives a reduction to which $\conn$ reduces, a flat rotation connection, so $d\rotpart=0$ and $\eulernumber(\seif)=0$ (Lemma~\ref{lem:euler}(1)), as in the first case of the proof of Theorem~\ref{thm:complete}. Suppose it fixes a point or a pair of points of $\R P^1$. Then $\holrep$ preserves the preimage of this set under the circle covering $\theta\mapsto N\theta/2$ (Proposition~\ref{prop:stab}(3)(b)), which has $N$ or $2N$ points in the fibre. The leaves of $\ker\ehres$ through them form a closed surface transverse to the fibres, and $\eulernumber(\seif)=0$ (Lemma~\ref{lem:transverse}(3)).

(2) A subgroup of $\PSL$ with proper Zariski closure is finite, or fixes a point or a pair of points of $\C P^1$, since the proper algebraic subgroups of $\PSLC$ are finite or lie in a Borel subgroup or in the normalizer of a torus \cite[Thm.~4.29]{vanderPutSinger}. A finite subgroup fixes a point of $\Hyp$ (Lemma~\ref{lem:centralfibre}(1)). Real matrices preserve $\R P^1$ and $\Hyp$, and they commute with complex conjugation. So a fixed non-real point gives a fixed point of $\Hyp$, itself or its conjugate. If exactly one member of a preserved pair is real, that member is fixed. If both members are non-real, replace each member outside $\Hyp$ by its conjugate. This gives a preserved set of one or two points of $\Hyp$, and its one point, or the midpoint of the geodesic segment joining its two points, is fixed. These cases, and those of a fixed real point and of a preserved pair of real points, are excluded by (1).

(3) The centralizer of a subgroup is the centralizer of its Zariski closure, here $\PSL$, whose centre is trivial.
\end{proof}

\begin{proposition}[The strata]\label{prop:strata}
Let $\charge\neq0$, let $\seif=\Mgp{\genus}{p}$, $p\neq0$, be the oriented circle bundle of Euler number $p$ over a closed oriented surface $\surf{\genus}$ of genus $\genus$ (Definition~\ref{def:eu}(2)), let $N\ge1$, let $\cM_N(\seif)$ be the moduli space of $\HN_N$-solutions (Definition~\ref{def:HNsolution}), and take $\baseframe$ as in Definition~\ref{def:holrep} with $\proj_{\baseframe}=\projN{N}$. For a homomorphism $\holrep:\pi_1\surf{\genus}\to\HN_N$, let $\holrepbar$ be its image under $\HN_N\to\HN_N/(\Z_N)=\HN_1=\PSL$.
\begin{enumerate}
\item $(\conn,\proj)\mapsto\holrep_{\conn,\baseframe}$ induces a bijection from $\cM_N(\seif)$ onto $\{\holrep\in\Hom(\pi_1\surf{\genus},\HN_N):\eulernumber(\holrepbar)=Np\}/\HN_N$, with $\HN_N$ acting by conjugation.
\item The map $\holrep\mapsto\holrepbar$ makes $\cM_N(\seif)$ a principal bundle
\[
\cM_N(\seif)\to\Homeu{Np}{\pi_1\surf{\genus}}/\PSL
\]
with structure group $(\Z_N)^{2\genus}=\Hom(\pi_1\surf{\genus},\Z_N)$, acting through the centre $\Z_N$ of $\HN_N$.
\item If $N|p|\le2\genus-2$, then $\Homeu{Np}{\pi_1\surf{\genus}}/\PSL$ is a nonempty connected smooth manifold of dimension $6\genus-6$ (Theorem~\ref{thm:goldman}(1),(2)).
\item If $N|p|=2\genus-2$, then $\Homeu{Np}{\pi_1\surf{\genus}}/\PSL$ consists of discrete faithful representations and is diffeomorphic to $\Teich_\genus$, a cell (Theorem~\ref{thm:goldman}(4)). The bundle of (2) is then trivial, and $\cM_N(\seif)$ is the disjoint union of $N^{2\genus}$ copies of $\Teich_\genus$. For $N=2$ the copies are labelled by the spin structures of $\surf{\genus}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Apply Proposition~\ref{prop:solutions}(2),(5) with $\proj_{\baseframe}=\projN{N}$, whose stabilizer is $\HN_N$ (Definition~\ref{def:stabilizer}): $\cM_N(\seif)$ is the set of classes of $\holrep:\pi_1\surf{\genus}\to\HN_N$ whose suspension is $\Mgp{\genus}{p}$. The suspension of $\holrep$ is a fibrewise $N$-fold cover of that of $\holrepbar$, the quotient by the central rotations (Proposition~\ref{prop:stab}(3)(d)), so $\eulernumber(\holrepbar)=N\eulernumber(\holrep)$ (Proposition~\ref{prop:eucover}(3)), and circle bundles over $\surf{\genus}$ with the same Euler number are isomorphic over $\mathrm{id}_{\surf{\genus}}$ (Lemma~\ref{lem:fixedbase}(2)).

This bijection is a homeomorphism for the quotient topology of Definition~\ref{def:action}(4). In the fixed fibre over $\basept$, choose normalized Hill solutions depending smoothly on $\proj_{\baseframe}$, with angle function $\anglefn_N=N\theta/2$ at $\projN{N}$. On the orbit of $\projN{N}$ their angle functions satisfy $\anglefn(\theta+2\pi)=\anglefn(\theta)+N\pi$ (Proposition~\ref{prop:stab}(2)). The diffeomorphism $\diffeo=2\anglefn/N$ therefore depends continuously in $C^\infty$ on $\proj_{\baseframe}$ and satisfies $\proj_{\baseframe}=\projN{N}\cdot\diffeo$ (Lemma~\ref{lem:angle}(1),(2)). It gives a local section of $\Diff\to\HN_N\backslash\Diff$ in this one fibre. Normalizing the pairs of Proposition~\ref{prop:solutions}(5) by this section reduces their quotient to conjugation by $\HN_N$. The inverse into solutions is the local suspension construction in that proposition. The same argument applies with cone points, and the constructions are smooth for smooth finite-dimensional families.

(2) The lifts of $\holrepbar$ to $\HN_N$ exist if and only if $N\mid\eulernumber(\holrepbar)$, and they form a torsor under $\Hom(\pi_1\surf{\genus},\Z_N)$ (Lemma~\ref{lem:lifting}(2),(3)). The action on classes is free: if $\chi\holrep=h\holrep h^{-1}$, then the image of $h$ centralizes $\holrepbar$, so it is trivial (Lemma~\ref{lem:nonelementary}(3)), $h$ is central and $\chi=1$. Lifting the images of generators locally preserves the relation because its error lies in the discrete centre. Local slices for the free proper $\PSL$-action on these non-elementary representations give the asserted covering on conjugacy classes.

(3) This is Theorem~\ref{thm:goldman}(1),(2) with $e=Np$, as $1\le N|p|\le2\genus-2$ forces $\genus\ge2$.

(4) By Theorem~\ref{thm:goldman}(4), $\Teich_\genus$ is a cell, so the finite covering of (2) is trivial, with $N^{2\genus}$ sheets. For $N=2$ the lifts to $\HN_2\cong\SL$ are the spin structures (Lemma~\ref{lem:lifting}(4)).
\end{proof}

\begin{lemma}[Reversing the fibres]\label{lem:reversefibres}
Let $\charge\neq0$, let $\seif\to\base$ be a Seifert fibration, and let $-\seif$ be $\seif$ with the orientation of the fibres reversed. Then $\eulernumber(-\seif)=-\eulernumber(\seif)$ (Proposition~\ref{prop:orientationreversal}(1)). For every $N\ge1$, keeping the plane field $\ker\ehres$ and the fibrewise projective structure (in local frames, the substitution $\theta\mapsto-\theta$) induces a homeomorphism $\cM_N(\seif)\to\cM_N(-\seif)$.
\end{lemma}
\begin{proof}
Let $\iota(\theta)=-\theta$. The map $q\mapsto q\circ\iota$ identifies the frame bundles of $\seif$ and $-\seif$, and it intertwines the actions of $\Diff$ through the automorphism $\diffeo\mapsto\iota\diffeo\iota$. The vertical diffeomorphisms are the same, so $\Aut(\frameQ)$ is unchanged. In frames, $\conn_i(x,\theta)\,\partial_\theta\mapsto-\conn_i(x,-\theta)\,\partial_\theta$, with the same $\ker\ehres$, and $\proj(x,\theta)\mapsto\proj(x,-\theta)$, as in Example~\ref{ex:fuchsian}(4). The map $\vfX\mapsto-\vfX\circ\iota$ is an automorphism of $\Vect$ for the bracket $\vfX'\vfY-\vfX\vfY'$, $\Schw(\iota\diffeo\iota)=\Schw(\diffeo)\circ\iota$, so the Schwarzian law is equivariant (Definition~\ref{def:projective}(2)), and $\coad_{\proj\circ\iota}(-\vfX\circ\iota)=(\coad_\proj\vfX)\circ\iota$. So $\curv=0$ and $\covd\proj=0$ are preserved (Proposition~\ref{prop:eom}(2)), and gauge orbits go to gauge orbits. Finally $\projN{N}\circ\iota=\projN{N}$ and $\iota\HN_N\iota=\HN_N$, so $\HN_N$-solutions go to $\HN_N$-solutions. The map on fields is continuous, and its inverse is the same construction for $-\seif$, so the induced map is a homeomorphism for the quotient topologies.
\end{proof}

{\setlength{\emergencystretch}{1em}%
\begin{definition}[Cone data of the strata]\label{def:stratumdata}
Let $\seif=\seifmodel{\genus}{(\seifa_1,\seifb_1),\allowbreak\dots,\allowbreak(\seifa_\nexc,\seifb_\nexc)}\to\base$ (Definition~\ref{def:seifert}) with $\eulernumber(\seif)<0$, cone points $\seifx_j$ and local invariants $\seifnu_j$ (Lemma~\ref{lem:seifertlocal}), let $\basept\in\base$ be a point that is not a cone point, and let $N\ge1$.
\begin{enumerate}
\item $\stratrot[N]{j}\in[0,1)$ is the fractional part of $N\seifnu_j/\seifa_j$.
\item $\stratn[N]$ is the number of $j$ with $\seifa_j\nmid N$.
\item $\stratm[N]=N|\eulernumber(\seif)|+\sum_j\stratrot[N]{j}$. It is an integer.
\item $\stratbase{N}$ is the closed $2$-orbifold with underlying surface $\baseund$ and a cone point of order $\seifa_j/\gcd(\seifa_j,N)$ at $\seifx_j$ for each $j$ with $\seifa_j\nmid N$.
\item If $\stratbase{N}$ is a good orbifold (Definition~\ref{def:orbcover}(2)), $\stratrep{N}{\seif}$ is the set of
\[
\psrep\in\Homeu{N\eulernumber(\seif)}{\piorb{\stratbase{N},\basept}}
\]
(Definition~\ref{def:eurep}) such that, for each $j$ with $\seifa_j\nmid N$, $\psrep(\coneloop{j})$ is conjugate to the rotation $\rot_{2\pi\stratrot[N]{j}}\in\rotK\subset\HN_1=\PSL$ (Definition~\ref{def:circle}), modulo conjugation by $\PSL$, with the quotient topology. Here $\coneloop{j}$ are the generators of Lemma~\ref{lem:pi1orb}.
\end{enumerate}
\end{definition}}
\begin{proof}[Proof of the claim in (3)]
We have $N|\eulernumber(\seif)|=N\sum_j\seifb_j/\seifa_j$ (Definition~\ref{def:eu}(1)) and $\stratrot[N]{j}\equiv N\seifnu_j/\seifa_j\equiv-N\seifb_j/\seifa_j\pmod1$. Since $\gcd(\seifnu_j,\seifa_j)=1$, the denominator of $\stratrot[N]{j}$ is $\seifa_j/\gcd(\seifa_j,N)$, the cone order of $\stratbase{N}$ at $\seifx_j$.
\end{proof}
If $\stratbase{N}$ is bad, then $\genus=0$ and $\stratn[N]\in\{1,2\}$ (Theorem~\ref{thm:badorbifolds}(1)), and $\stratrep{N}{\seif}$ is not defined. In that case $\stratm[N]\ge1>2\genus-2+\stratn[N]$, as $\stratm[N]$ is a positive integer, and Theorem~\ref{prop:strataorb}(4) gives $\cM_N(\seif)=\emptyset$.

\begin{theorem}[Orbifold bases; Mondello \cite{Mondello}, Nasatyr--Steer \cite{NasatyrSteer}, Deroin--Tholozan \cite{DeroinTholozan}, Weil \cite{Weil64}]\label{prop:strataorb}
Let $\charge\neq0$, let $\seif=\seifmodel{\genus}{(\seifa_1,\seifb_1),\allowbreak\dots,\allowbreak(\seifa_\nexc,\seifb_\nexc)}\to\base$ with $\eulernumber(\seif)<0$ (for $\eulernumber(\seif)>0$ see Lemma~\ref{lem:reversefibres}), let $N\ge1$, take $\basept$ and $\baseframe$ as in Definition~\ref{def:holrep} with $\proj_{\baseframe}=\projN{N}$, and let $\stratrot[N]{j}$, $\stratn[N]$, $\stratm[N]$, $\stratbase{N}$ and, when $\stratbase{N}$ is good, $\stratrep{N}{\seif}$ be as in Definition~\ref{def:stratumdata}. For a homomorphism $\holrep:\piorb{\base,\basept}\to\HN_N$, let $\holrepbar$ be its image in $\HN_N/(\Z_N)=\PSL$.
\begin{enumerate}
\item Suppose that $\base$ is good. Then $(\conn,\proj)\mapsto\holrep_{\conn,\baseframe}$ induces a homeomorphism from $\cM_N(\seif)$ onto the set of the homomorphisms $\holrep:\piorb{\base,\basept}\to\HN_N$ with $\eulernumber(\holrepbar)=N\eulernumber(\seif)$ that satisfy the cone condition of $\seif$ (Definition~\ref{def:holrep}(3)), modulo conjugation by $\HN_N$, with the quotient topology. If $\base$ is bad, no homomorphism satisfies the cone condition, and $\cM_N(\seif)$ is empty.
\item For such $\holrep$ and each $j$ with $\seifa_j\mid N$, $\holrep(\coneloop{j})$ lies in the centre $\Z_N$ of $\HN_N$. For each $j$ with $\seifa_j\nmid N$, $\holrepbar(\coneloop{j})$ is conjugate in $\PSL=\HN_1$ to the rotation $\rot_{2\pi\stratrot[N]{j}}$.
\item For such $\holrep$, the orbifold $\stratbase{N}$ is good, $\holrepbar$ factors through $\piorb{\stratbase{N},\basept}$, and its class lies in $\stratrep{N}{\seif}$.
\item $\cM_N(\seif)$ is nonempty if and only if $\stratm[N]\le2\genus-2+\stratn[N]$.
\item If $\cM_N(\seif)\neq\emptyset$, the map $\holrep\mapsto\holrepbar$ makes $\cM_N(\seif)$ a principal bundle over $\stratrep{N}{\seif}$ with structure group $\Hom(\pi_1\baseund,\Z_N)\cong(\Z_N)^{2\genus}$, acting through the centre of $\HN_N$.
\item If $\cM_N(\seif)\neq\emptyset$, then $\stratrep{N}{\seif}$ is one connected component of the space of homomorphisms $\pi_1(\baseund\setminus\{\seifx_j:\seifa_j\nmid N\},\basept)\to\PSL$ that send each $\coneloop{j}$ into the conjugacy class of $\rot_{2\pi\stratrot[N]{j}}$, modulo conjugation.
\item If $\cM_N(\seif)\neq\emptyset$, then $\stratrep{N}{\seif}$ is a smooth manifold of dimension $6\genus-6+2\stratn[N]$, diffeomorphic to the total space of an affine bundle of complex rank $\genus-1+\stratm[N]$ over the symmetric product $\Sym^{2\genus-2+\stratn[N]-\stratm[N]}(\baseund)$, where $\baseund$ is given a complex structure.
\item If $\genus=0$ and $\cM_N(\seif)\neq\emptyset$, the map of (5) is a diffeomorphism $\cM_N(\seif)\to\stratrep{N}{\seif}$.
\item If $\cM_N(\seif)\neq\emptyset$, then $\cM_N(\seif)$ is compact if and only if $\genus=0$ and $\stratm[N]=1$.
\item If $\genus=0$, $\stratm[N]=1$ and $\stratn[N]\ge3$, then $\cM_N(\seif)$ is diffeomorphic to $\C P^{\stratn[N]-3}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(2) Let $\holrep$ satisfy the cone condition. The rotation $\rot_u\in\rotK\subset\HN_N$ is the class of $\rtil_{Nu/2}$ (Proposition~\ref{prop:stab}(3)(a)), with $\PSL$-rotation number $Nu/2\pi\bmod1$. An element of $\HN_N$ of finite order is conjugate into $\rotK$. Its image fixes a point of $\Hyp$ (Lemma~\ref{lem:centralfibre}(1)), so it is conjugate into $\PSO$, whose preimage is $\rotK$ (Proposition~\ref{prop:stab}(3)(e)). The cone condition fixes the $\HN_N$-class of $\holrep(\coneloop{j})$ as that of $\rot_{2\pi\seifnu_j/\seifa_j}$, whose image has rotation number $\stratrot[N]{j}$. If $\seifa_j\mid N$, then $\rot_{2\pi\seifnu_j/\seifa_j}$ is a rotation through a multiple of $2\pi/N$, which is central (Proposition~\ref{prop:stab}(3)(d)).

Since $\seifnu_j$ is coprime to $\seifa_j$, the order of $\holrepbar(\coneloop{j})$ is $\seifa_j/\gcd(\seifa_j,N)$. Thus $\holrepbar$ factors through $\piorb{\stratbase{N},\basept}$ by Lemma~\ref{lem:pi1orb}. These orders exclude both bad orbifolds of Theorem~\ref{thm:badorbifolds}(1). On the sphere with one cone point the generator is trivial, and on the sphere with two cone points the generators are inverses and their images have equal orders.

(1) Suppose first that $\eulerchar^{\mathrm{orb}}(\base)<0$. By Proposition~\ref{prop:solutions}(1),(2),(5), with $\proj_{\baseframe}=\projN{N}$ and $\Stab(\projN{N})=\HN_N$, holonomies satisfy the cone condition, and a homomorphism $\holrep$ with the cone condition is a holonomy of $\seif$ if and only if its suspension $Y$ is isomorphic to $\seif$ over $\mathrm{id}_\base$. Here $Y$ is a Seifert fibration with the local invariants $\seifnu_j$ (Proposition~\ref{prop:suspension}(1),(2)). The product foliation and the constant $\projN{N}$ define an $\HN_N$-solution on $Y$ (Proposition~\ref{prop:solutions}(2),(3)), and $\Z_N$ acts on $Y$ by rotations in the rotation frames of Lemma~\ref{lem:maxcompact}(2). Let $F$ be the map of universal orbifold covers in the proof of Proposition~\ref{prop:eurepclassical}(5), for $\holrepbar$. The map $(z,\theta)\mapsto(F(z),N\theta)$ identifies $Y/(\Z_N)$ with the suspension of the factored representation over $\stratbase{N}$, whose Euler number is therefore $N\eulernumber(Y)$ (Proposition~\ref{prop:fibrequotient}(2)). Hence $\eulernumber(\holrepbar)=N\eulernumber(Y)$ (Proposition~\ref{prop:eurepclassical}(2),(5)). As $Y$ and $\seif$ lie over the same base with the same $\seifnu_j$, $Y\cong\seif$ over $\mathrm{id}_\base$ if and only if $\eulernumber(\holrepbar)=N\eulernumber(\seif)$ (Lemma~\ref{lem:fixedbase}(2), Theorem~\ref{thm:seifertclass}(2)). The bijection is a homeomorphism by the normalization in a fixed fibre in the proof of Proposition~\ref{prop:strata}(1), which applies with cone points. If $\eulerchar^{\mathrm{orb}}(\base)\ge0$, both sides are empty. There are no solutions (Theorem~\ref{thm:existence}(1)). For good $\base$, $\eulernumber(\holrepbar)=0$, by Theorem~\ref{thm:badorbifolds}(3) and Proposition~\ref{prop:eurepclassical}(4) if $\eulerchar^{\mathrm{orb}}(\base)>0$, and by Theorems~\ref{thm:badorbifolds}(4) and~\ref{thm:milnorwood}(2) if $\eulerchar^{\mathrm{orb}}(\base)=0$. For bad $\base$, $\piorb{\base}$ is trivial or, when $\base$ is the sphere with two cone points of orders $p\neq q$, isomorphic to $\Z_{\gcd(p,q)}$ (Lemma~\ref{lem:pi1orb}), so $\holrep(\coneloop{j})$ cannot have order $\seifa_j$ for every $j$.

(3) The factorization above, the Euler number in (1), which is the same over $\base$ and over $\stratbase{N}$ (Proposition~\ref{prop:eurepclassical}(5)), and the conjugacy classes in (2) give the conditions of Definition~\ref{def:stratumdata}(5).

When $\stratbase{N}$ is good, every $\psrep\in\stratrep{N}{\seif}$ lifts to such a $\holrep$, uniquely if $\genus=0$. Indeed, for each $j$, $\psrep(\coneloop{j})$ and the image of $\rot_{2\pi\seifnu_j/\seifa_j}$ both have rotation number $\stratrot[N]{j}$, so they are conjugate in $\PSL$, and lifting a conjugator gives a lift of $\psrep(\coneloop{j})$ to $\HN_N$ conjugate to $\rot_{2\pi\seifnu_j/\seifa_j}$. It is the only such lift, since another lift differs by $\rot_{2\pi k/N}$ with $k\not\equiv0\pmod N$, which changes the rotation number. The lifts of $\psrep(\gena{i})$ and $\psrep(\genb{i})$ are free. For the relation, let $\tilde g_j\in\Gcov$ be the lift of $\psrep(\coneloop{j})$ with translation number $\stratrot[N]{j}\in[0,1)$. By the lifted product formula (Proposition~\ref{prop:liftedproduct}), $\prod_i[\tilde u_i,\tilde v_i]\,\tilde g_1\cdots\tilde g_\nexc=\rtil_\pi^{\,m}$ with $m=\sum_j\stratrot[N]{j}-\eulernumber(\psrep)=\stratm[N]$. The chosen lift of $\coneloop{j}$ is the image of $\tilde g_j\rtil_\pi^{q_j}$, with $q_j=N\seifnu_j/\seifa_j-\stratrot[N]{j}\in\Z$, and
\[
\stratm[N]+\sum_jq_j=N\sum_j(\seifnu_j+\seifb_j)/\seifa_j\in N\Z ,
\]
so the relation holds in $\HN_N=\Gcov/\langle\rtil_{N\pi}\rangle$. Pairs with $\seifa_j=1$ have $\coneloop{j}=1$ and chosen lift $\rtil_\pi^{N\seifnu_j}=1$ in $\HN_N$.

(4) If $2\genus-2+\stratn[N]\le0$, the inequality fails, since $\stratm[N]\ge1$, and $\cM_N(\seif)$ is empty. Indeed, a solution would give a representation $\psrep$ as in (3). The group $\piorb{\stratbase{N}}$ is finite or $\Z^2$, so the image of $\psrep$ is abelian and lies in a one-parameter subgroup, as centralizers in $\PSL$ are connected. Its lifts commute, and the lifted product formula gives $\eulernumber(\psrep)=0\neq N\eulernumber(\seif)$. Otherwise apply Theorem~\ref{thm:relreps}(1) to $\stratbase{N}$, with $r=(\stratrot[N]{j})_{\seifa_j\nmid N}$ and $m=\stratm[N]$, and lift the representation as above.

(5) The lifts with the cone condition form a torsor under the homomorphisms $\piorb{\base}\to\Z_N$ that kill every $\coneloop{j}$, that is, under $\Hom(\pi_1\baseund,\Z_N)$. The action on classes is free by Lemma~\ref{lem:nonelementary}(3), as in Proposition~\ref{prop:strata}(2). Locally lift the images of the generators through $\HN_N\to\PSL$. The relations and the cone conditions persist because their errors lie in the discrete centre. Local slices for the free proper $\PSL$-action on the non-elementary representations then give a covering on conjugacy classes. Its smooth structure agrees with the quotient topology by the homeomorphism of (1), and the local suspension construction represents smooth families by smooth fields. (8) is the case $\genus=0$, in which the group is trivial.

(6), (7), (9), (10) These follow from Theorem~\ref{thm:relreps}(2),(3) (\cite[Thm.~2.19(b),(c), Cors.~3.20 and~4.17]{Mondello}, \cite[Prop.~6.13]{NasatyrSteer}, \cite[Thm.~4]{DeroinTholozan}), with $\stratrep{N}{\seif}=\Rep[{\stratm[N]}]{\stratbase{N}}{r}$. The integer $m$ is locally constant, so this is a component, and smoothness and compactness pass through the finite covering of (5). Weil's count \cite{Weil64} (Proposition~\ref{prop:weil}) gives the dimension $6\genus-6+2\stratn[N]$, a central $\holrep(\coneloop{j})$ contributing $0$.
\end{proof}
Without cone points, on $\Mgp{\genus}{p}$ with $p<0$, $\stratn[N]=0$ and $\stratm[N]=N|p|$, so Theorem~\ref{prop:strataorb}(4) is Theorem~\ref{thm:existence}(3) there, and Lemma~\ref{lem:reversefibres} gives the case $p>0$.

\begin{example}[A cone point of order three]\label{ex:conethree}
In the setting of Theorem~\ref{prop:strataorb}, suppose a cone point $\seifx_j$ has local invariants $(\seifa_j,\seifnu_j)=(3,1)$. Its local model is $(D^2\times S^1)/\Z_3$, with generator
\[
(z,\theta)\longmapsto(e^{2\pi i/3}z,\theta+2\pi/3).
\]
For $N=1,2,3$ the rotation numbers $\stratrot[N]{j}$ of Definition~\ref{def:stratumdata}(1) are the fractional parts of $1/3$, $2/3$ and $3/3$,
\[
\stratrot[1]{j}=\frac13,\qquad
\stratrot[2]{j}=\frac23,\qquad
\stratrot[3]{j}=0.
\]
For $N=3$, the $\HN_3$ cone holonomy is $\rot_{2\pi/3}$, which generates the centre $\Z_3$ of $\HN_3$ (Proposition~\ref{prop:stab}(3)(d)), so its image in $\PSL=\HN_3/\Z_3$ is the identity. This point contributes to $\stratn[1]$ and $\stratn[2]$, but not to $\stratn[3]$.
\end{example}

\begin{corollary}[Seifert homology spheres]\label{cor:homologyspheres}
Let $\charge\neq0$, let $\nexc\ge3$, and let $\seifa_1,\dots,\seifa_\nexc\ge2$ be pairwise coprime. Let $\orbsphere{\seifa_1,\dots,\seifa_\nexc}$ be the $2$-sphere with cone points of orders $\seifa_1,\dots,\seifa_\nexc$, let $\seif=\brieskorn(\seifa_1,\dots,\seifa_\nexc)\to\orbsphere{\seifa_1,\dots,\seifa_\nexc}$ be the Seifert homology sphere with exceptional fibres of these orders, oriented as a link (Proposition~\ref{prop:links}), and let $\seifL=\seifa_1\cdots\seifa_\nexc$. Then $\eulernumber(\seif)=-1/\seifL$ (Proposition~\ref{prop:links}(2)). Let $\stratrot[N]{j}$, $\stratn[N]$, $\stratm[N]$ and $\stratrep{N}{\seif}$ be as in Definition~\ref{def:stratumdata}.
\begin{enumerate}
\item $N=\seifL\big(\stratm[N]-\sum_j\stratrot[N]{j}\big)$ for every $N\ge1$.
\item $\cM_N(\seif)\neq\emptyset$ if and only if $\stratm[N]\le\stratn[N]-2$. In that case $\cM_N(\seif)$ is diffeomorphic to $\stratrep{N}{\seif}$ and has dimension $2\stratn[N]-6$, and it is compact if and only if $\stratm[N]=1$.
\item Suppose $\eulerchar^{\mathrm{orb}}(\orbsphere{\seifa_1,\dots,\seifa_\nexc})<0$, and let $\nteich=-\seifL\,\eulerchar^{\mathrm{orb}}(\orbsphere{\seifa_1,\dots,\seifa_\nexc})$, a positive integer. Then $\stratrot[\nteich]{j}=1/\seifa_j$ for every $j$ and $\stratm[\nteich]=\nexc-2$. The map $\holrep\mapsto\holrepbar$ identifies $\cM_{\nteich}(\seif)$ with the Teichm\"uller space $\Teich(\orbsphere{\seifa_1,\dots,\seifa_\nexc})$, a cell of dimension $2\nexc-6$.
\item If $\nexc=3$, then $\cM_N(\seif)$ is a point if $\seifa_j\nmid N$ for $j=1,2,3$ and $\sum_j\stratrot[N]{j}=1-N/\seifL$, and $\cM_N(\seif)$ is empty otherwise.
\item If $\nexc=4$, every nonempty $\cM_N(\seif)$ is of one of the following three kinds:
\begin{itemize}
\item a plane, if $\stratm[N]=2$, which happens for exactly $\prod_j(\seifa_j-1)/2$ values of $N$;
\item a $2$-sphere, if $\stratm[N]=1$ and no $\seifa_j$ divides $N$;
\item a point, if exactly one $\seifa_j$ divides $N$.
\end{itemize}
\item Some $\cM_N(\seif)$ is compact and of positive dimension if and only if $\sum_{j\in J}1/\seifa_j<1$ for some four-element subset $J\subset\{1,\dots,\nexc\}$.
\end{enumerate}
\end{corollary}
\begin{proof}
The normal form of Proposition~\ref{prop:homologysphere}(3) gives $\seifnu_j\seifL/\seifa_j\equiv-1\pmod{\seifa_j}$. (1) is Definition~\ref{def:stratumdata}(3) with $|\eulernumber(\seif)|=1/\seifL$, and (2) is Theorem~\ref{prop:strataorb}(4),(7),(8),(9) with $\genus=0$.

(3) The number $\nteich=\seifL(\nexc-2)-\sum_i\seifL/\seifa_i$ is a positive integer. Modulo $1$, $\nteich\seifnu_j/\seifa_j\equiv-(\seifL/\seifa_j)\seifnu_j/\seifa_j\equiv1/\seifa_j$, since the terms with $i\neq j$ are integers. So $\stratrot[\nteich]{j}=1/\seifa_j$, $\stratn[\nteich]=\nexc$ and $\stratm[\nteich]=\nexc-2=2\genus-2+\stratn[\nteich]$, and Theorem~\ref{thm:relreps}(5) \cite[Thm.~6.16]{NasatyrSteer} with Theorem~\ref{prop:strataorb}(8) gives the Teichm\"uller space.

(4) For $\nexc=3$, $\stratm[N]\le\stratn[N]-2$ forces $\stratn[N]=3$ and $\stratm[N]=1$, that is, $\sum_j\stratrot[N]{j}=1-N/\seifL$ by (1), and then the stratum is connected of dimension $0$. This agrees with Theorem~\ref{thm:triangle}(1),(2).

(5) For $\nexc=4$, $\stratn[N]=3$ forces $\stratm[N]=1$, a point, and $\stratn[N]=4$ allows $\stratm[N]=1$, which gives $\C P^1$ (Theorem~\ref{prop:strataorb}(10)), or $\stratm[N]=2$, which gives an affine line bundle over $\Sym^0$, a plane. For the count, let $\nexc\ge3$ be arbitrary. The map $N\bmod\seifL\mapsto(N\seifnu_j\bmod\seifa_j)_j$ is bijective by the Chinese remainder theorem, and $N=\seifL(\stratm[N]-\sum_j\stratrot[N]{j})$ by (1). So $N\mapsto(\stratm[N],(\stratrot[N]{j})_j)$ is a bijection from the integers $N\ge1$ onto the pairs $(m,(r_j)_j)$ with $m\in\Z$, $r_j\in\{0,1/\seifa_j,\dots,(\seifa_j-1)/\seifa_j\}$ and $m>\sum_jr_j$. For $\nexc=4$ the planes correspond to the tuples with all $r_j\neq0$ and $\sum_jr_j<2$. The involution $r_j\mapsto1-r_j$ exchanges $\sum_jr_j<2$ and $\sum_jr_j>2$, and $\sum_jr_j=2$ is impossible: multiplied by $\seifL$ and reduced modulo $\seifa_1$, it gives $\seifa_1\mid\seifa_1r_1\in(0,\seifa_1)$. Hence there are $\prod_j(\seifa_j-1)/2$ planes, for instance $96$ for $\brieskorn(2,5,7,9)$, $24$ for $\brieskorn(2,3,5,7)$ and $72$ for $\brieskorn(3,4,5,7)$.

(6) By (2), a stratum is compact of positive dimension if and only if $\stratm[N]=1$ and $\stratn[N]\ge4$. If so, $\stratrot[N]{j}\ge1/\seifa_j$ whenever $\seifa_j\nmid N$, so four such $j$ have $\sum1/\seifa_j\le\sum_j\stratrot[N]{j}=1-N/\seifL<1$. Conversely, for a four-element $J$ with $\sum_{j\in J}1/\seifa_j<1$, the bijection of the proof of (5), applied to $m=1$, $r_j=1/\seifa_j$ on $J$ and $r_i=0$ off $J$, gives $N=\seifL(1-\sum_{j\in J}1/\seifa_j)$ with $\stratn[N]=4$ and $\stratm[N]=1$, a $2$-sphere. Examples are $\brieskorn(2,5,7,9)$ at $N=29$, $\brieskorn(3,4,5,7)$ at $N=31$, $\brieskorn(2,3,7,43)$ at $N=1$ and $\brieskorn(2,3,5,7,11)$ at $N=538$, with $J=\{3,5,7,11\}$.
\end{proof}
With five or more cone points a stratum can be neither compact nor contractible. For $\seif=\brieskorn(2,3,5,7,11)$ and $N=13$, $(\seifa_j\stratrot[13]{j})_j=(1,1,1,1,9)$, so $\stratn[13]=5$ and $\stratm[13]=2$. By Corollary~\ref{cor:homologyspheres}(2) and Theorem~\ref{prop:strataorb}(7), $\cM_{13}(\seif)$ is diffeomorphic to the total space of an affine bundle of complex rank $1$ over $\Sym^1(\C P^1)=\C P^1$. So it is homotopy equivalent to $S^2$, and it is not compact, since $\stratm[13]\neq1$.

\subsection{The deformation complex}

An infinitesimal field is a pair consisting of a variation of the connection and a variation of the fibrewise projective structure. The first differential of the deformation complex $\defcx^\bullet$ is the infinitesimal gauge action and the second is the linearization of the equations of motion, so its first cohomology is the space of infinitesimal solutions modulo gauge. At a solution the infinitesimal coadjoint action $\coad_\proj$ is parallel, and $\defcx^\bullet$ is its mapping cone between the covariant de Rham complexes of the adjoint bundle $\adQ$ and the coadjoint bundle $\coadQ$ (Proposition~\ref{prop:defcomplex}).

\begin{definition}[Adjoint and coadjoint bundles]\label{def:adQ}
Let $\seif\to\base$ be a Seifert fibration with frame bundle $\frameQ$ (Definition~\ref{def:frame}, Proposition~\ref{prop:orbifold}), and let $(\conn,\proj)$ be a field, an element of the space $\fields$ of Definition~\ref{def:action}.
\begin{enumerate}
\item $\adQ=\frameQ\times_{\Diff}\Vect$ is the bundle over $\base$ whose sections are the vertical vector fields on $\seif$. $\coadQ$ is the bundle over $\base$ associated to $\frameQ$ with fibre the quadratic differentials on $S^1$, whose sections are the fibrewise quadratic differentials on $\seif$. Forms in $\Omega^i(\base;\adQ)$ and $\Omega^i(\base;\coadQ)$ are orbifold forms with values in these bundles.
\item The pairing $\pair{\cdot}{\cdot}$ of Definition~\ref{def:circle}, computed in any frame, pairs $\coadQ$ with $\adQ$. Combined with the wedge product it pairs $\Omega^i(\base;\coadQ)$ with $\Omega^j(\base;\adQ)$, written $\langle\Pi\wedge\alpha\rangle$, and $\pair{\beta}{\Xi}$ when $i=0$.
\item $\dcov{\conn}$ is the covariant exterior derivative induced by $\conn$ on $\Omega^\bullet(\base;\adQ)$ and on $\Omega^\bullet(\base;\coadQ)$. In a local frame it is the exterior derivative along the horizontal lifts $\partial_i-\conn_i\partial_\theta$, which act on vertical vector fields and on fibrewise quadratic differentials by the Lie derivative, and $\dcov{\conn}\alpha=d\alpha+[\conn\wedge\alpha]$ for $\alpha\in\Omega^\bullet(\base;\adQ)$, with the bracket of Lemma~\ref{lem:cocycle}(1).
\item $\coad_\proj:\adQ\to\coadQ$ is the bundle map given in a frame by the coadjoint operator $\coad_\proj$ of Definition~\ref{def:projective}(3). It does not depend on the frame (Proposition~\ref{prop:coadjoint}(3)).
\end{enumerate}
\end{definition}
\begin{proof}[Proof of the claims]
(2) and (4) do not depend on the frame, since $\pair{\diffeo^*q}{\diffeo^*\vfX}=\pair{q}{\vfX}$, $q\vfX\,d\theta$ being a $1$-form on $S^1$, and $\coad_{\proj\cdot\diffeo}(\diffeo^*\vfX)=\diffeo^*(\coad_\proj\vfX)$ (Proposition~\ref{prop:coadjoint}(3)(d)). In (3), the Lie derivative along $\partial_i-\conn_i\partial_\theta$ is $\partial_i\alpha+[\conn_i,\alpha]$ on $\adQ$, as the bracket of Lemma~\ref{lem:cocycle}(1) is minus that of vector fields, and $\partial_i\beta-2\beta\conn_i'-\beta'\conn_i$ on $\coadQ$, which is $\covd$ of Definition~\ref{def:nablab} without the term $\lam\conn_i'''$.
\end{proof}

\begin{lemma}[$\coad_\proj$ on shell]\label{lem:Dbparallel}
Let $\charge\neq0$ and let $(\conn,\proj)$ be a classical solution.
\begin{enumerate}
\item $\dcov{\conn}\circ\dcov{\conn}=0$ on $\Omega^\bullet(\base;\adQ)$ and on $\Omega^\bullet(\base;\coadQ)$. The cohomology groups of $\dcov{\conn}$ are written $H^i(\base;\adQ)$ and $H^i(\base;\coadQ)$.
\item $\coad_\proj$ is parallel: $\dcov{\conn}(\coad_\proj\alpha)=\coad_\proj(\dcov{\conn}\alpha)$ for $\alpha\in\Omega^\bullet(\base;\adQ)$.
\item Let $\holrep=\holrep_{\conn,\baseframe}$ for a frame $\baseframe$ as in Definition~\ref{def:holrep}. Then $\hflat{\holrep}=\ker\coad_\proj$ is a flat subbundle of $\adQ$. The frame $\baseframe$ identifies its fibre at $\basept$ with the Lie algebra $\ker\coad_{\proj_{\baseframe}}$ of $\Stab(\proj_{\baseframe})$, of dimension $1$ or $3$ (Proposition~\ref{prop:stab}(1)), and its holonomy is the adjoint action of $\holrep$, which takes values in $\Stab(\proj_{\baseframe})$ (Proposition~\ref{prop:solutions}(3)). For an $\HN_N$-solution with $\proj_{\baseframe}=\projN{N}$ this Lie algebra is $\hlie_N$ (Proposition~\ref{prop:stab}(3)(c)).
\item The image of $\coad_\proj$ is the annihilator of $\hflat{\holrep}$ under the pairing, $\coad_\proj$ induces an isomorphism of Fr\'echet bundles from $\adQ/\hflat{\holrep}$ onto it, and the pairing identifies $\operatorname{coker}\coad_\proj$ with the dual flat bundle $\hflat{\holrep}^*$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) $\dcov{\conn}$ is the Lie derivative along the horizontal lifts, whose bracket is $-\curv_{12}\,\partial_\theta$ (Proposition~\ref{prop:connections}(3)). So $\dcov{\conn}^2\alpha=[\curv,\alpha]$ on $\adQ$ and $\dcov{\conn}^2\beta=-(2\beta\curv_{12}'+\beta'\curv_{12})\,dx^1\wedge dx^2$ on $\coadQ$, and $\curv=0$ on solutions (Proposition~\ref{prop:eom}(2)).

(2) Put $\coad^{\mathrm{lin}}_q\vfX=2q\vfX'+q'\vfX$, the Lie derivative of $q\,d\theta^2$ along $\vfX\partial_\theta$, so that $\coad_\proj\vfX=\coad^{\mathrm{lin}}_\proj\vfX-\lam\vfX'''$. With $\diffeo=\mathrm{id}+t\vfY$ we have $\proj\cdot\diffeo=\proj+t\coad_\proj\vfY+O(t^2)$, $\diffeo^*\vfX=\vfX+t[\vfX,\vfY]+O(t^2)$ and $\diffeo^*q=q+t\coad^{\mathrm{lin}}_q\vfY+O(t^2)$, so the derivative of Proposition~\ref{prop:coadjoint}(3)(d) at $t=0$ is
\[
\coad_\proj[\vfX,\vfY]=\coad^{\mathrm{lin}}_{\coad_\proj\vfX}\vfY-\coad^{\mathrm{lin}}_{\coad_\proj\vfY}\vfX .
\]
In a frame, Definition~\ref{def:adQ}(3) and this identity give $\dcov{\conn}\coad_\proj\alpha-\coad_\proj\dcov{\conn}\alpha=\coad^{\mathrm{lin}}_{\covd\proj}\alpha$, which vanishes on solutions. As $\coad_\proj$ has form degree $0$, the identity holds coefficientwise for forms of positive degree, with no sign.

(3) Near each point of $\base$, in an orbifold chart, there are frames in which $\conn=0$, constant along the leaves of the foliation $\ker\ehres$ (Lemma~\ref{lem:frobenius}), and in them $\covd\proj=0$ says that $\proj$ does not depend on $x$ (Definition~\ref{def:nablab}). So $\ker\coad_\proj$ is a subbundle, whose fibres are conjugate to $\ker\coad_{\proj_{\baseframe}}$ (Proposition~\ref{prop:solutions}(4)), and by (2) it is $\dcov{\conn}$-invariant, a flat subbundle. Parallel transport in $\adQ$ is the identity in these frames, so its holonomy, read in the frame $\baseframe$, is the adjoint action of $\holrep$, in the convention of Definition~\ref{def:holrep}(1).

(4) The image lies in the annihilator, since $\pair{\coad_\proj\vfX}{\vfY}=-\pair{\coad_\proj\vfY}{\vfX}=0$ for $\vfY\in\ker\coad_\proj$ (Proposition~\ref{prop:coadjoint}(3)(b)). In a frame, $\coad_\proj=-\lam\partial^3+2\proj\partial+\proj'$ (Definition~\ref{def:projective}(3)) differs by an operator of order $1$ from $-\lam\partial^3+1$, which is invertible, as its Fourier multipliers $i\lam n^3+1$ do not vanish. So $\coad_\proj$ is Fredholm of index $0$ between Sobolev spaces, and by elliptic regularity its image in the smooth quadratic differentials has codimension $\dim\ker\coad_\proj$, that of the annihilator. Hence the image is the annihilator, and $\coad_\proj$ induces a continuous bijection of Fr\'echet spaces from $\Vect/\ker\coad_\proj$ onto it, whose inverse is continuous by the open mapping theorem. In the frames of the proof of (3) this inverse does not depend on $x$, and at the cone points it commutes with the local groups, since $\coad_\proj$ does not depend on the frame (Definition~\ref{def:adQ}(4)). So the induced bundle map is an isomorphism of Fr\'echet bundles. The pairing is parallel, so it identifies $\operatorname{coker}\coad_\proj$ with $\hflat{\holrep}^*$.
\end{proof}

\begin{definition}[The deformation complex]\label{def:defcomplex}
Let $\charge\neq0$ and let $(\conn,\proj)$ be a classical solution. Its \emph{deformation complex} is $\defcx^0\xrightarrow{\defd{0}}\defcx^1\xrightarrow{\defd{1}}\defcx^2\xrightarrow{\defd{2}}\defcx^3$, where $\defcx^i=\Omega^i(\base;\adQ)\oplus\Omega^{i-1}(\base;\coadQ)$, with $\Omega^{-1}=0$ and $\Omega^3(\base;\cdot)=0$, and
\[
\defd{0}\infgauge=(\dcov{\conn}\infgauge,\;\coad_\proj\infgauge),\qquad\defd{1}(\alpha,\beta)=(\dcov{\conn}\alpha,\;\dcov{\conn}\beta-\coad_\proj\alpha),\qquad\defd{2}(\Xi,\Pi)=(0,\;\dcov{\conn}\Pi+\coad_\proj\Xi).
\]
Its cohomology is written $H^i(\defcx)$. The pairing of $\defcx^2$ with $\defcx^1$ is
\[
\langle(\Xi,\Pi),(\alpha,\beta)\rangle=\int_\base\big(\pair{\beta}{\Xi}-\langle\Pi\wedge\alpha\rangle\big),
\]
the pairing of Proposition~\ref{prop:eom}(1).
\end{definition}
The complex $\defcx$ is the mapping cone of $\coad_\proj$, with these signs, and $\defcx^3=\Omega^2(\base;\coadQ)$. By Stokes' theorem and $\pair{\coad_\proj\vfX}{\vfY}=-\pair{\coad_\proj\vfY}{\vfX}$ (Proposition~\ref{prop:coadjoint}(3)(b)), $\langle(\Xi,\Pi),\defd{0}\infgauge\rangle=-\int_\base\pair{\dcov{\conn}\Pi+\coad_\proj\Xi}{\infgauge}$, which fixes the sign of $\coad_\proj\Xi$ in $\defd{2}$.

\begin{proposition}[The deformation complex]\label{prop:defcomplex}
Let $\charge\neq0$ and let $(\conn,\proj)$ be a classical solution, with deformation complex $\defcx$ (Definition~\ref{def:defcomplex}).
\begin{enumerate}
\item $\defd{1}\circ\defd{0}=0$ and $\defd{2}\circ\defd{1}=0$.
\item $\defd{0}$ is the infinitesimal action of gauge transformations by pullback: in a local frame, the change of fibre coordinate $\theta=\theta'+t\infgauge$, for a section $\infgauge$ of $\adQ$, changes $(\conn,\proj)$ by $t\,\defd{0}\infgauge+O(t^2)$ (the infinitesimal Schwarzian action of Proposition~\ref{prop:coadjoint}(3)).
\item $\defd{1}$ is the derivative at $(\conn,\proj)$ of the map $\fields\to\defcx^2$, $(\conn',\proj')\mapsto(\curv_{\conn'},\covd\proj')$, with $\curv_{\conn'}$ the curvature (Proposition~\ref{prop:connections}(3)), whose zero set is the set of classical solutions (Proposition~\ref{prop:eom}(2)).
\item Let $\hess$, the \emph{Hessian} of $\PerretAction$ at $(\conn,\proj)$, be the symmetric bilinear form on $\defcx^1$ with $\PerretAction(\conn+t\,\delta\conn,\,\proj+t\,\delta\proj)=\PerretAction(\conn,\proj)+t^2\,\hess(v,v)+O(t^3)$ for $v=(\delta\conn,\delta\proj)\in\defcx^1$. Then $2\hess(v,w)=\langle\defd{1}v,w\rangle$ for $v,w\in\defcx^1$, and, with $\dcov{\conn}$ as in Definition~\ref{def:adQ}(3) and the Kirillov form $\Kir_\proj$ of Definition~\ref{def:projective}(3),
\[
\hess(v,v)=\int_\base\Big(\pair{\delta\proj}{\dcov{\conn}\delta\conn}+\tfrac12\,\Kir_\proj(\delta\conn\wedge\delta\conn)\Big).
\]
\item The radical of $\hess$ on $\defcx^1$ is $\ker\defd{1}$.
\item Let $\hflat{\holrep}=\ker\coad_\proj$ be as in Lemma~\ref{lem:Dbparallel}(3). The maps $\alpha\mapsto(\alpha,0)$ and $(\Xi,\Pi)\mapsto\bar\Pi$, with $\bar\Pi$ the image of $\Pi$ under $\coadQ\to\operatorname{coker}\coad_\proj=\hflat{\holrep}^*$ (Lemma~\ref{lem:Dbparallel}(4)), induce a long exact sequence
\[
\cdots\to H^{i-2}(\base;\hflat{\holrep}^*)\to H^i(\base;\hflat{\holrep})\to H^i(\defcx)\to H^{i-1}(\base;\hflat{\holrep}^*)\to H^{i+1}(\base;\hflat{\holrep})\to\cdots .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(1) We have $\defd{1}\defd{0}\infgauge=\big(\dcov{\conn}^2\infgauge,\ \dcov{\conn}\coad_\proj\infgauge-\coad_\proj\dcov{\conn}\infgauge\big)$ and $\defd{2}\defd{1}(\alpha,\beta)=\big(0,\ \dcov{\conn}^2\beta-\dcov{\conn}\coad_\proj\alpha+\coad_\proj\dcov{\conn}\alpha\big)$, and both vanish by Lemma~\ref{lem:Dbparallel}(1),(2).

(2) Put $\theta=\diffeo(\theta')$ with $\diffeo=\mathrm{id}+t\infgauge$ in Proposition~\ref{prop:connections}(2). Then $\conn'_i=\conn_i+t(\partial_i\infgauge+\conn_i'\infgauge-\conn_i\infgauge')+O(t^2)=\conn_i+t(\dcov{\conn}\infgauge)_i+O(t^2)$, and $\proj\cdot\diffeo=\proj+t\coad_\proj\infgauge+O(t^2)$ (Propositions~\ref{prop:coadjoint}(3)(a) and~\ref{prop:splitting}).

(3) $\curv_{\conn+t\alpha}=\curv+t\,\dcov{\conn}\alpha+O(t^2)$, and, with $\coad^{\mathrm{lin}}$ as in the proof of Lemma~\ref{lem:Dbparallel}, $\covd(\proj+t\beta)$ for the connection $\conn+t\alpha$ is $\covd\proj+t\big(d\beta-\coad^{\mathrm{lin}}_\beta\conn-\coad_\proj\alpha\big)+O(t^2)=\covd\proj+t(\dcov{\conn}\beta-\coad_\proj\alpha)+O(t^2)$, by Definitions~\ref{def:nablab} and~\ref{def:adQ}(3). The zero set is Proposition~\ref{prop:eom}(2).

(4) In rotation frames $\PerretAction$ is a polynomial (Theorem~\ref{thm:holonomy}), with no linear term at a critical point, so $\hess(v,v)=\frac12d^2\PerretAction(v,v)$. Moreover $d^2\PerretAction(v,w)=\frac d{ds}\big|_{s=0}d\PerretAction_{(\conn,\proj)+sv}(w)=\langle\defd{1}v,w\rangle$, by Proposition~\ref{prop:eom}(1) and (3), since the pairing does not depend on the point of $\fields$. Explicitly, for $v=(\alpha_1,\beta_1)$ and $w=(\alpha_2,\beta_2)$, Stokes' theorem and $\pair{\coad_\proj\vfX}{\vfY}=\Kir_\proj(\vfX,\vfY)$ give
\[
\langle\defd{1}v,w\rangle=\int_\base\big(\pair{\beta_2}{\dcov{\conn}\alpha_1}+\pair{\beta_1}{\dcov{\conn}\alpha_2}+\Kir_\proj(\alpha_1\wedge\alpha_2)\big),
\]
which is symmetric. At $v=w$ it gives the formula for $\hess(v,v)$.

(5) $v$ is in the radical if and only if $\langle\defd{1}v,w\rangle=0$ for all $w\in\defcx^1$, if and only if $\defd{1}v=0$, as the pairing is fibrewise nondegenerate (as in the proof of Proposition~\ref{prop:eom}(2)).

(6) Since $\coad_\proj\hflat{\holrep}=0$, $\alpha\mapsto(\alpha,0)$ embeds $(\Omega^\bullet(\base;\hflat{\holrep}),\dcov{\conn})$ in $\defcx$. The quotient is the cone of the map $\Omega^\bullet(\base;\adQ/\hflat{\holrep})\to\Omega^\bullet(\base;\coadQ)$ induced by $\coad_\proj$, which is an isomorphism of complexes onto $\Omega^\bullet(\base;\operatorname{Ann}\hflat{\holrep})$ (Lemma~\ref{lem:Dbparallel}(2),(4)). So $(\Xi,\Pi)\mapsto\bar\Pi$ induces a quasi-isomorphism from the quotient to $\Omega^{\bullet-1}(\base;\hflat{\holrep}^*)$, and the sequence is the long exact sequence of the pair.
\end{proof}

\begin{proposition}[Cohomology of the deformation complex]\label{prop:defcohomology}
Let $\charge\neq0$ and $\eulernumber(\seif)\neq0$, let $(\conn,\proj)$ be an $\HN_N$-solution with holonomy $\holrep=\holrep_{\conn,\baseframe}$ and $\proj_{\baseframe}=\projN{N}$, let $\hflat{\holrep}$ be as in Lemma~\ref{lem:Dbparallel}(3), and let $\piorb{\base,\basept}$ act on $\hlie_N$ and on its dual $\hlie_N^*$ through $\holrep$ and the adjoint action of $\HN_N$.
\begin{enumerate}
\item $H^0(\base;\hflat{\holrep})$, $H^2(\base;\hflat{\holrep})$, $H^0(\base;\hflat{\holrep}^*)$ and $H^2(\base;\hflat{\holrep}^*)$ vanish, and $H^0(\defcx)=0$ and $H^3(\defcx)=0$.
\item The inclusion $\hflat{\holrep}\subset\adQ$ induces an isomorphism $H^1(\base;\hflat{\holrep})\to H^1(\defcx)$, and $H^1(\base;\hflat{\holrep})=H^1(\piorb{\base,\basept};\hlie_N)$.
\item The projection $\coadQ\to\operatorname{coker}\coad_\proj=\hflat{\holrep}^*$ (Lemma~\ref{lem:Dbparallel}(4)) induces an isomorphism $H^2(\defcx)\to H^1(\base;\hflat{\holrep}^*)=H^1(\piorb{\base,\basept};\hlie_N^*)$.
\item The pairing of $\defcx^2$ with $\defcx^1$ (Definition~\ref{def:defcomplex}) induces a nondegenerate pairing of $H^2(\defcx)$ with $H^1(\defcx)$. Under the isomorphisms of (2) and (3) it is the Poincar\'e duality pairing $([\bar\Pi],[\alpha])\mapsto-\int_\base\langle\bar\Pi\wedge\alpha\rangle$ of $H^1(\base;\hflat{\holrep}^*)$ with $H^1(\base;\hflat{\holrep})$ (Proposition~\ref{prop:orbpoincare}(4)), where $\bar\Pi\in\Omega^1(\base;\hflat{\holrep}^*)$ and $\alpha\in\Omega^1(\base;\hflat{\holrep})$ are $\dcov{\conn}$-closed.
\item Every $v\in\defcx^1$ with $\defd{1}v=0$ is the sum of $\defd{0}\infgauge$, for some $\infgauge\in\defcx^0$, and of $(\alpha,0)$, where $\alpha$ is an $\hflat{\holrep}$-valued $1$-form with $\dcov{\conn}\alpha=0$.
\item The stabilizer of $(\conn,\proj)$ in $\Aut(\frameQ)=\Diffv$ is the centre $\Z_N$ of $\HN_N$, which acts in the frames of $\Qred{\proj}$ (Lemma~\ref{lem:maxcompact}(1)) by the rotations through multiples of $2\pi/N$.
\end{enumerate}
\end{proposition}
\begin{proof}
The base $\base$ is good, since $\eulerchar^{\mathrm{orb}}(\base)<0$ (Theorem~\ref{thm:existence}(1), Theorem~\ref{thm:badorbifolds}(4)), so Proposition~\ref{prop:orbpoincare} applies. An $\Ad\holrepbar$-invariant vector of $\sltwo\cong\sltwo^*$, identified by the Killing form, is invariant under the Zariski closure $\PSL$ (Lemma~\ref{lem:nonelementary}(2)), so $H^0(\base;\hflat{\holrep})=H^0(\base;\hflat{\holrep}^*)=0$ (Proposition~\ref{prop:orbpoincare}(3)), and $H^2$ vanishes for both by Poincar\'e duality (Proposition~\ref{prop:orbpoincare}(4)). The long exact sequence of Proposition~\ref{prop:defcomplex}(6) then gives the rest of (1) and the isomorphisms of (2) and (3), and Proposition~\ref{prop:orbpoincare}(3) gives the identifications with group cohomology.

(4) The pairing is well defined on cohomology, by $\langle\defd{1}u,w\rangle=\langle\defd{1}w,u\rangle$ (Proposition~\ref{prop:defcomplex}(4)) and by the formula for $\langle(\Xi,\Pi),\defd{0}\infgauge\rangle$ after Definition~\ref{def:defcomplex}. On the representatives $(\alpha,0)$ of (2), $\langle(\Xi,\Pi),(\alpha,0)\rangle=-\int_\base\langle\bar\Pi\wedge\alpha\rangle$, with $\bar\Pi$ the image of $\Pi$ in $\Omega^1(\base;\hflat{\holrep}^*)$. This pairing is nondegenerate by Poincar\'e duality (Proposition~\ref{prop:orbpoincare}(4)).

(5) This is the surjectivity of $H^1(\base;\hflat{\holrep})\to H^1(\defcx)$ in (2).

(6) A gauge transformation that fixes $(\conn,\proj)$ preserves $\Qred{\proj}$. In its frames it is a parallel section of $\Qred{\proj}\times_{\HN_N}\HN_N$, with $\HN_N$ acting by conjugation, that is, an element of the centralizer of the image of $\holrep$ in $\HN_N$. Its image in $\PSL$ is trivial (Lemma~\ref{lem:nonelementary}(3)), so it is central, a rotation through a multiple of $2\pi/N$ (Proposition~\ref{prop:stab}(3)(d)), and it is compatible with the cone charts (Proposition~\ref{prop:orbifold}(2)). Conversely, the central rotations are parallel.
\end{proof}

\begin{lemma}[Attracting fixed points]\label{lem:attracting}
Let $\charge\neq0$ and $\eulernumber(\seif)\neq0$, and let $(\conn,\proj)$, $\holrep$ and $\holrepbar$ be as in Lemma~\ref{lem:nonelementary}. Let $S^1\to\R P^1=\R/\pi\Z$, $\theta\mapsto N\theta/2$, be the $N$-fold covering that intertwines the actions of $\HN_N$ and of $\HN_N/(\Z_N)=\PSL$ (Proposition~\ref{prop:stab}(3)(b)).
\begin{enumerate}
\item The image of $\holrepbar$ is either dense in $\PSL$ or a cocompact discrete subgroup.
\item Let $f$ be in the image of $\holrep$, with hyperbolic image $\bar f\in\PSL$. Then $f^N$ fixes each of the $2N$ points of $S^1$ over the two fixed points of $\bar f$ in $\R P^1$, and its derivative is less than $1$ at the $N$ points over the attracting fixed point of $\bar f$.
\item The fixed points of the $f^N$ of (2) at which the derivative of $f^N$ is less than $1$, taken over all $f$ as in (2), form a dense subset of $S^1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The closure $G$ of $\bar\fuchs=\holrepbar(\piorb{\base,\basept})$ is a Lie subgroup normalized by $\bar\fuchs$. If $\{1\}\neq G^0\neq\PSL$, then $G^0$ is conjugate to $\PSO$, to the diagonal group, to the unipotent group $\unip$ or to the upper triangular group, and its normalizer fixes a point of $\Hyp$, a pair of points or a point of $\R P^1$, which Lemma~\ref{lem:nonelementary}(1) excludes. So $\bar\fuchs$ is dense or discrete. Suppose it is discrete and not cocompact. It is finitely generated, so it is virtually free, and $H^2(\bar\fuchs;\R)=0$, by transfer to a free subgroup of finite index. By Definition~\ref{def:euorbrep}, $\eulernumber(\holrepbar)$ is $1/m$ times the Euler number of the restriction of $\holrepbar$ to the fundamental group of a finite manifold cover $\Sigma'\to\base$ of degree $m$. On the surface $\Sigma'$ that Euler number is the value on $[\Sigma']$ of the pulled-back Euler class, which factors through $H^2(\bar\fuchs;\R)$. So $\eulernumber(\holrepbar)=0$, whereas $\eulernumber(\holrepbar)=N\eulernumber(\seif)\neq0$ (Proposition~\ref{prop:strata}(1), Theorem~\ref{prop:strataorb}(1)).

(2) The element $f$ commutes with the centre $\Z_N$, which acts simply transitively on each fibre of $\theta\mapsto N\theta/2$. So $f$ moves the $N$ points over a fixed point of $\bar f$ by a central rotation, and $f^N$ fixes them. In the local coordinate $N\theta/2$, $(f^N)'=\bar f'(p_+)^N<1$ over the attracting fixed point $p_+$.

(3) The attracting fixed points of the hyperbolic elements of $\bar\fuchs$ are dense in $\R P^1$. If $\bar\fuchs$ is discrete, their closure is nonempty, closed and $\bar\fuchs$-invariant, since conjugating a hyperbolic element by an element of $\bar\fuchs$ moves its attracting fixed point by that element. So it contains the limit set of $\bar\fuchs$ \cite[Prop.~8.1.2]{ThurstonNotes}, as $\bar\fuchs$ is non-elementary (Lemma~\ref{lem:nonelementary}(1)). This limit set is $\R P^1$, as $\bar\fuchs$ is cocompact. Indeed, a finite cover of the orbifold $\Hyp/\bar\fuchs$ by a closed surface $\Sigma'$ (Theorem~\ref{thm:badorbifolds}(2)) gives a subgroup $\pi_1(\Sigma')\subset\bar\fuchs$ of finite index, with the same limit set, since each $\bar\fuchs$-orbit is a finite union of $\pi_1(\Sigma')$-orbits. The limit set of the fundamental group of a closed hyperbolic surface is the whole circle \cite[\S8.1, the examples after Cor.~8.1.3]{ThurstonNotes}. For dense $\bar\fuchs$, the hyperbolic elements with attracting fixed point in a given open interval form a nonempty open subset of $\PSL$. Their preimages under the covering are dense in $S^1$.
\end{proof}

\begin{proposition}[Uniqueness of $\proj$]\label{prop:uniqueb}
Let $\charge\neq0$ and $\eulernumber(\seif)\neq0$, and let $(\conn,\proj)$ be a classical solution on $\seif$.
\begin{enumerate}
\item $H^0(\base;\adQ)=0$ and $H^0(\base;\coadQ)=0$: no nonzero vertical vector field and no nonzero fibrewise quadratic differential on $\seif$ is $\dcov{\conn}$-parallel.
\item $\proj$ is the only fibrewise projective structure $\proj'$ for which $(\conn,\proj')$ is a classical solution.
\item The map $[(\conn,\proj)]\mapsto[\conn]$ from $\cM(\seif)$ to the set of $\Aut(\frameQ)$-orbits of flat connections on $\frameQ$ is injective.
\end{enumerate}
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:complete} the solution is an $\HN_N$-solution. Take $\baseframe$ with $\proj_{\baseframe}=\projN{N}$ and holonomy $\holrep$ in $\HN_N$ (Definition~\ref{def:HNsolution}(3)).

(1) A $\dcov{\conn}$-parallel section is determined by its value $\vfY$, resp.\ $q$, in the frame $\baseframe$, and this value is invariant: $f_*\vfY=\vfY$, resp.\ $f^*q=q$, for $f$ in the image of $\holrep$. At a fixed point $y$ of $f^N$ with $(f^N)'(y)<1$ (Lemma~\ref{lem:attracting}(2)), $\vfY(y)=(f^N)'(y)\vfY(y)$ and $q(y)=(f^N)'(y)^2q(y)$, so both vanish at $y$. These points are dense (Lemma~\ref{lem:attracting}(3)), so $\vfY=0$ and $q=0$.

(2) If $(\conn,\proj')$ is a solution, then $\proj'_{\baseframe}$ and $\projN{N}$ are fixed by $\holrep$ (Proposition~\ref{prop:solutions}(3)), and $\proj'_{\baseframe}-\projN{N}$ is a $\holrep$-invariant quadratic differential, since the Schwarzian terms cancel (Definition~\ref{def:projective}(2)(d)). It vanishes by (1), and $\proj'=\proj$, since $\proj$ is determined by $\proj_{\baseframe}$ (Proposition~\ref{prop:solutions}(3)).

(3) If $(\conn',\proj')$ is a solution with $\conn'=\gauge\cdot\conn$ for some $\gauge\in\Aut(\frameQ)$, then $(\conn,\gauge^{-1}\cdot\proj')$ is a solution, so $\gauge^{-1}\cdot\proj'=\proj$ by (2).
\end{proof}
Proposition~\ref{prop:uniqueb}(1) does not follow from the cohomology of $\defcx$. The vanishing of $H^0(\defcx)$ says only that no nonzero section of $\adQ$ lies in both $\ker\dcov{\conn}$ and $\ker\coad_\proj$.

\begin{corollary}[Maximal Euler number; Ghys \cite{Ghys93}]\label{cor:ghys}
Let $\charge\neq0$, $\genus\ge2$ and $\seif=\Mgp{\genus}{p}$ with $|p|=2\genus-2$, for instance $\unitT\surf{\genus}=\Mgp{\genus}{2-2\genus}$. Every flat connection $\conn$ on $\frameQ$ is gauge equivalent to one whose holonomy representation is a discrete faithful representation $\pi_1\surf{\genus}\to\HN_1\subset\Diff$. There is exactly one $\proj$ for which $(\conn,\proj)$ is a classical solution.
\end{corollary}
\begin{proof}
The holonomy $\holrep$ of a flat connection has $\eulernumber(\holrep)=\eulernumber(\seif)=\pm(2\genus-2)$ (Propositions~\ref{prop:solutions}(2) and~\ref{prop:eurepclassical}(2)). By Ghys's theorem \cite{Ghys93} (Theorem~\ref{thm:rigidity}(2)), $\holrep$ is conjugate in $\Diff$ to a discrete faithful $\holrep_0$ with values in $\HN_1$, and Proposition~\ref{prop:solutions}(2) gives the gauge equivalence. The extensions correspond to the elements of $\cP$ fixed by $\holrep_0(\pi_1\surf{\genus})$ (Proposition~\ref{prop:solutions}(3)), and $\projN{1}$ is one, as $\holrep_0(\pi_1\surf{\genus})\subset\HN_1=\Stab(\projN{1})$. It is the only one, by Proposition~\ref{prop:uniqueb}(2).
\end{proof}

\subsection{Tangent spaces of the strata}

\begin{corollary}[The Morse--Bott property modulo gauge]\label{prop:morsebott}
Let $\charge\neq0$, $\eulernumber(\seif)\neq0$ and $N\ge1$, let $(\conn,\proj)$ be an $\HN_N$-solution, and let $\hflat{\holrep}$ be as in Lemma~\ref{lem:Dbparallel}(3).
The radical of the Hessian $\hess$, modulo the tangent space of the gauge orbit, is the tangent space $H^1(\defcx)\cong H^1(\base;\hflat{\holrep})$ of $\cM_N(\seif)$ at the class of $(\conn,\proj)$. Its classes have representatives $(\delta\conn,0)$ with $\delta\conn$ an $\hflat{\holrep}$-valued $1$-form satisfying $\dcov{\conn}\delta\conn=0$. The action is constant on the $\HN_N$-solutions, with value $\onshell(N)$.
\end{corollary}
\begin{proof}
The radical modulo the gauge directions is $H^1(\defcx)$ by Proposition~\ref{prop:defcomplex}(2),(5). The representation-space covering of Proposition~\ref{prop:strata}(2) and Theorem~\ref{prop:strataorb}(5) identifies the tangent space with $H^1(\base;\hflat{\holrep})$ \cite[\S1.4, p.~205, and \S1.8, p.~210]{Goldman84}. For orbifold bases, the tangent space of $\stratrep{N}{\seif}$ is $H^1(\piorb{\stratbase{N}};\hlie_N)$ (Proposition~\ref{prop:weil}). The homomorphism $\piorb{\base}\to\piorb{\stratbase{N}}$ induces an isomorphism on $H^1$ with coefficients in $\hlie_N$, since its kernel is generated by elements of finite order that act trivially. Proposition~\ref{prop:defcohomology}(2),(5) identifies these groups and gives the representatives. The action value is Theorem~\ref{thm:action}(1).
\end{proof}
No manifold structure on the set of solutions inside the space of fields is claimed.

\subsection{The Hessian}\label{sec:hessian}

On variations $\delta\conn$ of the connection with $\dcov{\conn}\delta\conn=0$ only the Kirillov term of the Hessian (Proposition~\ref{prop:defcomplex}(4)) remains. The Kirillov form at the constant $\projN{N}$ has opposite signs on the pairs $(\cos n\theta,\sin n\theta)$ with $0<n<N$ and with $n>N$. The modes $0<|n|<N$ lie in acyclic summands of the deformation complex (Proposition~\ref{prop:ZNdecomposition}), and they do not determine the index of the Hessian (Remark~\ref{rem:index}).

\begin{proposition}[The Hessian]\label{prop:hessian}
Let $\charge\neq0$, let $(\conn,\proj)$ be a classical solution, and let $\hess$ be the Hessian of $\PerretAction$ at $(\conn,\proj)$ (Proposition~\ref{prop:defcomplex}(4)).
\begin{enumerate}
\item Let $\conn_t$ be a smooth curve of flat connections with $\conn_0=\conn$ and $\frac d{dt}\big|_{t=0}\conn_t=\delta\conn$, and let $\ehres_t$ be the Ehresmann connection of $\conn_t$. Then for every fibrewise quadratic differential $\delta\proj$, with $v=(\delta\conn,\delta\proj)$,
\[
\hess(v,v)=\frac12\int_\base\Kir_\proj(\delta\conn\wedge\delta\conn)=\frac\charge{48\pi}\cdot\frac12\,\frac{d^2}{dt^2}\Big|_{t=0}\GV(\ker\ehres_t).
\]
\item \cite[\S3, (75)--(79), p.~20]{Witten88} Let $(\conn,\proj)$ be an $\HN_N$-solution, written in frames with $\proj=\projN{N}$ (Lemma~\ref{lem:maxcompact}). The Kirillov form $\Kir_{\projN{N}}$ (Definition~\ref{def:projective}(3)) has radical $\hlie_N$, and it induces a weakly nondegenerate $2$-form on $\Vect/\hlie_N\cong T_{\projN{N}}(\Diff\cdot\projN{N})$, the tangent space of the orbit $\Diff\cdot\projN{N}\cong\Diff/\HN_N$. For $n\in\Z$, $\coad_{\projN{N}}e^{in\theta}=i\lam n(n^2-N^2)\,e^{in\theta}$ and $\Kir_{\projN{N}}(\cos n\theta,\sin n\theta)=-\tfrac12\lam n(n^2-N^2)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) $\curv_{\conn_t}=0$ gives $\dcov{\conn}\delta\conn=0$, so the $\delta\proj$-term of Proposition~\ref{prop:defcomplex}(4) drops. Moreover $\PerretAction(\conn_t,\proj)=\frac\charge{48\pi}\GV(\ker\ehres_t)$ for every $\proj$ (Corollary~\ref{cor:gvflat}), and its second derivative at $t=0$ is $2\hess(v,v)$, since the first variation vanishes.

(2) The radical of $\Kir_{\projN{N}}$ is $\ker\coad_{\projN{N}}$ (Proposition~\ref{prop:coadjoint}(3)(c)), which is $\hlie_N$ (Proposition~\ref{prop:stab}(3)(c)), and $\coad_{\projN{N}}$ maps $\Vect/\hlie_N$ onto the tangent space of the orbit (Proposition~\ref{prop:coadjoint}(3)(a)), whose stabilizer is $\HN_N$. By Definition~\ref{def:projective}(3), $\coad_{\projN{N}}=-\lam N^2\partial-\lam\partial^3$, so $\coad_{\projN{N}}\cos n\theta=-\lam n(n^2-N^2)\sin n\theta$, and $\Kir_{\projN{N}}(\cos n\theta,\sin n\theta)=\pair{\coad_{\projN{N}}\cos n\theta}{\sin n\theta}=-\frac12\lam n(n^2-N^2)$ (Proposition~\ref{prop:coadjoint}(3)(b)). For the Kirillov form of a coadjoint orbit see \cite[\S2, (6), p.~5]{Witten88}, and for the stabilizer equation \cite[(6) and the lemma after it]{Kirillov81}.
\end{proof}

\begin{proposition}[The $\Z_N$-decomposition]\label{prop:ZNdecomposition}
Let $\charge\neq0$, $\eulernumber(\seif)\neq0$ and $N\ge1$, and let $(\conn,\proj)$ be an $\HN_N$-solution, written in the rotation frames of Lemma~\ref{lem:maxcompact}(2),(3), in which $\proj=\projN{N}$. The centre $\Z_N$ of $\HN_N$ is the stabilizer of $(\conn,\proj)$ (Proposition~\ref{prop:defcohomology}(6)), and its generator acts on $\adQ$ and $\coadQ$ by the rotation $\rot_{2\pi/N}$ in these frames. For $[s]\in\Z_N$, let $\defcxs{s}\subset\defcx\otimes\C$ consist of the forms whose coefficients in these frames are combinations of the Fourier modes $e^{in\theta}$ with $n\equiv s\pmod N$, and extend $\hess$ complex-bilinearly.
\begin{enumerate}
\item $\defcx\otimes\C=\bigoplus_{[s]\in\Z_N}\defcxs{s}$ as complexes, and $\hess(\defcxs{s}^1,\defcxs{s'}^1)=0$ unless $[s]+[s']=[0]$.
\item For $[s]\neq[0]$, $\coad_{\projN{N}}$ maps the $[s]$-part of $\adQ\otimes\C$ isomorphically onto the $[s]$-part of $\coadQ\otimes\C$, and $\defcxs{s}$ is acyclic.
\item The inclusion $\defcxs{0}\subset\defcx\otimes\C$ induces an isomorphism in cohomology. $H^1(\defcxs{0})$ and $H^2(\defcxs{0})$ are the complexifications of $H^1(\piorb{\base,\basept};\sltwo)$ and $H^1(\piorb{\base,\basept};\sltwo^*)$, with $\piorb{\base,\basept}$ acting through the $\PSL$-image $\holrepbar$ and the adjoint action.
\item Let $\quotcoord=N\theta\in\R/2\pi\Z$ be the coordinate on the quotient of each fibre by the centre $\Z_N$ of $\HN_N$. In this coordinate $\projN{N}$ becomes $\projN{1}$, and $\HN_N$ acts through $\HN_N/(\Z_N)=\HN_1=\PSL$. The restriction of $\hess$ to $\defcxs{0}^1$ is $N$ times the form given by the formula of Proposition~\ref{prop:defcomplex}(4) at $\projN{1}$, with $\quotcoord$ in place of $\theta$.
\item The modes $0<|n|<N$ lie in the summands $\defcxs{s}$ with $[s]\neq[0]$. For $0<n<N$, $\Kir_{\projN{N}}(\cos n\theta,\sin n\theta)$ has the sign opposite to its sign for $n>N$ (Proposition~\ref{prop:hessian}(2)).
\end{enumerate}
\end{proposition}
\begin{proof}
Rotation frames of $\rotP\subset\Qred{\proj}$ change by $\theta\mapsto\theta+u(x)$ (Definition~\ref{def:reduction}(1)), which multiplies the $n$-th Fourier coefficient by $e^{inu}$. So the class of $n\bmod N$ does not depend on the frame, and the central rotations act globally, as they commute with the rotations $\seifrot{j}$ of the cone charts. $\defcxs{s}$ is the isotypic summand of the character $[s]$.

(1) $\Z_N$ fixes $(\conn,\proj)$ (Proposition~\ref{prop:defcohomology}(6)), so it commutes with $\defd{}$. Moreover $\hess=\frac12\langle\defd{1}\cdot,\cdot\rangle$ (Proposition~\ref{prop:defcomplex}(4)), and $\frac1{2\pi}\int_0^{2\pi}e^{in\theta}e^{im\theta}d\theta=0$ unless $m=-n$.

(2) For $[s]\neq[0]$ no $n\in\{0,\pm N\}$ lies in $[s]$, so $\coad_{\projN{N}}$, with eigenvalues $i\lam n(n^2-N^2)$ (Proposition~\ref{prop:hessian}(2)), is invertible on the $[s]$-part, with smooth inverse, and $\defcxs{s}$ is the cone of an isomorphism of complexes (Lemma~\ref{lem:Dbparallel}(2)). It is acyclic, with the contraction $h(\alpha,\beta)=\coad_\proj^{-1}\beta$ on $\defcx^1$, $h(\Xi,\Pi)=(-\coad_\proj^{-1}\Pi,0)$ on $\defcx^2$ and $h(0,\Pi)=(\coad_\proj^{-1}\Pi,0)$ on $\defcx^3$, for which $\defd{}h+h\defd{}=\mathrm{id}$, as $\coad_\proj^{-1}$ commutes with $\dcov{\conn}$.

(3) This is a quasi-isomorphism by (1) and (2), and Proposition~\ref{prop:defcohomology}(2),(3) gives the cohomology. The adjoint action of $\HN_N$ on $\hlie_N$ factors through $\HN_N/(\Z_N)=\PSL$, and the derivative of the covering $\HN_N\to\PSL$ (Proposition~\ref{prop:stab}(3)(b)) is an equivariant isomorphism $\hlie_N\cong\sltwo$.

(4) The $[0]$-parts are functions of $\quotcoord=N\theta$. Then $\vfX\partial_\theta=N\vfX\partial_{\quotcoord}$, $q\,d\theta^2=N^{-2}q\,d\quotcoord^2$, $\projN{N}$ becomes $\projN{1}$ (an affine change, with Schwarzian $0$), and $\coad_\proj$ and $\dcov{\conn}$ are natural, being local operators. The fibre integral over $\theta\in[0,2\pi)$ covers $N$ periods in $\quotcoord$, so the pairing of Definition~\ref{def:circle} is multiplied by $N$. The argument is pointwise in the base, and it uses no quotient of $\seif$ by $\Z_N$ (Proposition~\ref{prop:fibrequotient}(4)).

(5) $0<|n|<N$ gives $n\not\equiv0\pmod N$.
\end{proof}

\begin{example}[Even and odd modes at winding two]\label{ex:windingtwo}
Let $(\conn,\proj)$ be an $\HN_2$-solution on the circle bundle $\Mgp{2}{-1}$, in rotation frames with $\proj=\projN{2}$. Such solutions exist by Theorem~\ref{thm:existence}(3). The central rotation $\rot_\pi$ acts as $+1$ on even Fourier modes and $-1$ on odd modes. The infinitesimal coadjoint operator is $-\lam(\partial_\theta^3+4\partial_\theta)$, and for an integer $m$,
\[
\coad_{\projN{2}}e^{im\theta}
=\frac{i\charge}{12}\,m(m^2-4)e^{im\theta},
\qquad
\ker\coad_{\projN{2}}=\operatorname{span}_{\R}\{1,\cos2\theta,\sin2\theta\}.
\]
The odd character summand $\defcxs{1}$ is acyclic. The Kirillov form has opposite signs on two pairs of odd fibre modes:
\[
\Kir_{\projN{2}}(\cos\theta,\sin\theta)=\frac{\charge}{8},
\qquad
\Kir_{\projN{2}}(\cos3\theta,\sin3\theta)=-\frac{5\charge}{8}.
\]
\end{example}
\begin{proof}
The multiplier is that of Proposition~\ref{prop:hessian}(2) at $N=2$, and it vanishes only for $m=0,\pm2$. The two values of the Kirillov form are those of the same proposition for $n=1$ and $n=3$. The summand $\defcxs{1}$ is acyclic by Proposition~\ref{prop:ZNdecomposition}(2).
\end{proof}

\begin{remark}[Index and coindex]\label{rem:index}
Let $\charge\neq0$ and $\eulernumber(\seif)\neq0$. For every $N\ge1$, the Hessian $\hess$ at an $\HN_N$-solution has infinite index and infinite coindex on $\defcx^1/\ker\defd{1}$, because of the BF term $\int_\base\pair{\delta\proj}{\dcov{\conn}\delta\conn}$, as for the Hessian of Chern--Simons theory. The reversed weights of Proposition~\ref{prop:ZNdecomposition}(5) are a property of $\Kir_{\projN{N}}$, and they do not determine the index.
\end{remark}
\begin{proof}
Take $\delta\conn_k$ with disjoint supports and $\dcov{\conn}\delta\conn_k\neq0$, and $\delta\proj_k$ with the same supports and $\int_\base\pair{\delta\proj_k}{\dcov{\conn}\delta\conn_k}=1$. By Proposition~\ref{prop:defcomplex}(4) and polarization, $\hess$ on the span of the $(\delta\conn_k,0)$ and $(0,\delta\proj_k)$ is block diagonal, with blocks $\big(\begin{smallmatrix}a_k&1/2\\1/2&0\end{smallmatrix}\big)$, $a_k=\frac12\int_\base\Kir_\proj(\delta\conn_k\wedge\delta\conn_k)$, each of determinant $-\frac14$. The span meets $\ker\defd{1}$ only in $0$: the first component of $\defd{1}$ separates the $\delta\conn_k$, and a nonzero $\delta\proj_k$ with support in a disc is not $\dcov{\conn}$-parallel. So there are infinitely many positive and negative directions on $\defcx^1/\ker\defd{1}$. The index is infinite for every $N$, so it is not the number $N-1$ of reversed weights.
\end{proof}

\subsection{The symplectic form}\label{sec:symplectic}

\begin{proposition}[The Atiyah--Bott--Goldman form on the strata; Atiyah--Bott \cite{AtiyahBott}, Goldman \cite{Goldman84}]\label{prop:abg}
Let $\charge\neq0$, let $\seif\to\base$ be a Seifert fibration with $\eulernumber(\seif)\neq0$, possibly with exceptional fibres, let $N\ge1$ with $\cM_N(\seif)\neq\emptyset$, let $\killing(\vfY_1,\vfY_2)=\Tr(\operatorname{ad}_{\vfY_1}\operatorname{ad}_{\vfY_2})$ be the Killing form of $\hlie_N$, and represent the tangent vectors of $\cM_N(\seif)$ by $\hlie_N$-valued $1$-forms $\delta\conn$, as in Corollary~\ref{prop:morsebott}.
\begin{enumerate}
\item The $2$-form
\[
\omegaN{N}(\delta\conn,\delta\conn')=-\frac\lam{4\pi}\int_\base\killing(\delta\conn\wedge\delta\conn')
\]
is a well-defined symplectic form on $\cM_N(\seif)$.
\item $\omegaN{N}$ is the pullback, along $\holrep\mapsto\holrepbar$, of $-\lam/4\pi$ times the Atiyah--Bott--Goldman form $(u,v)\mapsto\int_\base\killing(u\wedge v)$ of $\killing$, on $\Homeu{Np}{\pi_1\surf{\genus}}/\PSL$ for $\seif=\Mgp{\genus}{p}$ (Proposition~\ref{prop:strata}(2)) and on $\stratrep{N}{\seif}$ for $\eulernumber(\seif)<0$ (Theorem~\ref{prop:strataorb}(5)).
\item For every Lie algebra isomorphism $\hiso:\hlie_N\to\sltwo$,
\[
\omegaN{N}(\delta\conn,\delta\conn')=-\frac\lam\pi\int_\base\Tr\big(\hiso(\delta\conn)\wedge\hiso(\delta\conn')\big).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(1) For $\seif=\Mgp{\genus}{p}$: $\killing$ is $\Ad$-invariant and nondegenerate on $\hlie_N\cong\sltwo$, so it identifies $\hflat{\holrep}$ with $\hflat{\holrep}^*$ as flat bundles. The form $\int_\base\killing(\cdot\wedge\cdot)$ is well defined on $H^1$ by Stokes' theorem, nondegenerate by Poincar\'e duality, and closed \cite[Thm.~1.7, p.~208, and pp.~209--210]{Goldman84}, after \cite{AtiyahBott}. For orbifold bases, take a finite regular manifold cover $\Sigma'\to\base$ with group $G$ (Proposition~\ref{prop:orbpoincare}(1), from Theorem~\ref{thm:badorbifolds}(2)). Then $H^1(\base;\hflat{\holrep})=H^1(\Sigma';\hflat{\holrep})^G$ (Proposition~\ref{prop:orbpoincare}(2)) and $\int_\base=\frac1{|G|}\int_{\Sigma'}$, and the form is nondegenerate on the invariants, by averaging. For closedness, restricting $\holrepbar$ to $\pi_1(\Sigma')$ maps the strata over $\base$, locally injectively, into the $G$-fixed set of the moduli space over $\Sigma'$, and the restriction of a symplectic form to the fixed set of a finite group of symplectomorphisms is symplectic.

(2) The coverings of Proposition~\ref{prop:strata}(2) and Theorem~\ref{prop:strataorb}(5) are local diffeomorphisms, and the derivative of $\HN_N\to\PSL$ is a Lie algebra isomorphism, so it preserves Killing forms.

(3) Lie algebra isomorphisms preserve Killing forms, and the Killing form of $\sltwo$ is $4\Tr$, so $\killing(\vfY_1,\vfY_2)=4\Tr\big(\hiso(\vfY_1)\hiso(\vfY_2)\big)$.
\end{proof}

\begin{remark}[The normalization of $\omegaN{N}$]\label{rem:normalization}
The form $\omegaN{N}$ is not induced by $\PerretAction$: $\vir$ has no invariant symmetric bilinear form (Proposition~\ref{prop:noform}), and $\PerretAction$ induces only the pairing of $H^2(\defcx)$ with $H^1(\defcx)$ (Proposition~\ref{prop:defcohomology}(4)). The normalization $-\lam/4\pi$ is the one fixed by the Drinfeld--Sokolov map at the level $\kbare=2\lam=\charge/6$ (Corollary~\ref{cor:moduliform}, Proposition~\ref{prop:dssymplectic}(2)).
\end{remark}

\begin{proposition}[The Weil--Petersson form on Teichm\"uller strata]\label{prop:wp}
Let $\charge\neq0$, $\genus\ge2$, $\seif=\Mgp{\genus}{p}$ and $N\ge1$ with $N|p|=2\genus-2$. Each component of $\cM_N(\seif)$ maps diffeomorphically onto $\Teich_\genus$ (Proposition~\ref{prop:strata}(4)). For $p<0$ use uniformizing holonomy, and for $p>0$ first precompose the holonomy with a fixed orientation-reversing diffeomorphism of $\surf{\genus}$. In Fenchel--Nielsen coordinates for a pants decomposition of $\surf{\genus}$, let $\fnlen{j}$ be the lengths and $\fntw{j}$ the length twists, positive for right twists. In a right twist, seen from either side of the curve in the orientation of $\surf{\genus}$, the other side moves to the right. The Weil--Petersson form
\[
\omegaWP:=\sum_{j=1}^{3\genus-3}d\fnlen{j}\wedge d\fntw{j}
\]
is twice the K\"ahler form of the Weil--Petersson metric. With these identifications, $\omegaN{N}=\sgn(p)\frac{\charge}{24\pi}\,\omegaWP$ on each component of $\cM_N(\seif)$.
\end{proposition}
\begin{proof}
On the uniformizing component, of Euler number $2-2\genus$ (Theorem~\ref{thm:goldman}(4), Example~\ref{ex:fuchsian}(2), Proposition~\ref{prop:eurepclassical}(2)), Kawazumi \cite[Prop.~6.1, (38), (47)]{Kawazumi25} gives
\[
\int_{\surf{\genus}}\Tr(u\wedge v)=\tfrac12\omegaWP(u,v)
\]
for tangent classes represented by $\sltwo$-valued $1$-forms $u,v$ in the adjoint local system. In (38) the form is positive on $(u,Ju)$ for $u\ne0$, where $J$ is the complex structure on harmonic Beltrami differentials. Kawazumi's twist parameters are positive for left twists \cite[Fig.~4]{Kawazumi25}, so \cite[(1)]{Kawazumi25} is our formula for $\omegaWP$.

For the direction of the twist, conjugate the holonomy of the $j$-th curve to $\exp(\frac{\fnlen{j}}2\slH)$, whose axis in $\Hyp$ is the imaginary axis, oriented upward. A right twist through length $t$ moves the side $\operatorname{Re}z<0$ by $\exp(\frac t2\slH)$ relative to the other side. So $\partial_{\fntw{j}}$ is represented by $-\frac12\slH\,\zeta$, with $\zeta$ a closed $1$-form supported near the curve, of integral $1$ across it from $\operatorname{Re}z<0$ to $\operatorname{Re}z>0$. The derivative of $\fnlen{j}$ along $v$ is the integral of $\Tr(\slH v)$ along the curve. Hence the trace pairing of $\partial_{\fntw{j}}$ with $v$ is $-\frac12d\fnlen{j}(v)=\frac12\omegaWP(\partial_{\fntw{j}},v)$.

Precomposition for $p>0$ negates the fundamental class and hence the trace pairing. By Proposition~\ref{prop:abg}(2),(3), $\omegaN{N}$ is $-\charge/(12\pi)$ times the trace pairing. Two choices of the orientation-reversing diffeomorphism differ by an orientation-preserving mapping class, which preserves $\omegaWP$.
\end{proof}

\begin{remark}[Compact strata; Deroin--Tholozan \cite{DeroinTholozan}]\label{rem:compactvolume}
Let $\charge\neq0$, let $\seif$ be as in Definition~\ref{def:stratumdata} with $\genus=0$, and let $N\ge1$ with $\stratm[N]=1$ and $\stratn[N]\ge3$. Then $\cM_N(\seif)$ is diffeomorphic to $\C P^{\stratn[N]-3}$ (Theorem~\ref{prop:strataorb}(10)).
\begin{enumerate}
\item $(\cM_N(\seif),\omegaN{N})$ is symplectomorphic to $\C P^{\stratn[N]-3}$ with a multiple of the Fubini--Study form.
\item Its volume is $(\pi|\charge|N|\eulernumber(\seif)|/6)^{\stratn[N]-3}/(\stratn[N]-3)!$. For $\stratn[N]=4$ its area is $2|\onshell(N)|/N$.
\item Let $\stratn[N]\ge4$. The rotation numbers of the holonomies around $\stratn[N]-3$ disjoint pants curves of $\baseund\setminus\{\seifx_j:\seifa_j\nmid N\}$ are the components of a moment map for a torus action. Their $\omegaN{N}$-Hamiltonian flows are periodic of period $\pi|\charge|/6$, and the image of the moment map is a simplex of edge $N|\eulernumber(\seif)|$.
\end{enumerate}
\end{remark}
\begin{proof}
Let $\omega_{\Tr}$ be the Goldman form for the trace form, the form with which the proof of \cite[Prop.~3.3, p.~1321]{DeroinTholozan} computes. A class in $H^1$ of $\baseund\setminus\{\seifx_j:\seifa_j\nmid N\}$, with coefficients in $\sltwo$ twisted by $\Ad\holrepbar$, that restricts to coboundaries at the punctures is the same as a class in $H^1(\piorb{\stratbase{N}};\sltwo)$, since $H^1$ of a finite cyclic group with real coefficients is $0$. Both forms are the integral of $\Tr(u\wedge v)$ over representatives that vanish near the punctures, with the constant of Proposition~\ref{prop:abg}(2),(3) for $\omegaN{N}$, so $\omegaN{N}=-\frac\lam\pi\omega_{\Tr}$.

(1) This is Theorem~\ref{prop:strataorb}(8),(10) and Theorem~\ref{thm:relreps}(3).

(3) By \cite[\S3]{DeroinTholozan}, the angles of the holonomies around the pants curves generate an $(\R/\pi\Z)^{\stratn[N]-3}$-action for $\omega_{\Tr}$. For $\omegaN{N}=-\frac\lam\pi\omega_{\Tr}$ the same action is generated by $\mp2\lam$ times the rotation numbers, so the flow of each rotation number has period $2\pi|\lam|=\pi|\charge|/6$. This agrees with Goldman's twist flows: for the rotation angle $2\arccos(\Tr A/2)=2\pi r$ of $A=\exp\big(\pi r(\slE-\slF)\big)$, $0<r<1$, the variation function for the trace form is $-(\slE-\slF)$, whose flow $\exp(-t(\slE-\slF))$ has period $\pi$ in $\PSL$. The edge $N|\eulernumber(\seif)|$ is the range of a pants-curve rotation number, for instance the interval $[7/10,47/63]$ of Example~\ref{ex:fourfibres}(5).

(2) By the theorem of Duistermaat and Heckman \cite[Prop.~3.2 and Cor.~3.3, p.~266]{DuistermaatHeckman}, the volume of a toric manifold over a simplex is the product of the period and the edge, raised to the power $\stratn[N]-3$ and divided by $(\stratn[N]-3)!$. For $\stratn[N]=4$, $\pi|\charge|N|\eulernumber(\seif)|/6=2|\onshell(N)|/N$ (Theorem~\ref{thm:action}(1)).
\end{proof}

\subsection{The case \texorpdfstring{$\eulernumber=0$}{eu = 0}}\label{sec:euzero}

\begin{proposition}[Fibrations with $\eulernumber=0$]\label{prop:euzero}
Let $\charge\neq0$, and let the types \otype{a}, \otype{b}, \otype{c} of classical solutions be those of Section~\ref{sec:gv} (Figure~\ref{fig:soltypes}). The type \otype{b} solutions are the $\HN_N$-solutions (Definition~\ref{def:HNsolution}).
\begin{enumerate}
\item If $\eulernumber(\seif)=0$, then $\PerretAction(\conn,\proj)=0$ for every classical solution $(\conn,\proj)$ on $\seif$.
\item Let $\seif=\surf{\genus}\times S^1$. The fibre of the map $\cM(\seif)\to\cP/\Diff$ that sends a classical solution to the orbit of $\proj_q$ (Proposition~\ref{prop:solutions}(4)) is:
\begin{itemize}
\item $\Hom(\pi_1\surf{\genus},\rotK)\cong T^{2\genus}$ over the orbit of a constant $\projconst\notin\{\projN{N}\}_{N\ge1}$ (type \otype{a});
\item $\Hom(\pi_1\surf{\genus},\Stab(\proj))\cong(\R\times\Z_n)^{2\genus}$ over the orbit of a $\proj$ whose monodromy is hyperbolic or parabolic and whose lifted monodromy has translation number $n\ge1$ (type \otype{c}; Definition~\ref{def:monodromy}, Proposition~\ref{prop:stab}(7), Theorem~\ref{thm:constants}(4));
\item the Euler-zero character variety $\{\holrep\in\Hom(\pi_1\surf{\genus},\HN_N):\eulernumber(\holrepbar)=0\}/\HN_N$ over the orbit of $\projN{N}$ (type \otype{b}).
\end{itemize}
\item Let $\seif=\surf{\genus}\times S^1$. A type \otype{b} solution has \emph{holonomy irreducible over $\C$} if $\holrepbar:\pi_1\surf{\genus}\to\PSL$ fixes no point of $\C P^1$, that is, if $\holrepbar$ is conjugate neither into $\rotK$ nor into the upper triangular subgroup. Near the classes of the type \otype{a} solutions, of the type \otype{c} solutions with hyperbolic monodromy, and of the type \otype{b} solutions with holonomy irreducible over $\C$, $\cM(\seif)$ is a smooth manifold, of dimension $2\genus+1$, $2\genus+1$ and $6\genus-6$ respectively.
\item Let $\seif=\surf{\genus}\times S^1$ and $N\ge1$. Every neighbourhood of the class of the solution $(0,\projN{N})$, in the product frame $\theta$, contains classes of all three types and is not Hausdorff. No neighbourhood of this class is homeomorphic to an open subset of a Euclidean space.
\item Let $\seif=\surf{\genus}\times S^1$, and let $(\conn,\proj)=(0,\projN{N})$ in the product frame $\theta$. Then $H^0(\defcx)=\hlie_N$, and $\dim H^1(\defcx)=6\genus+3$ is larger than the dimension of each stratum in (3).
\item If $\eulernumber(\seif)=0$ and $\base$ has cone points, the fibre of $\cM(\seif)\to\cP/\Diff$ (Proposition~\ref{prop:solutions}(4)) over the orbit of a constant $\projconst\notin\{\projN{N}\}_{N\ge1}$ is a torsor under $\Hom(\pi_1\baseund,\rotK)\cong T^{2\genus}$.
\end{enumerate}
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:solutions}(4),(5), the fibre over the orbit of $\proj\in\cP$ is the set of $\holrep:\piorb{\base}\to\Stab(\proj)$ with suspension $\seif$, modulo conjugation by $\Stab(\proj)$.

(1) Type \otype{a}: the frames with $\proj_q=\projconst$ form a reduction to $\rotK$ (Proposition~\ref{prop:stab}(4)), so $\conn$ is a flat rotation connection and $\PerretAction=-2\pi\,\eulernumber(\seif)\,\projconst=0$ (Corollary~\ref{cor:rotation}(2)). Type \otype{b}: $\onshell(N)=0$ (Theorem~\ref{thm:action}(1)). Type \otype{c}: $\Stab(\proj)\cong\R\times\Z_n$ is abelian with Lie algebra $\R\vfY$ (Propositions~\ref{prop:stab}(1),(7), Theorem~\ref{thm:constants}(4)), and $\conn$ reduces to $\{q:\proj_q=\proj_{\baseframe}\}$, a reduction of $\frameQ$ to $\Stab(\proj_{\baseframe})$. On a finite cover $\Sigma'\to\base$ that kills the $\Z_n$-part and trivializes this reduction, $\ehres=d\theta+\psi\,\vfY(\theta)$ in a global frame of it, with a closed $1$-form $\psi$, by flatness. Then $d\ehres=\gvform\wedge\ehres$ with $\gvform=-\vfY'\psi$ (Definition~\ref{def:gvform}(1)), and $\gvform\wedge d\gvform=\vfY'\vfY''\,\psi\wedge d\theta\wedge\psi=0$. So $\GV=0$ on the cover, hence on $\seif$, as it multiplies by the degree, and $\PerretAction=0$ (Corollary~\ref{cor:gvflat}).

(2) Type \otype{a}: $\rotK$ is abelian, so conjugation is trivial, and every $\holrep:\pi_1\surf{\genus}\to\rotK$ has Euler number $0$, since its lifts commute. This gives $\rotK^{2\genus}$. Type \otype{c}: $\Stab(\proj)\cong\R\times\Z_n$, and its preimage in the universal cover of $\Diff$ is abelian (Proposition~\ref{prop:stab}(7)), so the Euler number is $0$, which gives $(\R\times\Z_n)^{2\genus}$. Type \otype{b}: apply Proposition~\ref{prop:solutions}(5) with $\proj_{\baseframe}=\projN{N}$. The suspension is $\surf{\genus}\times S^1$ if and only if $\eulernumber(\holrepbar)=0$, as in Proposition~\ref{prop:strata}(1).

(3) Type \otype{a}, and type \otype{c} with hyperbolic monodromy: since $\Stab(\proj_{\baseframe})$ is abelian, $\hflat{\holrep}$ is a trivial line bundle (Lemma~\ref{lem:Dbparallel}(3)), and the long exact sequence of Proposition~\ref{prop:defcomplex}(6) gives $H^0(\defcx)=\R$, the stabilizer. Its connecting map $H^0(\base;\hflat{\holrep}^*)\to H^2(\base;\hflat{\holrep})$ vanishes. Since the pullback to a finite cover is injective on $H^2(\base;\hflat{\holrep})$ and commutes with the connecting map, it suffices to show this on a finite cover on which $\conn=\psi\,\vfY(\theta)\,\partial_\theta$ in a global frame, with a closed $1$-form $\psi$, a generator $\vfY$ of $\ker\coad_\proj$ and $\proj$ independent of $x$, as in the proof of (1). Let $\beta$ be a quadratic differential on $S^1$ with $\pair{\beta}{\vfY}=1$, and let $\coad^{\mathrm{lin}}_\beta\vfY=2\beta\vfY'+\beta'\vfY$, as in the proof of Lemma~\ref{lem:Dbparallel}. Since $(\coad^{\mathrm{lin}}_\beta\vfY)\,\vfY=(\beta\vfY^2)'$ has mean zero, there is $\vfX\in\Vect$ with $\coad_\proj\vfX=-\coad^{\mathrm{lin}}_\beta\vfY$ (Lemma~\ref{lem:Dbparallel}(4)). Then $\dcov{\conn}(\psi\vfX)=0$ and $\dcov{\conn}\beta=-\psi\,\coad^{\mathrm{lin}}_\beta\vfY=\coad_\proj(\psi\vfX)$, so $(\psi\vfX,\beta)$ is a cocycle, and its image in $H^0(\base;\hflat{\holrep}^*)$ is not zero. So $H^1(\defcx)$ has dimension $2\genus+1$.

Type \otype{b} with holonomy irreducible over $\C$, which needs $\genus\ge2$: a nonzero invariant $\vfY\in\sltwo$, or a nontrivial element of the centralizer of $\holrepbar$, would put the image in the centralizer of a one-parameter subgroup, conjugate to $\rotK$, to the diagonal subgroup or to the unipotent subgroup, which fixes a point of $\C P^1$. So $H^0(\pi_1\surf{\genus};\sltwo)=0$ and the centralizer of $\holrepbar$ is trivial, and $(\Z_N)^{2\genus}$ acts freely on the lifts, as in Proposition~\ref{prop:strata}(2). Hence $H^0(\base;\hflat{\holrep})=0$, and $H^2(\base;\hflat{\holrep})=0$ by Poincar\'e duality, as $\hflat{\holrep}\cong\hflat{\holrep}^*$ by the Killing form. The representations irreducible over $\C$ are open in $\Hom(\pi_1\surf{\genus},\PSL)$, and $\PSL$ acts on them freely and properly, as they are the real points of the stable locus of $\PSLC$ \cite[Thm.~1.1, Prop.~1.1]{JohnsonMillson}. Irreducibility over $\C$ excludes the non-abelian upper triangular $\holrepbar$, which also have $H^0=0$ but whose orbits are not closed. The dimension is $6\genus-6$ \cite[\S1.3, p.~205]{Goldman84}, and the long exact sequence of Proposition~\ref{prop:defcomplex}(6) gives $H^1(\defcx)=H^1(\base;\hflat{\holrep})$, of dimension $-3\eulerchar(\surf{\genus})=6\genus-6$.

Near these classes the solutions are of the same type. Near a type \otype{a} orbit the translation number of the lifted monodromy stays in the same open interval $(k,k+1)$, or in $[0,1)$ if it is $0$, so the nearby orbits contain constants other than the $\projN{N}$ (Proposition~\ref{prop:orbits}(2)). Near a type \otype{c} orbit with hyperbolic monodromy, the monodromy stays hyperbolic and the translation number of the lifted monodromy stays the same. Near a type \otype{b} class with holonomy irreducible over $\C$ the holonomy stays non-abelian, whereas types \otype{a} and \otype{c} have abelian holonomy.

The parameters of these families are continuous functions of the class, for the quotient topology (Proposition~\ref{prop:solutions}(5)), and the class depends continuously on the parameters. So each family is homeomorphic to its space of parameters, a manifold, and by the previous paragraph it is open in $\cM(\seif)$. For type \otype{b} the continuity is the normalization in a fixed fibre in the proof of Proposition~\ref{prop:strata}(1). For types \otype{a} and \otype{c}, the translation number of the lifted monodromy and the trace of the monodromy are continuous by Theorem~\ref{thm:virmonodromy}(1). For type \otype{a}, the constant $\projconst$ is a continuous function of the translation number where that is positive, and of the trace where the translation number is less than $1$. The holonomy $\holrep(\gamma)$ is a rotation, determined by its rotation number, which is continuous and invariant under conjugation, and the class is a continuous function of $\projconst$ and $\holrep$.

For type \otype{c}, write $\holrep(\gamma)=\zeta\exp(s\vfY)$, with $\zeta\in\Stab(\proj_{\baseframe})$ of order dividing $n$ and $\vfY$ the generator of the identity component whose derivative is $1$ at its zeros over the attracting eigenline of the monodromy. The rotation number of $\holrep(\gamma)$ determines $\zeta$. The zeros over the attracting eigenline depend continuously on $\proj_{\baseframe}$, and the derivative of $\holrep(\gamma)^n$ at them is $e^{ns}$, so $s$ is continuous. Conversely, the map $\cP\to\cP/\Diff$ is open, so by Theorem~\ref{thm:virmonodromy}(1), for traces $t_k\to t$ and a given $\proj$ with trace $t$ there are $\proj_k\to\proj$ with traces $t_k$. Since $\zeta$ and $\vfY$ depend continuously on $\proj$, the class depends continuously on the parameters.

(5) At $(0,\projN{N})$, $\hflat{\holrep}=\surf{\genus}\times\hlie_N$ is trivial, so the long exact sequence of Proposition~\ref{prop:defcomplex}(6) gives $H^0(\defcx)=H^0(\base;\hlie_N)=\hlie_N$. The connecting map $H^0(\base;\hlie_N^*)\to H^2(\base;\hlie_N)$ vanishes, since $(0,\beta)$ with $\beta$ constant along $\surf{\genus}$ is a cocycle. So $\dim H^1(\defcx)=\dim H^1(\surf{\genus};\hlie_N)+\dim H^0(\surf{\genus};\hlie_N^*)=6\genus+3$, larger than $2\genus+1$ and $6\genus-6$.

(4) The map $\proj\mapsto(0,\proj)$ is continuous and equivariant for fibre diffeomorphisms constant on the base, so it induces a continuous injective map $\cP/\Diff\to\cM(\surf{\genus}\times S^1)$ (Proposition~\ref{prop:solutions}(5)). For $t>0$, with $\slE,\slH$ as in Definition~\ref{def:circleconn}(1), centrality of $\rtil_{N\pi}$ gives the identity in $\Gcov$
\[
\exp\big(\tfrac12(\log t)\slH\big)\,
\rtil_{N\pi}\exp(\slE)\,
\exp\big(-\tfrac12(\log t)\slH\big)
=\rtil_{N\pi}\exp(t\slE)
\xrightarrow{t\to0^+}\rtil_{N\pi}.
\]
The homeomorphism of Theorem~\ref{thm:virmonodromy}(1) implies that the class of $(0,\projN{N})$ lies in the closure of the singleton defined by a type \otype{c} solution $(0,\proj')$ with lifted monodromy conjugate to $\rtil_{N\pi}\exp(\slE)$. Every neighbourhood of the first class contains the second, whose singleton is not closed in that neighbourhood. Thus no such neighbourhood is Hausdorff or homeomorphic to an open subset of a Euclidean space. Type \otype{a} classes $(0,\projconst)$ with $\projconst\to\projN{N}$ also converge to $(0,\projN{N})$, which is itself of type \otype{b}.

The other type \otype{b} classes with abelian holonomy need not be singular. Let $\seif=T^2\times S^1$ and $N=1$, and let $\holrep$ send one generator of $\pi_1T^2$ to $\rot_{2\pi/3}$ and the other to $\mathrm{id}$. Type \otype{c} classes do not come near the type \otype{b} solution with holonomy $\holrep$. Near $\projN{1}$ their lifted monodromy has translation number $1$, so their stabilizer $\Stab(\proj)\cong\R$ is the flow of a vector field with zeros (Proposition~\ref{prop:stab}(1),(6),(7)), whose elements have rotation number $0$, while $\rot_{2\pi/3}$ has rotation number $\frac13$. Commuting holonomies near $\holrep$ are conjugate to pairs of rotations $(\rot_\alpha,\rot_\beta)$, since the centralizer in $\PSL$ of an elliptic element that is not an involution is a conjugate of $\PSO$. So near this class $\cM(\seif)$ consists of the classes of the type \otype{a} solutions with a constant $\projconst$ near $\projN{1}$ and holonomy $(\rot_\alpha,\rot_\beta)$, and of the type \otype{b} solutions with holonomy $(\rot_\alpha,\rot_\beta)$. It is a manifold of dimension $3$ there, with coordinates $\projconst$, $\alpha$ and $\beta$.

(6) The base is good. A bad base is $\orbsphere{p}$ or $\orbsphere{p,q}$ with $p\neq q$ (Theorem~\ref{thm:badorbifolds}(1)), and there $\eulernumber(\seif)=-\sum_j\seifb_j/\seifa_j$ is not $0$, since $\gcd(\seifa_j,\seifb_j)=1$. For type \otype{a}, $\rotK$ is abelian, so $\holrep(\coneloop{j})=\rot_{2\pi\seifnu_j/\seifa_j}$ is forced. Then $\prod_j\holrep(\coneloop{j})=\mathrm{id}$, since $\sum_j\seifnu_j/\seifa_j\equiv-\sum_j\seifb_j/\seifa_j=\eulernumber(\seif)=0\pmod1$, the elements $\holrep(\gena{i}),\holrep(\genb{i})\in\rotK$ are free, and $\eulernumber(\holrep)=0$, since the lifts commute. The suspension is a Seifert fibration with the local invariants $\seifnu_j$ of $\seif$ and Euler number $0$ (Propositions~\ref{prop:suspension}(1),(2) and~\ref{prop:eurepclassical}(2)), so it is isomorphic to $\seif$ over $\mathrm{id}_\base$ (Lemma~\ref{lem:fixedbase}(2)). This gives a $\Hom(\pi_1\baseund,\rotK)$-torsor.
\end{proof}

%% file: paper1/s7_chern_simons.tex
\section{Relation to \texorpdfstring{$\SL$}{SL(2,R)} Chern--Simons theory}\label{sec:cs}

Drinfeld--Sokolov reduction along the fibres associates an $\SL$-connection on the Seifert manifold $\seif$ to a Perret field. The Perret action is the Chern--Simons action of this connection at the level $\charge/6$, where $\charge$ is the central charge (Theorem~\ref{thm:csaction}), and the classical solutions are the fields for which the connection is flat (Proposition~\ref{prop:dsflat}(2)).

The gauge group of the Perret theory is the group $\Aut(\frameQ)$ of vertical diffeomorphisms of $\seif$, where $\frameQ$ is the frame bundle of the fibres. The extended gauge group of Chern--Simons theory is generated by these diffeomorphisms and the $\SL$ gauge transformations. In it, the stabilizer of the image of the space of Perret fields is isomorphic to $\Aut(\frameQ)\times\Z_2$, with $\Z_2$ acting trivially (Proposition~\ref{prop:dsstab}(2)). Elements outside this stabilizer can relate the images of distinct Perret gauge classes (Proposition~\ref{prop:dsmoduli}(3)). The standing hypothesis of nonzero central charge (Section~\ref{sec:HNsol}) is used from Section~\ref{sec:dsmap} on.

\subsection{Chern--Simons theory and its history as a gravity theory}\label{sec:csintro}

In first-order form, three-dimensional gravity with negative cosmological constant on a closed $3$-manifold is the difference of the Chern--Simons actions at the level $\lev=\ell/4G$ (Definition~\ref{def:cs}(2)) of two $\SL$-connections, the spin connection plus and minus the dreibein divided by $\ell$. Here $\ell$ is the AdS radius and $G$ is Newton's constant (Ach\'ucarro--Townsend \cite{AchucarroTownsend}, Witten \cite{Witten88grav}). For an invertible dreibein, the pairs of flat connections are the solutions of Einstein's equations. With the boundary conditions of Brown and Henneaux \cite{BrownHenneaux}, the asymptotic symmetries of AdS$_3$ gravity form two Virasoro algebras with central charge $\charge=3\ell/2G$. Coussaert, Henneaux and van Driel \cite{CHvD} showed that these boundary conditions reduce the Chern--Simons theory to the $\SL$ Wess--Zumino--Witten model on the boundary and impose on it the constraints of the Hamiltonian (Drinfeld--Sokolov) reduction to Liouville theory. In two dimensions, gravity in the light-cone gauge has a hidden chiral $\SL$ current algebra (Polyakov \cite{Polyakov87}). The physical state conditions of $\SL$ Chern--Simons theory, in a non-standard polarization, are the Virasoro Ward identities (H.~Verlinde \cite{Verlinde90}). Bershadsky and Ooguri \cite{BershadskyOoguri} obtained the Virasoro algebra from the $\SL$ current algebra by quantum Drinfeld--Sokolov reduction. Perret \cite{Perret} wrote Polyakov's chiral induced gravity on $\base\times S^1$ in first-order form. On $\base\times S^1$ the theory of this paper is Perret's (Proposition~\ref{prop:perret}, Remark~\ref{rem:perretsol}). Here the Drinfeld--Sokolov condition holds along every fibre of a closed Seifert fibration, not at a boundary. There is one chiral copy and no metric, and the level is $\kbare=\charge/6$ (Theorem~\ref{thm:csaction}, Remark~\ref{rem:brownhenneaux}).

\begin{definition}[Chern--Simons theory; (1) Alekseev--Meinrenken \cite{AlekseevMeinrenken}]\label{def:cs}
Throughout this section, $\pi:\seif\to\Sorb$ is a closed connected Seifert fibration (Definition~\ref{def:seifert}), oriented by the base followed by the fibre. $\frameQ$ is its frame bundle (Definition~\ref{def:frame}), and $\rotP\subset\frameQ$ is a reduction (Definition~\ref{def:reduction}), fixed throughout. The rotation frames of $\rotP$ give the fibre coordinate $\theta$ and the vertical vector field $\partial_\theta$ (Definition~\ref{def:reduction}(2)). $\DiffX$ is the group of orientation-preserving diffeomorphisms of $\seif$. The following are as in Definition~\ref{def:circleconn}: the basis $\slE,\slF,\slH$ of $\sltwo$, the standard basis $\stdvec{1},\stdvec{2}$ of $\R^2$, the upper triangular subgroup $\borel\subset\SL$, its identity component $\borel_0$ and the unipotent subgroup $\unip\subset\borel_0$.
\begin{enumerate}
\item $\Conn(\seif)=\Omega^1(\seif;\sltwo)$. An element $\DSconn\in\Conn(\seif)$ stands for the connection $d+\DSconn$ on $\seif\times\R^2$, with curvature $\curv_{\DSconn}=d\DSconn+\DSconn\wedge\DSconn$. $\Flat(\seif)\subset\Conn(\seif)$ is the set of flat connections. The \emph{Borel components} of $\DSconn$ are its matrix entries, $\DSconn=\big(\begin{smallmatrix}\DSconn_{11}&\DSconn_{12}\\ \DSconn_{21}&-\DSconn_{11}\end{smallmatrix}\big)$ \cite[\S5.4, (70) and the proof of Thm.~5.11]{AlekseevMeinrenken}. For a loop $\gamma$ in $\seif$, $\Hol_\gamma(\DSconn)\in\SL$ is the inverse of the parallel transport of vectors around $\gamma$, as in Definition~\ref{def:circleconn}. For flat $\DSconn$, $\gamma\mapsto\Hol_\gamma(\DSconn)$ is the \emph{holonomy representation} of $\pi_1(\seif)$, in the convention of Definition~\ref{def:holrep}(1). A flat $\DSconn$ is \emph{irreducible over $\C$} if its holonomy preserves no line in $\C^2$.
\item $\CS(\DSconn)=\int_\seif\Tr\big(\DSconn\wedge d\DSconn+\tfrac23\,\DSconn\wedge\DSconn\wedge\DSconn\big)$. The \emph{Chern--Simons action at level $\lev\in\R$} is $\frac{\lev}{4\pi}\CS$.
\item The group $\DiffX\ltimes\Map(\seif,\SL)$ has the product $(\gauge_1,\jetg_1)(\gauge_2,\jetg_2)=\big(\gauge_1\circ\gauge_2,\allowbreak(\gauge_2^*\jetg_1)\,\jetg_2\big)$. It acts on $\Conn(\seif)$ on the right by $\DSconn\cdot(\gauge,\jetg)=\jetg^{-1}(\gauge^*\DSconn)\,\jetg+\jetg^{-1}d\jetg$. Its subgroup $\Map(\seif,\SL)$ is the \emph{gauge group}.
\item The \emph{extended gauge group} is $\Gext=\Diffv\ltimes\Map(\seif,\SL)$. Here $\Diffv=\Aut(\frameQ)$ is the group of vertical diffeomorphisms (Definition~\ref{def:frame}(2)).
\end{enumerate}
\end{definition}
The formula in (3) is a right action for this product, since $(\gauge_1\circ\gauge_2)^*=\gauge_2^*\gauge_1^*$, and $\Gext$ is a subgroup, since $\Map(\seif,\SL)$ is normal and $\Diffv\subset\DiffX$ (Definition~\ref{def:frame}(2)). In (1), $\Hol_\gamma(\DSconn\cdot\jetg)=\jetg(\gamma(0))^{-1}\Hol_\gamma(\DSconn)\,\jetg(\gamma(0))$, and $\gamma\mapsto\Hol_\gamma(\DSconn)$ is a homomorphism because the transport is inverted, as in Definitions~\ref{def:circleconn}(5) and~\ref{def:holrep}(1).

\begin{proposition}[The level is real]\label{prop:csinv}
For every $\lev\in\R$, $\frac{\lev}{4\pi}\CS$ is invariant under $\DiffX\ltimes\Map(\seif,\SL)$.
\end{proposition}
\begin{proof}
The functional $\CS$ is invariant under orientation-preserving diffeomorphisms, $\CS(\gauge^*\DSconn)=\CS(\DSconn)$. For $\jetg:\seif\to\SL$, $\CS(\DSconn\cdot\jetg)-\CS(\DSconn)=-\frac13\int_\seif\jetg^*\Tr(\mu\wedge\mu\wedge\mu)$, where $\mu$ is the Maurer--Cartan form of $\SL$, since the remaining term is exact and integrates to zero over the closed manifold $\seif$. The invariant $3$-form $\Tr(\mu\wedge\mu\wedge\mu)$ is closed, and $H^3(\SL;\R)=H^3(\mathrm{SO}(2);\R)=0$, so it is exact and the integral vanishes.
\end{proof}

\begin{proposition}[Borel form; (3) compare Brooks--Goldman \cite{BrooksGoldman}, Derbez--Wang \cite{DerbezWang}]\label{prop:borel}
Let $\DSconn\in\Conn(\seif)$.
\begin{enumerate}
\item $\curv_{\DSconn}=(d\DSconn_{11}+\DSconn_{12}\wedge\DSconn_{21})\,\slH+(d\DSconn_{12}+2\DSconn_{11}\wedge\DSconn_{12})\,\slE+(d\DSconn_{21}-2\DSconn_{11}\wedge\DSconn_{21})\,\slF$.
\item $\CS(\DSconn)$ is an affine function of $\DSconn_{12}$:
\[
\CS(\DSconn)=2\int_\seif\DSconn_{11}\wedge d\DSconn_{11}+2\int_\seif\DSconn_{12}\wedge(d\DSconn_{21}-2\DSconn_{11}\wedge\DSconn_{21}).
\]
\item Suppose $\DSconn_{21}$ vanishes nowhere and $d\DSconn_{21}=2\DSconn_{11}\wedge\DSconn_{21}$. Then $\ker\DSconn_{21}$ is a transversely oriented foliation with Godbillon--Vey form $2\DSconn_{11}$ (Definition~\ref{def:gvform}(1)), and $\CS(\DSconn)=\frac12\GV(\ker\DSconn_{21})$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) This is $\curv_{\DSconn}=d\DSconn+\frac12[\DSconn\wedge\DSconn]$, with $[\slH,\slE]=2\slE$, $[\slH,\slF]=-2\slF$ and $[\slE,\slF]=\slH$.

(2) Pointwise, $\Tr(\DSconn\wedge d\DSconn)=2\DSconn_{11}\wedge d\DSconn_{11}+2\DSconn_{12}\wedge d\DSconn_{21}-d(\DSconn_{21}\wedge\DSconn_{12})$ and $\frac23\Tr(\DSconn\wedge\DSconn\wedge\DSconn)=-4\,\DSconn_{12}\wedge\DSconn_{11}\wedge\DSconn_{21}$. Integrating over the closed manifold $\seif$ gives the formula, which is affine in $\DSconn_{12}$.

(3) Compare \cite[Prop.~2.12]{DerbezWang}, the flat case, which Derbez and Wang credit to Khoi, and \cite[Prop.~2.9]{DerbezWang}, where $\GV=\mathrm{Vol}$ after Brooks--Goldman \cite{BrooksGoldman}. The equation $d\DSconn_{21}=2\DSconn_{11}\wedge\DSconn_{21}$ gives $\DSconn_{21}\wedge d\DSconn_{21}=0$, so $\ker\DSconn_{21}$ is a foliation by the Frobenius theorem. It is transversely oriented by $\DSconn_{21}$, and its Godbillon--Vey form for $\DSconn_{21}$ is $2\DSconn_{11}$ (Definition~\ref{def:gvform}(1)). The second term of (2) vanishes, and $\CS(\DSconn)=\frac12\int_\seif(2\DSconn_{11})\wedge d(2\DSconn_{11})=\frac12\GV(\ker\DSconn_{21})$.
\end{proof}

\subsection{The Drinfeld--Sokolov map}\label{sec:dsmap}

\begin{definition}[The Drinfeld--Sokolov map]\label{def:dsconn}
Let $\charge\neq0$, and let $(\conn,\proj)\in\fields$ be a field (Definition~\ref{def:action}(1)). It consists of a connection $\conn$ on $\frameQ$, with Ehresmann connection $\ehres$ (Proposition~\ref{prop:connections}(1)), and a fibrewise projective structure $\proj$. Let $\jetbun=J^1_{\mathrm v}(\vdens{-1/2})$ be the bundle of vertical $1$-jets of fibrewise densities of weight $-\frac12$. On each fibre $\fibre{x}$, $\jetbun$ is the jet bundle $\jetbun_{\fibre{x}}$ of Definition~\ref{def:jetcircle}(1). For such a density $u$, $\jet(u)$ is its vertical $1$-jet. $\hillop_\proj$ is the fibrewise Hill operator of $\proj$ (Definition~\ref{def:jetcircle}(2)).
\begin{enumerate}
\item The \emph{Drinfeld--Sokolov connection} $\DSmap(\conn,\proj)$ is the connection $\nabla$ on $\jetbun$ such that, for every local fibrewise solution $u$ of $\hillop_\proj u=0$:
\begin{enumerate}
\item[(i)] $\nabla_V\jet(u)=0$ for vertical $V$, that is, $\nabla$ is the Hill jet connection on each fibre (Definition~\ref{def:jetcircle}(2)).
\item[(ii)] $\nabla_{\tilde v}\jet(u)=\jet(\Lie_{\tilde v}u)$ for the horizontal lift $\tilde v\in\ker\ehres$ of every vector field $v$ on the base.
\end{enumerate}
It is well defined and uses no reduction (Lemma~\ref{lem:dslocal}(3)).
\item The reduction $\rotP$ trivializes $\jetbun$ by $\jettriv{\rotP}:\jet(u)\mapsto(\partial_\theta u,u)^T$ in rotation frames. The \emph{Drinfeld--Sokolov map} $\DSmap=\DSmap_\rotP:\fields\to\Conn(\seif)$ sends $(\conn,\proj)$ to the connection form of $\DSmap(\conn,\proj)$ in $\jettriv{\rotP}$.
\end{enumerate}
\end{definition}

\begin{lemma}[Local formula]\label{lem:dslocal}
Let $(\conn,\proj)\in\fields$. In rotation frames over base coordinates $(x^1,x^2)$, it has Ehresmann form $\ehres$ (Definition~\ref{def:reduction}(2)), Godbillon--Vey form $\gvform$ (Definition~\ref{def:gvform}(2)) and Hill potential $\hillpot=\hillpot_\proj$ (Definition~\ref{def:projective}(4)), and we write $\conn=\conn_i\,dx^i$. The Drinfeld--Sokolov lift $\DS_\hillpot$ and the oper $\oper_\hillpot$ of Definition~\ref{def:jetcircle}(3) are applied to functions on $\seif$ and to forms with values in vertical vector fields, with $\infgauge'$ read as $\Lie_{\partial_\theta}\infgauge$.
\begin{enumerate}
\item $\jettriv{\rotP}$ is an $\SL$-trivialization of $\jetbun$ with $\jettriv{\rotP}(\jetline)=\seif\times\R\stdvec{1}$. Here $\jetline\subset\jetbun$ is the line of jets with value zero (Definition~\ref{def:jetcircle}(1)).
\item In $\jettriv{\rotP}$, $\DSmap(\conn,\proj)=\DS_\hillpot(\ehres)=\oper_\hillpot\,d\theta+\DS_\hillpot(\conn_i)\,dx^i$. Its Borel components are $\DSmap_{11}=\frac12\gvform$, $\DSmap_{21}=-\ehres$ and $\DSmap_{12}=\hillpot\ehres+\frac12\Lie_{\partial_\theta}^2\ehres$.
\item $\DSmap(\conn,\proj)$ exists, is unique and is an $\SL$-connection. Its parallel sections are the $\jet(u)$ with $\hillop_\proj u=0$ and $\Lie_{\tilde v}u=0$ for all horizontal lifts $\tilde v$.
\item Take the connection form of $\DSmap(\conn,\proj)$ in an $\SL$-trivialization of $\jetbun$. Its Chern--Simons functional does not depend on the trivialization, and this number is denoted $\CS(\DSmap(\conn,\proj))$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) On each fibre, $\jettriv{\rotP}$ is the $\SL$-trivialization of Lemma~\ref{lem:dscircle}(1)(a), which maps $\jetline$ to $\R\stdvec{1}$. A change of rotation frames shifts $\theta$ by a function on the base and does not change $\partial_\theta$, so $\jettriv{\rotP}$ is defined globally.

(2) Apply $\DS_\hillpot$ to $\ehres=d\theta+\conn_i\,dx^i$ (Proposition~\ref{prop:connections}(2)), with $\DS_\hillpot(\partial_\theta)=\oper_\hillpot$ (Definition~\ref{def:jetcircle}(3)). The diagonal entry is $-\frac12\Lie_{\partial_\theta}\ehres=-\frac12\conn_i'\,dx^i=\frac12\gvform$ (Definition~\ref{def:gvform}(2)), and the other entries are those of Definition~\ref{def:jetcircle}(3).

(3) The jets of local solutions span $\jetbun$. Property (i) holds on each fibre by Lemma~\ref{lem:dscircle}(1)(b). For (ii), along $\tilde v=v^i(\partial_i-\conn_i\partial_\theta)$ we have $\Lie_{\tilde v}u=v^i(\partial_iu-\conn_iu'+\frac12\conn_i'u)$, and $\DS_\hillpot(\infgauge)\,\jet(u)=-\jet(\Lie_\infgauge u)$ (Lemma~\ref{lem:dscircle}(3)) together with (i) gives $(d+\DS_\hillpot(\ehres))_{\tilde v}\,\jet(u)=\jet(\Lie_{\tilde v}u)$. A connection is determined by the derivatives of a spanning family of sections, so $d+\DS_\hillpot(\ehres)$ is the unique connection with (i) and (ii). It is trace-free, hence an $\SL$-connection, and its parallel sections are read off from (i) and (ii).

(4) Two $\SL$-trivializations differ by a map $\seif\to\SL$, which acts on the connection form as a gauge transformation, and $\CS$ is gauge invariant (Proposition~\ref{prop:csinv}).
\end{proof}

\begin{definition}[Drinfeld--Sokolov form]\label{def:dsform}
A $1$-form on $\seif$ is \emph{horizontal} if it vanishes on $\partial_\theta$. A connection $\DSconn\in\Conn(\seif)$ is in \emph{Drinfeld--Sokolov form} if $\DSconn_{21}(\partial_\theta)=-1$ and $\DSconn_{11}(\partial_\theta)=0$.
\end{definition}

\begin{lemma}[Drinfeld--Sokolov gauge; compare Alekseev--Meinrenken \cite{AlekseevMeinrenken}]\label{lem:dsform}
Let $\DSconn\in\Conn(\seif)$.
\begin{enumerate}
\item Suppose $\DSconn_{21}(\partial_\theta)<0$ on $\seif$. Then there is $\jetg\in\Map(\seif,\borel_0)$ with $\DSconn\cdot\jetg$ in Drinfeld--Sokolov form, and the $\jetg'\in\Map(\seif,\borel)$ with this property are exactly $\pm\jetg$.
\item Suppose $\DSconn$ is in Drinfeld--Sokolov form. Then $\DSconn_{21}=-\ehres$ for the Ehresmann form $\ehres$ of a unique connection $\conn$ on $\frameQ$, and $\DSconn_{12}=\hillpot\ehres+v$ with $\hillpot=\DSconn_{12}(\partial_\theta)$ and $v$ horizontal.
\end{enumerate}
\end{lemma}
\begin{proof}
On a circle, the unipotent step is Theorem~\ref{thm:classicalds}(1) \cite[Thm.~5.11 and its proof]{AlekseevMeinrenken}. The gauge transformation $\diag(a,a^{-1})$, for a positive function $a$, sends the Borel components $(\DSconn_{11},\DSconn_{12},\DSconn_{21})$ to $(\DSconn_{11}+d\log a,\,a^{-2}\DSconn_{12},\,a^2\DSconn_{21})$, and for a function $t$, $\exp(t\,\slE)$ sends them to $(\DSconn_{11}-t\DSconn_{21},\,\DSconn_{12}+2t\DSconn_{11}-t^2\DSconn_{21}+dt,\,\DSconn_{21})$.

(1) Take $a=(-\DSconn_{21}(\partial_\theta))^{-1/2}$, and then the $t$ that makes the new $\DSconn_{11}(\partial_\theta)$ vanish. Then $\jetg=\diag(a,a^{-1})\exp(t\,\slE)\in\Map(\seif,\borel_0)$. By the same formulas, an element of $\borel=\{\pm I\}\times\borel_0$ that preserves Drinfeld--Sokolov form has $a^2=1$ and $t=0$, so it is $\pm I$.

(2) The form $\ehres=-\DSconn_{21}$ has $\ehres(\partial_\theta)=1$, so it is the Ehresmann form of a unique connection $\conn$ (Proposition~\ref{prop:connections}(1)), and $v=\DSconn_{12}-\hillpot\ehres$ vanishes on $\partial_\theta$.
\end{proof}

\begin{proposition}[The fibre oper]\label{prop:dsfibre}
Let $(\conn,\proj)\in\fields$ with $\hillpot=\hillpot_\proj$, and let $x\in\Sorb$ be a regular point. Identify the fibre $\fibre{x}$ with $\R/2\pi\Z$ by a rotation frame.
\begin{enumerate}
\item The pullback of $\DSmap(\conn,\proj)$ to $\fibre{x}$ is the oper $\oper_\hillpot\,d\theta$ of $\proj|_{\fibre{x}}$. Its parallel sections are the jets $\jet(u)$ with $\hillop_\proj u=0$.
\item The holonomy of $\DSmap(\conn,\proj)$ around the oriented fibre $\fibre{x}$ is conjugate in $\SL$ to the monodromy $\monod(\proj|_{\fibre{x}})$. The lift to $\Gcov$ of the path of inverse parallel transports is conjugate to the lifted monodromy $\liftmonod(\proj|_{\fibre{x}})$ (Definition~\ref{def:monodromy}, Lemma~\ref{lem:angle}).
\item Let $\wrep$ be a finite-dimensional representation of $\SL$. Then the fibre Wilson loop $\Tr_\wrep\Hol_{\fibre{x}}\DSmap(\conn,\proj)$ equals $\Tr_\wrep\monod(\proj|_{\fibre{x}})$. As a function of $x$, it is the same for $(\conn,\proj)$ as for $\gauge\cdot(\conn,\proj)$, for every $\gauge\in\Aut(\frameQ)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Pull back Lemma~\ref{lem:dslocal}(2) to $\fibre{x}$, where $dx^i=0$. The parallel sections are given by Lemma~\ref{lem:dscircle}(1).

(2) This is Proposition~\ref{prop:operhol}(2) for $\proj|_{\fibre{x}}$.

(3) $\Tr_\wrep$ is a class function, so (2) gives the formula. A gauge transformation $\gauge$ restricts to a diffeomorphism of $\fibre{x}$ and moves $\proj|_{\fibre{x}}$ within its $\Diff$-orbit, on which the conjugacy class of $\monod$ is constant (Proposition~\ref{prop:orbits}(1)).
\end{proof}

\begin{example}[Two Perret gauge classes on $S^2\times S^1$]\label{ex:productds}
On the product fibration $\seif=S^2\times S^1$, which has $\eulernumber(\seif)=0$, the fields $(0,\projN{1})$ and $(0,\projN{3})$, with $\projN{1}=-\charge/24$ and $\projN{3}=-3\charge/8$ (Example~\ref{ex:oddmonodromy}), are classical solutions in distinct Perret gauge classes. Their Drinfeld--Sokolov images $\DSconn_1$ and $\DSconn_3$ are
\[
\DSconn_1=
\begin{pmatrix}0&1/4\\-1&0\end{pmatrix}d\theta,
\qquad
\DSconn_3=
\begin{pmatrix}0&9/4\\-1&0\end{pmatrix}d\theta.
\]
Both have fibre holonomy $-I$. They are in the same $\Map(\seif,\SL)$-orbit, by the periodic gauge transformation
\[
\jetg(\theta):=\exp(-\theta\oper_{1/4})\exp(\theta\oper_{9/4}),
\qquad
\DSconn_1\cdot\jetg=\DSconn_3,
\]
where $\oper_\hillpot$ is the oper matrix of Definition~\ref{def:jetcircle}(3).
\end{example}
\begin{proof}
Both fields satisfy $\curv=0$ and $\covd\proj=0$, and a Perret gauge equivalence would identify the two fibre orbits, contrary to Example~\ref{ex:oddmonodromy}. Lemma~\ref{lem:dslocal}(2) gives the matrices. Their oper exponentials at $2\pi$ are both $-I$, so $\jetg$ is periodic. Finally $d\jetg=-\DSconn_1\jetg+\jetg\DSconn_3$, which is the stated gauge identity.
\end{proof}

\begin{proposition}[Projective structures without a constant representative]\label{prop:offshell}
Let the central charge $\charge$ and the Euler number $\eulernumber(\seif)$ be nonzero, and let $\proj$ be a fibrewise projective structure on $\seif$ (Proposition~\ref{prop:splitting}). Then there is a frame $q\in\frameQ$ for which $\proj_q$ lies in the $\Diff$-orbit of a constant.
\end{proposition}
\begin{proof}
Suppose not. Then for every frame $q$ the monodromy $\monod(\proj_q)$ is hyperbolic or parabolic and the lifted monodromy $\liftmonod(\proj_q)$ has translation number at least $1$ (Theorem~\ref{thm:constants}(4), Proposition~\ref{prop:orbits}(2)).

Let $\mu_q$ be the eigenvalue of $\monod(\proj_q)$ of largest modulus, and let $w_q$ span the line of solutions $w$ of Hill's equation of $\proj_q$ with $w(\theta+2\pi)=\mu_qw(\theta)$. The line depends continuously on $q$ and changes with the frame by Proposition~\ref{prop:coadjoint}(4)(a), so its zero set in the fibre $\fibre{x}$ does not depend on the frame.

For a normalized lift $\nlift$ with angle function $\anglefn$, $w_q=a|\nlift|\sin(\anglefn-\anglefn_0)$ with $a\neq0$, and its zeros are simple and lie where $\anglefn\in\anglefn_0+\pi\Z$ (Lemma~\ref{lem:angle}(1)). Since $w_q$ is an eigen-solution, $\monod(\proj_q)$ fixes the point $(\sin\anglefn_0:\cos\anglefn_0)$ of $\R P^1$, so $\liftmonod$ preserves $\anglefn_0+\pi\Z$. As the translation $\rtil_\pi$ by $\pi$ is central in $\Gcov$, $\liftmonod(\anglefn_0+j\pi)=\anglefn_0+(j+N)\pi$ with $N=\transl(\liftmonod)\ge1$. By Lemma~\ref{lem:angle}(4), $\anglefn$ maps a period $[\theta,\theta+2\pi)$ onto $[\anglefn(\theta),\liftmonod(\anglefn(\theta)))$, so $w_q$ has exactly $N$ zeros in each period, and $N$ is constant because $\seif$ is connected.

The zero sets form a closed surface $\Sigma'\subset\seif$ transverse to the fibres. Where $\monod(\proj_q)$ is parabolic, the two eigenlines meet, and $\Sigma'$ is only continuous in $x$. Lemma~\ref{lem:transverse} makes $\Sigma'$ an $N$-sheeted orbifold cover of $\base$ and gives $\eulernumber(\seif)=0$, a contradiction.
\end{proof}

\begin{remark}[Perret's fibre Wilson loops; Perret \cite{Perret}]\label{rem:perretloops}
Let $x$ be a regular point, and identify $\fibre{x}$ with $\R/2\pi\Z$ by a rotation frame. Let $m$ be an eigenvalue of the monodromy $\monod(\proj|_{\fibre{x}})$ (Definition~\ref{def:monodromy}(1)), and let $u$ be a nowhere-vanishing, possibly complex, solution of $\hillop_\proj u=0$ on $\fibre{x}$ with $u(\theta+2\pi)=m\,u(\theta)$. Such a $u$ exists if and only if the $\Diff$-orbit of $\proj|_{\fibre{x}}$ is of type \otype{a} or \otype{b} (Definition~\ref{def:casimir}(2)). Then $\Pell=2u'/u$ is $2\pi$-periodic with $\proj=\lam(\Pell'+\frac12\Pell^2)$ on $\fibre{x}$ (Perret's Miura form \cite{Perret}, Corollary~\ref{cor:miura}). Perret's abelian connection \cite{Perret}, $\PA=\gvform+\Pell\,\ehres$ as in Corollary~\ref{cor:miura}(1), restricts to $\Pell\,d\theta$ on $\fibre{x}$. For $s\in\frac12\Z$, Perret's fibre Wilson loop \cite[(4.8)]{Perret} is $e^{s\oint_{\fibre{x}}\PA}=m^{2s}$. For $j\in\frac12\Z_{\ge0}$, the sum of these loops over the weights $s=-j,-j+1,\dots,j$ of the spin-$j$ representation $V_j$ of $\SL$ is the fibre Wilson loop $\Tr_{V_j}\Hol_{\fibre{x}}\DSmap(\conn,\proj)$ (Proposition~\ref{prop:dsfibre}(3)).
\end{remark}
\begin{proof}
Since $u(\theta+2\pi)=m\,u(\theta)$, $\Pell=2u'/u$ is periodic. With $u''=-\hillpot_\proj u$ and $\hillpot_\proj=-\proj/2\lam$, $\frac12\Pell'+\frac14\Pell^2=u''/u=\proj/2\lam$, that is, $\proj=\lam(\Pell'+\frac12\Pell^2)$ (Corollary~\ref{cor:miura}). The form $\gvform$ is horizontal and $\ehres|_{\fibre{x}}=d\theta$ (Definition~\ref{def:gvform}(2)), so $\PA|_{\fibre{x}}=\Pell\,d\theta$, and $\oint_{\fibre{x}}\PA=2\oint d\log u$ is twice a logarithm of $m$, since $u$ is continuous and vanishes nowhere. For $s\in\frac12\Z$ this gives $e^{s\oint\PA}=m^{2s}$, whatever the logarithm. The monodromy $\monod(\proj|_{\fibre{x}})$ has eigenvalues $m^{\pm1}$, and the weights of $V_j=\Sym^{2j}\C^2$ give $\Tr_{V_j}\monod(\proj|_{\fibre{x}})=\sum_{s=-j}^jm^{2s}$, which is the fibre Wilson loop by Proposition~\ref{prop:dsfibre}(3). On the orbit of the constant $\frac\lam2t^2$, $t>0$, we have $m=e^{\pm\pi t}$, and the sum is $\sinh((2j+1)\pi t)/\sinh(\pi t)$.

For the existence of $u$, let $w=|w|(\sin\anglefn,\cos\anglefn)^T$ be a normalized lift of $\proj|_{\fibre{x}}$ with angle function $\anglefn$ and lifted monodromy $\liftmonod$ (Lemma~\ref{lem:angle}(4)), and write $\monod=\monod(\proj|_{\fibre{x}})$. A nonzero real solution $v$ with $v(\theta+2\pi)=m\,v(\theta)$, $m$ real, is $a^Tw$ with $a^T\monod=m\,a^T$, so it is a real multiple of $|w|\sin(\anglefn-\anglefn_0)$, where $(\sin\anglefn_0:\cos\anglefn_0)$ is a fixed point of $\monod$ on $\R P^1$. The lifted monodromy $\liftmonod$ lifts this action and commutes with $\rtil_\pi$, so $\liftmonod(\anglefn_0+n\pi)=\anglefn_0+(n+\transl(\liftmonod))\pi$ for $n\in\Z$, and $v$ has exactly $\transl(\liftmonod)$ zeros in each period, as in the proof of Proposition~\ref{prop:offshell}.

For types \otype{a} and \otype{b}, the orbit contains a constant (Definition~\ref{def:casimir}(2)), so $\transl(\liftmonod)=0$, or $\liftmonod$ is conjugate to a translation $\rtil_{\pi\tau}$ with $\tau>0$ (Proposition~\ref{prop:orbits}(2)). If $\transl(\liftmonod)=0$, the constant is $\frac\lam2t^2$ with $t\ge0$, and $\monod$ is conjugate to $\exp(\pi t\,\slH)$, or to $\exp(2\pi\slE)$ if $t=0$ (proof of Proposition~\ref{prop:orbits}(2)). Its eigenvalues are real, and by the previous paragraph the real solutions $v$ for them vanish nowhere. Otherwise choose $\anglefn$ with lifted monodromy $\rtil_{\pi\tau}$ (Lemma~\ref{lem:angle}(3),(4)), with its normalized lift $w$, and put $u=w_2+iw_1=|w|e^{i\anglefn}$. It solves $\hillop_\proj u=0$ and vanishes nowhere. As $\anglefn(\theta+2\pi)=\anglefn(\theta)+\pi\tau$ and $|w|=\anglefn'^{-1/2}$ (Lemma~\ref{lem:angle}(1)), $u(\theta+2\pi)=e^{i\pi\tau}u(\theta)$, and $\bar u$ does the same for the other eigenvalue $e^{-i\pi\tau}$.

For type \otype{c}, $\monod$ is hyperbolic or parabolic with $\transl(\liftmonod)\ge1$ (Theorem~\ref{thm:constants}(4)). Its eigenvalues are real and $\monod\neq\pm I$, so for each eigenvalue $m$ the solutions with $u(\theta+2\pi)=m\,u(\theta)$ are the complex multiples of one real solution $v$, which has $\transl(\liftmonod)\ge1$ zeros in each period.
\end{proof}

\begin{proposition}[Flatness]\label{prop:dsflat}
Let $(\conn,\proj)\in\fields$ with $\hillpot=\hillpot_\proj$. Let $\curv=\curv_{12}\,dx^1\wedge dx^2$ be the curvature of $\conn$ (Proposition~\ref{prop:connections}(3)), and let $\covd\proj$ be the covariant derivative of $\proj$ (Definition~\ref{def:nablab}).
\begin{enumerate}
\item $\curv_{\DSmap(\conn,\proj)}=\DS_\hillpot(\curv)-\frac1{2\lam}(\covd\proj\wedge\ehres)\,\slE$.
\item $\DSmap(\conn,\proj)$ is flat if and only if $(\conn,\proj)$ lies in the set $\crit(\PerretAction)$ of classical solutions (Definition~\ref{def:action}(4)), that is, if and only if $\curv=0$ and $\covd\proj=0$ (Proposition~\ref{prop:eom}(2)).
\end{enumerate}
\end{proposition}
\begin{proof}
(1) In rotation frames $\DSmap(\conn,\proj)=\oper_\hillpot\,d\theta+\DS_\hillpot(\conn_i)\,dx^i$ (Lemma~\ref{lem:dslocal}(2)). The $d\theta\wedge dx^i$-component of its curvature is
\[
\partial_\theta\DS_\hillpot(\conn_i)+[\oper_\hillpot,\DS_\hillpot(\conn_i)]-\partial_i\oper_\hillpot=\frac1{2\lam}(\partial_i\proj-\coad_\proj\conn_i)\,\slE=\frac1{2\lam}(\covd_i\proj)\,\slE,
\]
by Lemma~\ref{lem:dsalg}(1), $\partial_i\hillpot=-\partial_i\proj/2\lam$ and Definition~\ref{def:nablab}. By $\partial_i\DS_\hillpot(\infgauge)=\DS_\hillpot(\partial_i\infgauge)+(\partial_i\hillpot)\,\infgauge\,\slE$ and the bracket formula of Lemma~\ref{lem:dsalg}(1), the $dx^1\wedge dx^2$-component is $\DS_\hillpot(\curv_{12})-\frac1{2\lam}(\conn_2\covd_1\proj-\conn_1\covd_2\proj)\,\slE$. Together the two components are (1).

(2) The lower left entry of $\curv_{\DSmap(\conn,\proj)}$ is $-\curv$. Once $\curv=0$, the rest is $-\frac1{2\lam}(\covd\proj\wedge\ehres)\,\slE$, which vanishes if and only if $\covd\proj=0$, since $\covd\proj$ is horizontal and $\ehres(\partial_\theta)=1$. Then apply Proposition~\ref{prop:eom}(2).
\end{proof}

\begin{remark}[Transversely projective foliations; Blumenthal \cite{Blumenthal79}, Sc\'ardua \cite{Scardua97}, Cerveau--Lins Neto--Loray--Pereira--Touzet \cite{CLNLPT07}, Loray--Pereira--Touzet \cite{LorayPereiraTouzet}]\label{rem:transproj}
The classical solutions are transversely projective foliations (\S\ref{sec:gv}). For them, Proposition~\ref{prop:dsflat} realizes the classical descriptions of such foliations \cite[Thm.~1, Cor.~1 and \S3]{Blumenthal79}, \cite[Ch.~II, Prop.~1.1]{Scardua97}, \cite[Rem.~2.12 and Prop.~2.9]{CLNLPT07}, \cite[(1.1)]{LorayPereiraTouzet}. The flat bundle is $(\jetbun,\DSmap(\conn,\proj))$, the transverse section is the jet line $\jetline$ (Lemma~\ref{lem:dslocal}(1)), and the projective triple is $(\ehres,-\gvform,2\,\DSmap_{12})$.
\end{remark}
\begin{proof}
The Borel components of $\DSmap(\conn,\proj)$ are $\frac12\gvform$, $\DSmap_{12}$ and $-\ehres$ (Lemma~\ref{lem:dslocal}(2)). By Proposition~\ref{prop:borel}(1) its curvature has $\slF$-, $\slH$- and $\slE$-components $-(d\ehres-\gvform\wedge\ehres)$, $\frac12(d\gvform-2\DSmap_{12}\wedge\ehres)$ and $d\DSmap_{12}-\DSmap_{12}\wedge\gvform$. So Proposition~\ref{prop:dsflat}(2) is the description of the foliation as $\ker\ehres$ for the triple $(\ehres,-\gvform,2\DSmap_{12})$, with $d\ehres=\gvform\wedge\ehres$, $d\gvform=2\DSmap_{12}\wedge\ehres$ and $d\DSmap_{12}=\DSmap_{12}\wedge\gvform$ \cite[Cor.~1 and \S3]{Blumenthal79}, \cite[Ch.~II, Prop.~1.1]{Scardua97}, \cite[Rem.~2.12]{CLNLPT07}, \cite[(1.1)]{LorayPereiraTouzet}. The other description pulls back the horizontal foliation of a flat $\R P^1$-bundle with structure group $\PSL$ by a transverse section \cite[Thm.~1]{Blumenthal79}, \cite[Prop.~2.9]{CLNLPT07}. Here the section $\jetline$, which is $\seif\times\R\stdvec{1}$ in $\jettriv{\rotP}$, has second fundamental form $\DSmap_{21}=-\ehres$, which is nonzero on the fibres. On each fibre, $\jetline$ transported to one point is the developing map of $\proj$, up to a projective transformation (Proposition~\ref{prop:operhol}(3)). In the normalizations of the sources the triple is $(\ehres,-\gvform,-4\DSmap_{12})$ \cite[Cor.~1]{Blumenthal79}, $(\ehres,\gvform,-2\DSmap_{12})$ \cite[Ch.~II, Prop.~1.1]{Scardua97} and $(\ehres,-\gvform,\DSmap_{12})$ \cite[(12)]{CLNLPT07}, and $\DSmap(\conn,\proj)$ is a matrix as in \cite[(1.1)]{LorayPereiraTouzet}, with lower left entry $-\ehres$.
\end{proof}

\subsection{Equivariance}\label{sec:csequiv}

\begin{definition}[Jet gauge transformations; Alekseev--Meinrenken \cite{AlekseevMeinrenken}]\label{def:jetg}
$\Difffib$ is the group of orientation-preserving diffeomorphisms $\gauge$ of $\seif$ that map oriented fibres to oriented fibres. For such $\gauge$, $d\gauge(\partial_\theta)=\gauge'\,\partial_\theta$, with the \emph{fibre derivative} $\gauge'>0$. The group $\Difffib$ contains $\Aut(\frameQ)$, whose identity component is $\Aut_0(\frameQ)$. For $\gauge\in\Difffib$, $\jetg_\gauge:\seif\to\borel_0$ is the matrix $\jetg_\diffeo$ of Lemma~\ref{lem:dscircle}(2) with $\gauge'$ in place of $\diffeo'$ and $\partial_\theta\gauge'$ in place of $\diffeo''$, and $\gaugeext_\gauge=(\gauge,\jetg_\gauge)$. Let $\gauge\in\Aut(\frameQ)$, written $\gauge(x,\theta)=(x,\diffeo_x(\theta))$ in rotation frames. On each fibre, $\jetg_\gauge$ is the matrix $\jetg_{\diffeo_x}$ of Lemma~\ref{lem:dscircle}(2) \cite[(69), Prop.~5.8]{AlekseevMeinrenken}. On fibrewise densities $u$ of weight $-\frac12$, $\gauge^*u=(u\circ\diffeo_x)\,\diffeo_x'^{-1/2}$.
\end{definition}

\begin{proposition}[Equivariance]\label{prop:dsgauge}
Let $\gauge,\gauge_1,\gauge_2\in\Aut(\frameQ)$, with $\jetg_\gauge$ and $\gaugeext_\gauge$ as in Definition~\ref{def:jetg}, and let $(\conn,\proj)\in\fields$ with $\hillpot=\hillpot_\proj$.
\begin{enumerate}
\item $\jetg_{\gauge_1\circ\gauge_2}=(\gauge_2^*\jetg_{\gauge_1})\,\jetg_{\gauge_2}$, and $\gauge\mapsto\gaugeext_\gauge$ is an injective homomorphism $\Aut(\frameQ)\to\Gext$. $\jetg_\gauge=I$ if and only if $\gauge$ lies in the subgroup $\Aut(\rotP)$ of rotations $\rot_u$ (Definition~\ref{def:reduction}(2)).
\item $\DSmap(\gauge^*(\conn,\proj))=\DSmap(\conn,\proj)\cdot\gaugeext_\gauge$.
\item In $\jettriv{\rotP}$, $\jetg_\gauge$ is the jet transition matrix of $\gauge$. That is, $\jet(\gauge^*u)=\jetg_\gauge^{-1}\,(\jet(u)\circ\gauge)$ for every fibrewise density $u$ of weight $-\frac12$.
\item Let $\gauge_t$ be the flow of a vertical vector field $\infgauge\,\partial_\theta$, let $\DSconn=\DSmap(\conn,\proj)$, and let $\delta\DSconn$ be the derivative of $\DSmap(\gauge_t^*(\conn,\proj))$ at $t=0$. Then $\delta\DSconn=\dcov{\DSconn}\DS_\hillpot(\infgauge)+\iota_{\infgauge\partial_\theta}\curv_{\DSconn}$, where $\dcov{\DSconn}\Lambda=d\Lambda+[\DSconn,\Lambda]$.
\item Form $\jetg_\gauge$ with $\rotP$. Then $\DSmap_{\gauge(\rotP)}(\conn,\proj)=\DSmap_\rotP(\conn,\proj)\cdot(\jetg_\gauge\circ\gauge^{-1})$.
\item The $\Map(\seif,\borel_0)$-orbit and the $\Gext$-orbit of $\DSmap_\rotP(\conn,\proj)$ do not depend on the reduction $\rotP$.
\end{enumerate}
\end{proposition}
\begin{proof}
(3) This is Lemma~\ref{lem:dscircle}(2) on each fibre.

(1) On each fibre, the composition rule is that of Lemma~\ref{lem:dscircle}(2), and with the product of Definition~\ref{def:cs}(3) it is the homomorphism property. The homomorphism is injective, since the first component of $\gaugeext_\gauge$ is $\gauge$. Finally, $\jetg_\gauge=I$ if and only if $\gauge'=1$, that is, if and only if $\gauge$ is a rotation $\rot_u$ (Definition~\ref{def:reduction}(2)).

(2) The diffeomorphism $\gauge$ maps the fibrewise Hill solutions and the horizontal lifts of $(\conn,\proj)$ to those of $\gauge^*(\conn,\proj)$, and pulling back jets is $\gaugeext_\gauge$ in $\jettriv{\rotP}$, by (3). So (2) follows from the characterization in Definition~\ref{def:dsconn}(1). On each fibre it is Theorem~\ref{thm:classicalds}(2).

(4) Differentiating (2) gives $\delta\DSconn=\Lie_V\DSconn+\dcov{\DSconn}\dot\jetg$, with $V=\infgauge\,\partial_\theta$ and $\dot\jetg=\frac d{dt}\big|_{t=0}\jetg_{\gauge_t}=-\frac12\infgauge'\slH+\frac12\infgauge''\slE$. By Cartan's formula $\Lie_V\DSconn=\iota_V\curv_{\DSconn}+\dcov{\DSconn}(\infgauge\oper_\hillpot)$, and $\infgauge\oper_\hillpot+\dot\jetg=\DS_\hillpot(\infgauge)$. On each fibre, where $\iota_V\curv_{\DSconn}$ pulls back to $0$, this is the infinitesimal action of Theorem~\ref{thm:classicalds}(2).

(5) By (3), the jets in the frames of $\gauge(\rotP)$ are $\jettriv{\rotP}(\jet(\gauge^*u))\circ\gauge^{-1}=(\jetg_\gauge\circ\gauge^{-1})^{-1}\jettriv{\rotP}(\jet(u))$. So $\jettriv{\gauge(\rotP)}=(\jetg_\gauge\circ\gauge^{-1})^{-1}\jettriv{\rotP}$, which gives (5).

(6) Every reduction is $\gauge(\rotP)$ for some $\gauge\in\Aut(\frameQ)$ (Lemma~\ref{lem:reductions}(3)), and $\jetg_\gauge\circ\gauge^{-1}\in\Map(\seif,\borel_0)\subset\Gext$.
\end{proof}

\subsection{The action and the level}\label{sec:cslevel}

\begin{proposition}[The Chern--Simons density]\label{prop:ds}
\leavevmode
\begin{enumerate}
\item Let $\DSconn=\DSconn_{11}\,\slH-\ehres\,\slF+(\hillpot\ehres+v)\,\slE$ be in Drinfeld--Sokolov form, as in Lemma~\ref{lem:dsform}(2). Here $\ehres$ is the Ehresmann form of a connection $\conn$ on $\frameQ$, $\hillpot$ is a function on $\seif$ and $v$ is a horizontal $1$-form. Then $\CS(\DSconn)$ is an affine function of $v$, with linear part $-2\int_\seif v\wedge(d\ehres-2\,\DSconn_{11}\wedge\ehres)$.
\item This linear part vanishes for all horizontal $v$ if and only if $\DSconn_{11}=\frac12\gvform$, where $\gvform$ is the Godbillon--Vey form of $\conn$ (Definition~\ref{def:gvform}(2)).
\item If $\DSconn_{11}=\frac12\gvform$, then $\CS(\DSconn)=\CS(\DSmap(\conn,-2\lam\hillpot))$.
\item Let $\DSconn=\DSmap(\conn,\proj)$. Then $\fibint\Tr\big(\DSconn\wedge d\DSconn+\frac23\,\DSconn\wedge\DSconn\wedge\DSconn\big)=\frac{2\pi}{\lam}\,\trivform_{\liesplit(\conn)}$. Here $\fibint$ is integration over the fibres, and $\trivform_{\liesplit(\conn)}$ is the $2$-form of the canonical trivialization (Propositions~\ref{prop:canonical} and~\ref{prop:integrand}(1)).
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Substitute $\DSconn_{21}=-\ehres$ and $\DSconn_{12}=\hillpot\ehres+v$ in Proposition~\ref{prop:borel}(2). The terms with $v$ are $-2\int_\seif v\wedge(d\ehres-2\DSconn_{11}\wedge\ehres)$.

(2) In Drinfeld--Sokolov form, $\DSconn_{11}=h_i\,dx^i$ in rotation frames. The $d\theta\wedge dx^i$-part of $d\ehres-2\DSconn_{11}\wedge\ehres$ is $(\conn_i'+2h_i)\,d\theta\wedge dx^i$, and only this part pairs with a horizontal $v$. It vanishes if and only if $\DSconn_{11}=-\frac12\conn_i'\,dx^i=\frac12\gvform$ (Definition~\ref{def:gvform}(2)).

(3) Then $\DSconn$ and $\DSmap(\conn,-2\lam\hillpot)$ (Lemma~\ref{lem:dslocal}(2)) differ by a horizontal multiple of $\slE$, along which $\CS$ is constant by (1) and (2).

(4) Pointwise, by the computation in the proof of Proposition~\ref{prop:borel}(2), the density is
\[
\tfrac12\gvform\wedge d\gvform+2\DSconn_{12}\wedge(d\DSconn_{21}-2\DSconn_{11}\wedge\DSconn_{21})+d\big(\ehres\wedge\tfrac12\Lie^2_{\partial_\theta}\ehres\big).
\]
The fibre integral of $\ehres\wedge\Lie^2_{\partial_\theta}\ehres$ is the integral of a $\theta$-derivative, so it vanishes, and the exact term has zero fibre integral. The first term has fibre integral $\frac{2\pi}\lam\,\GFc(\conn_1,\conn_2)\,dx^1\wedge dx^2$ (Proposition~\ref{prop:gv}(2)). The second term is $-2\hillpot\,\curv_{12}\,\ehres\wedge dx^1\wedge dx^2$ (Proposition~\ref{prop:gv}(1)), with fibre integral $\frac{2\pi}\lam\pair{\proj}{\curv_{12}}\,dx^1\wedge dx^2$. By Proposition~\ref{prop:integrand}(1) the sum is $\frac{2\pi}\lam\,\trivform_{\liesplit(\conn)}$.
\end{proof}

\begin{keyresult}
\begin{theorem}[The action is Chern--Simons]\label{thm:csaction}
Let $\charge\neq0$. On $\fields$, the Perret action $\PerretAction$ (Definition~\ref{def:action}(3)) is
\[
\PerretAction=\frac{\kbare}{4\pi}\,\CS\circ\DSmap,
\]
with classical level $\kbare=2\lam=\frac\charge6$.
\end{theorem}
\end{keyresult}
\begin{proof}
Integrating Proposition~\ref{prop:ds}(4) over $\base$ gives $\CS(\DSmap(\conn,\proj))=\frac{2\pi}\lam\int_\base\trivform_{\liesplit(\conn)}=\frac{2\pi}\lam\,\PerretAction(\conn,\proj)$, by Definition~\ref{def:action}(3) with the canonical trivialization (Proposition~\ref{prop:canonical}(2)). The left side does not depend on the trivialization of $\jetbun$ (Lemma~\ref{lem:dslocal}(4)). So $\PerretAction=\frac\lam{2\pi}\CS\circ\DSmap=\frac{\kbare}{4\pi}\CS\circ\DSmap$ with $\kbare=2\lam=\charge/6$. Over the cone points the integrals are orbifold integrals (Proposition~\ref{prop:orbifold}(2)), and the identity of Proposition~\ref{prop:ds}(4) is local on $\base$.
\end{proof}

\begin{remark}[The Brown--Henneaux relation; Campoleoni--Fredenhagen--Pfenninger--Theisen \cite{CampoleoniFPT}, Brown--Henneaux \cite{BrownHenneaux}]\label{rem:brownhenneaux}
The equality $\charge=6\kbare$ of Theorem~\ref{thm:csaction} is the relation between the Virasoro central charge $\charge=3\ell/2G$ and the $\SL$ Chern--Simons level $\lev=\ell/4G$ of each chiral half of three-dimensional gravity with negative cosmological constant, in the normalization of Definition~\ref{def:cs}(2) \cite[(2.22)--(2.25), (4.23), (5.6)--(5.7)]{CampoleoniFPT}. Here $\ell$ is the AdS radius and $G$ is Newton's constant, as in Section~\ref{sec:csintro}.
\end{remark}

\subsection{The restrictions}\label{sec:csrestrict}

\begin{definition}[The Drinfeld--Sokolov slice]\label{def:dsslice}
The \emph{Drinfeld--Sokolov slice} is $\DSslice_\rotP=\{\DS_\hillpot(\ehres)\}\subset\Conn(\seif)$. It ranges over the $1$-forms $\ehres$ on $\seif$ with $\ehres(\partial_\theta)=1$, which are the Ehresmann forms of the connections on $\frameQ$ (Proposition~\ref{prop:connections}(1)), and the functions $\hillpot$ on $\seif$, with $\DS_\hillpot$ applied as in Lemma~\ref{lem:dslocal}.
\end{definition}
Each $\DS_\hillpot(\ehres)$ is a global $\sltwo$-valued $1$-form, since $\ehres$ and $\hillpot$ are global and $\infgauge'=\Lie_{\partial_\theta}\infgauge$. The slice depends on $\rotP$ only through $\partial_\theta$.

\begin{proposition}[Restricted fields]\label{prop:Psi}
\leavevmode
\begin{enumerate}
\item $\DSmap:\fields\to\DSslice_\rotP$ is a bijection.
\item $\DSslice_\rotP$ consists of the $\DSconn$ in Drinfeld--Sokolov form with $\iota_{\partial_\theta}\curv_{\DSconn}\in\Omega^1(\seif)\otimes\R\,\slE$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) $\DSmap(\conn,\proj)=\DS_{\hillpot_\proj}(\ehres)\in\DSslice_\rotP$ (Lemma~\ref{lem:dslocal}(2)). The map is injective, since $\DSmap_{21}=-\ehres$ determines $\conn$ and the value $\oper_\hillpot$ of $\DSmap(\conn,\proj)$ on $\partial_\theta$ determines $\proj=-2\lam\hillpot$. It is onto, since every function is some $\hillpot_\proj$, as $\charge\neq0$.

(2) Write $\DSconn=h_i\,dx^i\,\slH-\ehres\,\slF+(\hillpot\ehres+v_i\,dx^i)\,\slE$ (Lemma~\ref{lem:dsform}(2)). By Proposition~\ref{prop:borel}(1) the $\slF$- and $\slH$-components of $\curv_{\DSconn}(\partial_\theta,\partial_i)$ are $-\conn_i'-2h_i$ and $h_i'+v_i$. They vanish if and only if $h_i=-\frac12\conn_i'$ and $v_i=\frac12\conn_i''$, that is, if and only if $\DSconn=\DS_\hillpot(\ehres)$.
\end{proof}

\begin{proposition}[Restricted gauge transformations]\label{prop:dsstab}
\leavevmode
\begin{enumerate}
\item Let $(\gauge,\jetg)\in\Gext$. Then $\DSslice_\rotP\cdot(\gauge,\jetg)\subset\DSslice_\rotP$ if and only if $\jetg=\pm\jetg_\gauge$. In that case, $\DSslice_\rotP\cdot(\gauge,\jetg)=\DSslice_\rotP$.
\item $\Stab_{\Gext}(\DSslice_\rotP)=\{\gaugeext_\gauge:\gauge\in\Aut(\frameQ)\}\times\{\pm I\}\cong\Aut(\frameQ)\times\Z_2$. The factor $\{\pm I\}$ is central and acts trivially on $\Conn(\seif)$. It equals $\Stab_{\Gext}(\DSslice_\rotP)\cap\Map(\seif,\SL)$.
\item Let $(\gauge,\jetg)\in\DiffX\ltimes\Map(\seif,\SL)$. Then $\DSslice_\rotP\cdot(\gauge,\jetg)\subset\DSslice_\rotP$ if and only if $\gauge\in\Difffib$ (Definition~\ref{def:jetg}) and $\jetg=\pm\jetg_\gauge$. In that case, $\DSslice_\rotP\cdot(\gauge,\jetg)=\DSslice_\rotP$. The map $\gauge\mapsto\gaugeext_\gauge$ is an injective homomorphism on $\Difffib$ that extends the homomorphism of Proposition~\ref{prop:dsgauge}(1).
\item Let $(\psi,\jetg)\in\DiffX\ltimes\Map(\seif,\SL)$ and $\DSconn\in\DSslice_\rotP$ satisfy $\DSconn\cdot\gaugeext_\gauge\cdot(\psi,\jetg)\in\DSslice_\rotP$ for all $\gauge\in\Aut_0(\frameQ)$. Then $(\psi,\jetg)$ stabilizes $\DSslice_\rotP$.
\item Suppose $\crit(\PerretAction)\neq\emptyset$. Then $\DSmap(\crit(\PerretAction))$ has the same stabilizers as $\DSslice_\rotP$, both in $\Gext$ and in $\DiffX\ltimes\Map(\seif,\SL)$.
\item Let $\DSconn=\DSmap(\conn,\proj)$ with $\covd\proj\neq0$ on a dense set. Then $\{(\gauge,\jetg)\in\Gext:\DSconn\cdot(\gauge,\jetg)\in\DSslice_\rotP\}=\Stab_{\Gext}(\DSslice_\rotP)$.
\end{enumerate}
\end{proposition}
\begin{proof}
We use four facts. (F1) On $\partial_\theta$ every element of $\DSslice_\rotP$ is some $\oper_\hillpot$, so the differences of elements of $\DSslice_\rotP$, evaluated on $\partial_\theta$, lie in $\R\slE$. (F2) The lower left entry of $\jetg^{-1}\slE\jetg$ is minus the square of the lower left entry of $\jetg$, so $\jetg^{-1}\slE\jetg\in\R\slE$ if and only if $\jetg\in\borel$. (F3) The formulas in the proof of Lemma~\ref{lem:dsform}, and the uniqueness in Lemma~\ref{lem:dsform}(1). (F4) Proposition~\ref{prop:Psi}(2), and $\iota_{\partial_\theta}\curv_{\DSmap(\conn,\proj)}=\frac1{2\lam}\covd\proj\otimes\slE$ (Proposition~\ref{prop:dsflat}(1)).

First, the pure gauge case. Suppose $\DSslice_\rotP\cdot\jetg\subset\DSslice_\rotP$ for some $\jetg\in\Map(\seif,\SL)$. Then $\DS_{\hillpot+1}(\ehres)\cdot\jetg-\DS_\hillpot(\ehres)\cdot\jetg=\ehres\,\jetg^{-1}\slE\jetg$, so $\jetg$ is $\borel$-valued by (F1) and (F2), and $\jetg=\pm I$ by (F3).

(1) The ``if'' part is Proposition~\ref{prop:Psi}(1) with Proposition~\ref{prop:dsgauge}(2). For ``only if'', write $(\gauge,\jetg)=\gaugeext_\gauge\,(\mathrm{id},\jetg_\gauge^{-1}\jetg)$ and apply the pure gauge case.

(2) The elements $\pm I$ are constant, hence central, and they act trivially. Moreover $\gaugeext_\gauge(\mathrm{id},\pm I)\in\Map(\seif,\SL)$ if and only if $\gauge=\mathrm{id}$, and $(\gauge,\pm I)\mapsto\gaugeext_\gauge(\mathrm{id},\pm I)$ is an isomorphism by Proposition~\ref{prop:dsgauge}(1).

(3) For ``if'', let $\gauge\in\Difffib$. Then $(\gauge^*\DSconn)(\partial_\theta)=\gauge'\,\oper_{\hillpot\circ\gauge}$, and $\jetg_\gauge$ is the $\borel_0$-gauge of Lemma~\ref{lem:dsform}(1) for it. The form $\iota_{\partial_\theta}\curv$ changes by the factor $\gauge'$, by $\gauge^*$ and by conjugation by $\jetg_\gauge$, which preserves $\R\slE$ (F2). So $\DSconn\cdot\gaugeext_\gauge\in\DSslice_\rotP$ (Proposition~\ref{prop:Psi}(2)). The cocycle identity holds since both sides are $\borel_0$-valued and restore Drinfeld--Sokolov form, so they agree by the uniqueness in Lemma~\ref{lem:dsform}(1). Equality of the sets follows from $\gaugeext_{\gauge^{-1}}=\gaugeext_\gauge^{-1}$. For ``only if'', let $w=d\gauge(\partial_\theta)$. At every point, the shift $\hillpot\mapsto\hillpot+1$ changes the value on $\partial_\theta$ by $\ehres(w)\,\jetg^{-1}\slE\jetg$, and $\ehres(w)\neq0$ for some $\ehres$ of Definition~\ref{def:dsslice}, so $\jetg$ is $\borel$-valued by (F1) and (F2). Then $\jetg^{-1}d\jetg$ is upper triangular, and with $\jetg=\pm\diag(a,a^{-1})\exp(t\,\slE)$ the lower left entry of $(\DS_\hillpot(\ehres)\cdot(\gauge,\jetg))(\partial_\theta)$ is $-a^2\ehres(w)$, which must be $-1$ for every $\ehres$ of Definition~\ref{def:dsslice}. This forces $w=\gauge'\partial_\theta$ with $a^2\gauge'=1$, so $\gauge\in\Difffib$. With the ``if'' part for $\gaugeext_\gauge$, the pure gauge case gives $\jetg=\pm\jetg_\gauge$, as in (1).

(6) Write $(\gauge,\jetg)=\gaugeext_\gauge(\mathrm{id},\jetg_0)$. Then $\DSconn\cdot\gaugeext_\gauge=\DSmap(\gauge^*(\conn,\proj))$ again has $\covd\proj\neq0$ on a dense set. By (F4), $\iota_{\partial_\theta}\curv_{\DSconn\cdot\gaugeext_\gauge\cdot\jetg_0}=\frac1{2\lam}\covd(\gauge^*\proj)\otimes\jetg_0^{-1}\slE\jetg_0$, so $\jetg_0$ is $\borel$-valued on a dense set, hence everywhere, and $\jetg_0=\pm I$ by (F3).

(4) Let $y\in\seif$ with $\psi(y)$ on a regular fibre. Let $\gauge_t\in\Aut_0(\frameQ)$ be the flow of $\infgauge\,\partial_\theta$, $\infgauge\in C^\infty(\seif)$. Then $\DSconn_t=\DSconn\cdot\gaugeext_{\gauge_t}\in\DSslice_\rotP$ and $\DSconn_t\cdot(\psi,\jetg)\in\DSslice_\rotP$. Differentiating at $t=0$ and evaluating on $\partial_\theta$ at $y$ gives $\jetg(y)^{-1}\,\delta\DSconn(w)\,\jetg(y)\in\R\slE$, with $w=d\psi_y(\partial_\theta)$ and $\delta$ as in Proposition~\ref{prop:dsgauge}(4), by (F1).

The vector $w$ is vertical. Otherwise choose a rotation frame near $\psi(y)$, let $s=\theta-\theta(\psi(y))$, choose base coordinates $(x^1,x^2)$ centred at $\pi(\psi(y))$ with $d\pi(w)=\partial_1$, let $\chi$ be a bump function on $\seif$ equal to $1$ near $\psi(y)$, and put $\infgauge=\chi\,x^1(\alpha+\beta s+\frac12\gamma s^2)$ with $\alpha,\beta,\gamma\in\R$. Then $\infgauge$ and its first three $\theta$-derivatives vanish at $\psi(y)$, so $\DS_\hillpot(\infgauge)$ and $\iota_{\infgauge\partial_\theta}\curv_\DSconn$ vanish there, and Proposition~\ref{prop:dsgauge}(4) gives $\delta\DSconn(w)=w(\DS_\hillpot(\infgauge))=-\alpha\,\slF-\frac12\beta\,\slH+\big(\frac12\gamma+\hillpot\alpha\big)\slE$ at $\psi(y)$. These values fill $\sltwo$, which contradicts the previous paragraph.

So $w=\psi'\partial_\theta$ with $\psi'\neq0$. Now take $\infgauge=\chi\,s^3/6$. Then $\infgauge$, $\infgauge'$ and $\infgauge''$ vanish at $\psi(y)$ and $\infgauge'''=1$ there, and Proposition~\ref{prop:dsgauge}(4) gives $\delta\DSconn(\partial_\theta)=\partial_\theta\DS_\hillpot(\infgauge)=\frac12\slE$ at $\psi(y)$, so $\jetg(y)\in\borel$ by (F2). This holds on the open dense set $U$ of points $y$ with $\psi(y)$ on a regular fibre. On $U$, $\jetg$ is $\borel$-valued, so $\jetg^{-1}d\jetg$ is upper triangular. With $\jetg=\pm\diag(a,a^{-1})\exp(t\,\slE)$, the lower left entry of $(\DSconn\cdot(\psi,\jetg))(\partial_\theta)$ is then $-a^2\psi'$, and it equals $-1$, so $\psi'>0$ on $U$. By continuity, $w$ is vertical, $\jetg$ is $\borel$-valued and $\psi'\ge0$ at every point of $\seif$, and $\psi'\neq0$ since $d\psi$ is invertible. So $\psi\in\Difffib$ and $\jetg$ is $\borel$-valued. Write $(\psi,\jetg)=\gaugeext_\psi(\mathrm{id},\jetg_0)$ with $\jetg_0=\jetg_\psi^{-1}\jetg$, which is $\borel$-valued. By (3), $\DSconn\cdot\gaugeext_\psi\in\DSslice_\rotP$, and $(\DSconn\cdot\gaugeext_\psi)\cdot\jetg_0=\DSconn\cdot(\psi,\jetg)\in\DSslice_\rotP$ by the hypothesis with $\gauge=\mathrm{id}$, so $\jetg_0=\pm I$ by (F3). Then $(\psi,\jetg)$ stabilizes $\DSslice_\rotP$ by (3).

(5) We have $\DSmap(\crit(\PerretAction))=\DSslice_\rotP\cap\Flat(\seif)$ (Proposition~\ref{prop:Psi}(1), Proposition~\ref{prop:dsflat}(2)), and every $(\psi,\jetg)$ preserves flatness, so the stabilizers of $\DSslice_\rotP$ stabilize it. Conversely, $\DSmap(\crit(\PerretAction))$ is $\Aut(\frameQ)$-invariant (Proposition~\ref{prop:dsgauge}(2)), so an element that stabilizes it satisfies the hypothesis of (4) for any $\DSconn$ in it, and it stabilizes $\DSslice_\rotP$ by (4).
\end{proof}

\begin{keyresult}
\begin{corollary}[No extra critical points]\label{cor:dscrit}
\leavevmode
\begin{enumerate}
\item The critical points of $\PerretAction=\frac{\kbare}{4\pi}\CS\circ\DSmap$ are the fields $(\conn,\proj)$ for which $\DSmap(\conn,\proj)$ is a critical point of $\CS$ on all of $\Conn(\seif)$.
\item $\DSmap$ maps $\crit(\PerretAction)$ bijectively onto the flat connections in Drinfeld--Sokolov form (Definition~\ref{def:dsform}).
\end{enumerate}
\end{corollary}
\end{keyresult}
\begin{proof}
(1) A field $(\conn,\proj)$ lies in $\crit(\PerretAction)$ if and only if $\DSmap(\conn,\proj)$ is flat (Proposition~\ref{prop:dsflat}(2)). On $\Conn(\seif)$, $\delta\CS=2\int_\seif\Tr(\delta\DSconn\wedge\curv_{\DSconn})$, so the critical points of $\CS$ are the flat connections.

(2) $\DSmap:\fields\to\DSslice_\rotP$ is a bijection (Proposition~\ref{prop:Psi}(1)), and a flat $\DSconn$ in Drinfeld--Sokolov form has $\iota_{\partial_\theta}\curv_{\DSconn}=0$, so it lies in $\DSslice_\rotP$ (Proposition~\ref{prop:Psi}(2)).
\end{proof}

\begin{definition}[Vertical tori]\label{def:torus}
Let $\gamma\subset\Sorb$ be an embedded oriented circle that avoids the cone points, let $\vtorus_\gamma$ be the oriented vertical torus over $\gamma$ (Definition~\ref{def:pieces}(2)), and let $\iota_\gamma$ be its inclusion.
\begin{enumerate}
\item The \emph{vertical-torus data} of $(\conn,\proj)$ are $(\conn_\gamma,\proj_\gamma)$, where $\conn_\gamma$ is the pullback of $\conn$ to $\gamma$ and $\proj_\gamma$ is the restriction of $\proj$ to $\vtorus_\gamma$. Their space $\fields_\gamma$ has the $2$-form $\omegaT{\gamma}(\delta_1,\delta_2)=\oint_\gamma\big(\pair{\delta_1\proj_\gamma}{\delta_2\conn_\gamma}-\pair{\delta_2\proj_\gamma}{\delta_1\conn_\gamma}\big)$, written $\omegaT{\gamma}=\oint_\gamma\langle\delta\proj_\gamma\wedge\delta\conn_\gamma\rangle$. Here $\pair{\cdot}{\cdot}$ is the pairing of Definition~\ref{def:circle} on each fibre.
\item $\DSmap_\gamma(\conn_\gamma,\proj_\gamma)=\iota_\gamma^*\DSmap(\conn,\proj)$. For a level $\lev\in\R$ (Definition~\ref{def:cs}(2)), $\omegaCS(u,w)=-\frac{\lev}{2\pi}\int_{\vtorus_\gamma}\Tr(u\wedge w)$ on $\Omega^1(\vtorus_\gamma;\sltwo)$.
\end{enumerate}
\end{definition}
The form $\omegaT{\gamma}$ does not depend on frames: $\delta\proj_\gamma$ is a fibrewise quadratic differential and $\delta\conn_\gamma$ a $1$-form on $\gamma$ with values in fibrewise vector fields, paired as in Definition~\ref{def:circle}. The orientation of $\vtorus_\gamma$ fixes the sign of $\omegaCS$.

\begin{proposition}[Vertical tori; compare Alekseev--Meinrenken \cite{AlekseevMeinrenken}]\label{prop:dstorus}
Let $\gamma$, $\fields_\gamma$, $\omegaT{\gamma}$, $\DSmap_\gamma$ and $\omegaCS$ be as in Definition~\ref{def:torus}.
\begin{enumerate}
\item $\DSmap_\gamma$ is injective. At the level $\kbare$ of Theorem~\ref{thm:csaction}, $\DSmap_\gamma^*\omegaCS=\omegaT{\gamma}$ on all of $\fields_\gamma$.
\item $\DSmap_\gamma(\conn_\gamma,\proj_\gamma)$ is flat if and only if the pullback of $\covd\proj$ to $\gamma$ vanishes.
\end{enumerate}
\end{proposition}
\begin{proof}
The circle analogue is \cite[Thm.~5.6, Prop.~5.9]{AlekseevMeinrenken}. On the torus the component of $\conn$ along $\gamma$ enters as well, and it has no analogue on the circle.

(1) With $s$ a coordinate on $\gamma$, $\DSmap_\gamma=\oper_\hillpot\,d\theta+\DS_\hillpot(\conn_\gamma)\,ds$ (Lemma~\ref{lem:dslocal}(2)), so $\delta\DSmap_\gamma=\delta\hillpot\,\slE\,d\theta+\big(\DS_\hillpot(\delta\conn_\gamma)+\delta\hillpot\,\conn_\gamma\,\slE\big)\,ds$. Since $\Tr(\slE Y)=Y_{21}$ and $\DS_\hillpot(\infgauge)_{21}=-\infgauge$,
\[
\Tr(\delta_1\DSmap_\gamma\wedge\delta_2\DSmap_\gamma)=(\delta_1\hillpot\,\delta_2\conn_\gamma-\delta_2\hillpot\,\delta_1\conn_\gamma)\,ds\wedge d\theta.
\]
With $\hillpot=-\proj/2\lam$ its integral over $\vtorus_\gamma$ is $-\frac\pi\lam\,\omegaT{\gamma}(\delta_1,\delta_2)$, so $\DSmap_\gamma^*\omegaCS=\frac{\lev}{2\lam}\,\omegaT{\gamma}$, which is $\omegaT{\gamma}$ at the level $\kbare=2\lam$. Injectivity is proved as in Proposition~\ref{prop:Psi}(1).

(2) Restrict Proposition~\ref{prop:dsflat}(1) to $\vtorus_\gamma$: the curvature $\curv$ pulls back to $0$, and $\covd\proj\wedge\ehres$ pulls back to $(\iota_\gamma^*\covd\proj)\wedge d\theta$.
\end{proof}

\subsection{\texorpdfstring{$\HN_N$}{H\_N}-solutions and the moduli covering}\label{sec:dsmoduli}

\begin{proposition}[$\HN_N$-solutions; (2) for $N=1$ compare Derbez--Wang \cite{DerbezWang}]\label{prop:dsHN}
Let $N\ge1$, and let $(\conn,\proj)$ be an $\HN_N$-solution (Definition~\ref{def:HNsolution}). Let $\holrep=\holrep_{\conn,\baseframe}$ be its holonomy representation in a frame $\baseframe$ with $\proj_{\baseframe}=\projN{N}$ (Definitions~\ref{def:holrep} and~\ref{def:stabilizer}). Let $\holrepbar$ be the image of $\holrep$ in $\HN_N/(\Z_N)=\PSL$ (Proposition~\ref{prop:stab}(3)). Let $\hiso:\hlie_N\to\sltwo$ be the linear map with $\hiso(1)=-\slF+\frac{N^2}4\slE$, $\hiso(\cos N\theta)=-\slF-\frac{N^2}4\slE$ and $\hiso(\sin N\theta)=-\frac N2\slH$.
\begin{enumerate}
\item $\DSmap(\conn,\proj)$ is flat, with holonomy $(-1)^NI$ around the regular fibres.
\begin{itemize}
\item Its image in $\PSL$ is gauge equivalent to the pullback of the flat $\PSL$-connection on $\Sorb$ whose holonomy is $\holrepbar$.
\item If $\Sorb$ is a closed surface $\surf{\genus}$, the Euler number of this image is $\eulernumber(\holrepbar)$ (Definition~\ref{def:eurep}).
\item For $N$ even, the same holds in $\SL$, with the image $\holrepSL$ of $\holrep$ under $\HN_N\to\SL$ in place of $\holrepbar$.
\end{itemize}
\item $\CS(\DSmap(\conn,\proj))=2\pi^2\eulernumber(\seif)\,N^2$.
\item If $\eulernumber(\seif)\neq0$, then $\DSmap(\conn,\proj)$ is irreducible over $\C$.
\item $\hiso$ is a Lie algebra isomorphism. It is the derivative of $\HN_N\to\HN_N/(\Z_N)=\PSL$ followed by an inner automorphism of $\sltwo$.
\end{enumerate}
\end{proposition}
\begin{proof}
(4) The derivative of $\Gcov\to\HN_N$ (Proposition~\ref{prop:stab}(3)(a), with $\ucoord\leftrightarrow(\sin\ucoord:\cos\ucoord)$ as in Definition~\ref{def:monodromy}(3)) is $\slE\mapsto\frac1N(1+\cos N\theta)$, $\slF\mapsto-\frac1N(1-\cos N\theta)$, $\slH\mapsto\frac2N\sin N\theta$, a Lie algebra map for the bracket of Lemma~\ref{lem:cocycle}(1). Its inverse is the derivative of $\HN_N\to\PSL$, and it maps $1$, $\cos N\theta$, $\sin N\theta$ to $\frac N2(\slE-\slF)$, $\frac N2(\slE+\slF)$, $\frac N2\slH$. With $C_N=(\frac N2)^{1/2}\slE-(\frac2N)^{1/2}\slF\in\SL$, $\Ad_{C_N}$ maps $\slE$, $\slF$, $\slH$ to $-\frac2N\slF$, $-\frac N2\slE$, $-\slH$, and $\hiso$ is $\Ad_{C_N}$ composed with this inverse.

(1) The connection $\DSmap(\conn,\proj)$ is flat by Proposition~\ref{prop:dsflat}(2). Its fibre holonomy is conjugate to $\monod(\projN{N})=(-1)^NI$ (Propositions~\ref{prop:dsfibre}(2) and~\ref{prop:orbits}(2)), hence equal to it. Pass to the rotation frames of a reduction $\rotP'\subset\Qred{\proj}$ (Lemma~\ref{lem:maxcompact}), which changes $\DSmap$ by a gauge transformation (Proposition~\ref{prop:dsgauge}(5)). There $\hillpot=N^2/4$ and $\conn$ is $\hlie_N$-valued. The function $g(\theta)=\exp(-\theta\oper_\hillpot)$ has $g(\theta+2\pi)=(-1)^Ng(\theta)$, since $\oper_\hillpot^2=-\frac{N^2}4I$. For $\infgauge\in\hlie_N$, $g^{-1}\DS_\hillpot(\infgauge)\,g$ is constant (Lemma~\ref{lem:dsalg}(2)), equal to $\DS_\hillpot(\infgauge)|_{\theta=0}=\hiso(\infgauge)$. So $\DSmap(\conn,\proj)\cdot g=\hiso(\conn_i)\,dx^i$, and by (4) $\hiso(\conn)$ has holonomy $C_N\holrepbar\,C_N^{-1}$, both holonomies in the convention of Definition~\ref{def:holrep}(1).

In another rotation frame of $\rotP'$, $\theta=\theta'+u(x)$, we have $\conn'=\conn\circ\rot_u+du\,\partial_\theta$ (Lemma~\ref{lem:rotconn}(3)). Since $\hiso(\infgauge\circ\rot_u)=\DS_\hillpot(\infgauge)|_{\theta=u}=\Ad_{\exp(-u\oper_\hillpot)}\hiso(\infgauge)$ and $\hiso(1)=\oper_\hillpot$, this gives $\hiso(\conn')=\hiso(\conn)\cdot\exp(u\oper_\hillpot)$ in the right action of Definition~\ref{def:cs}(3), and the function $g$ of the new frame is $g\exp(u\oper_\hillpot)$. As $\exp(2\pi\oper_\hillpot)=(-1)^NI$, the local forms $\hiso(\conn_i)\,dx^i$ define a flat $\PSL$-connection on the bundle $\rotP'\times_\rotK\PSL$ over $\Sorb$, where $\rot_u\in\rotK$ acts by $\exp(u\oper_\hillpot)$, and the functions $g$ identify its pullback to $\seif$ with $\seif\times\PSL$. So the $\PSL$-image of $\DSmap(\conn,\proj)$ is gauge equivalent to the pullback of this flat connection. For $N$ even, $g$ itself is periodic, which gives the $\SL$ statement with $\holrepSL$. Finally, $\eulernumber(C_N\holrepbar\,C_N^{-1})=\eulernumber(\holrepbar)$, since $C_N$ acts by an inner automorphism.

(2) For $N=1$ compare \cite[\S4.1]{DerbezWang}. By Theorems~\ref{thm:csaction} and~\ref{thm:action}, $\CS(\DSmap(\conn,\proj))=\frac{2\pi}\lam\onshell(N)=\frac{2\pi}\lam\cdot\pi\lam\,\eulernumber(\seif)N^2=2\pi^2\eulernumber(\seif)N^2$.

(3) The image $\holrepbar$ is Zariski dense (Lemma~\ref{lem:nonelementary}(2)). By (1) the holonomy of $\DSmap(\conn,\proj)$ has image conjugate to $\holrepbar$ in $\PSL$, the fibre acting by $\pm I$. A line in $\C^2$ preserved by it would put $\holrepbar$ in a Borel subgroup of $\PSLC$, a proper algebraic subgroup.
\end{proof}

\begin{lemma}[On shell]\label{lem:onshell}
Let $\DSconn\in\Flat(\seif)$.
\begin{enumerate}
\item Let $\gauge\in\DiffX$ be isotopic to the identity. Then
\[
\gauge^*\DSconn=\DSconn\cdot\jetg
\]
for some $\jetg\in\Map(\seif,\SL)$.
\item The $\Gext$-orbit of $\DSconn$ is $\bigcup_{\rot_u\in\Aut(\rotP)}(\rot_u^*\DSconn)\cdot\Map(\seif,\SL)$. Here $\rot_u$ is the rotation by $u\in C^\infty(\base;S^1)$ (Definition~\ref{def:reduction}(2)). The set $(\rot_u^*\DSconn)\cdot\Map(\seif,\SL)$ depends only on the class $[u]\in H^1(\baseund;\Z)$, where $\baseund$ is the underlying surface of $\Sorb$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Let $\gauge_t$ be an isotopy from the identity to $\gauge$, with $\frac d{dt}\gauge_t=d\gauge_t(V_t)$, and let $\DSconn_t=\gauge_t^*\DSconn$. Flatness and Cartan's formula give $\frac d{dt}\DSconn_t=\Lie_{V_t}\DSconn_t=\dcov{\DSconn_t}(\iota_{V_t}\DSconn_t)$. Solve $g_t^{-1}\dot g_t=\iota_{V_t}\DSconn_t$, $g_0=I$, pointwise. Then $\DSconn\cdot g_t$ and $\DSconn_t$ solve the same linear equation $\dot Y=d\Lambda_t+[Y,\Lambda_t]$, $\Lambda_t=\iota_{V_t}\DSconn_t$, with the same initial value, so they agree.

(2) Every $\gauge\in\Aut(\frameQ)$ is isotopic in $\Aut(\frameQ)$ to some $\rot_u$, and $\rot_u$, $\rot_{u'}$ are isotopic if and only if $[u]=[u']$ (Lemma~\ref{lem:reductions}(2)--(4)). Write $\gauge=\rot_u\circ\gauge_0$ with $\gauge_0$ isotopic to the identity. Then $\gauge^*\DSconn=\gauge_0^*(\rot_u^*\DSconn)$, and (1) applies.
\end{proof}

\begin{lemma}[Vertical rotations on the fundamental group]\label{lem:verticalrotation}
Let $\rotP\subset\frameQ$ be a reduction, let $u\in C^\infty(\base;S^1)$, with class $[u]\in H^1(\baseund;\Z)$, and let $\rot_u\in\Aut(\rotP)$ be the vertical rotation of Definition~\ref{def:reduction}(2). Let $y_0\in\seif$ with $u(\seifproj(y_0))=0$. For $x\in\pi_1(\seif,y_0)$ let $[\seifproj\circ x]\in H_1(\baseund;\Z)$ be the class of the projected loop, and let $\kron{\cdot}{\cdot}$ be the Kronecker pairing.
\begin{enumerate}
\item $(\rot_u)_*:\pi_1(\seif,y_0)\to\pi_1(\seif,y_0)$ is $x\mapsto x\,\seiffib^{\kron{[u]}{[\seifproj\circ x]}}$.
\item $(\rot_u)_*$ depends only on $[u]$, and $[u]\mapsto(\rot_u)_*$ is a homomorphism
\[
H^1(\baseund;\Z)\to\Aut(\pi_1(\seif,y_0)).
\]
\item If $\holrep:\pi_1(\seif)\to\SL$ has $\holrep(\seiffib)=(-1)^NI$ for an integer $N$, then $\holrep\big((\rot_u)_*x\big)=(-1)^{N\kron{[u]}{[\seifproj\circ x]}}\holrep(x)$ for every $x\in\pi_1(\seif,y_0)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) $\rot_u$ is a fibre-preserving diffeomorphism fixing $y_0$. For a loop $x$ at $y_0$, lift $t\mapsto u(\seifproj(x(t)))$ to $\tilde f:[0,1]\to\R$ with $\tilde f(0)=0$. Then $\tilde f(1)=2\pi k$, with $k=\kron{[u]}{[\seifproj\circ x]}$. The map $F(s,t)=e^{is\tilde f(t)}\cdot x(t)$ has sides $x$ ($s=0$), $\rot_u\circ x$ ($s=1$), the constant $y_0$ ($t=0$) and the orbit $s\mapsto e^{2\pi iks}\cdot y_0$ ($t=1$), which is $\seiffib^k$, since the orbits of the circle action are the oriented fibres (Lemma~\ref{lem:lengthforms}(1)). So $\rot_u\circ x\simeq x\,\seiffib^k$ relative to the endpoints.

(2) The formula depends only on $[u]$, the exponent is additive in $[u]$, and $(\rot_u)_*\seiffib=\seiffib$, so $[u]\mapsto(\rot_u)_*$ is a homomorphism.

(3) $\holrep\big((\rot_u)_*x\big)=\holrep(x)\holrep(\seiffib)^k=(-1)^{Nk}\holrep(x)$.
\end{proof}

\begin{definition}[Flat connections of type $N$]\label{def:flatN}
Let $\seif=\Mgp{\genus}{p}$ be the circle bundle of Euler number $p\neq0$ over a closed oriented surface $\surf{\genus}$ of genus $\genus$ (Definition~\ref{def:eu}(2)), and let $N\ge1$. $\Flat_N(\seif)$ is the set of $\Gext$-orbits of the $\DSconn\in\Flat(\seif)$ that satisfy two conditions. The holonomy of $\DSconn$ around the fibre is $(-1)^NI$. The image of $\DSconn$ in $\PSL$, a representation of $\pi_1(\surf{\genus})$ (Lemma~\ref{lem:pi1}(2)), has Euler number $Np$ (Proposition~\ref{prop:dsHN}(1)). The set $\Flat_N(\seif)$ has the quotient topology of the space of the holonomy representations $\pi_1(\seif)\to\SL$ of these $\DSconn$. If $N|p|\le2\genus-2$, the $\PSL$-image defines a finite covering $\Flat_N(\seif)\to\Homeu{Np}{\pi_1\surf{\genus}}/\PSL$ of a manifold (proof of Proposition~\ref{prop:dsmoduli}(1)), and $\Flat_N(\seif)$ has the smooth structure for which this covering is a local diffeomorphism. Its tangent space at the class of $\DSconn$ is $H^1(\pi_1\surf{\genus};\sltwo)$, with $\pi_1\surf{\genus}$ acting by the adjoint action of the $\PSL$-image.
\end{definition}
\begin{proof}[The conditions are invariant under $\Gext$]
Gauge transformations conjugate the holonomy, and $\Aut_0(\frameQ)$ acts on flat connections by gauge transformations (Lemma~\ref{lem:onshell}(1)). A rotation $\rot_u$ multiplies the holonomy by powers of the fibre holonomy $\pm I$ (Lemma~\ref{lem:verticalrotation}(3)), which is trivial in $\PSL$. The $\PSL$-image factors through $\pi_1(\surf{\genus})$ because the fibre goes to $\pm I$ (Lemma~\ref{lem:pi1}(2)).
\end{proof}

\begin{proposition}[Moduli]\label{prop:dsmoduli}
Let $\seif=\Mgp{\genus}{p}$ with $p\neq0$, and let $N\ge1$ with $N|p|\le2\genus-2$. Let $\cM_N(\seif)$ be the set of classes of $\HN_N$-solutions (Definition~\ref{def:HNsolution}).
\begin{enumerate}
\item $\DSmap$ induces a map $\DSmap:\cM_N(\seif)\to\Flat_N(\seif)$ (Definition~\ref{def:flatN}). It is a surjective covering, of degree $N^{2\genus}$ for $N$ odd and $(N/2)^{2\genus}$ for $N$ even. For $N$ even, $\Flat_N(\seif)$ is also the set of $\Map(\seif,\SL)$-orbits of the same connections.
\item The image of the moduli space $\cM(\seif)$ (Definition~\ref{def:action}(4)) in $\Flat(\seif)/\Gext$ is
\[
\bigsqcup_{N\ge1}\Flat_N(\seif).
\]
This image does not contain the orbit of the trivial connection.
\item The covering of (1) is injective if and only if $N\le2$. For $N\ge3$ there are $\HN_N$-solutions in distinct $\Aut(\frameQ)$-orbits whose images are related by some element of $\Gext$, and every such element lies outside $\Stab_{\Gext}(\DSslice_\rotP)$ (Proposition~\ref{prop:dsstab}(2)). The case $N=3$ occurs if and only if $3|p|\le2\genus-2$, for example on $\Mgp{3}{\pm1}$, where the degree is $3^6$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The map is well defined by Proposition~\ref{prop:dsgauge}(2),(6), and it lands in $\Flat_N(\seif)$ by Proposition~\ref{prop:dsHN}(1) and $\eulernumber(\holrepbar)=Np$ (Proposition~\ref{prop:strata}(1)). Over $\Homeu{Np}{\pi_1\surf{\genus}}/\PSL$, flat connections with fibre holonomy $(-1)^NI$ and the same $\PSL$-image differ, up to gauge, by a character $\chi:\pi_1\surf{\genus}\to\{\pm I\}$, and distinct $\chi$ are not gauge equivalent (Lemma~\ref{lem:nonelementary}(3)). The lemma applies, since every class in $\Homeu{Np}{\pi_1\surf{\genus}}/\PSL$ is the image $\holrepbar$ of the holonomy of an $\HN_N$-solution (Proposition~\ref{prop:strata}(2)).

Each twist by a character $\chi$ is again a flat connection on $\seif\times\R^2$. The twisted bundle is $(\seif\times\R^2)\otimes L_\chi=L_\chi\oplus L_\chi$, where $L_\chi$ is the flat line bundle with holonomy $\chi$, and its Euler class is the Bockstein of $w_1(L_\chi)$. This class vanishes, since $\chi$ factors through $\pi_1\surf{\genus}$, where every class in $H^1(\surf{\genus};\Z_2)$ is the reduction of an integral class. An $\SL$-bundle with vanishing Euler class is trivial, since $\SL\simeq\mathrm{SO}(2)$.

The rest of $\Gext$ acts by the characters $\chi=(-1)^{N\langle[u],\cdot\rangle}$ (Lemmas~\ref{lem:onshell}(2) and~\ref{lem:verticalrotation}(3)), which are all characters for $N$ odd and only the trivial one for $N$ even. So $\Flat_N(\seif)$ has one point over each $\holrepbar$ for $N$ odd, and $2^{2\genus}$ points for $N$ even.

On the other side, $\cM_N(\seif)$ is a principal $(\Z_N)^{2\genus}$-bundle over the same base (Proposition~\ref{prop:strata}(2)), and the centre $\Z_N$ of $\HN_N$ acts on $\DSmap$ through its image in $\{\pm I\}$, which is trivial for $N$ odd and all of $\{\pm I\}$ for $N$ even. This gives surjectivity and the degrees $N^{2\genus}$ and $(N/2)^{2\genus}$ (Figure~\ref{fig:dscovering}).

The $\PSL$-image maps $\Flat_N(\seif)$ to $\Homeu{Np}{\pi_1\surf{\genus}}/\PSL$, a connected manifold (Proposition~\ref{prop:strata}(3)). By the local lifting argument in the proof of Proposition~\ref{prop:strata}(2) it is a homeomorphism for $N$ odd and a finite covering for $N$ even. The map from $\cM_N(\seif)$ to the same manifold is a finite covering, and $\DSmap$ commutes with the two maps. For $N$ odd $\DSmap$ is therefore continuous, and for $N$ even it is continuous since the holonomy of $\DSmap(\conn,\proj)$ over $\surf{\genus}$ is conjugate to $\holrepSL$ (Proposition~\ref{prop:dsHN}(1)). So $\DSmap$ is a covering. For $N$ even the vertical rotations act trivially, so the $\Gext$-orbits are $\Map(\seif,\SL)$-orbits.

(2) For $N|p|\le2\genus-2$ this follows from Theorem~\ref{thm:complete}, Proposition~\ref{prop:strata}, Proposition~\ref{prop:dsHN}(1) and (1). For $N|p|>2\genus-2$ both $\cM_N(\seif)$ and $\Flat_N(\seif)$ are empty, by Theorem~\ref{thm:existence}(3), and by the Milnor--Wood inequality (Theorem~\ref{thm:milnorwood}(1)) for the Euler number $Np$ of the $\PSL$-image. The orbit of the trivial connection is not in the image, since every image is irreducible over $\C$ (Proposition~\ref{prop:dsHN}(3)).

(3) By (1), the covering is injective if and only if its degree is $1$, that is, if and only if $N\le2$. An element of $\Stab_{\Gext}(\DSslice_\rotP)=\{\gaugeext_\gauge\}\times\{\pm I\}$ (Proposition~\ref{prop:dsstab}(2)) that relates the images of two solutions relates the solutions, by Proposition~\ref{prop:dsgauge}(2) and the injectivity in Proposition~\ref{prop:Psi}(1). The case $N=3$ occurs if and only if $3|p|\le2\genus-2$ (Theorem~\ref{thm:existence}(3)), and on $\Mgp{3}{\pm1}$, where $2\genus-2=4$, the degree is $3^{2\genus}=3^6$.
\end{proof}

\begin{figure}[htb]\centering
\input{paper1/figs/fig_dscovering}
\caption{The covering $\DSmap:\cM_N(\seif)\to\Flat_N(\seif)$ over $\Homeu{Np}{\pi_1\surf{\genus}}/\PSL$ (Propositions~\ref{prop:strata}(2) and~\ref{prop:dsmoduli}(1)). On $\Mgp{3}{\pm1}$ with $N=3$ its degree is $3^6$.}
\label{fig:dscovering}
\end{figure}

\begin{corollary}[The moduli form at the Chern--Simons level]\label{cor:moduliform}
Let $\seif=\Mgp{\genus}{p}$ with $p\neq0$, and let $N\ge1$ with $N|p|\le2\genus-2$. Let $\omegaN{N}$ be the symplectic form of Proposition~\ref{prop:abg}, let $\hiso$ be the Lie algebra isomorphism of Proposition~\ref{prop:dsHN}(4), and let $\kbare$ be the level of Theorem~\ref{thm:csaction}. Then, for tangent vectors $\delta\conn,\delta\conn'$ represented as in Corollary~\ref{prop:morsebott},
\[
\omegaN{N}(\delta\conn,\delta\conn')=-\frac{\kbare}{2\pi}\int_{\surf{\genus}}\Tr\big(\hiso(\delta\conn)\wedge\hiso(\delta\conn')\big).
\]
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:abg}(3), $\omegaN{N}=-\frac\lam\pi\int_{\surf{\genus}}\Tr(\hiso\wedge\hiso)=-\frac{2\lam}{2\pi}\int_{\surf{\genus}}\Tr(\hiso\wedge\hiso)$, and $\kbare=2\lam$ by Theorem~\ref{thm:csaction}.
\end{proof}

\begin{proposition}[The Drinfeld--Sokolov map on moduli is a local symplectomorphism]\label{prop:dssymplectic}
Let $\seif=\Mgp{\genus}{p}$ with $p\neq0$, and let $N\ge1$ with $N|p|\le2\genus-2$. Let $\omegaN{N}$ be as in Proposition~\ref{prop:abg}, let $\kbare$ be the level of Theorem~\ref{thm:csaction}, and let $\ehres$ be the Ehresmann form of a connection on $\frameQ$. A representative $u\in\Omega^1(\seif;\sltwo)$ of a tangent vector of $\Flat_N(\seif)$ is \emph{basic} if it vanishes on vertical vectors.
\begin{enumerate}
\item Every tangent vector of $\Flat_N(\seif)$ has basic representatives. The $2$-form
\[
(u,v)\mapsto-\frac{\kbare}{4\pi^2}\int_\seif\ehres\wedge\Tr(u\wedge v),
\]
evaluated on basic representatives, is well defined on $\Flat_N(\seif)$, and it does not depend on $\ehres$.
\item The covering $\DSmap:\cM_N(\seif)\to\Flat_N(\seif)$ of Proposition~\ref{prop:dsmoduli}(1) is a local symplectomorphism from $\omegaN{N}$ to this $2$-form.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Let $\DSconn$ represent a point of $\Flat_N(\seif)$. By Proposition~\ref{prop:dsmoduli}(1) we may take $\DSconn=\DSmap(\conn,\proj)$ for an $\HN_N$-solution $(\conn,\proj)$. Its holonomy acts on $\sltwo$ by the adjoint action of $\holrepbar$, pulled back to $\pi_1(\seif)$, since the fibre acts by $\pm I$ (Proposition~\ref{prop:dsHN}(1)). The classes of $\dcov{\DSconn}$-closed forms in $\Omega^1(\seif;\sltwo)$ form $H^1(\pi_1\seif;\sltwo)$, as $\seif$ is aspherical (Lemma~\ref{lem:aspherical}(3)). By the Hochschild--Serre sequence of $1\to\langle\seiffib\rangle\to\pi_1(\seif)\to\pi_1(\surf{\genus})\to1$ (Lemma~\ref{lem:pi1}(2)), with $\seiffib$ acting trivially on $\sltwo$ and $H^0(\pi_1\surf{\genus};\sltwo)=0$ (Lemma~\ref{lem:nonelementary}(3)), every class comes from $H^1(\pi_1\surf{\genus};\sltwo)$. On forms, this is the pullback of closed $1$-forms on $\surf{\genus}$ with values in the flat bundle with holonomy the adjoint action of $\holrepbar$, and such pullbacks are basic.

Let $u$ and $v$ be basic. The $2$-form $\Tr(u\wedge v)$ is closed and vanishes on vertical vectors, so it is invariant under the flow of $\partial_\theta$, and it is the pullback $\pi^*\beta$ of a $2$-form $\beta$ on $\surf{\genus}$. Since $\ehres\wedge\pi^*\beta=\ehres(\partial_\theta)\,\pi^*\beta\wedge d\theta$, and $\seif$ is oriented by the base followed by the fibre,
\[
\int_\seif\ehres\wedge\pi^*\beta=\int_{\surf{\genus}}\Big(\int_{\fibre{x}}\ehres\Big)\beta=2\pi\int_{\surf{\genus}}\beta,
\]
which does not depend on $\ehres$. Let $u+\dcov{\DSconn}\xi$, with $\xi:\seif\to\sltwo$, be another basic representative. Then $\Tr(\dcov{\DSconn}\xi\wedge v)=d\Tr(\xi v)$. The $1$-form $\Tr(\xi v)$ vanishes on vertical vectors, and it is invariant under the flow of $\partial_\theta$, since $\iota_{\partial_\theta}d\Tr(\xi v)=\iota_{\partial_\theta}\Tr(\dcov{\DSconn}\xi\wedge v)=0$. So $\Tr(\xi v)=\pi^*\gamma$ for a $1$-form $\gamma$ on $\surf{\genus}$, and the value of the $2$-form changes by $-\frac{\kbare}{2\pi}\int_{\surf{\genus}}d\gamma=0$. Finally, $\Gext$ maps basic representatives to basic representatives, and the values use $\ehres$ only through $\int_{\fibre{x}}\ehres=2\pi$, so the $2$-form is well defined on $\Flat_N(\seif)$.

(2) At a class $[\conn,\projN{N}]$, the tangent vectors are the $\hlie_N$-valued $\delta\conn$ with $\dcov{\conn}\delta\conn=0$ and $\delta\proj=0$, in the rotation frames of a reduction $\rotP'\subset\Qred{\proj}$ (Corollary~\ref{prop:morsebott}, Lemma~\ref{lem:maxcompact}). At fixed $\projN{N}$, $\DSmap=\oper_\hillpot\,d\theta+\DS_\hillpot(\conn_i)\,dx^i$ is affine in $\conn$ (Lemma~\ref{lem:dslocal}(2)), so $u=\delta\DSmap=\DS_\hillpot(\delta\conn_i)\,dx^i=g\,\hiso(\delta\conn_i)\,g^{-1}\,dx^i$, with $g=\exp(-\theta\oper_\hillpot)$ independent of $\conn$ (proof of Proposition~\ref{prop:dsHN}(1)). So $u$ is basic, and $\Tr(u\wedge v)=\Tr(\hiso(\delta\conn)\wedge\hiso(\delta\conn'))=\frac14\pi^*\killing(\delta\conn\wedge\delta\conn')$, which does not depend on the frames. By the integration formula in the proof of (1),
\[
-\frac{\kbare}{4\pi^2}\int_\seif\ehres\wedge\Tr(u\wedge v)=-\frac{\kbare}{2\pi}\int_{\surf{\genus}}\Tr\big(\hiso(\delta\conn)\wedge\hiso(\delta\conn')\big)=\omegaN{N}(\delta\conn,\delta\conn')
\]
by Corollary~\ref{cor:moduliform}. Since $\DSmap$ is a covering (Proposition~\ref{prop:dsmoduli}(1)), the $2$-form on $\Flat_N(\seif)$ is locally the push-forward of $\omegaN{N}$, hence closed and nondegenerate.
\end{proof}

\begin{remark}[The deformation complex and Chern--Simons theory]\label{rem:dsdeformation}
Let $\eulernumber(\seif)\neq0$. Let $(\conn,\proj)$ be an $\HN_N$-solution with deformation complex $\defcx^\bullet$ (Definition~\ref{def:defcomplex}), and let $\holrepbar$ be as in Proposition~\ref{prop:dsHN}. Let $\DSconn=\DSmap(\conn,\proj)$, and let $\adbun{\DSconn}$ be the flat bundle $\seif\times\sltwo$ with the connection $\dcov{\DSconn}$, on which the holonomy of $\DSconn$ acts by the adjoint action. Let $\hillpot=\hillpot_\proj$, and let $\ehres$ be the Ehresmann form of $\conn$. The derivative of $\DSmap$ extends to a chain map $\DSlin$ from $\defcx^\bullet$ to the de Rham complex $(\Omega^\bullet(\seif;\sltwo),\allowbreak\dcov{\DSconn})$ of $\adbun{\DSconn}$, with
\begin{align*}
\DSlin^0&=\DS_\hillpot,&\DSlin^1(\alpha,\beta)&=\DS_\hillpot(\alpha)-\tfrac1{2\lam}\beta\,\ehres\,\slE,\\
\DSlin^2(\Xi,\Pi)&=\DS_\hillpot(\Xi)-\tfrac1{2\lam}(\Pi\wedge\ehres)\,\slE,&\DSlin^3(0,\Gamma)&=-\tfrac1{2\lam}(\Gamma\wedge\ehres)\,\slE.
\end{align*}
It multiplies the pairing of $\defcx^2$ with $\defcx^1$ (Definition~\ref{def:defcomplex}) by $\frac\pi\lam$:
\[
\int_\seif\Tr\big(\DSlin^2(\Xi,\Pi)\wedge\DSlin^1(\alpha,\beta)\big)=\frac\pi\lam\,\big\langle(\Xi,\Pi),(\alpha,\beta)\big\rangle.
\]
Moreover:
\begin{itemize}
\item $\DSlin^1$ induces an isomorphism $H^1(\defcx^\bullet)\cong H^1(\seif;\adbun{\DSconn})$.
\item By duality, $\DSlin^2$ induces an isomorphism $H^2(\defcx^\bullet)\cong H^2(\seif;\adbun{\DSconn})$.
\item By the Hochschild--Serre sequence of the central fibre class, all four groups are isomorphic to $H^1(\piorb{\base};\sltwo)$, with $\piorb{\base}$ acting by the adjoint action of $\holrepbar$.
\end{itemize}
\end{remark}
\begin{proof}
The identity $\DSlin^1\defd{0}=\dcov{\DSconn}\DSlin^0$ is Proposition~\ref{prop:dsgauge}(4) on shell, and $\DSlin^2\defd{1}=\dcov{\DSconn}\DSlin^1$ is Proposition~\ref{prop:dsflat}(1) linearized at $\curv=0$, $\covd\proj=0$ (Proposition~\ref{prop:defcomplex}(2),(3)). For $\DSlin^3\defd{2}=\dcov{\DSconn}\DSlin^2$: Lemma~\ref{lem:dsalg}(1) gives $\dcov{\DSconn}\DS_\hillpot(\Xi)=-\frac1{2\lam}(\coad_\proj\Xi\wedge\ehres)\,\slE$, since horizontal $3$-forms vanish, and Proposition~\ref{prop:gv}(1) gives $\dcov{\DSconn}\big((\Pi\wedge\ehres)\,\slE\big)=\big((\dcov{\conn}\Pi)\wedge\ehres\big)\,\slE$, where the $\slH$-terms cancel since $\ehres\wedge\Pi\wedge\ehres=0$.

For the pairing, $\Tr(\DS_\hillpot(\vfX)\,\slE)=-\vfX$, $\slE^2=0$, and horizontal $3$-forms vanish. Hence
\[
\Tr\big(\DSlin^2(\Xi,\Pi)\wedge\DSlin^1(\alpha,\beta)\big)=\tfrac1{2\lam}(\beta\,\Xi-\Pi\wedge\alpha)\wedge\ehres,
\]
and integration over the fibres, with $\pair{\beta}{\vfX}=\frac1{2\pi}\int\beta\,\vfX\,d\theta$, gives the factor $\frac{2\pi}{2\lam}=\frac\pi\lam$.

On $H^1$: we compute in the rotation frames of a reduction $\rotP'\subset\Qred{\proj}$ (Lemma~\ref{lem:maxcompact}(2)). By Proposition~\ref{prop:dsgauge}(5) this changes $\DSconn$ by a fixed $\borel_0$-valued gauge transformation and conjugates $\DSlin$ by it, so the statements on cohomology do not change. By Proposition~\ref{prop:defcohomology}(2),(5), the classes are represented by $(\alpha,0)$ with $\alpha$ a flat $\hflat{\holrep}$-valued form, and $H^1(\defcx^\bullet)=H^1(\piorb{\base};\hlie_N)$. Moreover $\DSlin^1(\alpha,0)=g\,\hiso(\alpha)\,g^{-1}$ (proof of Proposition~\ref{prop:dsHN}(1)). The map $\hiso$ identifies $\hflat{\holrep}$ with $\sltwo$ twisted by the adjoint action of $C_N\holrepbar\,C_N^{-1}$, with $C_N$ as in the proof of Proposition~\ref{prop:dsHN}(4), since the centre $\Z_N$ acts trivially on $\hlie_N$. On the other side, $H^1(\seif;\adbun{\DSconn})=H^1(\pi_1\seif;\sltwo)$, as $\seif$ is aspherical (Lemma~\ref{lem:aspherical}(3); $\eulerchar^{\mathrm{orb}}<0$ by Theorem~\ref{thm:existence}(1)). In the Hochschild--Serre sequence of $1\to\langle\seiffib\rangle\to\pi_1(\seif)\to\piorb{\base}\to1$ (Lemma~\ref{lem:pi1}(2)), $\seiffib$ acts trivially on $\sltwo$ and $H^0(\piorb{\base};\sltwo)=0$ (Lemma~\ref{lem:nonelementary}(3)), so the inflation map $H^1(\piorb{\base};\sltwo)\to H^1(\pi_1\seif;\sltwo)$ is an isomorphism. On the classes $(\alpha,0)$, $\DSlin^1$ is $\hiso$ followed by this inflation map, so it is an isomorphism on $H^1$.

On $H^2$: the two pairings are nondegenerate on cohomology (Proposition~\ref{prop:defcohomology}(4), and Poincar\'e duality on $\seif$ with the trace form), so $\DSlin^2$ is an isomorphism on $H^2$ once $\DSlin^1$ is one on $H^1$, and $H^2(\seif;\adbun{\DSconn})\cong H^1(\seif;\adbun{\DSconn})^*\cong H^1(\piorb{\base};\sltwo)$.
\end{proof}

\begin{remark}[What gravity means here]\label{rem:gravity}
The fields of the theory are the pairs $(\conn,\proj)$ and its gauge group is $\Diffv$ (Definition~\ref{def:action}). On $\base\times S^1$ it is Perret's theory (Proposition~\ref{prop:perret}). There is no metric, there are no Einstein equations, and there is one chiral copy. The flat connections in Drinfeld--Sokolov form are the transversely projective foliations transverse to the fibres (Corollary~\ref{cor:dscrit}(2), Propositions~\ref{prop:solutions}(6) and~\ref{prop:dsflat}, Remark~\ref{rem:transproj}). On Perret's solutions \cite{Perret} the action is a boundary term, while its value $\onshell(N)$ on $\HN_N$-solutions is not (Remark~\ref{rem:perretsol}, Theorem~\ref{thm:action}). The theory is not equivalent to $\SL$ Chern--Simons theory, since on the circle bundles $\Mgp{\genus}{p}$, $p\neq0$, the map of moduli spaces is not injective on the nonempty strata with $N\ge3$ and is not onto (Proposition~\ref{prop:dsmoduli}(2),(3)), and it is not Virasoro TQFT. Nothing is said here about AdS$_3$, BTZ black holes or entropy, and all statements are classical.
\end{remark}

%% file: paper1/figs/fig_dscovering.tex
\begin{tikzcd}[column sep=2.6em,row sep=5.2em,
  execute at end picture={\node[below=1pt of B,align=center,font=\small]
    {a manifold of dimension $6\genus-6$,\\ equal to $\Teich_\genus$ if $N|p|=2\genus-2$};}]
\cM_N(\seif)
  \arrow[rr,"\DSmap"]
  \arrow[rr,swap,"{\begin{array}{c}\scriptstyle\text{covering of degree }N^{2\genus}\text{ for }N\text{ odd},\\[-1pt] \scriptstyle(N/2)^{2\genus}\text{ for }N\text{ even}\end{array}}"]
  \arrow[dr,swap,"{\begin{array}{r}\scriptstyle\holrep\,\mapsto\,\holrepbar\\[-1pt]\scriptstyle\text{principal }(\Z_N)^{2\genus}\text{-bundle}\end{array}}"]
& & \Flat_N(\seif)
  \arrow[dl,"{\begin{array}{l}\scriptstyle\text{bijective for }N\text{ odd},\\[-1pt]\scriptstyle\text{principal }(\Z_2)^{2\genus}\text{-bundle for }N\text{ even}\end{array}}"] \\
& |[alias=B]| \Homeu{Np}{\pi_1\surf{\genus}}/\PSL &
\end{tikzcd}

%% file: paper1/s8_examples.tex
\section{Examples}\label{sec:examples}

Table~\ref{tab:examples} lists the strata and action values of the running examples, and Table~\ref{tab:checkpoint2}, at the end of Section~\ref{sec:homology}, lists their Drinfeld--Sokolov images. The running examples and the first table use only Sections~\ref{sec:solutions}--\ref{sec:moduli}. Section~\ref{sec:homology} uses the global Drinfeld--Sokolov map, and Section~\ref{sec:sigma237} describes the isolated solution on $\brieskorn(2,3,7)$. The central charge is nonzero, as in Section~\ref{sec:HNsol}.

\subsection{The running examples}\label{sec:running}

\begin{example}[$\base\times S^1$]\label{ex:product}
Let $\genus\ge0$ and let $\seif=\surf{\genus}\times S^1$ with the product fibration, which has $\eulernumber(\seif)=0$. This is the setting of Proposition~\ref{prop:perret}. The product fibre coordinate $\theta$ is a global frame of the frame bundle $\frameQ$ (Definition~\ref{def:frame}). For $x\in\surf{\genus}$, $\proj(x)\in\cP$ denotes the projective structure $\proj$ in the frame $\theta$ over $x$.
\begin{enumerate}
\item For every $\proj_{\basept}\in\cP$, the pair with $\conn=0$ and $\proj(x)=\proj_{\basept}$ for every $x\in\surf{\genus}$ is a classical solution. For $\proj_{\basept}=\projN{N}$ (Definition~\ref{def:stabilizer}) it is an $\HN_N$-solution (Definition~\ref{def:HNsolution}).
\item The $\Diff$-orbit of $\proj(x)$ defines a surjection $\cM(\seif)\to\cP/\Diff$, where $\cM(\seif)$ is the moduli space of classical solutions (Definition~\ref{def:action}(4)). Its fibres are those of Proposition~\ref{prop:euzero}(2), and $\PerretAction=0$ on all of $\cM(\seif)$ (Proposition~\ref{prop:euzero}(1)).
\end{enumerate}
\end{example}
\begin{proof}
(1) In the frame $\theta$, $\conn=0$ and $\proj$ does not depend on $x$, so $\curv=0$ and $\covd\proj=0$ (Definition~\ref{def:nablab}), and the pair is a classical solution (Proposition~\ref{prop:eom}(2)). Its holonomy is trivial, so for $\proj_{\basept}=\projN{N}$ condition (3) of Definition~\ref{def:HNsolution} holds.

(2) The map is defined by Proposition~\ref{prop:solutions}(4), and it is onto by (1).
\end{proof}

\begin{example}[Unit tangent bundles]\label{ex:unittangentsol}
Let $\genus\ge2$ and let $\seif=\unitT\surf{\genus}=\Mgp{\genus}{2-2\genus}$, oriented as in Example~\ref{ex:unittangent}, with $\eulernumber(\seif)=2-2\genus$.
\begin{enumerate}
\item $\cM(\seif)=\cM_1(\seif)\cong\Teich_\genus$. Here $\cM_N(\seif)$ is the set of classes of $\HN_N$-solutions (Definition~\ref{def:HNsolution}), and $\Teich_\genus$ is the Teichm\"uller space of $\surf{\genus}$ (Definition~\ref{def:eurep}(3)). Under this identification the class of a hyperbolic metric on $\surf{\genus}$ corresponds to the class of its Fuchsian solution (Example~\ref{ex:fuchsian}).
\item $\onshell(1)=-\pi\charge(\genus-1)/6$ (Theorem~\ref{thm:action}).
\item The same holds for $\Mgp{\genus}{2\genus-2}$, which is $\unitT\surf{\genus}$ with the orientation of the fibres reversed (Example~\ref{ex:fuchsian}(4)), except that there $\onshell(1)=+\pi\charge(\genus-1)/6$.
\end{enumerate}
\end{example}
\begin{proof}
By Example~\ref{ex:unittangent}(2),(4), $\eulernumber(\unitT\surf{\genus})=\eulerchar(\surf{\genus})=2-2\genus\neq0$.

(1) By Theorem~\ref{thm:complete}, $\cM(\seif)=\bigsqcup_N\cM_N(\seif)$, and by Theorem~\ref{thm:existence}(3), $N(2\genus-2)\le2\genus-2$ forces $N=1$. Proposition~\ref{prop:strata}(4) with $N=1$ and $N|p|=2\genus-2$ gives $1^{2\genus}=1$ copy of $\Teich_\genus$. A hyperbolic metric, $\surf{\genus}=\fuchs\backslash\Hyp$, gives the discrete faithful class $[\fuchs\subset\PSL]\in\Teich_\genus$ (Proposition~\ref{prop:strata}(4)). In a frame $\baseframe$ with $\proj_{\baseframe}=\projN{1}$, the holonomy of the Fuchsian solution of $\fuchs$ is conjugate in $\HN_1$ to the inclusion $\fuchs\subset\PSL\cong\HN_1$ (Example~\ref{ex:fuchsian}(2)), and Proposition~\ref{prop:strata}(1) gives the identification.

(2) Theorem~\ref{thm:action}(1) with $N=1$ gives $\pi\charge(2-2\genus)/12=-\pi\charge(\genus-1)/6$, as in Example~\ref{ex:fuchsian}(3).

(3) $\Mgp{\genus}{2\genus-2}=-\unitT\surf{\genus}$ (Proposition~\ref{prop:orientationreversal}(1), Theorem~\ref{thm:seifertclass}(5), Example~\ref{ex:fuchsian}(4)). Lemma~\ref{lem:reversefibres} gives $\cM(-\seif)=\cM_1(-\seif)\cong\Teich_\genus$, and Theorem~\ref{thm:action}(1) with $\eulernumber=2\genus-2$ gives $+\pi\charge(\genus-1)/6$.
\end{proof}

\begin{example}[The spin bundle]\label{ex:spin}
Let $\genus\ge2$ and let $\seif=\Mgp{\genus}{1-\genus}$, the fibrewise connected double cover of $\unitT\surf{\genus}$, with $\eulernumber(\seif)=1-\genus$.
\begin{enumerate}
\item $\cM(\seif)=\cM_1(\seif)\sqcup\cM_2(\seif)$, and both are nonempty.
\item $\cM_1(\seif)\cong\Homeu{1-\genus}{\pi_1\surf{\genus}}/\PSL$, the homomorphisms of Euler number $1-\genus$ modulo conjugation (Definition~\ref{def:eurep}(2)). It is a connected smooth manifold of dimension $6\genus-6$.
\item $\cM_2(\seif)$ is the disjoint union of $2^{2\genus}$ copies of $\Teich_\genus$, labelled by the spin structures of $\surf{\genus}$.
\item $\onshell(1)=-\pi\charge(\genus-1)/12$ and $\onshell(2)=-\pi\charge(\genus-1)/3$.
\end{enumerate}
\end{example}
\begin{proof}
$\eulernumber(\Mgp{\genus}{1-\genus})=1-\genus$ (Definition~\ref{def:eu}(2)), and $\seif=\fibcov{2}$ for the lifts of a Fuchsian group of $\surf{\genus}$ to $\HN_2\cong\SL$ (Proposition~\ref{prop:XN}(6)).

(1) This is Theorem~\ref{thm:complete} and Theorem~\ref{thm:existence}(3): $N(\genus-1)\le2\genus-2$ if and only if $N\le2$.

(2) This is Proposition~\ref{prop:strata}(1)--(3) with $N=1$, where the structure group $(\Z_1)^{2\genus}$ is trivial. The stratum is not a Teichm\"uller component, since $|1-\genus|<2\genus-2$.

(3) Proposition~\ref{prop:strata}(4) with $N=2$ and $N|p|=2\genus-2$ gives $2^{2\genus}$ copies of $\Teich_\genus$, labelled by the spin structures (Lemma~\ref{lem:lifting}(4)). Each class is a Fuchsian solution $(\fuchsconn{2},\projN{2})$ on some $\fibcov{2}\cong\seif$ (Example~\ref{ex:fuchsian}(2), Proposition~\ref{prop:XN}(5)), whose holonomy is the lift $\fuchs_2$ (Proposition~\ref{prop:strata}(1)).

(4) Theorem~\ref{thm:action}(1) with $\eulernumber=1-\genus$ gives $-\pi\charge(\genus-1)/12$ for $N=1$ and $-4\pi\charge(\genus-1)/12=-\pi\charge(\genus-1)/3$ for $N=2$, as in Example~\ref{ex:fuchsian}(3).
\end{proof}

\begin{example}[Circle bundles]\label{ex:mgp}
Let $\genus\ge0$, $p\neq0$ and let $\seif=\Mgp{\genus}{p}$, the oriented circle bundle over $\surf{\genus}$ with $\eulernumber(\seif)=p$.
\begin{enumerate}
\item $\cM(\seif)$ is the disjoint union of the $\cM_N(\seif)$ with $N|p|\le2\genus-2$, and each of these is nonempty (Theorems~\ref{thm:complete} and~\ref{thm:existence}). Proposition~\ref{prop:strata} describes each $\cM_N(\seif)$.
\item $\onshell(N)=\pi\charge\,pN^2/12$ (Theorem~\ref{thm:action}).
\end{enumerate}
\end{example}
\begin{proof}
(1) This is Theorem~\ref{thm:complete} and Theorem~\ref{thm:existence}(3), since $\eulernumber(\seif)=p\neq0$ (Definition~\ref{def:eu}(2)). For $\genus\le1$ no $N\ge1$ satisfies $N|p|\le2\genus-2$, and $\cM(\seif)=\emptyset$.

(2) This is Theorem~\ref{thm:action}(1) with $\eulernumber=p$.
\end{proof}
For instance, on $\Mgp{3}{\pm1}$ the strata are $N=1,2,3,4$, with $\onshell(N)=\pm\pi\charge/12$, $\pm\pi\charge/3$, $\pm3\pi\charge/4$ and $\pm4\pi\charge/3$, and $\cM_4(\Mgp{3}{\pm1})$ is $4^6=4096$ copies of $\Teich_3$.

\begin{example}[Four exceptional fibres: $\brieskorn(2,5,7,9)$; (6) Deroin--Tholozan \cite{DeroinTholozan}]\label{ex:fourfibres}
Let $\seif=\brieskorn(2,5,7,9)$, the Seifert homology sphere over $\orbsphere{2,5,7,9}$, oriented as a link (Proposition~\ref{prop:links}). Let $\stratrot[N]{j}$, $\stratn[N]$ and $\stratm[N]$ be as in Definition~\ref{def:stratumdata}. By Theorem~\ref{prop:strataorb}(2), $\stratrot[N]{j}$ is the rotation number of $\holrepbar(\coneloop{j})$, where $\holrepbar$ is the $\PSL$-image of the holonomy representation $\holrep$ of an $\HN_N$-solution (Definition~\ref{def:holrep}(1)) and $\coneloop{j}$ is the loop around the $j$-th cone point (Lemma~\ref{lem:pi1orb}).
\begin{enumerate}
\item $\seifL=2\cdot5\cdot7\cdot9=630$, $\eulernumber(\seif)=-1/630$ and $\eulerchar^{\mathrm{orb}}(\orbsphere{2,5,7,9})=-659/630$.
\item $\cM_N(\seif)$ is nonempty for exactly $129$ values of $N$. For $32$ of them it is a point, for $96$ a plane, and for one, $N=29$, a $2$-sphere (Corollary~\ref{cor:homologyspheres}(2),(5)).
\item At $N=659=-\seifL\,\eulerchar^{\mathrm{orb}}$, $\cM_{659}(\seif)$ is the Teichm\"uller space $\Teich(\orbsphere{2,5,7,9})$ of the orbifold $\orbsphere{2,5,7,9}$, a plane (Corollary~\ref{cor:homologyspheres}(3)). On $\cM_{659}(\seif)$, $\PerretAction=\onshell(659)=-434281\pi\charge/7560$ (Theorem~\ref{thm:action}).
\item At $N=29=659-\seifL$, $\stratrot[29]{j}=1/\seifa_j$ for every $j$, as at $N=659$, and $\stratm[29]=1$. $\cM_{29}(\seif)$ is diffeomorphic to $S^2$ (Theorem~\ref{prop:strataorb}(10)). On all of $\cM_{29}(\seif)$, $\PerretAction=\onshell(29)=-841\pi\charge/7560$ and $\GV(\ker\ehres)=-1682\pi^2/315$.
\item Let $\delta$ be a simple closed curve in $S^2$ minus the cone points that separates the cone points of orders $2$ and $5$ from those of orders $7$ and $9$, oriented as the boundary of the disc that contains the cone points of orders $2$ and $5$. On $\cM_{29}(\seif)$, the rotation number of $\holrepbar(\delta)$ takes every value in $[7/10,\,47/63]$, an interval of length $29/630=29\,|\eulernumber(\seif)|$. The level sets of this function are circles, except at the two endpoints of the interval, where they are points.
\item On $\cM_{29}(\seif)$, every non-contractible simple closed curve in $S^2$ minus the cone points has elliptic $\PSL$-holonomy (Theorem~\ref{thm:relreps}(4)).
\item The area of $\cM_{29}(\seif)$ for the symplectic form $\omegaN{29}$ of Proposition~\ref{prop:abg} is $29\pi|\charge|/3780=2|\onshell(29)|/29$ (Remark~\ref{rem:compactvolume}(2)).
\item The Drinfeld--Sokolov images of $\cM_{29}(\seif)$ and of $\cM_{659}(\seif)$ lie in one connected component of the space of irreducible flat $\SLC$-connections on $\seif$ modulo gauge transformations.
\end{enumerate}
\end{example}
\begin{proof}
By Proposition~\ref{prop:homologysphere}(3) the normal form is $\seifmodel{0}{(1,-2),(2,1),(5,1),(7,6),(9,4)}$, so $(\seifnu_j)_j=(1,4,1,5)$ (Lemma~\ref{lem:seifertlocal}), and $\stratrot[N]{j}$ is the fractional part of $N\seifnu_j/\seifa_j$.

(1) $\eulernumber(\seif)=-1/630$ by Proposition~\ref{prop:links}(2), and $\eulerchar^{\mathrm{orb}}=2-\sum_j(1-\frac1{\seifa_j})=-2+\frac{601}{630}=-\frac{659}{630}$.

(2) By Corollary~\ref{cor:homologyspheres}(1),(2), a nonempty stratum has $\stratn[N]\ge3$, and $N=\seifL(\stratm[N]-\sum_j\stratrot[N]{j})<\seifL\stratm[N]\le\seifL(\stratn[N]-2)\le2\seifL$, so only $N<1260$ occur. The planes have $\stratm[N]=2$ and $\stratn[N]=4$, and there are $\prod_j(\seifa_j-1)/2=96$ of them (Corollary~\ref{cor:homologyspheres}(5)). A $2$-sphere has $\stratm[N]=1$ and $\stratn[N]=4$, so $\sum_j\stratrot[N]{j}=1-N/630<1$ and every $\stratrot[N]{j}$ is a positive multiple of $1/\seifa_j$. As $\sum_j1/\seifa_j=601/630$ and $1/\seifa_j\ge70/630$, any $\stratrot[N]{j}>1/\seifa_j$ would make the sum at least $671/630>1$. So $\stratrot[N]{j}=1/\seifa_j$ for every $j$, and $N=630(1-601/630)=29$. By (4), $\cM_{29}(\seif)$ is a $2$-sphere. Running through the $N<1260$ gives the $32$ points, with $\stratn[N]=3$ and $\stratm[N]=1$, and $129$ strata in all. By Theorem~\ref{thm:relreps}(5), six of the points and two of the planes are the Teichm\"uller spaces $\Teich(\stratbase{N})$ of the quotient bases $\stratbase{N}$ (Definition~\ref{def:stratumdata}(4)), and they are listed in Table~\ref{tab:examples}. At $N=519$, $\gcd(9,519)=3$ gives $\stratbase{519}=\orbsphere{2,3,5,7}$.

(3) By (1), $\nteich=-\seifL\,\eulerchar^{\mathrm{orb}}=659$ in Corollary~\ref{cor:homologyspheres}(3), which gives the Teichm\"uller space and $\stratrot[659]{j}=1/\seifa_j$ for every $j$. Theorem~\ref{thm:action}(1) gives $\onshell(659)=-659^2\pi\charge/7560=-434281\pi\charge/7560$.

(4) $29\equiv659\pmod{630}$, so $\stratrot[29]{j}=\stratrot[659]{j}=1/\seifa_j\neq0$ for every $j$. So no $\seifa_j$ divides $29$, $\stratn[29]=4$, and $\stratm[29]=\frac{29+601}{630}=1\le\stratn[29]-2$. Theorem~\ref{prop:strataorb}(10) gives $S^2$, and Theorem~\ref{thm:action} gives $\onshell(29)=-841\pi\charge/7560$ and $\GV=-1682\pi^2/315$.

(5) With the $\coneloop{j}$ oriented as $\partial\seifD_j$ and $\coneloop{1}\coneloop{2}\coneloop{3}\coneloop{4}=1$ (Lemma~\ref{lem:pi1orb}), these generators can be chosen so that $\delta\simeq\coneloop{1}\coneloop{2}$. For the loops constructed in the proof of Lemma~\ref{lem:pi1orb}, $\coneloop{1}\coneloop{2}$ is freely homotopic to the boundary, oriented as such, of a disc that contains the cone points of orders $2$ and $5$ and no other cone point. An orientation-preserving diffeomorphism of $S^2$ that fixes the cone points maps this curve to $\delta$, and it changes neither the conjugacy classes of the $\holrepbar(\coneloop{j})$ nor the Euler number. On $\cM_{29}(\seif)$ the element $\holrepbar(\delta)$ is elliptic (Theorem~\ref{thm:relreps}(4)), say of rotation number $t$. A product of positive rotations by $2\pi r_1$ and $2\pi r_2$, $r_1+r_2<1$, about distinct points, if elliptic of rotation number $s$, has $s>r_1+r_2$: the two centres and its fixed point span a hyperbolic triangle with angles $\pi r_1$, $\pi r_2$, $\pi(1-s)$, whose angle sum is less than $\pi$. The angles $\pi(1-r_1)$ and $\pi(1-r_2)$ at the two centres do not occur, since their sum is greater than $\pi$. About one point it has rotation number $r_1+r_2$. Applied to $\coneloop{1}\coneloop{2}$, of rotation number $t$, and to $\coneloop{3}\coneloop{4}=(\coneloop{1}\coneloop{2})^{-1}$, of rotation number $1-t$, this gives $t\in[\frac7{10},\frac{47}{63}]$, with $\frac7{10}=\frac12+\frac15$ and $\frac{47}{63}=1-\frac17-\frac19$.

Every value is attained. By the same triangle relation, for $t$ in the interval, the rotations by $\pi$ and $\frac{2\pi}5$ about two vertices of a hyperbolic triangle with angles $\frac\pi2,\frac\pi5,\pi(1-t)$, reduced to a point if the angle sum is $\pi$, have as product the rotation of rotation number $t$ about the third vertex $w$. Take these as $\holrepbar(\coneloop{1})$ and $\holrepbar(\coneloop{2})$, and as $\holrepbar(\coneloop{3})$ and $\holrepbar(\coneloop{4})$ the rotations by $\frac{2\pi}7$ and $\frac{2\pi}9$ about two vertices of a triangle with angles $\frac\pi7,\frac\pi9,\pi t$ and third vertex $w$, whose product is the inverse rotation. Let $d$ be the distance between the centres of $\holrepbar(\coneloop{1})$ and $\holrepbar(\coneloop{2})$. By the hyperbolic law of cosines, $\cos\pi t=\cos\pi r_1\cos\pi r_2-\cosh d\,\sin\pi r_1\sin\pi r_2$, with $r_1=\frac12$ and $r_2=\frac15$. The positive lifts of $\holrepbar(\coneloop{1})$ and $\holrepbar(\coneloop{2})$, those with translation number in $(0,1)$ (Definition~\ref{def:monodromy}(3)), multiply to the lift of $\holrepbar(\delta)$ of translation number $t$. Indeed, translation number minus rotation number of their product is integer-valued and continuous for $0\le d<d_{\max}$, where $d_{\max}$ is the distance at which the right side of the law of cosines reaches $-1$ and the product stops being elliptic, and it is $0$ at $d=0$. The same argument, with $\frac17$, $\frac19$ and $1-t$ in place of $r_1$, $r_2$ and $t$, shows that the positive lifts of $\holrepbar(\coneloop{3})$ and $\holrepbar(\coneloop{4})$ multiply to the lift of $\holrepbar(\delta)^{-1}$ of translation number $1-t$. So the four positive lifts multiply to $\rtil_\pi$, Proposition~\ref{prop:liftedproduct} gives $\eulernumber(\holrepbar)=\sum_j\stratrot[29]{j}-1=-\frac{29}{630}=29\,\eulernumber(\seif)$, and the class of $\holrepbar$ lies in $\stratrep{29}{\seif}\cong\cM_{29}(\seif)$ (Definition~\ref{def:stratumdata}(5), Theorem~\ref{prop:strataorb}(8)).

Conjugation of $(\holrepbar(\coneloop{3}),\holrepbar(\coneloop{4}))$ by the rotations about $w$ acts transitively on the classes with a given $t$, since a triangle is determined by its angles. For $t$ in the interior it acts freely: both triangles are non-degenerate, so the two rotations of each pair have distinct centres, and an element of $\PSL$ that commutes with both fixes both centres and is the identity. So the level set is a circle. At an endpoint one triangle degenerates to a common centre, and the other, with angles $\frac{7\pi}{10},\frac\pi7,\frac\pi9$, resp.\ $\frac\pi2,\frac\pi5,\frac{16\pi}{63}$, is unique, so the level set is a point. For the opposite orientation of $\delta$, $\delta^{-1}\simeq\coneloop{3}\coneloop{4}$, the interval is $[\frac{16}{63},\frac3{10}]$.

(6) This is Theorem~\ref{thm:relreps}(4), with $\stratn[29]=4$ and $\stratm[29]=1$ by (4).

(7) By Remark~\ref{rem:compactvolume}(2) with $\stratn[29]=4$, the area is $\pi|\charge|\cdot29|\eulernumber(\seif)|/6=29\pi|\charge|/3780$, which is $2|\onshell(29)|/29$.

(8) The fibre has the holonomy $-I$ on both strata. In the notation of Lemma~\ref{lem:pi1} the holonomy along $\seifsec_j$ has the trace $2\cos(\pi N\seifb_j/\seifa_j)$ (Proposition~\ref{prop:brieskornsl}(2)). For $\seifa_1=2$ it is $0$ for odd $N$. For $\seifa_j=5,7,9$ it agrees at $N=29$ and $N=659=29+630$, since $630/\seifa_j$ is even. The irreducible flat $\SLC$-connections with given traces along the $\seifsec_j$ form a connected set \cite[Prop.~5]{AndersenMistegard}.
\end{proof}

\begin{example}[Bases with $\eulerchar^{\mathrm{orb}}\ge0$]\label{ex:spherical}
There are no classical solutions on the following Seifert fibrations, which have $\eulerchar^{\mathrm{orb}}\ge0$ and $\eulernumber\neq0$ (Theorem~\ref{thm:existence}(1)).
\begin{enumerate}
\item The Nil manifolds $\Mgp{1}{p}$ with $p\neq0$ have $\eulerchar^{\mathrm{orb}}=\eulerchar(T^2)=0$ and $\eulernumber=p$ (Example~\ref{ex:lensnil}(4)).
\item The fibrations $\seifmodel{0}{(\seifa_1,\seifb_1),(\seifa_2,\seifb_2)}$ (Definition~\ref{def:seifert}) with $\eulernumber\neq0$ have $\eulerchar^{\mathrm{orb}}=1/\seifa_1+1/\seifa_2$. Their total spaces are the lens spaces with finite fundamental group, among them $S^3$, and they include $\Mgp{0}{p}$ for $p\neq0$ (Example~\ref{ex:lensnil}(1)).
\item $\brieskorn(2,3,5)$ with either orientation, over $\orbsphere{2,3,5}$, has $\eulerchar^{\mathrm{orb}}=1/30$. Oriented as a link it has $\eulernumber=-1/30$. With the opposite orientation it is $\unitT\orbsphere{2,3,5}=\seifmodel{0}{(1,-2),\allowbreak(2,1),\allowbreak(3,2),\allowbreak(5,4)}$, with $\eulernumber=1/30$ (Example~\ref{ex:sigma235}).
\end{enumerate}
\end{example}
\begin{proof}
Theorem~\ref{thm:existence}(1) applies in each case. The invariants in (1) and (3) are those of Example~\ref{ex:lensnil}(4) and Example~\ref{ex:sigma235}(1),(2). In (2), $\eulerchar^{\mathrm{orb}}=2-(1-\frac1{\seifa_1})-(1-\frac1{\seifa_2})=\frac1{\seifa_1}+\frac1{\seifa_2}>0$, and $\Mgp{0}{p}=\seifmodel{0}{(1,-p)}=\seifmodel{0}{(1,-p),(1,0)}$ (Theorem~\ref{thm:seifertclass}(3)(a)).
\end{proof}

The entries of Table~\ref{tab:examples} come from Examples~\ref{ex:product}--\ref{ex:spherical}, from Corollary~\ref{cor:homologyspheres} for the homology spheres (for $\brieskorn(2,3,7)$ only $N=1$ occurs, by Corollary~\ref{cor:homologyspheres}(4)), and from Theorem~\ref{thm:action}(1) for the values of the action. For $\brieskorn(2,3,5,7)$, with $\seifL=210$, the Teichm\"uller stratum of Corollary~\ref{cor:homologyspheres}(3) is at $N=\nteich=173$. There are $24=\frac{1\cdot2\cdot4\cdot6}2$ planes, and no $2$-sphere, since $\frac12+\frac13+\frac15+\frac17=\frac{247}{210}>1$ (Corollary~\ref{cor:homologyspheres}(6)). As in the proof of Example~\ref{ex:fourfibres}(2), only $N<2\seifL=420$ occur, and running through them gives the $7$ points, with $\stratn[N]=3$ and $\stratm[N]=1$, and $31$ strata in all. Its strata of the form $\Teich(\stratbase{N})$ are given by Theorem~\ref{thm:relreps}(5). The Seifert invariants are in Table~\ref{tab:checkpoint0}.

\begin{table}[htb]\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.14\textwidth}@{}}
\toprule
$\seif$ & $N$ with $\cM_N(\seif)\neq\emptyset$ & $\cM_N(\seif)$ & $\onshell(N)$ \\
\midrule
$S^3=\Mgp{0}{\pm1}$, lens spaces, Nil $\Mgp{1}{p}$ with $p\neq0$, $\pm\brieskorn(2,3,5)$ & none & --- & --- \\
\addlinespace
$\surf{\genus}\times S^1$ ($\eulernumber=0$) & every $N\ge1$ (solutions of types \otype{a} and \otype{c} as well, Definition~\ref{def:casimir}(2), Figure~\ref{fig:soltypes}) & see Proposition~\ref{prop:euzero} & $0$ \\
\addlinespace
$\unitT\surf{2}=\Mgp{2}{-2}$ & $1$ & $\Teich_2$ & $-\pi\charge/6$ \\
\addlinespace
spin bundle $\Mgp{2}{-1}$ & $1$; $2$ & $\Homeu{-1}{\pi_1\surf{2}}/\PSL$, dim $6$; $16$ copies of $\Teich_2$ & $-\pi\charge/12$; $-\pi\charge/3$ \\
\addlinespace
$\Mgp{3}{\pm1}$ & $1,2,3,4$ & $N\le3$: principal $(\Z_N)^6$-bundle over $\Homeu{\pm N}{\pi_1\surf{3}}/\PSL$, dim $12$; $N=4$: $4^6$ copies of $\Teich_3$ & $\pm\pi\charge N^2/12$ \\
\addlinespace
$\brieskorn(2,3,7)$ & $1$ & a point & $-\pi\charge/504$ \\
\addlinespace
$\brieskorn(2,3,5,7)$, $\seifL=210$ & $31$ values: points at $N=3$, $5$, $8$, $26$, $33$, $38$, $68$; $24$ planes, from $N=1$ to $N=173$ & the points at $N=5$, $33$, $68$ are $\Teich(\stratbase{N})$ for $\stratbase{N}=\orbsphere{2,3,7}$, $\orbsphere{2,5,7}$, $\orbsphere{3,5,7}$; $N=173$: $\Teich(\orbsphere{2,3,5,7})$ & $-\pi\charge N^2/2520$ \\
\addlinespace
$\brieskorn(2,5,7,9)$, $\seifL=630$ & $129$ values: $32$ points, $96$ planes, one $2$-sphere ($N=29$) & as in Example~\ref{ex:fourfibres}; the points at $N=15$, $99$, $119$, $155$, $204$, $344$ are $\Teich(\stratbase{N})$ for $\stratbase{N}=\orbsphere{2,3,7}$, $\orbsphere{2,5,7}$, $\orbsphere{2,5,9}$, $\orbsphere{2,7,9}$, $\orbsphere{3,5,7}$, $\orbsphere{5,7,9}$; the planes at $N=519$ and $N=659$ are $\Teich(\orbsphere{2,3,5,7})$ and $\Teich(\orbsphere{2,5,7,9})$ & $-\pi\charge N^2/7560$ \\
\bottomrule
\end{tabular}
\caption{The running examples: the $N$ for which $\cM_N(\seif)$ is nonempty, the strata, and the value $\onshell(N)$ of the action (Theorem~\ref{thm:action}). The Godbillon--Vey invariant of $\ker\ehres$ is $\frac{48\pi}\charge\onshell(N)$ (Corollary~\ref{cor:gvflat}).}
\label{tab:examples}
\end{table}

%% file: paper1/s9_homology_spheres.tex
\subsection{Seifert homology spheres}\label{sec:homology}

On a Seifert homology sphere the Drinfeld--Sokolov map identifies the moduli space with the flat $\SL$-connections irreducible over $\C$, modulo gauge equivalence and conjugation by $\diag(1,-1)$. The lift of the regular fibre holonomy to $\Gcov$, the universal cover of $\SL$, determines the stratum (Proposition~\ref{prop:brieskornsl}). For three exceptional fibres, Kitano and Yamaguchi \cite[Thms.~1.1 and~3.1, Rem.~1.2]{KitanoYamaguchi} classify the irreducible $\SLC$-representations that are not conjugate into $\mathrm{SU}(2)$. They obtain real representatives from the base orbifold and determine the unique Euler class in their parametrization for each $\SLC$-conjugacy class.

\begin{proposition}[The $\SL$-connections of a Seifert homology sphere; after Kitano--Yamaguchi \cite{KitanoYamaguchi} for $\nexc=3$]\label{prop:brieskornsl}
Let $\seif=\brieskorn(\seifa_1,\dots,\seifa_\nexc)$ be the Seifert homology sphere over $\orbsphere{\seifa_1,\dots,\seifa_\nexc}$, with $\nexc\ge3$ and pairwise coprime $\seifa_j\ge2$, oriented as a link (Proposition~\ref{prop:links}). Its Euler number is $\eulernumber(\seif)=-1/\seifL$, where $\seifL=\seifa_1\cdots\seifa_\nexc$ (Proposition~\ref{prop:links}(2)). Let $\seiffib\in\pi_1(\seif)$ be the class of a regular fibre (Lemma~\ref{lem:pi1}), and let $\DSconn$ be a flat $\SL$-connection on $\seif$ that is irreducible over $\C$ (Definition~\ref{def:cs}(1)).
\begin{enumerate}
\item Either $\DSconn$ or its conjugate by $\diag(1,-1)$ is gauge equivalent to $\DSmap(\conn,\proj)$ (Definition~\ref{def:dsconn}) for an $\HN_N$-solution $(\conn,\proj)$ on $\seif$ (Definition~\ref{def:HNsolution}), $N\ge1$.
\item Let $\holrepbar:\pi_1(\seif)\to\PSL$ be the image of the holonomy representation of $\DSconn$. It has a unique lift $\holreplift:\pi_1(\seif)\to\Gcov$, and $\holreplift(\seiffib)$ is $\rtil_{N\pi}$ or $\rtil_{-N\pi}$, with $N$ as in (1). Here $\rtil_\vartheta\in\Gcov$ is the translation by $\vartheta$ of Definition~\ref{def:monodromy}(3), central for $\vartheta\in\pi\Z$. Conjugating $\DSconn$ by $\diag(1,-1)$ exchanges the two cases. The connection $\DSconn$ itself is gauge equivalent to the Drinfeld--Sokolov image of an $\HN_N$-solution on $\seif$ if and only if $\holreplift(\seiffib)=\rtil_{N\pi}$.
\item Let $\core{j}\in\pi_1(\seif)$ be the class of the exceptional fibre of order $\seifa_j$, oriented as a fibre (Lemma~\ref{lem:pi1}(3)), and let $N$ be as in (1). If $\holreplift(\seiffib)=\rtil_{\pm N\pi}$, the holonomy of $\DSconn$ along $\core{j}$ is conjugate in $\SL$ to $\exp\big(\pm\frac{N\pi}{\seifa_j}(\slE-\slF)\big)$, with the same sign, and its trace is $2\cos(N\pi/\seifa_j)$.
\item $\DSmap$ induces a bijection from $\cM(\seif)=\bigsqcup_{N\ge1}\cM_N(\seif)$ (Theorem~\ref{thm:complete}), whose strata $\cM_N(\seif)$ are described in Corollary~\ref{cor:homologyspheres}, onto the set of gauge equivalence classes of flat $\SL$-connections on $\seif$ irreducible over $\C$, modulo conjugation by $\diag(1,-1)$. It maps $\cM_N(\seif)$ onto the classes with $\holreplift(\seiffib)=\rtil_{\pm N\pi}$.
\item For every $N\ge1$, the gauge classes of the conjugates by $\diag(1,-1)$ of the Drinfeld--Sokolov images of the $\HN_N$-solutions on $\seif$ are exactly those of the Drinfeld--Sokolov images of the $\HN_N$-solutions on $-\seif$, which is $\seif$ with the orientation of the fibres reversed (Lemma~\ref{lem:reversefibres}).
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Let $\holrep$ be the holonomy representation of $\DSconn$. Its image is not abelian, since $\DSconn$ is irreducible over $\C$, so $\holrep(\seiffib)=\pm I$, and $\holrepbar$ factors through $\piorb{\base}$, with $\base=\orbsphere{\seifa_1,\dots,\seifa_\nexc}$ (Lemma~\ref{lem:centralfibre}(2)). If $\eulerchar^{\mathrm{orb}}(\base)\ge0$, then $\seif=\brieskorn(2,3,5)$. Indeed, for $\nexc=3$ the only pairwise coprime orders with $\sum_j1/\seifa_j\ge1$ are $2,3,5$. For $\nexc\ge4$ each $\seifa_j$ has a prime factor $p_j$, and the $p_j$ are distinct by coprimality, so $\sum_j1/\seifa_j$ is at most the sum of $1/p$ over the first $\nexc$ primes, which is less than $\nexc-2$: it is $\frac{247}{210}$ for $\nexc=4$, and each further prime adds less than $1$. On $\brieskorn(2,3,5)$, $\eulerchar^{\mathrm{orb}}=\frac1{30}>0$, so $\pi_1(\seif)$ is finite (Lemma~\ref{lem:aspherical}(2)), and its image in $\SL$ is cyclic, hence reducible (Lemma~\ref{lem:centralfibre}(1)), a contradiction. Otherwise $\seif$ is aspherical and $H^1(\seif;\Z)=H^2(\seif;\Z)=0$ (Lemma~\ref{lem:aspherical}(3), and $H_1(\seif)=0$), so $\holrepbar$ has a unique lift $\holreplift$ to $\Gcov$ (Lemma~\ref{lem:lifting}(1)). The element $\holreplift(\seiffib)$ lies in $\langle\rtil_\pi\rangle$, the kernel of $\Gcov\to\PSL$, so $\holreplift(\seiffib)=\rtil_{N\pi}$ with $N\in\Z$. Here $N\neq0$: otherwise the relations $\seifsec_j^{\seifa_j}\seiffib^{\seifb_j}=1$ of Lemma~\ref{lem:pi1}(1) give $\holreplift(\seifsec_j)^{\seifa_j}=1$, so $\holreplift(\seifsec_j)=1$, since $\Gcov$ is torsion-free, and then $\holreplift$ is trivial, since the base has genus $0$. Conjugation by $\diag(1,-1)$ sends $\exp(t(\slE-\slF))$ to $\exp(-t(\slE-\slF))$, so its lift to $\Gcov$ sends $\rtil_\vartheta$ to $\rtil_{-\vartheta}$ (Definition~\ref{def:monodromy}(3)). If $N<0$ we replace $\DSconn$ by this conjugate, so we may take $N\ge1$.

The lift $\holreplift$ induces $\holrep_N:\piorb{\base}\to\Gcov/\langle\rtil_{N\pi}\rangle=\HN_N\subset\Diff$ (Lemma~\ref{lem:pi1}(2), Proposition~\ref{prop:stab}(3)(a)), where $\rtil_{N\pi}$ acts on $\R$, the universal cover of $S^1$, by $\theta\mapsto\theta+2\pi$. The relation $\seifsec_j^{\seifa_j}\seiffib^{\seifb_j}=1$ gives $\holreplift(\seifsec_j)^{\seifa_j}=\rtil_{-N\seifb_j\pi}$. So $\holrep_N(\coneloop{j})$, the image of $\holreplift(\seifsec_j)$, has order exactly $\seifa_j$, since $\gcd(\seifa_j,\seifb_j)=1$, and rotation number $-\seifb_j/\seifa_j\equiv\seifnu_j/\seifa_j$. Having finite order, it is conjugate into $\rotK$, since its image in $\PSL$ is conjugate into $\PSO$ (Lemma~\ref{lem:centralfibre}(1)), whose preimage is $\rotK$ (Proposition~\ref{prop:stab}(3)(e)). Hence it is conjugate in $\HN_N$ to $\rot_{2\pi\seifnu_j/\seifa_j}$, which is the cone condition of $\seif$ (Definition~\ref{def:holrep}(3)).

Let $Y$ be the suspension of $\holrep_N$ (Definition~\ref{def:holrep}(2)). It is a Seifert fibration over the same base, with local invariants $\seifnu_j$ (Proposition~\ref{prop:suspension}(1),(2)). Its universal cover is $\Hyp\times\R$, with deck group the pairs $(\bar x,\tilde g)$ of $\bar x\in\piorb{\base}$ and a lift $\tilde g\in\Gcov$ of $\holrep_N(\bar x)$. The map $x\mapsto(\bar x,\holreplift(x))$ is an isomorphism from $\pi_1(\seif)$ onto this deck group, since both groups are central extensions of $\piorb{\base}$ by the fibre class (Lemma~\ref{lem:pi1}(2)) and $\seiffib$ has infinite order (Lemma~\ref{lem:aspherical}(3)). So $H_1(Y)=0$, and $|\eulernumber(Y)|=1/\seifL$ (Proposition~\ref{prop:homologysphere}(1)). Moreover $\eulernumber(Y)\equiv\sum_j\seifnu_j/\seifa_j\equiv\eulernumber(\seif)\pmod\Z$ (Proposition~\ref{prop:eurepclassical}(1),(2), Definition~\ref{def:eu}(1)), and $2/\seifL\notin\Z$, so $\eulernumber(Y)=-1/\seifL=\eulernumber(\seif)$. Hence $Y\cong\seif$ by an isomorphism covering $\mathrm{id}_\base$ (Lemma~\ref{lem:fixedbase}(2)), as Proposition~\ref{prop:solutions}(2) requires.

By Proposition~\ref{prop:solutions}(2),(3), $\holrep_N$ is the holonomy of a flat connection $\conn$ on $\frameQ$, and $\proj=\projN{N}$ in its frames is fixed by $\HN_N$, so $(\conn,\proj)$ is an $\HN_N$-solution (Definition~\ref{def:HNsolution}(3)). The $\PSL$-image of the holonomy of $\DSmap(\conn,\proj)$ is conjugate to $\holrepbar$ in $\PSL$ (Proposition~\ref{prop:dsHN}(1)). The lift of $\holrepbar$ to $\SL$ is unique, since $\Hom(\pi_1(\seif),\Z_2)=0$ (Lemma~\ref{lem:lifting}(2), with $\HN_2\cong\SL$). So the holonomies of $\DSmap(\conn,\proj)$ and of $\DSconn$ are conjugate in $\SL$, and the two connections are gauge equivalent.

(2) The uniqueness of $\holreplift$, the values $\rtil_{\pm N\pi}$ and their exchange are shown in (1), and ``if'' is (1) without the conjugation by $\diag(1,-1)$. For ``only if'', let $(\conn,\proj)$ be an $\HN_N$-solution, and take the base point on a regular fibre. Lifting to $\Gcov$, from $1$, the path of inverse parallel transports of $\DSmap(\conn,\proj)$ along each loop defines a homomorphism $\pi_1(\seif)\to\Gcov$ over $\holrepbar$, since $\DSmap(\conn,\proj)$ is flat. By uniqueness it is $\holreplift$. Its value at $\seiffib$ is the lift of Proposition~\ref{prop:dsfibre}(2), which is conjugate to the lifted monodromy $\rtil_{N\pi}$ of $\projN{N}$ (Proposition~\ref{prop:stab}(2)), hence equal to it, as $\rtil_{N\pi}$ is central. The element $\holreplift(\seiffib)$ is central, so gauge equivalence does not change it, and $\rtil_{N\pi}\neq\rtil_{-N\pi}$.

(3) The core $\core{j}$ of the $j$-th exceptional fibre, oriented as a fibre, has $\core{j}^{\seifa_j}=\seiffib$ (Lemma~\ref{lem:pi1}(3)), so $\holreplift(\core{j})^{\seifa_j}=\rtil_{\pm N\pi}$ by (2). The element $\holrepbar(\core{j})$ has finite order, since $\holrepbar(\core{j})^{\seifa_j}=\holrepbar(\seiffib)=1$, so $\holreplift(\core{j})$ is conjugate to a translation $\rtil_\vartheta$ (proof of Proposition~\ref{prop:orbits}(2)), with $\seifa_j\vartheta=\pm N\pi$. The holonomy of $\DSconn$ along $\core{j}$ is the image of $\holreplift(\core{j})$ in $\SL$, since the lift of $\holrepbar$ to $\SL$ is unique. So it is conjugate in $\SL$ to $\exp\big(\pm\frac{N\pi}{\seifa_j}(\slE-\slF)\big)$, with the sign of $\holreplift(\seiffib)$. The classes for the two signs differ unless $\seifa_j\mid N$. For a Drinfeld--Sokolov image the sign is $+$, by (2), and this is the monodromy of $\seifa_j^{-2}\projN{N}$.

(4) The map is well defined: $\cM(\seif)=\bigsqcup_{N\ge1}\cM_N(\seif)$ (Theorem~\ref{thm:complete}), the images are flat and irreducible over $\C$ (Propositions~\ref{prop:dsflat}(2) and~\ref{prop:dsHN}(3)), and $\Aut(\frameQ)$-equivalent solutions, or a change of the reduction $\rotP$, give $\Gext$-equivalent images (Proposition~\ref{prop:dsgauge}(2),(6)). On flat connections the $\Gext$-orbits are the $\Map(\seif,\SL)$-orbits, since $H^1(\baseund;\Z)=H^1(S^2;\Z)=0$ (Lemma~\ref{lem:onshell}(2)). The map is onto by (1). It is injective: a different $N$, or a conjugation by $\diag(1,-1)$, changes $\holreplift(\seiffib)$ by (2), and two $\HN_N$-solutions with gauge equivalent images have conjugate $\holrepbar$ (Proposition~\ref{prop:dsHN}(1)), so they agree in $\cM_N(\seif)$. Here $[\holrep]\mapsto[\holrepbar]$ is injective, since $\genus=0$ (Theorem~\ref{prop:strataorb}(8)). Finally, $\cM_N(\seif)$ maps onto the classes with $\holreplift(\seiffib)=\rtil_{\pm N\pi}$ by (2).

(5) Reversing the fibres by $\iota(\theta)=-\theta$ is a bijection from the $\HN_N$-solutions on $\seif$ onto those on $-\seif$ that keeps $\ker\ehres$ and $\proj$ (Lemma~\ref{lem:reversefibres}). It keeps the function $u$ of a density $u\,|d\theta|^{-1/2}$, hence the fibrewise solutions of $\hillop_\proj u=0$, the horizontal lifts and the connection $\DSmap(\conn,\proj)$ on $\jetbun$ (Definition~\ref{def:dsconn}(1)). It changes the trivialization $\jettriv{\rotP}:\jet(u)\mapsto(\partial_\theta u,u)^T$ (Definition~\ref{def:dsconn}(2)) by $\diag(-1,1)$, which acts by conjugation as $\diag(1,-1)$ does. On $-\seif$ the Wronskian is taken in the coordinate $-\theta$, so it changes sign, and the trivialization $\jettriv{\rotP\circ\iota}$ given by the reduction $\rotP\circ\iota=\{q\circ\iota:q\in\rotP\}$ of $-\seif$ is an $\SL$-trivialization of the jet bundle of $-\seif$ (Lemma~\ref{lem:dslocal}(1) on $-\seif$). So $\DSmap$ on $-\seif$ of the reversed solution, formed with $\rotP\circ\iota$, is the $\diag(1,-1)$-conjugate of $\DSmap$ on $\seif$. Another reduction of $-\seif$ changes it within its $\Gext$-orbit (Proposition~\ref{prop:dsgauge}(6)), which on flat connections is its gauge orbit, as in (4).
\end{proof}

\begin{corollary}[The classical solutions of a Brieskorn sphere; (1), (2) compare Jankins--Neumann \cite{JankinsNeumannFuchsian}, (3) compare Kitano--Yamaguchi \cite{KitanoYamaguchi}]\label{cor:brieskornsol}
Let $\seif=\brieskorn(\seifa_1,\seifa_2,\seifa_3)$ be as in Proposition~\ref{prop:brieskornsl} with $\nexc=3$, with local invariants $\seifnu_j$ (Lemma~\ref{lem:seifertlocal}).
\begin{enumerate}
\item There is an $\HN_N$-solution on $\seif$ if and only if
\[
N=\seifL\Big(1-\sum_{j=1}^3\frac{\gamma_j}{\seifa_j}\Big)
\]
for integers $0<\gamma_j<\seifa_j$ with $\sum_j\gamma_j/\seifa_j<1$.
\item In that case $\gamma_j/\seifa_j=\stratrot[N]{j}$, the fractional part of $N\seifnu_j/\seifa_j$ (Definition~\ref{def:stratumdata}(1)). The stratum $\cM_N(\seif)$ is a single point.
\item The Drinfeld--Sokolov map gives one class for each such triple $(\gamma_1,\gamma_2,\gamma_3)$ and exhausts the flat $\SL$-connections on $\seif$ irreducible over $\C$, modulo gauge equivalence and conjugation by $\diag(1,-1)$.
\end{enumerate}
\end{corollary}
\begin{proof}
(1), (2) By Corollary~\ref{cor:homologyspheres}(4), $\cM_N(\seif)$ is a point if $\seifa_j\nmid N$ for every $j$ and $\sum_j\stratrot[N]{j}=1-N/\seifL$, and it is empty otherwise. For $\nexc=3$ and $\sum_j1/\seifa_j<1$ this is also the theorem of Jankins and Neumann for the $(\seifa_1,\seifa_2,\seifa_3)$ triangle group with $e=-N/\seifL$ (Theorem~\ref{thm:triangle}(1),(2)), \cite[Thm.~1, pp.~480--481]{JankinsNeumannFuchsian} in the form \cite[Thm.~2.5 and Lemma~2.8]{KitanoYamaguchi}. Write $\seif=\seifmodel{0}{(\seifa_1,\seifb_1),(\seifa_2,\seifb_2),(\seifa_3,\seifb_3)}$ (Definition~\ref{def:seifert}), so that $\seifnu_j\equiv-\seifb_j\pmod{\seifa_j}$ (Lemma~\ref{lem:seifertlocal}(1)). We have $\seifb_j\seifL/\seifa_j\equiv1\pmod{\seifa_j}$ (Proposition~\ref{prop:homologysphere}(3)), where $\seifb_j$ mod $\seifa_j$ is an invariant (Theorem~\ref{thm:seifertclass}(2)). For $N=\seifL(1-\sum_k\gamma_k/\seifa_k)$ we have $N\equiv-\gamma_j\seifL/\seifa_j\pmod{\seifa_j}$, so $N\seifnu_j\equiv\gamma_j\pmod{\seifa_j}$. Hence $\stratrot[N]{j}=\gamma_j/\seifa_j\neq0$ and $\sum_j\stratrot[N]{j}=1-N/\seifL$. Conversely, if the criterion holds, put $\gamma_j=\seifa_j\stratrot[N]{j}$. This proves (2).

(3) Proposition~\ref{prop:brieskornsl}(4) and (1)--(2) give the bijection. Kitano and Yamaguchi \cite[Rem.~1.2, Lemma~2.7, Thm.~3.1]{KitanoYamaguchi} use conjugation by $\SLC$.\footnote{Kitano and Yamaguchi obtain their representations by pulling back along the universal abelian covering $\seif\to\overline M$, where $\overline M$ is a Seifert fibration with $|H_1(\overline M;\Z)|=N$ \cite[Prop.~2.6 and \S2.2]{KitanoYamaguchi}. Their construction of $\overline M$ and of this covering needs $\gcd(\seifa_j,N)=1$ for $j=1,2,3$. Their count \cite[Thm.~3.1 with Lemma~2.7]{KitanoYamaguchi} agrees with Corollary~\ref{cor:brieskornsol} in all cases.} On real representations irreducible over $\C$ this is the same as conjugation by $\SL$ and $\diag(1,-1)$. Let $A\in\SLC$ conjugate two such representations. Then $A^{-1}\overline A$ commutes with the first representation, so it is $\pm I$ by Schur's lemma and the determinant condition. In the first case $A\in\SL$. In the second case $iA$ is real of determinant $-1$, so $iA\diag(1,-1)\in\SL$. Conversely, $i\diag(1,-1)\in\SLC$ induces the same conjugation as $\diag(1,-1)$.
\end{proof}

For the Drinfeld--Sokolov image of an $\HN_N$-solution, the lift $\holreplift$ of Proposition~\ref{prop:brieskornsl}(2) sends the fibre to $\rtil_{N\pi}$. Suppose that $\gcd(\seifa_j,N)=1$ for $j=1,2,3$. Then this is the element $\mathrm{sh}(\seifL|e(\overline M)|)$ of Kitano and Yamaguchi (proof of \cite[Lemma~3.9]{KitanoYamaguchi}), with $\overline M$ as in the footnote to Corollary~\ref{cor:brieskornsol}(3) and $e(\overline M)$ its Euler number. Our $\HN_N$-solutions correspond to their Euler classes of type (b) in \cite[Thm.~2.5]{KitanoYamaguchi}, or of type (a) after \cite[Lemma~2.8]{KitanoYamaguchi}, by homomorphisms $\pi_1(\seif)\to\pi_1(\overline M)$ that cover the identity of $\piorb{\base}$. Kitano and Yamaguchi write $\mathrm{sh}(\seifL|e(\overline M)|)$ for type (a), and for type (b) the element with the opposite sign (after \cite[Prop.~3.12]{KitanoYamaguchi}). The traces do not depend on this sign. The proof of Proposition~\ref{prop:brieskornsl} uses the image $\holrepbar$ and no quotient $3$-manifold. The quotient of $\seif$ by the centre $\Z_N$ of $\HN_N$, acting on the frames of a solution, is Seifert fibred over the orbifold $\stratbase{N}$ of Definition~\ref{def:stratumdata}(4) (Proposition~\ref{prop:fibrequotient}(2)). When $\gcd(\seifa_j,N)>1$ for some $j$, this orbifold differs from the base $\base$ of $\seif$, and the quotient map is branched (Proposition~\ref{prop:fibrequotient}(4)). For $\nexc\ge4$ we have not found a classification of these representations in terms of $3$-manifolds.

For example, $\seif=\brieskorn(2,7,9)$ has an $\HN_3$-solution, with the triple $(\gamma_1,\gamma_2,\gamma_3)=(1,1,3)$ of Corollary~\ref{cor:brieskornsol}(1). The image $\holrepbar$ of its holonomy representation in $\HN_3/(\Z_3)=\PSL$ factors through the Fuchsian $(2,7,3)$ triangle group. The quotient $\seif/(\Z_3)$ is $\brieskorn(2,3,7)$, Seifert fibred over $\orbsphere{2,7,3}$, and the quotient map is branched along the fibre of order $9$ (Proposition~\ref{prop:fibrequotient}(2),(4)).

\begin{table}[htb]\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.12\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}@{}}
\toprule
$\seif$ & $N$ & fibre holonomy & degree of $\DSmap$ on $\cM_N(\seif)$ & irreducible over $\C$ \\
\midrule
$S^3=\Mgp{0}{\pm1}$, lens spaces, Nil $\Mgp{1}{p}$ with $p\neq0$, $\pm\brieskorn(2,3,5)$ & none & --- & --- & --- \\
\addlinespace
$\surf{\genus}\times S^1$ ($\eulernumber=0$) & every $N\ge1$, and types \otype{a}, \otype{c} & $\monod(\proj)$ & --- ($\Flat_N$ not defined) & types \otype{a}, \otype{c}: no; type \otype{b}: exactly when $\holrepbar$ fixes no point of $\C P^1$ \\
\addlinespace
$\unitT\surf{2}=\Mgp{2}{-2}$ & $1$ & $-I$ & $1$ & yes \\
\addlinespace
spin bundle $\Mgp{2}{-1}$ & $1$; $2$ & $-I$; $I$ & $1$; $1$ & yes \\
\addlinespace
$\Mgp{3}{\pm1}$ & $1,2,3,4$ & $(-1)^NI$ & $1,1,3^6,2^6$ & yes \\
\addlinespace
$\brieskorn(2,3,7)$ & $1$ & $-I$ & $1$ & yes \\
\addlinespace
$\brieskorn(2,3,5,7)$, $\brieskorn(2,5,7,9)$ & as in Table~\ref{tab:examples} & $(-1)^NI$ & $1$ & yes \\
\bottomrule
\end{tabular}
\caption{The Drinfeld--Sokolov images of the running examples: the fibre holonomy $(-1)^NI$ (Proposition~\ref{prop:dsHN}), the degree of $\DSmap$ on each stratum (Proposition~\ref{prop:dsmoduli}(1) for $\Mgp{\genus}{p}$, Proposition~\ref{prop:brieskornsl}(4) for the homology spheres), and irreducibility. The Chern--Simons invariant of the image is $\CS/8\pi^2=3\onshell(N)/\pi\charge$, with $\onshell(N)$ as in Table~\ref{tab:examples} (Theorem~\ref{thm:csaction}).}
\label{tab:checkpoint2}
\end{table}

\subsection{The Brieskorn sphere \texorpdfstring{$\brieskorn(2,3,7)$}{Sigma(2,3,7)}}\label{sec:sigma237}

On $\brieskorn(2,3,7)$ the classical solutions form a single gauge equivalence class, with $N=1$ and the triple $(1,1,1)$ (Example~\ref{ex:sigma237}). The Drinfeld--Sokolov image of the Fuchsian solution in this class is a conjugate of the left Maurer--Cartan form of $\SL$ (Example~\ref{ex:dssigma237}).

\begin{example}[$\brieskorn(2,3,7)$; (3) Roussarie \cite{GodbillonVey}, Ghys \cite{Ghys89}, Hedlund \cite{Hedlund36}]\label{ex:sigma237}
Let $\seif=\brieskorn(2,3,7)=\unitT\orbsphere{2,3,7}$ (Proposition~\ref{prop:sigma237}), with $\eulernumber(\seif)=\eulerchar^{\mathrm{orb}}(\orbsphere{2,3,7})=-\frac1{42}$ (Proposition~\ref{prop:sigma237}(1)). Let $\fuchs=\trigp{2,3,7}\subset\PSL$ be the triangle group of Theorem~\ref{thm:uniformization}(3), with vertices $\trivert{2},\trivert{3},\trivert{7}$ of its triangle at the angles $\frac\pi2,\frac\pi3,\frac\pi7$. For $\seifa\in\{2,3,7\}$ it contains the rotation $\trirot{\seifa}$ by $2\pi/\seifa$ about $\trivert{\seifa}$, and $\fuchs\backslash\Hyp=\orbsphere{2,3,7}$, with the images of the $\trivert{\seifa}$ as cone points. In the coordinates $(z,\theta)$ of Example~\ref{ex:fuchsian}, $z=x+iy$, $\seif=\fuchs\backslash(\Hyp\times\R/2\pi\Z)$, with $\gamma\cdot(z,\theta)=\big(\gamma z,\ \theta+\arg\gamma'(z)\big)$ for $\gamma\in\fuchs$ (Lemma~\ref{lem:gammapsl}(2)).
\begin{enumerate}
\item $\cM(\seif)=\cM_1(\seif)$ is a single point, the class of the Fuchsian solution $(\conn,\proj)$ of the hyperbolic triangle orbifold $\orbsphere{2,3,7}$ (Example~\ref{ex:fuchsian}).
\item $\onshell(1)=-\pi\charge/504$ (Theorem~\ref{thm:action}), and $\GV(\ker\ehres)=-2\pi^2/21$.
\item Let $\xi(z,\theta)=x-y\cot\frac\theta2\in\R\cup\{\infty\}=\partial\Hyp$, the endpoint of the geodesic through $(z,\theta)$.
\begin{enumerate}
\item $\ehres=\Big(d\theta+\dfrac{(1-\cos\theta)\,dx-\sin\theta\,dy}{y}\Big)\partial_\theta$, which is $\dfrac{2\sin^2(\theta/2)}{y}\,d\xi\;\partial_\theta$ for $\theta\notin2\pi\Z$.
\item The leaves of $\ker\ehres$ are the images of the level sets of $\xi$. The leaf through a unit vector consists of the unit vectors whose geodesics are forward asymptotic to its geodesic.
\item Every leaf is dense in $\seif$. A leaf is a cylinder if its point of $\partial\Hyp$ is fixed by a hyperbolic element of $\fuchs$, and a plane otherwise.
\item Let $\hypframe{z}$ be the upper triangular element of $\SL$ of Lemma~\ref{lem:gammapsl}, which maps $i$ to $z$, and let $\slE,\slF$ be the standard basis elements of $\sltwo$ (Definition~\ref{def:circleconn}). The map $(z,\theta)\mapsto\fuchs\,\hypframe{z}\exp\big(\frac\theta2(\slE-\slF)\big)$ identifies $\seif$ with $\fuchs\backslash\PSL$ (Lemma~\ref{lem:gammapsl}). Under this identification the fibres are the orbits of $\PSO$, and the leaves are the orbits of the image of the upper triangular subgroup $\borel$ (Definition~\ref{def:circleconn}), both acting on the right.
\end{enumerate}
\item $\proj=\projN{1}$ in the frames $\theta$ (Definition~\ref{def:stabilizer}). On each regular fibre it is the projective structure of $\partial\Hyp=\R P^1$, pulled back by $\theta\mapsto\xi(z,\theta)$. The holonomy representation (Definition~\ref{def:holrep}) is the Fuchsian representation $\fuchs\subset\PSL=\HN_1$, acting on $\partial\Hyp$ by M\"obius transformations.
\item $\trirot{\seifa}(\trivert{\seifa},\theta)=(\trivert{\seifa},\theta+\frac{2\pi}\seifa)$, and the exceptional fibre over the cone point of order $\seifa$ is the circle $\{\trivert{\seifa}\}\times\R/\frac{2\pi}\seifa\Z$. This is the local model of Lemma~\ref{lem:seifertlocal} with $\seifnu_j=1$. In the coordinate $\varphi=\seifa\theta\in\R/2\pi\Z$ of this fibre, $\proj$ is the constant $-\frac{\lam}{2\seifa^2}$. Its lifted monodromy has translation number $\frac1\seifa$, and its monodromy is $\exp\big(\frac\pi\seifa(\slE-\slF)\big)$, an $\seifa$-th root of $\monod(\projN{1})=-I$ (Definition~\ref{def:monodromy}). The trace of this monodromy is $0$, $1$ and $2\cos\frac\pi7$ for $\seifa=2,3,7$. Near this fibre, $\ker\ehres$ is the suspension of the action of $\trirot{\seifa}$ on $\partial\Hyp$, which is a rotation of order $\seifa$.
\end{enumerate}
\end{example}
\begin{proof}
For (3), compare Roussarie \cite[\S2, Ex.~(iii), p.~93]{GodbillonVey}, Ghys \cite[\S1, pp.~157--158]{Ghys89} and, for the density of the leaves, Hedlund \cite{Hedlund36}.

(1) The bound $N|\eulernumber(\seif)|\le-\eulerchar^{\mathrm{orb}}(\orbsphere{2,3,7})$ gives $N\le1$ (Theorems~\ref{thm:complete} and~\ref{thm:existence}(2)). Equivalently, $(1,1,1)$ is the only triple of Corollary~\ref{cor:brieskornsol}(1), with $N=42(1-\frac12-\frac13-\frac17)=1$. By Corollary~\ref{cor:homologyspheres}(3) with $\nteich=1$ (Proposition~\ref{prop:sigma237}(4)), $\cM_1(\seif)=\Teich(\orbsphere{2,3,7})$, of dimension $2\cdot3-6=0$. Its point is the Fuchsian representation (Theorem~\ref{thm:triangle}(3)), realized by Example~\ref{ex:fuchsian}(2) on $\unitT\orbsphere{2,3,7}$.

(2) By Theorem~\ref{thm:action}, $\onshell(1)=\frac{\pi\charge\,\eulernumber(\seif)}{12}=-\frac{\pi\charge}{504}$ and $\GV=4\pi^2\eulernumber(\seif)=-\frac{2\pi^2}{21}$.

(3) The first expression for $\ehres$ is $d\theta+\fuchsconn{1}_i\,dx^i$ in rotation frames (Example~\ref{ex:fuchsian} with $N=1$, Proposition~\ref{prop:connections}(2)). With $d\xi=dx-\cot\frac\theta2\,dy+\frac{y}{2\sin^2(\theta/2)}\,d\theta$, the form $\frac{2\sin^2(\theta/2)}{y}\,d\xi$ is the same for $\theta\notin2\pi\Z$. Along $\{\theta=0\}=\{\xi=\infty\}$ the first expression is $d\theta\,\partial_\theta$, so the image of this section is also a leaf. The element $\hypframe{z}\exp\big(\frac\theta2(\slE-\slF)\big)$ maps $\infty$ to $\xi(z,\theta)$, so the level set $\{\xi=\xi_0\}$ is a coset $g\borel$, since $\borel$ fixes $\infty$, and it is a section over $\Hyp$. Its image in $\seif$ is its quotient by the stabilizer of $\xi_0$ in $\fuchs$, which is trivial or generated by a hyperbolic element, since $\fuchs$ is cocompact. Hence the leaf is a plane or a cylinder. The function $\xi$ is $\fuchs$-equivariant, and the orbit $\fuchs\xi_0$ is dense in $\partial\Hyp$, so every leaf meets every fibre in a dense set and is dense. Lemma~\ref{lem:gammapsl}(1),(3) gives the identification with $\fuchs\backslash\PSL$ and the fibres, and the coset description gives the leaves.

(4) This is Example~\ref{ex:fuchsian}(1),(2). The function $\theta/2$ is an angle function of $\projN{1}$, since $-\lam\big(\Schw(\theta/2)+2\cdot\frac14\big)=-\frac\lam2$ (Lemma~\ref{lem:angle}(1)), and $\xi=x-y\cot\frac\theta2$ is a M\"obius function of its developing map $(\sin\frac\theta2:\cos\frac\theta2)$.

(5) We have $\trirot{\seifa}'(\trivert{\seifa})=e^{2\pi i/\seifa}$, so $\trirot{\seifa}$ shifts $\theta$ by $\frac{2\pi}\seifa$ over $\trivert{\seifa}$ (Lemma~\ref{lem:gammapsl}(2)), and $\seifnu_j=1$ as in Example~\ref{ex:unittangent}(3). The change of coordinate $\varphi=\seifa\theta$ is affine, so $\proj$ becomes $\seifa^{-2}\projN{1}=-\frac{\lam}{2\seifa^2}$. Its lifted monodromy is $\rtil_{\pi/\seifa}$ (Theorem~\ref{thm:constants}(3)), its monodromy is $\monod=\exp\big(\frac\pi\seifa(\slE-\slF)\big)$, with $\monod^\seifa=\exp(\pi(\slE-\slF))=-I$, and $\Tr\monod=2\cos\frac\pi\seifa$. In the coordinates $(z,\xi)$ the leaves are the sets $\{\xi=\xi_0\}$, and $\trirot{\seifa}$ acts by $(z,\xi)\mapsto(\trirot{\seifa}z,\trirot{\seifa}\xi)$.
\end{proof}

\begin{example}[$\brieskorn(2,3,7)$ and the Gukov--Mari\~no--Putrov connection \cite{GMP}; (4) Roussarie \cite{GodbillonVey}, (7) Kitano--Yamaguchi \cite{KitanoYamaguchi}]\label{ex:dssigma237}
Let $(\conn,\proj)$ be the Fuchsian solution on $\brieskorn(2,3,7)=\unitT\orbsphere{2,3,7}$, the only classical solution up to gauge (Example~\ref{ex:sigma237}(1)), and let $\fuchs$, $\hypframe{z}$ and the coordinates $(z,\theta)$, $z=x+iy$, be as in Example~\ref{ex:sigma237}.
\begin{enumerate}
\item $\DSmap(\conn,\proj)$ is a flat $\SL$-connection, irreducible over $\C$, with holonomy $-I$ around the regular fibres and $\frac1{8\pi^2}\CS(\DSmap(\conn,\proj))=-\frac1{168}$ (Proposition~\ref{prop:dsHN}). Up to conjugation by $\diag(1,-1)$, it is the flat $\SL$-connection on $\brieskorn(2,3,7)$ of Gukov, Mari\~no and Putrov \cite[\S3.5, (3.60)--(3.61)]{GMP}.
\item As a connection on $(\Hyp\times\R/2\pi\Z)\times\R^2$ (Lemma~\ref{lem:dslocal}(2), Example~\ref{ex:fuchsian}(3)),
\begin{gather*}
\DSmap(\conn,\proj)=\begin{pmatrix}\frac12\gvform&\frac14\,d\theta+\frac{(1+\cos\theta)\,dx+\sin\theta\,dy}{4y}\\[2pt]-\ehres&-\frac12\gvform\end{pmatrix},\\
\ehres=d\theta+\frac{(1-\cos\theta)\,dx-\sin\theta\,dy}{y},\qquad\gvform=\frac{-\sin\theta\,dx+\cos\theta\,dy}{y},
\end{gather*}
where $\gvform$ is the Godbillon--Vey form of $\conn$ (Definition~\ref{def:gvform}(2)).
\item Let $\pslchart(z,\theta)=\hypframe{z}\exp\big(\frac\theta2(\slE-\slF)\big)$. Then $(z,\theta)\mapsto\fuchs\pslchart(z,\theta)$ is the identification $\brieskorn(2,3,7)=\fuchs\backslash\PSL$ of Example~\ref{ex:sigma237}(3)(d), and $\DSmap(\conn,\proj)$ is the left Maurer--Cartan form of $\SL$ conjugated by a constant matrix:
\[
\DSmap(\conn,\proj)=\Dconj\,\pslchart^{-1}d\pslchart\,\Dconj^{-1},\qquad\Dconj=\diag(2^{-1/2},2^{1/2}).
\]
\item $\ker\ehres$ is Roussarie's foliation of $\fuchs\backslash\PSL$ by the orbits of $\borel$ acting on the right \cite[\S2, Ex.~(iii), p.~93]{GodbillonVey}, \cite[\S1, p.~143]{Blumenthal79}.
\item The pullback of $\DSmap(\conn,\proj)$ to $\PSL$ is invariant under left multiplication. $\DSmap(\conn,\proj)$ is a connection on $\brieskorn(2,3,7)\times\R^2$, and the image in $\PSL$ of its holonomy is conjugate in $\PSL$ to the triangle group $\fuchs$.
\item The Chern--Simons form of $\DSmap(\conn,\proj)$ is $-\frac13\Tr\big((\pslchart^{-1}d\pslchart)^3\big)=-\frac1{2y^2}\,dx\wedge dy\wedge d\theta$, a multiple of the Haar measure. $\CS(\DSmap(\conn,\proj))=-\pi\operatorname{Area}(\orbsphere{2,3,7})=-\pi^2/21$ (Definition~\ref{def:cs}(2)).
\item The holonomy of $\DSmap(\conn,\proj)$ along the exceptional fibre of order $\seifa$ is conjugate to the monodromy $\exp\big(\frac\pi\seifa(\slE-\slF)\big)$ of $\proj$ on that fibre (Example~\ref{ex:sigma237}(5), Proposition~\ref{prop:brieskornsl}(3)), with trace $0$, $1$ and $2\cos\frac\pi7$ for $\seifa=2,3,7$. These are the traces along the exceptional fibres of the $\SL$-representation of $\brieskorn(2,3,7)$ constructed by Kitano and Yamaguchi \cite[\S4.1, pp.~11--12]{KitanoYamaguchi}, to which Gukov, Mari\~no and Putrov refer \cite[\S3.5]{GMP}.
\item Up to conjugation by $\diag(1,-1)$, $\DSmap(\conn,\proj)$ is the only flat $\SL$-connection on $\brieskorn(2,3,7)$ irreducible over $\C$, up to gauge equivalence (Corollary~\ref{cor:brieskornsol}, with the single triple $(1,1,1)$ and $N=1$).
\item The character of the holonomy of $\DSmap(\conn,\proj)$ is the only character of an irreducible $\SL$-representation of $\pi_1(\brieskorn(2,3,7))$.
\end{enumerate}
\end{example}
\begin{proof}
(1) The connection is flat (Proposition~\ref{prop:dsflat}(2)) and irreducible over $\C$ (Proposition~\ref{prop:dsHN}(3), with $\eulernumber=-\frac1{42}\neq0$), its fibre holonomy is $(-1)^NI=-I$ (Proposition~\ref{prop:dsHN}(1), $N=1$), and $\frac1{8\pi^2}\CS=\frac{2\pi^2\eulernumber(\seif)N^2}{8\pi^2}=\frac{\eulernumber(\seif)}4=-\frac1{168}$ (Proposition~\ref{prop:dsHN}(2)). Up to conjugation by $\diag(1,-1)$, it is the connection of \cite[\S3.5, (3.60)--(3.61)]{GMP}, by (7)--(9): theirs is the representation of \cite[\S4.1]{KitanoYamaguchi}, which is irreducible and unique up to conjugation by $\diag(1,-1)$. Their value $\CS=-\frac1{168}$ mod $1$ is in the normalization in which $\frac1{8\pi^2}\int\Tr F\wedge F$ over $\R\times\seif$ is the difference of the values at the two ends modulo $1$ \cite[(4.3)--(4.4)]{GMP}. This is the normalization $\frac1{8\pi^2}\int\Tr\big(A\wedge dA+\frac23A\wedge A\wedge A\big)$.

(2) Here $\hillpot=-\projN{1}/2\lam=\frac14$. By Lemma~\ref{lem:dslocal}(2) the Borel components are $\frac12\gvform$, $-\ehres$, and $\frac14\ehres+\frac12\partial_\theta^2\ehres$ with $\partial_\theta^2\ehres=\frac{\cos\theta\,dx+\sin\theta\,dy}{y}$, which gives the $(1,2)$ entry. The Godbillon--Vey form is $\gvform=-\Lie_{\partial_\theta}\ehres$ (Example~\ref{ex:fuchsian}(3) with $N=1$).

(3) We have $\hypframe{z}^{-1}d\hypframe{z}=\frac{dy}{2y}\slH+\frac{dx}y\slE$. Conjugating by $\exp\big(\frac\theta2(\slE-\slF)\big)$ and adding $\frac12(\slE-\slF)\,d\theta$ gives the matrix of (2) with the $(1,2)$ entry doubled and the $(2,1)$ entry halved, and conjugation by $\Dconj$ multiplies these entries by $\frac12$ and $2$.

(4) This is Example~\ref{ex:sigma237}(3)(d).

(5) For constant $g_0$, $(g_0\pslchart)^{-1}d(g_0\pslchart)=\pslchart^{-1}d\pslchart$. Moreover $\pslchart(z,\theta+2\pi)=-\pslchart(z,\theta)$, and $\pslchart^{-1}d\pslchart$ is unchanged by $\pslchart\mapsto-\pslchart$, so it is a form on $\PSL$, and it descends to $\fuchs\backslash\PSL$. The matrix $-\Dconj\,\pslchart^{-1}(\slE-\slF)$ is a parallel frame on the covering $\Hyp\times\R$. Since $\pslchart(\gamma\cdot(z,\theta))=\pm\gamma\,\pslchart(z,\theta)$ (Lemma~\ref{lem:gammapsl}(1)) and $(\slE-\slF)\gamma^T=\gamma^{-1}(\slE-\slF)$ for $\gamma\in\SL$, the element $\gamma\in\fuchs$ changes this frame by right multiplication with $\pm\gamma^T$, so the image of the holonomy in $\PSL$ is conjugate to $\fuchs$.

(6) On a flat $\DSconn$, $\Tr\big(\DSconn\wedge d\DSconn+\frac23\DSconn\wedge\DSconn\wedge\DSconn\big)=-\frac13\Tr(\DSconn\wedge\DSconn\wedge\DSconn)$. With $A=\pslchart^{-1}d\pslchart$, $\Tr(A\wedge A\wedge A)=3\Tr(A_x[A_y,A_\theta])\,dx\wedge dy\wedge d\theta=\frac3{2y^2}\,dx\wedge dy\wedge d\theta$, and $\Dconj$ drops out. Integrating over $\seif$ gives $-\frac12\cdot2\pi\cdot\operatorname{Area}(\orbsphere{2,3,7})$, with $\operatorname{Area}(\orbsphere{2,3,7})=-2\pi\eulerchar^{\mathrm{orb}}=\frac\pi{21}$ (Proposition~\ref{prop:gaussbonnet}), so $\CS=-\frac{\pi^2}{21}$.

(7) Apply Proposition~\ref{prop:brieskornsl}(3) with $N=1$ and $\holreplift(\seiffib)=\rtil_\pi$, which holds for a Drinfeld--Sokolov image (Proposition~\ref{prop:brieskornsl}(2)). In \cite[\S4.1, pp.~11--12]{KitanoYamaguchi}, with $n=k=1$, three generators of $\pi_1(\brieskorn(2,3,7))$ with product $1$ have as square, cube and seventh power $\seiffib^{-1}$, $\seiffib^2$ and $\seiffib^{-1}$, and their images have traces $0$, $-1$ and $2\cos\frac\pi7$. With $\seiffib\mapsto-I$, the cores are the first generator times $\seiffib$, the inverse of the second times $\seiffib$, and the inverse of the third, with traces $0$, $1$ and $2\cos\frac\pi7$.

(8) We have $\frac12+\frac13+\frac17=\frac{41}{42}$, and raising any $\gamma_j$ gives at least $\frac{47}{42}>1$, so $(1,1,1)$ is the only triple, with $N=1$ (Corollary~\ref{cor:brieskornsol}(1),(3)).

(9) Irreducibility over $\R$ and over $\C$ agree here: otherwise the image is abelian, hence trivial, as $H_1(\brieskorn(2,3,7))=0$. Every representation is the holonomy of a flat connection on $\brieskorn(2,3,7)\times\R^2$, since $H^2(\brieskorn(2,3,7);\Z)=0$. By (8), every irreducible representation is conjugate, by $\SL$ and $\diag(1,-1)$, to the holonomy of $\DSmap(\conn,\proj)$, and conjugate representations have the same character.
\end{proof}

%% file: paper1/app_seifert1.tex
\section{Seifert fibrations}\label{app:seifert}
\setcounter{subsection}{-1}

This appendix collects the facts on Seifert fibrations used in the text: local models at exceptional fibres, Euler numbers and lifting conditions, and holonomy representations of transverse foliations. The orientation and sign conventions are those of Jankins--Neumann \cite{JankinsNeumannLectures}. The Euler number and its sign are specified in Definition~\ref{def:eu} and Proposition~\ref{prop:signanchors}. Section~\ref{app:cutting} gives cutting, gluing and framing conventions. This paper uses its vertical tori, and the remaining framing material is for the quantum theory in Paper~II.

\subsection{Scope and conventions}

Table~\ref{tab:seifertconventions} compares the gluing coefficient, the rotation of the fibre in a cone chart and the return map on a transverse disc.

\begin{definition}[Scope and orientations]\label{def:seifertscope}
\leavevmode
\begin{enumerate}
\item In this paper every Seifert fibration $\seifproj:\seif\to\Sorb$ (Definition~\ref{def:seifertfib}) has a closed connected oriented total space $\seif$, oriented fibres and a closed orientable base orbifold $\Sorb$ (Definition~\ref{def:orbifold}). The base is oriented so that $\seif$ is oriented by the base followed by the fibre.
\item $-\seif$ denotes $\seif$ with the orientation of the fibres reversed and the orientation of the base kept. Its total space is $\seif$ with the opposite orientation (Proposition~\ref{prop:orientationreversal}).
\item The Euler number $\eulernumber(\seif)\in\Q$ (Definition~\ref{def:eu}) is the first Chern number of $\seifproj$ as a principal $S^1$-bundle over the orbifold $\Sorb$ (Proposition~\ref{prop:circleaction}(3)). For every $S^1$-invariant connection form $\ehres=d\theta+\rotpart$ (Lemma~\ref{lem:euler}) the first Chern class is represented by $-\frac1{2\pi}\,d\rotpart$ (Lemma~\ref{lem:euler}(1)).
\end{enumerate}
\end{definition}
\begin{proof}[Proof of (2) and (3)]
(2) is Proposition~\ref{prop:orientationreversal}(1): one of base and fibre is reversed, so the orientation of the total space is reversed. (3) is Lemma~\ref{lem:euler}(1) read through Chern--Weil theory: the $\mathfrak u(1)$-connection $i\ehres$ has curvature $i\,d\rotpart$, so $c_1=[\frac i{2\pi}\cdot i\,d\rotpart]=[-\frac1{2\pi}d\rotpart]$, and $\int_{\Sorb}-\frac1{2\pi}d\rotpart=\eulernumber(\seif)$.
\end{proof}

\begin{proposition}[Sign anchors; Jankins--Neumann \cite{JankinsNeumannLectures}]\label{prop:signanchors}
\leavevmode
\begin{enumerate}
\item For a closed oriented $2$-orbifold $\Sorb$, the unit tangent bundle $\unitT\Sorb$, oriented by the base followed by the counterclockwise fibre, has $\eulernumber(\unitT\Sorb)=\eulerchar^{\mathrm{orb}}(\Sorb)$ (Definition~\ref{def:orbifold}(2), Example~\ref{ex:unittangent}).
\item Let $(V,0)\subset(\C^m,0)$ be a normal surface singularity with a good $\C^*$-action, one with positive weights, so that $0$ lies in the closure of every orbit. Its link $V\cap S^{2m-1}$, oriented as the boundary of $V\cap B^{2m}$ and Seifert fibred by the orbits of $S^1\subset\C^*$, has $\eulernumber<0$.
\item The complex Hopf fibration of $S^3\subset\C^2$, by the orbits of $t\cdot(z_1,z_2)=(tz_1,tz_2)$, with $S^3$ oriented as the boundary of the unit ball, is $\Mgp{0}{-1}$ (Definition~\ref{def:eu}(2)).
\item For $p\ge1$ and $q$ coprime to $p$, let $\lens{p}{q}=S^3/(\Z_p)$, oriented as a quotient of the $S^3$ of (3), where the generator of $\Z_p$ acts by $(z_1,z_2)\mapsto(e^{2\pi i/p}z_1,e^{2\pi iq/p}z_2)$. Then $\lens{p}{1}$, fibred by the images of the Hopf fibres of (3), is $-\Mgp{0}{p}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) is proved in Example~\ref{ex:unittangent}(2). For good orbifolds, with at least three cone points if the genus is $0$, it is also \cite[Thm.~9.3]{JankinsNeumannLectures}.

(2) is \cite[Thms.~7.2, 8.2]{JankinsNeumannLectures} for Brieskorn complete intersections with pairwise coprime orders, where $\eulernumber=-1/\seifL$ with $\seifL$ the product of the orders, and Neumann's appendix to \cite{JankinsNeumannLectures}, pp.~A17--A18, for quasi-homogeneous links. The reason is that the link is the unit circle bundle of a negative orbifold line bundle over the orbifold curve $(V\setminus0)/\C^*$, whose zero section collapses to $0$ \cite{OrlikWagreich,Pinkham}. For $V=\C^2$ with weights $(1,1)$ this is (3).

(3) is \cite[\S4, p.~31]{JankinsNeumannLectures} and (4) is \cite[Def.~4.1, Thm.~4.4]{JankinsNeumannLectures}. Both are also derived in our conventions below: (3) in the proof of Lemma~\ref{lem:euler}, and (4) in the proof of Proposition~\ref{prop:fibrequotient}.
\end{proof}

\begin{table}[htb]\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Local data & In our notation & $(\seifa_j,\seifb_j)=(7,4)$\\
\midrule
Meridian (Definition~\ref{def:seifert}) &
$\seifa_j\seifsec_j+\seifb_j\seiffib$ & $7\seifsec_j+4\seiffib$\\
Cone action on the fibre (Lemma~\ref{lem:seifertlocal}) &
$\seifnu_j\equiv-\seifb_j$ & $\seifnu_j=3$\\
Disc return map (Remark~\ref{rem:orbitinvariants}) &
$-\seifnu_j^{-1}\equiv\seifb_j^{-1}$ & $2$\\
Hansen's $(\mu,\nu')$ \cite[pp.~631--632]{Hansen} &
$(\seifa_j,\seifb_j^{-1})$ & $(7,2)$\\
Scott's $(p,q)$ \cite[pp.~429, 437--438]{Scott} &
$(\seifa_j,\seifb_j^{-1})$ & $(7,2)$\\
\bottomrule
\end{tabular}
\caption{An exceptional fibre of order $\seifa_j>1$. Rotation angles are in units of $2\pi/\seifa_j$, with residues and inverses modulo $\seifa_j$. The section curve $\seifsec_j$ follows the boundary of the base disc and $\seiffib$ is the oriented regular fibre.}
\label{tab:seifertconventions}
\end{table}

\subsection{Closed 2-orbifolds}

\begin{definition}[Closed $2$-orbifolds]\label{def:orbifold}
Let $\baseund$ be a closed connected oriented surface of genus $\genus$, let $\seifx_1,\dots,\seifx_\nexc\in\baseund$ be distinct points with integers $\seifa_j\ge1$, let $\seifD_j\ni\seifx_j$ be disjoint closed discs, each identified with the closed unit disc in $\C$ by an orientation-preserving diffeomorphism taking $\seifx_j$ to $0$, and let $\basezero=\baseund\setminus\bigcup_j\operatorname{int}\seifD_j$.
\begin{enumerate}
\item The closed oriented $2$-orbifold $\Sorb$, also written $\base$, has underlying surface $\baseund$ and a cone point of order $\seifa_j$ at each $\seifx_j$ with $\seifa_j\ge2$. Its chart at $\seifx_j$ is $\orbchart{j}:\tilde\seifD_j\to\seifD_j$, $\orbchart{j}(z)=z^{\seifa_j}$, on a disc $\tilde\seifD_j$ on which $\Z_{\seifa_j}$ acts by $z\mapsto\coneroot{j}z$, $\coneroot{j}=e^{2\pi i/\seifa_j}$. The chart identifies $\tilde\seifD_j/\Z_{\seifa_j}$ with $\seifD_j$. For $\genus=0$ we write $\orbsphere{\seifa_1,\dots,\seifa_\nexc}$, listing only the $\seifa_j\ge2$.
\item The orbifold Euler characteristic is $\eulerchar^{\mathrm{orb}}(\Sorb)=2-2\genus-\sum_j(1-1/\seifa_j)$.
\item Let $\basept\in\basezero$, and for each $j$ let $\coneloop{j}$ be a loop based at $\basept$ that is freely homotopic in $\baseund\setminus\{\seifx_1,\dots,\seifx_\nexc\}$ to $\partial\seifD_j$, oriented as the boundary of $\seifD_j$. The orbifold fundamental group $\piorb{\Sorb,\basept}$ is the quotient of $\pi_1(\baseund\setminus\{\seifx_1,\dots,\seifx_\nexc\},\basept)$ by the normal subgroup generated by $\coneloop{1}^{\seifa_1},\dots,\coneloop{\nexc}^{\seifa_\nexc}$. The product $\gamma_1\gamma_2$ of two loops is $\gamma_1$ followed by $\gamma_2$, as in Definition~\ref{def:holrep}(1).
\end{enumerate}
\end{definition}
This follows \cite[Ch.~13]{ThurstonNotes} and \cite[\S2, pp.~423--424, 427]{Scott}. For a good orbifold the group of (3) is Thurston's, the deck group of the universal orbifold cover \cite[Def.~13.2.5]{ThurstonNotes} (Proposition~\ref{prop:orbcover}(2)). The value $\seifa_j=1$ is allowed: then $\seifx_j$ is a regular point, it contributes $0$ to $\eulerchar^{\mathrm{orb}}$, and $\coneloop{j}=1$ in (3). This keeps the indexing of Definition~\ref{def:seifert}, with pairs $(1,\seifb_0)$.
\begin{proof}[Proof that (3) is well defined]
Another choice of $\coneloop{j}$, with another path from $\basept$, is a conjugate of $\coneloop{j}$, so the normal subgroup is the same.
\end{proof}

\begin{definition}[Orbifold forms and principal bundles]\label{def:orbbundle}
Let $\Sorb$ be as in Definition~\ref{def:orbifold}, and let $\grpG$ be a Lie group, possibly infinite-dimensional.
\begin{enumerate}
\item Differential forms and other tensors on $\Sorb$ are those on $\baseund\setminus\{\seifx_1,\dots,\seifx_\nexc\}$ whose pullbacks by each $\orbchart{j}$ extend smoothly over $\tilde\seifD_j$. Riemannian metrics on $\Sorb$ are the Riemannian metrics on $\baseund\setminus\{\seifx_1,\dots,\seifx_\nexc\}$ whose pullbacks by each $\orbchart{j}$ extend to Riemannian metrics on $\tilde\seifD_j$. The integral of a $2$-form $\omega$ is $\int_{\Sorb}\omega=\int_{\baseund\setminus\{\seifx_1,\dots,\seifx_\nexc\}}\omega$, and $\int_{\seifD_j}\omega=\frac1{\seifa_j}\int_{\tilde\seifD_j}\orbchart{j}^*\omega$.
\item A principal $\grpG$-bundle over $\Sorb$ is a principal $\grpG$-bundle $\orbbun$ over $\baseund\setminus\{\seifx_1,\dots,\seifx_\nexc\}$ together with, for each $j$, a principal $\grpG$-bundle $\tilde\orbbun_j\to\tilde\seifD_j$, an action of $\Z_{\seifa_j}$ on $\tilde\orbbun_j$ by bundle maps that commute with $\grpG$ and cover $z\mapsto\coneroot{j}z$, and an isomorphism $(\tilde\orbbun_j|_{\tilde\seifD_j\setminus\{0\}})/\Z_{\seifa_j}\cong\orbbun|_{\seifD_j\setminus\{\seifx_j\}}$. Its total space is obtained from $\orbbun$ and the quotients $\tilde\orbbun_j/\Z_{\seifa_j}$ by gluing along these isomorphisms. Its connections, sections, gauge transformations and associated bundles are those over $\baseund\setminus\{\seifx_1,\dots,\seifx_\nexc\}$ that extend to $\Z_{\seifa_j}$-equivariant ones on the $\tilde\orbbun_j$.
\end{enumerate}
\end{definition}
For orbifold charts, forms and bundles see \cite[Chs.~1--2]{ALR}.
\begin{proof}[Proof that (1) and (2) are consistent]
(1) $\orbchart{j}$ is an $\seifa_j$-sheeted covering off $0$, so the two integrals agree. They converge: on $\baseund$, in the coordinate $w=u+iv=z^{\seifa_j}$, an orbifold $2$-form is $O(|w|^{2/\seifa_j-2})\,du\wedge dv$, which is integrable.

(2) An equivariant extension over $\tilde\seifD_j$ is unique when it exists, since $\tilde\seifD_j\setminus\{0\}$ is dense.
\end{proof}

\begin{proposition}[Orbifold Gauss--Bonnet; Satake \cite{Satake57}, Thurston \cite{ThurstonNotes}, Scott \cite{Scott}]\label{prop:gaussbonnet}
Let $\base$ have a Riemannian metric (Definition~\ref{def:orbbundle}(1)) with Gauss curvature $\gausscurv$ and area form $\areaform$.
\begin{enumerate}
\item $\int_\base\gausscurv\,\areaform=2\pi\eulerchar^{\mathrm{orb}}(\base)$.
\item If $\gausscurv=-1$, then the area of $\base$ is $-2\pi\eulerchar^{\mathrm{orb}}(\base)$.
\end{enumerate}
\end{proposition}
\begin{proof}
See \cite[\S3, Thm.~2, p.~482]{Satake57}, \cite[(13.3.5)]{ThurstonNotes} and \cite[p.~428]{Scott}. The direct argument for (1) is as follows. Gauss--Bonnet on each disc $\tilde\seifD_j$ with the lifted metric, divided by $\seifa_j$, gives $\int_{\seifD_j}\gausscurv\,\areaform+\oint_{\partial\seifD_j}k_g\,ds=2\pi/\seifa_j$ (Definition~\ref{def:orbbundle}(1)), with $k_g$ the geodesic curvature and $ds$ the arclength. Gauss--Bonnet on $\basezero$, with boundary $-\bigcup_j\partial\seifD_j$, gives $\int_{\basezero}\gausscurv\,\areaform-\sum_j\oint_{\partial\seifD_j}k_g\,ds=2\pi(2-2\genus-\nexc)$. The sum of these identities is $2\pi\eulerchar^{\mathrm{orb}}(\base)$ (Definition~\ref{def:orbifold}(2)). (2) is (1) with $\gausscurv=-1$.
\end{proof}

\begin{definition}[Orbifold coverings]\label{def:orbcover}
Let $\Sigma'$ be an oriented $2$-orbifold without boundary: it is defined as in Definition~\ref{def:orbifold}(1), except that $|\Sigma'|$ is an oriented surface without boundary, possibly noncompact or disconnected, with a discrete set of cone points.
\begin{enumerate}
\item An orbifold covering $\orbcov:\Sigma'\to\base$ is a continuous map $|\Sigma'|\to\baseund$ with two properties. Over $\baseund\setminus\{\seifx_1,\dots,\seifx_\nexc\}$, $\Sigma'$ has no cone points and $\orbcov$ is an orientation-preserving covering map and a local diffeomorphism. Every connected component of $\orbcov^{-1}(\seifD_j)$ contains exactly one point $y$ of $\orbcov^{-1}(\seifx_j)$, and on this component $\orbcov$ is, in orbifold charts, the map $\tilde\seifD_j/\Z_k\to\tilde\seifD_j/\Z_{\seifa_j}$ induced by the identity of $\tilde\seifD_j$. Here $k$ divides $\seifa_j$, $\Z_k\subset\Z_{\seifa_j}$ is the subgroup of order $k$, and $y$ is a cone point of order $k$ ($k=1$ if $y$ is a regular point). The degree of $\orbcov$ is its number of sheets over $\baseund\setminus\{\seifx_1,\dots,\seifx_\nexc\}$.
\item $\base$ is good if it has an orbifold covering by a surface, that is, by an orbifold without cone points. Otherwise it is bad.
\end{enumerate}
\end{definition}
This follows \cite[Defs.~13.2.2, 13.2.3]{ThurstonNotes} and \cite[\S2, pp.~423--424]{Scott}. Without the condition that $\Sigma'$ has no cone points over the regular points of $\base$, (1) would allow coverings of the underlying surfaces that are not coverings of orbifolds. The degree is well defined since $\baseund\setminus\{\seifx_1,\dots,\seifx_\nexc\}$ is connected. On underlying discs, with coordinates $w=z^k$ at $y$ and $z^{\seifa_j}$ at $\seifx_j$, the map is $w\mapsto w^{\seifa_j/k}$. So the local degree at $y$ is $\seifa_j/k_y$, with $k_y$ the order of $y$, and $\sum_{y\in\orbcov^{-1}(\seifx_j)}\seifa_j/k_y=\deg\orbcov$.

\begin{proposition}[Coverings and the universal cover; Thurston \cite{ThurstonNotes}, Scott \cite{Scott}]\label{prop:orbcover}
\leavevmode
\begin{enumerate}
\item If $\orbcov:\Sigma'\to\base$ is an orbifold covering of finite degree $m$ by a closed oriented $2$-orbifold $\Sigma'$, then $\eulerchar^{\mathrm{orb}}(\Sigma')=m\,\eulerchar^{\mathrm{orb}}(\base)$.
\item If $\base$ is good, it has a universal orbifold cover $\baseuniv\to\base$, an orbifold covering by a simply connected surface $\baseuniv$. The group $\piorb{\base,\basept}$ (Definition~\ref{def:orbifold}(3)) acts on $\baseuniv$ by orientation-preserving deck transformations with quotient $\base$. For a fixed point of $\baseuniv$ over $\basept$, the class of a loop $\gamma$ maps this point to the end of the lift of $\gamma$ that starts there. The stabilizer of a point over $\seifx_j$ is cyclic of order $\seifa_j$, generated by a conjugate of $\coneloop{j}$.
\item If $\base$ is good, the connected orbifold coverings of $\base$ of finite degree $m$ are, up to isomorphism over $\base$, the quotient maps $\fuchs'\backslash\baseuniv\to\base$ for the subgroups $\fuchs'$ of index $m$ in $\piorb{\base,\basept}$, and $\fuchs'\backslash\baseuniv$ is a surface if and only if $\fuchs'$ meets no stabilizer of (2) nontrivially.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) is the orbifold Riemann--Hurwitz formula \cite[Prop.~13.3.4]{ThurstonNotes}, \cite[\S2, pp.~426--427]{Scott}, and the direct argument is as follows. For a finite set $F$ of points of the underlying surface containing the cone points, $\eulerchar^{\mathrm{orb}}=\eulerchar(|\cdot|\setminus F)+\sum_{y\in F}1/k_y$, with $k_y$ the order of $y$ (Definition~\ref{def:orbifold}(2)). Take $F=\orbcov^{-1}\{\seifx_1,\dots,\seifx_\nexc\}$ on $\Sigma'$ and $F=\{\seifx_1,\dots,\seifx_\nexc\}$ on $\base$. The $m$-sheeted covering of the regular part gives $\eulerchar(|\Sigma'|\setminus F)=m(2-2\genus-\nexc)$, and the local degrees give $\sum_{y\in\orbcov^{-1}(\seifx_j)}1/k_y=m/\seifa_j$ (Definition~\ref{def:orbcover}(1)).

(2) is \cite[Prop.~13.2.4, Def.~13.2.5]{ThurstonNotes}, and (3) follows from the lifting property of the universal cover and its regularity, both stated there: $\baseuniv\to\base$ factors through every connected orbifold covering $\Sigma'\to\base$, and $\Sigma'$ is the quotient of $\baseuniv$ by the subgroup of deck transformations over $\Sigma'$, whose index is the degree. The cone points of $\Sigma'$ are the images of the points with nontrivial stabilizer in that subgroup.
\end{proof}

\begin{lemma}[The orbifold fundamental group; Scott \cite{Scott}, Jankins--Neumann \cite{JankinsNeumannLectures}]\label{lem:pi1orb}
Let $\basept\in\basezero$. There are based loops $\gena{1},\genb{1},\dots,\allowbreak\gena{\genus},\genb{\genus}$ and $\coneloop{1},\dots,\coneloop{\nexc}$ in $\basezero$, the $\coneloop{j}$ as in Definition~\ref{def:orbifold}(3), such that
\[
\pi_1(\basezero,\basept)=\Big\langle\gena{i},\genb{i},\coneloop{j}\ \Big|\ \prod_{i=1}^\genus[\gena{i},\genb{i}]\,\coneloop{1}\cdots\coneloop{\nexc}=1\Big\rangle
\]
and
\[
\piorb{\base,\basept}=\Big\langle\gena{1},\genb{1},\dots,\gena{\genus},\genb{\genus},\coneloop{1},\dots,\coneloop{\nexc}\ \Big|\ \prod_{i=1}^\genus[\gena{i},\genb{i}]\,\coneloop{1}\cdots\coneloop{\nexc}=1,\ \coneloop{j}^{\seifa_j}=1\ (1\le j\le\nexc)\Big\rangle .
\]
If $\nexc=0$, let $\seifD_0\subset\baseund$ be a closed disc that does not contain $\basept$. The $\gena{i},\genb{i}$ are then chosen in $\baseund\setminus\seifD_0$ and such that $\prod_i[\gena{i},\genb{i}]\,\coneloop{0}=1$ in $\pi_1(\baseund\setminus\seifD_0,\basept)$, where $\coneloop{0}$ is freely homotopic in $\baseund\setminus\operatorname{int}\seifD_0$ to $\partial\seifD_0$, oriented as the boundary of $\seifD_0$.
\end{lemma}
\begin{proof}
For the presentations see \cite[\S2, p.~424]{Scott} and \cite[Thm.~9.2]{JankinsNeumannLectures}. The following argument also gives the orientation of the $\coneloop{j}$.

Let $\nexc\ge1$. The surface $\baseund\setminus\{\seifx_1,\dots,\seifx_\nexc\}$ deformation retracts onto $\basezero$. The inclusion of $\basezero$ into the corresponding surface for smaller discs is a homotopy equivalence, so we may shrink the $\seifD_j$ and assume that $\basept$ is an interior point of $\basezero$. Cut $\basezero$ along standard curves $\alpha_1,\beta_1,\dots,\alpha_\genus,\beta_\genus$ based at $\basept$ and along disjoint arcs from $\basept$ to the $\partial\seifD_j$, all of which leave $\basept$ in one corner of the complement of the curves. The result is a disc. Let $\coneloop{j}$ follow the $j$-th arc, run once around $\partial\seifD_j$, oriented as the boundary of $\seifD_j$, and return. Since $\partial\basezero=-\bigcup_j\partial\seifD_j$, the boundary word of the disc contains the inverses of the $\coneloop{j}$, and the arcs can be chosen in the order in which it is
\[
\prod_{i=1}^\genus[\alpha_i,\beta_i]\;\coneloop{\nexc}^{-1}\cdots\coneloop{1}^{-1}.
\]
This word is the only relation between the generators $\alpha_i,\beta_i,\coneloop{j}$ of $\pi_1(\basezero,\basept)$. Its inverse is conjugate to $[\beta_\genus,\alpha_\genus]\cdots[\beta_1,\alpha_1]\,\coneloop{1}\cdots\coneloop{\nexc}$, so $\gena{i}=\beta_{\genus+1-i}$ and $\genb{i}=\alpha_{\genus+1-i}$ give the first presentation. The second follows by dividing by the normal closure of the $\coneloop{j}^{\seifa_j}$ (Definition~\ref{def:orbifold}(3)).

Let $\nexc=0$. Apply the first presentation to $\baseund$ with one point of order $1$ in the interior of $\seifD_0$ and the disc $\seifD_0$. The inclusion of $\baseund\setminus\seifD_0$ into $\baseund\setminus\operatorname{int}\seifD_0$ is a homotopy equivalence, so this gives loops in $\baseund\setminus\seifD_0$ with the stated relation. Gluing in $\seifD_0$ adds the relation $\coneloop{0}=1$ and gives the presentation of $\pi_1(\baseund,\basept)=\piorb{\base,\basept}$.
\end{proof}

\begin{theorem}[Bad orbifolds and finite covers; Scott \cite{Scott}, Thurston \cite{ThurstonNotes}]\label{thm:badorbifolds}
\leavevmode
\begin{enumerate}
\item The bad closed oriented $2$-orbifolds are $\orbsphere{p}$ with $p\ge2$ and $\orbsphere{p,q}$ with $2\le p<q$.
\item Every good closed oriented $2$-orbifold has an orbifold covering of finite degree by a closed surface.
\item If $\eulerchar^{\mathrm{orb}}(\base)>0$, then $\piorb{\base,\basept}$ is finite.
\item If $\eulerchar^{\mathrm{orb}}(\base)\le0$, then $\base$ is good and $\piorb{\base,\basept}$ is infinite.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) is \cite[Thm.~2.3]{Scott}, and (2) is \cite[Thm.~2.5]{Scott}, when $\eulerchar^{\mathrm{orb}}<0$ by Fox's theorem or by Selberg's lemma.

For (3) and (4) see \cite[Thm.~13.3.6]{ThurstonNotes}. They follow from (1) and Theorem~\ref{thm:uniformization}. The bad orbifolds have $\eulerchar^{\mathrm{orb}}=1+1/p$ or $1/p+1/q$, both positive, so $\eulerchar^{\mathrm{orb}}\le0$ forces $\base$ to be good. For good $\base$, the group $\fuchs\cong\piorb{\base,\basept}$ of Theorem~\ref{thm:uniformization}(1) acts properly discontinuously and cocompactly on $\modelgeom$. So it is infinite for the noncompact $\modelgeom=\Eucl{2},\Hyp$, and finite for $\modelgeom=S^2$, being discrete in $\mathrm{SO}(3)$. For bad $\base$, Lemma~\ref{lem:pi1orb} gives $\piorb{\orbsphere{p}}=1$ and $\piorb{\orbsphere{p,q}}=\Z_{\gcd(p,q)}$, both finite.
\end{proof}

\begin{theorem}[Uniformization; Scott \cite{Scott}, Thurston \cite{ThurstonNotes}]\label{thm:uniformization}
Let $\base$ be good.
\begin{enumerate}
\item $\base=\fuchs\backslash\modelgeom$ as oriented orbifolds, where $\modelgeom$ is the round sphere $S^2$, the Euclidean plane $\Eucl{2}$ or the hyperbolic plane $\Hyp$ according as $\eulerchar^{\mathrm{orb}}(\base)>0$, $=0$ or $<0$, and $\fuchs\cong\piorb{\base,\basept}$ is a discrete cocompact group of orientation-preserving isometries of $\modelgeom$.
\item If $\eulerchar^{\mathrm{orb}}(\base)<0$, then $\fuchs\subset\PSL$ is a cocompact Fuchsian group acting on the upper half plane $\Hyp$, and for each $j$ with $\seifa_j\ge2$ the class of $\coneloop{j}$ is mapped to an elliptic element of order $\seifa_j$.
\item If $\genus=0$, $\nexc=3$ and $\sum_j1/\seifa_j<1$, then $\fuchs$ is conjugate in $\PSL$ to the triangle group $\trigp{\seifa_1,\seifa_2,\seifa_3}$, generated by the rotations by $2\pi/\seifa_j$ about the vertices of a hyperbolic triangle with angles $\pi/\seifa_1,\pi/\seifa_2,\pi/\seifa_3$.
\end{enumerate}
\end{theorem}
\begin{proof}
See \cite[Thm.~2.4]{Scott}, by which a good closed $2$-orbifold has a metric of constant curvature, and \cite[Thm.~13.3.6]{ThurstonNotes}.

(1) By Proposition~\ref{prop:gaussbonnet}(1), a constant curvature $\gausscurv$ has the sign of $\eulerchar^{\mathrm{orb}}(\base)$. $\modelgeom$ is the universal orbifold cover with the lifted metric, and $\fuchs$ is its deck group (Proposition~\ref{prop:orbcover}(2)).

(2) The stabilizer of a point over $\seifx_j$ is generated by a conjugate of $\coneloop{j}$, of order $\seifa_j$ (Proposition~\ref{prop:orbcover}(2)), and a nontrivial orientation-preserving isometry of $\Hyp$ with a fixed point is elliptic.

(3) is the rigidity of triangle groups \cite[Cor.~13.3.7]{ThurstonNotes}: the Teichm\"uller space of $\orbsphere{\seifa_1,\seifa_2,\seifa_3}$ is a point. Directly, the fixed points of $\coneloop{1},\coneloop{2},\coneloop{3}$ span a hyperbolic triangle with angles $\pi/\seifa_j$, unique up to isometry, and the triangle and its mirror image form a fundamental domain, by Poincar\'e's polygon theorem. Reflection in a side normalizes $\trigp{\seifa_1,\seifa_2,\seifa_3}$, so the conjugacy holds in $\PSL$.
\end{proof}

\begin{proposition}[Orbifold de Rham theorem and Poincar\'e duality; compare Satake \cite{Satake56}]\label{prop:orbpoincare}
Let $\base$ be good, let $\basept\in\basezero$, and let $E\to\base$ be a flat real vector bundle of finite rank, associated with a principal bundle over $\base$ with a flat connection (Definition~\ref{def:orbbundle}(2)). Let $E^*$ be the dual flat bundle, let $d_\nabla$ be the exterior covariant derivative of the flat connection, and let $H^k(\base;E)$ be the cohomology of the complex $(\Omega^\bullet(\base;E),d_\nabla)$ of orbifold forms with values in $E$ (Definition~\ref{def:orbbundle}(1),(2)).
\begin{enumerate}
\item $\base$ is the quotient $\Sigma'/G$ of a closed connected surface $\Sigma'$ by a finite group $G$ of orientation-preserving diffeomorphisms, and the quotient map $\orbcov:\Sigma'\to\base$ is an orbifold covering of degree $|G|$ (Definition~\ref{def:orbcover}).
\item For every such $\orbcov$, the pullback $\orbcov^*$ is an isomorphism of $H^k(\base;E)$ onto the $G$-invariant part of $H^k(\Sigma';\orbcov^*E)$, the de Rham cohomology of $\Sigma'$ with coefficients in the flat bundle $\orbcov^*E$, and $H^k(\base;E)$ is finite-dimensional.
\item Evaluation at $\basept$ identifies $H^0(\base;E)$ with the subspace of $E_{\basept}$ fixed by the holonomy representation of $\piorb{\base,\basept}$ on $E_{\basept}$, given by the inverse of parallel transport along loops in $\basezero$, and $H^1(\base;E)=H^1(\piorb{\base,\basept};E_{\basept})$, the group cohomology of this representation.
\item For $k=0,1,2$ the pairing $H^k(\base;E)\times H^{2-k}(\base;E^*)\to\R$, $([\alpha],[\beta])\mapsto\int_\base\langle\alpha\wedge\beta\rangle$, where $\langle\cdot\wedge\cdot\rangle$ combines the wedge product with the pairing of $E$ and $E^*$, is well defined and nondegenerate.
\end{enumerate}
\end{proposition}
\begin{proof}
For constant real coefficients see \cite{Satake56}.

(1) Write $\fuchs$ for $\piorb{\base,\basept}$, acting on the universal orbifold cover $\baseuniv$ by deck transformations (Proposition~\ref{prop:orbcover}(2)). Theorem~\ref{thm:badorbifolds}(2) gives a finite orbifold covering by a closed surface, the quotient of $\baseuniv$ by a subgroup $\fuchs'$ of finite index in $\fuchs$ that acts freely (Proposition~\ref{prop:orbcover}(3)). Its normal core $\fuchs''=\bigcap_{\gamma\in\fuchs}\gamma\fuchs'\gamma^{-1}$, an intersection of finitely many conjugates, is normal of finite index and acts freely. Take $\Sigma'=\fuchs''\backslash\baseuniv$ and $G=\fuchs/\fuchs''$.

(2) The orbifold forms on $\base$ with values in $E$ are the $G$-invariant forms on $\Sigma'$ with values in $\orbcov^*E$. Over $\baseund\setminus\{\seifx_1,\dots,\seifx_\nexc\}$, $\orbcov$ is a covering with group $G$, and at a point over $\seifx_j$ it is the chart $\orbchart{j}$, with the stabilizer of the point acting as $\Z_{\seifa_j}$ (Definitions~\ref{def:orbbundle}(1),(2) and~\ref{def:orbcover}(1)). The averaging map $\frac1{|G|}\sum_{g\in G}g^*$ is a chain map onto the invariant forms that fixes them, so with real coefficients the invariant subcomplex has cohomology $H^k(\Sigma';\orbcov^*E)^G$. It is finite-dimensional by the de Rham theorem with local coefficients on the closed surface $\Sigma'$.

(3) A section $s$ with $d_\nabla s=0$ is parallel, so it is determined by $s(\basept)$, which is fixed by the holonomy along the loops in $\basezero$. The holonomy factors through $\piorb{\base,\basept}$ (Definition~\ref{def:orbifold}(3)): along $\coneloop{j}$ it is the action of a generator of $\Z_{\seifa_j}$ on the fibre of the flat bundle over $0\in\tilde\seifD_j$. Conversely, a fixed vector extends by parallel transport, over each $\seifD_j$ through the chart.

For $H^1$: for the connected surface $\Sigma'$, $H^1(\Sigma';\orbcov^*E)=H^1(\fuchs'';E_{\basept})$, and its $G$-invariants are $H^1(\fuchs;E_{\basept})$ by inflation--restriction, since $H^i(G;\cdot)=0$ for $i\ge1$ with real coefficients.

(4) For orbifold $2$-forms, $\int_\base\omega=\frac1{|G|}\int_{\Sigma'}\orbcov^*\omega$ (Definition~\ref{def:orbbundle}(1)), since $\orbcov$ has degree $|G|$. So Stokes' theorem holds on $\base$ and the pairing is well defined. By (2) it is $\frac1{|G|}$ times the Poincar\'e duality pairing of $\Sigma'$ with local coefficients, restricted to the $G$-invariants. That pairing is nondegenerate and $G$-invariant, since $G$ preserves the orientation. Its restriction to the invariants is nondegenerate by averaging: for invariant $a$ and every $b$, $\langle a,b\rangle=\langle a,\frac1{|G|}\sum_{g\in G}g^*b\rangle$.
\end{proof}

\subsection{Seifert invariants}

\begin{definition}[Seifert fibrations]\label{def:seifertfib}
Let $\seif$ be a closed connected oriented $3$-manifold. For coprime integers $\seifa\ge1$ and $\seifnu$, the fibred solid torus $\fibtorus{\seifa}{\seifnu}=(\tilde\seifD\times S^1)/\Z_\seifa$ is the quotient of $\tilde\seifD\times S^1$, with $\tilde\seifD$ a disc in $\C$ centred at $0$, by the free action of $\Z_\seifa$ generated by $(z,\theta)\mapsto(e^{2\pi i/\seifa}z,\theta+2\pi\seifnu/\seifa)$. It is oriented by $\tilde\seifD$ followed by $S^1$, and fibred by the images of the oriented circles $\{z\}\times S^1$.
\begin{enumerate}
\item A Seifert fibration of $\seif$ is a decomposition of $\seif$ into disjoint oriented circles, the fibres, such that every fibre has a neighbourhood that is a union of fibres and is mapped onto some $\fibtorus{\seifa}{\seifnu}$ by an orientation-preserving diffeomorphism that takes oriented fibres to oriented fibres and the given fibre to the image of $\{0\}\times S^1$.
\item The fibre is regular if $\seifa=1$, and exceptional of order $\seifa$ if $\seifa\ge2$.
\item The base $\Sorb$ is the space of fibres, with a cone point of order $\seifa$ at each exceptional fibre of order $\seifa$ and the charts $\tilde\seifD\to\tilde\seifD/\Z_\seifa$ (Definition~\ref{def:orbifold}). The projection is $\seifproj:\seif\to\Sorb$.
\item An isomorphism of Seifert fibrations is an orientation-preserving diffeomorphism of the total spaces that maps fibres to fibres, preserving their orientations.
\end{enumerate}
\end{definition}
This follows \cite{Seifert33}, \cite[Defs.~1.1, 1.4]{JankinsNeumannLectures}, \cite[p.~429]{Scott} and \cite[p.~631]{Hansen}.
\begin{proof}[Proof that the definition makes sense]
The $k$-th power of the generator fixes a point only if $\seifa\mid k\seifnu$, that is $\seifa\mid k$, so the action is free. $\fibtorus{\seifa}{\seifnu}$ depends only on $\seifnu$ modulo $\seifa$. On the core $\{0\}\times S^1$ the generator is the rotation by $2\pi\seifnu/\seifa$, so the core is covered $\seifa$ times and a nearby regular fibre winds $\seifa$ times along it. In (3), the charts are those of Definition~\ref{def:orbifold}(1), and the base is orientable because $\seif$ and the fibres are oriented (Definition~\ref{def:seifertscope}(1)).
\end{proof}

\begin{definition}[Seifert models]\label{def:seifert}
Let $\baseund$, $\seifx_j$, $\seifD_j$ and $\basezero$ be as in Definition~\ref{def:orbifold}. On $\partial\seifD_j\times S^1$, with $S^1=\R/2\pi\Z$, let $\seifsec_j=\partial\seifD_j\times\{0\}$, oriented as $\partial\seifD_j$, and $\seiffib=\{\mathrm{pt}\}\times S^1$. For coprime integers $(\seifa_j,\seifb_j)$ with $\seifa_j\ge1$, the model $\seifmodel{\genus}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$ is obtained from $\basezero\times S^1$, oriented by $\basezero$ followed by $S^1$, by gluing solid tori $\solid{j}=D^2\times S^1$, the meridian of $\solid{j}$ going to $\seifa_j\seifsec_j+\seifb_j\seiffib$. The projection extends to a Seifert fibration $\seifproj:\seif\to\Sorb$ with oriented fibres, over the orbifold of Definition~\ref{def:orbifold} with these $\seifa_j$.
\end{definition}
The gluing convention (Figure~\ref{fig:seifert}) agrees with \cite[\S1, pp.~7--8]{JankinsNeumannLectures} and \cite[\S3, pp.~647--648]{EHN}. The glued manifold depends only on the image of the meridian, so the model is well defined up to isomorphism. The fibres extend over $\solid{j}$ because $\seiffib$ meets the meridian $\seifa_j\ge1$ times. Then $\solid{j}$ is the fibred solid torus $\fibtorus{\seifa_j}{\seifnu_j}$ with $\seifnu_j\equiv-\seifb_j$ modulo $\seifa_j$ (Lemma~\ref{lem:seifertlocal}(1)).

\begin{definition}[Euler number and circle bundles]\label{def:eu}
\leavevmode
\begin{enumerate}
\item The Euler number of $\seif=\seifmodel{\genus}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$ is $\eulernumber(\seif)=-\sum_j\seifb_j/\seifa_j$. A model is in normal form if it is $\seifmodel{\genus}{(1,\seifb_0),(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$ with $\seifb_0\in\Z$ and $0<\seifb_j<\seifa_j$ for $1\le j\le\nexc$. Then $\eulernumber(\seif)=-\big(\seifb_0+\sum_{j\ge1}\seifb_j/\seifa_j\big)$.
\item For $p\in\Z$, $\Mgp{\genus}{p}=\seifmodel{\genus}{(1,-p)}$. It is a circle bundle over the closed surface $\surf{\genus}$ of genus $\genus$, with $\eulernumber(\Mgp{\genus}{p})=p$.
\end{enumerate}
\end{definition}
The Euler number and the normal form are those of \cite[Def.~1.7]{JankinsNeumannLectures} and \cite[p.~437]{Scott}. The Euler number is an invariant of the oriented fibration (Theorem~\ref{thm:seifertclass}(2)), and Lemma~\ref{lem:euler}(1) expresses it by the curvature of an invariant connection form. Every model is isomorphic to a model in normal form, which is unique up to the order of the pairs with $\seifa_j\ge2$ (Theorem~\ref{thm:seifertclass}(4)). The manifold $\Mgp{\genus}{p}$ is the unit circle bundle of a complex line bundle of degree $p$ (Lemma~\ref{lem:euler}(3)).

\begin{theorem}[Classification and normal form; Jankins--Neumann \cite{JankinsNeumannLectures}]\label{thm:seifertclass}
\leavevmode
\begin{enumerate}
\item Every Seifert fibration (Definitions~\ref{def:seifertscope} and~\ref{def:seifertfib}) is isomorphic to a model $\seifmodel{\genus}{(\seifa_j,\seifb_j)}$ (Definition~\ref{def:seifert}).
\item Two models $\seifmodel{\genus}{(\seifa_j,\seifb_j)}$ and $\seifmodel{\genus'}{(\seifa'_k,\seifb'_k)}$ are isomorphic if and only if $\genus=\genus'$, the non-integral numbers among the $\seifb_j/\seifa_j$ and among the $\seifb'_k/\seifa'_k$ agree modulo 1 up to permutation, and the two Euler numbers are equal.
\item Two models are isomorphic if and only if they are related by a finite sequence of the following moves:
\begin{enumerate}
\item Adding or removing a pair $(1,0)$.
\item Replacing each $\seifb_j$ by $\seifb_j+t_j\seifa_j$, with $t_j\in\Z$ and $\sum_jt_j=0$.
\item Reordering the pairs.
\end{enumerate}
\item Every model is isomorphic to a model in normal form (Definition~\ref{def:eu}(1)), which is unique up to the order of the pairs $(\seifa_j,\seifb_j)$ with $\seifa_j\ge2$.
\item The Seifert fibrations over $\surf{\genus}$ without exceptional fibres, the oriented circle bundles over $\surf{\genus}$, are the $\Mgp{\genus}{p}$ with $p\in\Z$, and $\Mgp{\genus}{p}\cong\Mgp{\genus}{p'}$ if and only if $p=p'$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1)--(3) are \cite[Thm.~1.5, Cor.~1.6]{JankinsNeumannLectures}. The moves of (3) preserve $\genus$, the non-integral $\seifb_j/\seifa_j$ modulo $1$, and $\eulernumber$, since move (b) changes $\sum_j\seifb_j/\seifa_j$ by $\sum_jt_j=0$.

(4) Add a pair $(1,0)$ by move (a). Move (b) makes $0<\seifb_j<\seifa_j$ for $\seifa_j\ge2$ and moves all integer parts into one pair $(1,\seifb_0)$. Move (a) removes the other pairs with $\seifa_j=1$, which are now all $(1,0)$. For uniqueness, $\seifb_j/\seifa_j$ modulo $1$ determines $(\seifa_j,\seifb_j)$ with $0<\seifb_j<\seifa_j$, and $\eulernumber$ determines $\seifb_0$ (Definition~\ref{def:eu}(1)).

(5) Without pairs with $\seifa_j\ge2$, the normal form is $\seifmodel{\genus}{(1,\seifb_0)}=\Mgp{\genus}{-\seifb_0}$ (Definition~\ref{def:eu}(2)), determined by $\eulernumber=-\seifb_0$.
\end{proof}

\begin{proposition}[Orientation reversal; Jankins--Neumann \cite{JankinsNeumannLectures}, Hansen \cite{Hansen}]\label{prop:orientationreversal}
Let $\seif$ be the Seifert model $\seifmodel{\genus}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$.
\begin{enumerate}
\item $-\seif=\seifmodel{\genus}{(\seifa_1,-\seifb_1),\dots,(\seifa_\nexc,-\seifb_\nexc)}$, and $\eulernumber(-\seif)=-\eulernumber(\seif)$.
\item Reversing the orientations of both the base and the fibres of $\seif$ gives a Seifert fibration isomorphic to $\seif$.
\item If $\seif=\seifmodel{\genus}{(1,\seifb_0),(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$ is in normal form with all $\seifa_j\ge2$, then $-\seif=\seifmodel{\genus}{(1,-\nexc-\seifb_0),(\seifa_1,\seifa_1-\seifb_1),\dots,(\seifa_\nexc,\seifa_\nexc-\seifb_\nexc)}$, also in normal form.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) is \cite[Cor.~1.7]{JankinsNeumannLectures}, (2) is \cite[pp.~12--13]{JankinsNeumannLectures} and (3) is \cite[p.~632, after Thm.~2.1]{Hansen}.

(1) Reversing the fibres keeps $\seifsec_j$ and replaces $\seiffib$ by $\seiffib'=-\seiffib$, so the meridian is $\seifa_j\seifsec_j-\seifb_j\seiffib'$. The orientation of $\basezero\times S^1$ is reversed, as in Definition~\ref{def:seifertscope}(2). The Euler number follows from Definition~\ref{def:eu}(1).

(2) Reversing the base as well replaces $\seifsec_j$ by $\seifsec'_j=-\seifsec_j$. The meridian is $\pm(\seifa_j\seifsec'_j+\seifb_j\seiffib')$ and the orientation of the total space is kept, so the invariants are unchanged (Theorem~\ref{thm:seifertclass}(2)).

(3) By (1), $-\seif=\seifmodel{\genus}{(1,-\seifb_0),(\seifa_1,-\seifb_1),\dots,(\seifa_\nexc,-\seifb_\nexc)}$. Move (b) of Theorem~\ref{thm:seifertclass}(3) with $t_0=-\nexc$ on $(1,-\seifb_0)$ and $t_j=1$ on each $(\seifa_j,-\seifb_j)$, for which $\sum t=0$, gives the stated form. It is normal since $0<\seifa_j-\seifb_j<\seifa_j$.
\end{proof}

\begin{figure}[htb]\centering
\input{paper1/figs/fig_seifert}
\caption{A Seifert fibration over an orbifold with two cone points. An $S^1$-invariant connection form $d\theta+\rotpart$ with $\rotpart=0$ over $\basezero$ has flux $2\pi\seifb_j/\seifa_j$ through $\seifD_j$ and total flux $-2\pi\eulernumber(\seif)$ (Lemma~\ref{lem:euler}).}
\label{fig:seifert}
\end{figure}

\subsection{Local models and the circle action}

\begin{lemma}[Local models]\label{lem:seifertlocal}
Let $\seif=\seifmodel{\genus}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$ and $\seifnu_j\equiv-\seifb_j\pmod{\seifa_j}$.
\begin{enumerate}
\item $\seifproj^{-1}(\seifD_j)\cong(\tilde\seifD_j\times S^1)/\Z_{\seifa_j}=\fibtorus{\seifa_j}{\seifnu_j}$ (Definition~\ref{def:seifertfib}), preserving the orientation and the oriented fibres, and $\seifproj$ is induced by the chart $\orbchart{j}$ of Definition~\ref{def:orbifold}(1).
\item The rotations $\theta\mapsto\theta+u$ of the $S^1$ factors of $\basezero\times S^1$ and of the local models of (1) form a locally free action of $S^1$ on $\seif$ whose orbits are the oriented fibres. The points of the $j$-th exceptional fibre have isotropy group $\Z_{\seifa_j}\subset S^1$, the subgroup of order $\seifa_j$, and all other points have trivial isotropy.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The generator acts freely since $\gcd(\seifnu_j,\seifa_j)=1$ (Definition~\ref{def:seifertfib}), so the quotient $V$ is a solid torus, fibred by the images of the circles $\{z\}\times S^1$. On $\partial V$, $s(\varphi)=[e^{i\varphi/\seifa_j},\seifnu_j\varphi/\seifa_j]$, $\varphi\in[0,2\pi]$, is a closed section over $\partial\seifD_j$. The meridian $\partial\tilde\seifD_j\times\{0\}$ is $\psi\mapsto[e^{i\psi},0]$, which is $s(\seifa_j\psi)$ moved by $-\seifnu_j\psi$ along the fibre, so it is homologous to $\seifa_j[s]-\seifnu_j[\seiffib]$. For the section $\seifsec_j=s+k\seiffib$ the meridian is $\seifa_j\seifsec_j-(\seifa_jk+\seifnu_j)\seiffib$. Take $k=-(\seifb_j+\seifnu_j)/\seifa_j$, an integer since $\seifnu_j\equiv-\seifb_j$ modulo $\seifa_j$. Then the meridian is $\seifa_j\seifsec_j+\seifb_j\seiffib$, as in Definition~\ref{def:seifert}. The identification preserves orientations, by $z\mapsto z^{\seifa_j}$ on the base and $\theta$ on the fibre.

(2) The rotations $\theta\mapsto\theta+u$ commute with the generator and with this identification, so they glue to an action of $S^1$ whose orbits are the oriented fibres. For the isotropy, $u$ fixes $[z,\theta]$ if and only if $(z,\theta+u)=(\coneroot{j}^kz,\theta+2\pi k\seifnu_j/\seifa_j)$ for some $k$. For $z\neq0$ this forces $\seifa_j\mid k$, so $u\in2\pi\Z$. For $z=0$ it gives $u\in\frac{2\pi}{\seifa_j}\Z$, since $k\seifnu_j$ runs over all residues modulo $\seifa_j$. On $\basezero\times S^1$ the action is free.
\end{proof}

\begin{remark}[Orbit invariants; Hansen \cite{Hansen}, Scott \cite{Scott}]\label{rem:orbitinvariants}
\leavevmode
\begin{enumerate}
\item Hansen \cite{Hansen} writes $\seifproj^{-1}(\seifD_j)$ as the fibred solid torus $T(\mu,\nu')$, the quotient of $B^2\times[0,1]$ by $(z,1)\sim(e^{2\pi i\nu'/\mu}z,0)$, with $\mu=\seifa_j$ and $\nu'\equiv-\seifnu_j^{-1}\equiv\seifb_j^{-1}\pmod{\seifa_j}$, where $\seifnu_j^{-1}$ and $\seifb_j^{-1}$ denote inverses modulo $\seifa_j$. Hansen's Seifert invariants of this fibre, $\mu$ and the inverse of $\nu'$ modulo $\mu$, are $\seifa_j$ and $\seifb_j$ modulo $\seifa_j$.
\item Scott's orbit invariants $(p,q)$ \cite{Scott} of $\seifproj^{-1}(\seifD_j)$ have $p=\seifa_j$, and Scott's Seifert invariant $\beta$ is defined by $\beta q\equiv1\pmod p$. In Scott's presentation of the fundamental group, with the relation $x^pk^\beta=1$ \cite[p.~438]{Scott}, $\beta\equiv\seifb_j$ modulo $\seifa_j$.
\end{enumerate}
\end{remark}
\begin{proof}
The sources are \cite[pp.~631--632, Thm.~2.1]{Hansen} and \cite[pp.~429, 437--438]{Scott}. For (1), take the first-return map of the fibre flow on the meridian disc, the image of $\tilde\seifD_j\times\{0\}$ in $\fibtorus{\seifa_j}{\seifnu_j}$. The point $[z,0]$ first returns at $\theta=2\pi/\seifa_j$, where $(z,2\pi/\seifa_j)=g^k(\coneroot{j}^{-k}z,0)$, with $g$ the generator and $k\seifnu_j\equiv1$ modulo $\seifa_j$. So the map is $z\mapsto e^{-2\pi i\seifnu_j^{-1}/\seifa_j}z$. Hansen's $T(\mu,\nu')$ has first-return map $z\mapsto e^{2\pi i\nu'/\mu}z$. So $\mu=\seifa_j$ and $\nu'\equiv-\seifnu_j^{-1}\equiv\seifb_j^{-1}$ modulo $\seifa_j$.
\end{proof}

\begin{proposition}[Seifert fibrations are circle actions; Raymond \cite{Raymond68}, Orlik--Raymond \cite{OrlikRaymond}, Jankins--Neumann \cite{JankinsNeumannLectures}, Furuta--Steer \cite{FurutaSteer}]\label{prop:circleaction}
Let $\seif$ be a closed connected oriented $3$-manifold.
\begin{enumerate}
\item The orbits of an effective, locally free action of $S^1$ on $\seif$ (one with trivial kernel and finite isotropy groups), oriented by the action, are the oriented fibres of a Seifert fibration of $\seif$ over an orientable base. Its exceptional fibres are the orbits with nontrivial isotropy, and an orbit with isotropy $\Z_\seifa\subset S^1$ is exceptional of order $\seifa$.
\item Every Seifert fibration of $\seif$ (Definition~\ref{def:seifertscope}) is the orbit fibration of such an action, for instance of the action of Lemma~\ref{lem:seifertlocal}(2) on a model.
\item For such an action, $\seifproj:\seif\to\Sorb$ is a principal $S^1$-bundle over the orbifold $\Sorb$ (Definition~\ref{def:orbbundle}(2)) in which each $\Z_{\seifa_j}$ acts freely on $\tilde\orbbun_j$. Conversely, the total space of such a principal $S^1$-bundle over a closed oriented $2$-orbifold is a $3$-manifold, Seifert fibred by the orbits.
\end{enumerate}
\end{proposition}
\begin{proof}
See \cite[Thm.~2.1]{JankinsNeumannLectures} for effective actions, \cite{Raymond68,OrlikRaymond}, and \cite{FurutaSteer} for the orbifold-bundle form (3).

(1) By the slice theorem, an orbit with isotropy $\Z_\seifa$ has an invariant neighbourhood $(\tilde\seifD\times S^1)/\Z_\seifa$, with $\Z_\seifa$ rotating the slice $\tilde\seifD$. This action on $\tilde\seifD$ is faithful. An element acting trivially on $\tilde\seifD$ fixes this open neighbourhood pointwise. It is an isometry of an $S^1$-invariant metric on the connected manifold $\seif$, so it acts on $\seif$ as the identity, and it is trivial by effectiveness. The generator rotating $\tilde\seifD$ by $2\pi/\seifa$ moves $S^1$ by some $2\pi\seifnu/\seifa$ with $\gcd(\seifnu,\seifa)=1$. This is $\fibtorus{\seifa}{\seifnu}$ (Definition~\ref{def:seifertfib}).

(2) This is Lemma~\ref{lem:seifertlocal}(2) on a model, with Theorem~\ref{thm:seifertclass}(1).

(3) The slice neighbourhoods, which on a model are the charts of Lemma~\ref{lem:seifertlocal}(1), give the $\tilde\orbbun_j=\tilde\seifD_j\times S^1$ of Definition~\ref{def:orbbundle}(2), with $\Z_{\seifa_j}$ acting freely. Conversely, a free $\Z_\seifa$-action on $\tilde\seifD\times S^1$ commuting with $S^1$ and covering $z\mapsto\zeta z$, with $\zeta=e^{2\pi i/\seifa}$, is $(z,\theta)\mapsto(\zeta z,\theta+\phi(z))$ with $\phi(0)=2\pi\seifnu/\seifa$ and $\gcd(\seifnu,\seifa)=1$. The quotient is a solid torus, and (1) applies.
\end{proof}

\begin{lemma}[Sections and fibrations over a fixed base]\label{lem:fixedbase}
\leavevmode
\begin{enumerate}
\item Let $t_1,\dots,t_\nexc$ be integers with $\sum_jt_j=0$, and let $u:\basezero\to S^1$ have degree $t_j$ along each $\partial\seifD_j$. Then $(x,\theta)\mapsto(x,\theta+u(x))$ on $\basezero\times S^1$ extends to an isomorphism $\seifmodel{\genus}{(\seifa_j,\seifb_j)}\to\seifmodel{\genus}{(\seifa_j,\seifb_j+t_j\seifa_j)}$ (Definition~\ref{def:seifertfib}(4)) that covers $\mathrm{id}_\base$. Every section of $\basezero\times S^1\to\basezero$ is the image of $\basezero\times\{0\}$ under such a map.
\item Let $\seif$ and $\seif'$ be Seifert fibrations over the same base $\base$, with projections $\seifproj$ and $\seifproj'$, such that $\seifproj^{-1}(\seifD_j)$ and $\seifproj'^{-1}(\seifD_j)$ are both isomorphic to $\fibtorus{\seifa_j}{\seifnu_j}$ for each $j$ (Definition~\ref{def:seifertfib}(1)), and let $\eulernumber(\seif)=\eulernumber(\seif')$. Then there is an isomorphism $\seif\to\seif'$ that covers $\mathrm{id}_\base$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The map sends the section curve $\seifsec_j$ to the graph of $u$ over $\partial\seifD_j$, of class $\seifsec_j+t_j\seiffib$, so it maps $\seifa_j\seifsec_j+\seifb_j\seiffib$ to $\seifa_j\seifsec_j+(\seifb_j+t_j\seifa_j)\seiffib$. On each $\partial\solid{j}$ this map differs from the gluing of the second model by a rotation $[z,\theta]\mapsto[z,\theta+f_j(z)]$ (Lemma~\ref{lem:seifertlocal}(1)) that fixes the class of the meridian. So $f_j$ has degree $0$, and it lifts to a real $\Z_{\seifa_j}$-invariant function, which extends to a real $\Z_{\seifa_j}$-invariant function $F_j$ on $\tilde\seifD_j$. With the rotations $[z,\theta]\mapsto[z,\theta+F_j(z)]$ of the $\solid{j}$, this gives an isomorphism over $\mathrm{id}_\base$. A section of $\basezero\times S^1\to\basezero$ is the graph of a map $u:\basezero\to S^1$, and its degrees along the $\partial\seifD_j$ sum to $0$, since $\partial\basezero=-\bigcup_j\partial\seifD_j$.

(2) Choose circle actions as in Proposition~\ref{prop:circleaction}(2), and, if $\nexc=0$, a disc $\seifD_1$ around a regular point, with $\seifa_1=1$ (Definition~\ref{def:orbifold}). The pullback of $\seifproj^{-1}(\seifD_j)$ to $\tilde\seifD_j$ is a principal $S^1$-bundle with a commuting action of $\Z_{\seifa_j}$ that covers the rotations of $\tilde\seifD_j$ (Proposition~\ref{prop:circleaction}(3)). An $S^1$-invariant connection form on $\seif$ lifts to a $\Z_{\seifa_j}$-invariant one on this bundle. As $\Z_{\seifa_j}$ permutes the radii of $\tilde\seifD_j$, radial parallel transport from the fibre over $0$ is a trivialization over $\tilde\seifD_j$ that is equivariant for $S^1$ and $\Z_{\seifa_j}$. It gives an $S^1$-equivariant isomorphism of $\seifproj^{-1}(\seifD_j)$ with $\fibtorus{\seifa_j}{\seifnu_j}$ over $\mathrm{id}_{\seifD_j}$. These charts and sections of the free parts over $\basezero$ identify $\seif$ and $\seif'$, equivariantly and over $\mathrm{id}_\base$, with models $\seifmodel{\genus}{(\seifa_j,\seifb_j)}$ and $\seifmodel{\genus}{(\seifa_j,\seifb'_j)}$ with the action of Lemma~\ref{lem:seifertlocal}(2). Here $\seifb_j\equiv\seifb'_j\equiv-\seifnu_j$ modulo $\seifa_j$ (Lemma~\ref{lem:seifertlocal}(1)). Equal Euler numbers give $\seifb'_j=\seifb_j+t_j\seifa_j$ with $\sum_jt_j=0$ (Definition~\ref{def:eu}(1)), and (1) gives an isomorphism of the two models over $\mathrm{id}_\base$.
\end{proof}

\subsection{The Euler number as a flux}

\begin{lemma}[The Euler number as a flux]\label{lem:euler}
Let $\seif=\seifmodel{\genus}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}\to\base$, and let $\partial_\theta$ be the generator of an effective, locally free action of $S^1=\R/2\pi\Z$ on $\seif$ whose orbits are the oriented fibres (Proposition~\ref{prop:circleaction}). An $S^1$-invariant connection form is a $1$-form $\ehres$ on $\seif$ with $\ehres(\partial_\theta)=1$ and $\Lie_{\partial_\theta}\ehres=0$, where $\Lie$ is the Lie derivative. In the fibre coordinate $\theta$ given by a local section over the regular points, $\ehres=d\theta+\rotpart$ for a $1$-form $\rotpart$ on the base, and the change of coordinate $\theta=\theta'+u$ replaces $\rotpart$ by $\rotpart+du$.
\begin{enumerate}
\item $d\ehres=\seifproj^*d\rotpart$, where $d\rotpart$ is a well-defined $2$-form on $\base$ (Definition~\ref{def:orbbundle}(1)), and $\frac1{2\pi}\int_\base d\rotpart=-\eulernumber(\seif)$.
\item If the action is that of Lemma~\ref{lem:seifertlocal}(2) and $\rotpart=0$ on $\basezero$ in the product coordinates of $\basezero\times S^1$, then $\int_{\seifD_j}d\rotpart=2\pi\seifb_j/\seifa_j$ for each $j$.
\item Let $L$ be a complex line bundle of degree $p$ over $\surf{\genus}$. Its unit circle bundle, with the fibres oriented by the complex structure and the total space oriented as the boundary of the unit disc bundle, is $\Mgp{\genus}{p}$ (Definition~\ref{def:eu}(2)).
\end{enumerate}
\end{lemma}
\begin{proof}
We have $\iota_{\partial_\theta}d\ehres=\Lie_{\partial_\theta}\ehres-d(\ehres(\partial_\theta))=0$ and $\Lie_{\partial_\theta}d\ehres=0$, so $d\ehres=\seifproj^*d\rotpart$, independently of the section, since $d(\rotpart+du)=d\rotpart$. On $\tilde\seifD_j\times S^1$ (Lemma~\ref{lem:seifertlocal}(1), Proposition~\ref{prop:circleaction}(3)) the lift of $\ehres$ is $d\theta+\tilde\rotpart$ with $\tilde\rotpart$ smooth, so $\orbchart{j}^*d\rotpart=d\tilde\rotpart$ extends (Definition~\ref{def:orbbundle}(1)). Such $\ehres$ exist: take $g(\partial_\theta,\cdot)/g(\partial_\theta,\partial_\theta)$ for an $S^1$-invariant Riemannian metric $g$ on $\seif$.

Let $\Delta_j\subset\solid{j}$ be the meridian disc, the image of $\tilde\seifD_j\times\{0\}$, which is embedded (Lemma~\ref{lem:seifertlocal}(1)). Then $\partial\Delta_j=\seifa_j\seifsec_j+\seifb_j\seiffib$ in $H_1(\partial\solid{j})$ (Definition~\ref{def:seifert}), and $\seifproj|_{\Delta_j}=\orbchart{j}$ has degree $\seifa_j$, so $\int_{\Delta_j}d\ehres=\seifa_j\int_{\seifD_j}d\rotpart$ (Definition~\ref{def:orbbundle}(1)). On $\partial\solid{j}=\seifproj^{-1}(\partial\seifD_j)$, $d\ehres=\seifproj^*d\rotpart$ vanishes, since $\seifproj$ maps it onto a circle. So $\ehres|_{\partial\solid{j}}$ is closed, and $\oint_{\partial\Delta_j}\ehres$ depends only on the homology class. A regular fibre is a free orbit, so $\oint_\seiffib\ehres=2\pi$. Stokes' theorem on $\Delta_j$ gives
\[
\seifa_j\int_{\seifD_j}d\rotpart=\seifa_j\oint_{\seifsec_j}\ehres+2\pi\seifb_j .
\]

(2) $\rotpart=0$ on $\basezero$ means $\ehres=d\theta$ there, so $\oint_{\seifsec_j}\ehres=0$ in the display.

(1) The section $\basezero\times\{0\}$ has boundary $-\sum_j\seifsec_j$, so $\int_{\basezero}d\rotpart=-\sum_j\oint_{\seifsec_j}\ehres$. Adding the disc identities gives $\int_\base d\rotpart=2\pi\sum_j\seifb_j/\seifa_j=-2\pi\eulernumber(\seif)$ (Definition~\ref{def:eu}(1)). Only $d\ehres=\seifproj^*d\rotpart$ and $\oint_\seiffib\ehres=2\pi$ enter, so (1) holds for every action and every $\ehres$.

(3) This is \cite[\S3, pp.~21 and~23]{JankinsNeumannLectures}. The boundary orientation of the disc bundle, outward normal first, is the base followed by the fibre. A unitary connection $d+i\rotpart$ on $L$ gives $\ehres=d\theta+\rotpart$ on the circle bundle and $c_1(L)=[-\frac1{2\pi}d\rotpart]$, so (1) gives $\eulernumber=\deg L$, and the unit circle bundle is $\Mgp{\genus}{\deg L}$ by Theorem~\ref{thm:seifertclass}(5).

For Proposition~\ref{prop:signanchors}(3), take the Hopf action, with $\ehres=\operatorname{Im}(\bar z_1dz_1+\bar z_2dz_2)|_{S^3}$. On the section $s(w)=(1,w)/\sqrt{1+|w|^2}$, $w=re^{i\varphi}$, we have $s^*\ehres=r^2d\varphi/(1+r^2)$, with the base oriented by $w$, since the base followed by the fibre is the orientation of $\partial B^4$ at $(1,0)$. So $\int_{\C P^1}d\rotpart=2\pi\int_0^\infty\frac{2r\,dr}{(1+r^2)^2}=2\pi$. Hence $\eulernumber=-1$ and $S^3=\Mgp{0}{-1}$ (Theorem~\ref{thm:seifertclass}(5)).
\end{proof}

\begin{proposition}[Naturality under coverings; Scott \cite{Scott}, Jankins--Neumann \cite{JankinsNeumannLectures}]\label{prop:eucover}
\leavevmode
\begin{enumerate}
\item Let $\tilde\seif\to\seif$ be a finite covering map between Seifert fibrations that preserves the orientation and maps oriented fibres onto oriented fibres. Let $l$ be the degree of the induced orbifold covering of the bases (Definition~\ref{def:orbcover}), and $m$ the degree with which a regular fibre of $\tilde\seif$ covers a regular fibre of $\seif$. Then $\eulernumber(\tilde\seif)=\frac lm\eulernumber(\seif)$.
\item Let $\orbcov:\Sigma'\to\base$ be an orbifold covering of finite degree $l$ by a closed connected oriented $2$-orbifold $\Sigma'$. The fibre product $\orbcov^*\seif\to\Sigma'$, formed in the orbifold charts, is a Seifert fibration, and $\eulernumber(\orbcov^*\seif)=l\eulernumber(\seif)$.
\item If $\tilde\seif\to\seif$ is a fibrewise $N$-fold covering, with $l=1$ and $m=N$ in (1), then $\eulernumber(\tilde\seif)=\eulernumber(\seif)/N$.
\end{enumerate}
\end{proposition}
\begin{proof}
See \cite[Thm.~3.6]{Scott} and \cite[Prop.~3.1, Thm.~3.3]{JankinsNeumannLectures}.

(1) Let $\tilde\seifproj:\tilde\seif\to\Sigma'$ be the projection to the base of $\tilde\seif$, and $\orbcov:\Sigma'\to\base$ the covering of the bases, of degree $l$. The lift of $\partial_\theta$ to $\tilde\seif$ has a flow of period $2\pi m$ on regular fibres, so $m$ times this lift generates an action as in Proposition~\ref{prop:circleaction}, with invariant connection form $\frac1m$ times the pullback of $\ehres$. Its differential is $\frac1m\tilde\seifproj^*\orbcov^*d\rotpart$, and $\int_{\Sigma'}\orbcov^*d\rotpart=l\int_\base d\rotpart$ (Definitions~\ref{def:orbcover}(1) and~\ref{def:orbbundle}(1)), so Lemma~\ref{lem:euler}(1) gives the formula.

(2) Over a chart $\tilde\seifD_j/\Z_k\to\tilde\seifD_j/\Z_{\seifa_j}$, $\orbcov^*\seif$ is the fibred solid torus $\fibtorus{k}{\seifnu_j}$, the quotient of $\tilde\seifD_j\times S^1$ by the restricted free action (Lemma~\ref{lem:seifertlocal}(1)), and $\orbcov^*\seif\to\seif$ is as in (1) with $m=1$.

(3) is (1) with $l=1$, $m=N$. For example, $S^3=\Mgp{0}{-1}$ is the fibrewise $p$-fold cover of $\lens{p}{1}=\Mgp{0}{-p}$, and $-p/p=-1$.
\end{proof}

\begin{proposition}[Fibrewise quotients; (2) compare Jankins--Neumann \cite{JankinsNeumannLectures}]\label{prop:fibrequotient}
Let $\seif=\seifmodel{\genus}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$ with an effective, locally free action of $S^1$ whose orbits are the oriented fibres (Proposition~\ref{prop:circleaction}), for instance the action of Lemma~\ref{lem:seifertlocal}(2). Let $N\ge1$, let $\Z_N\subset S^1$ be the subgroup of order $N$, and let $\isoord{j}=\gcd(\seifa_j,N)$.
\begin{enumerate}
\item The points of the $j$-th exceptional fibre have isotropy group $\Z_{\isoord{j}}$ in $\Z_N$, and all other points have trivial isotropy. The action of $\Z_N$ is free if and only if $\isoord{j}=1$ for every $j$.
\item The quotient space $\seif/(\Z_N)$ is a closed oriented $3$-manifold, Seifert fibred by the orbits of $S^1/(\Z_N)\cong S^1$, and
\[
\seif/(\Z_N)=\seifmodel{\genus}{(\seifa_1/\isoord{1},N\seifb_1/\isoord{1}),\dots,(\seifa_\nexc/\isoord{\nexc},N\seifb_\nexc/\isoord{\nexc})}.
\]
Its base is the orbifold of Definition~\ref{def:orbifold} with underlying surface $\baseund$ and the orders $\seifa_j/\isoord{j}$ at the $\seifx_j$, and $\eulernumber(\seif/(\Z_N))=N\eulernumber(\seif)$.
\item If $\isoord{j}=1$ for every $j$, then $\seif\to\seif/(\Z_N)$ is a fibrewise $N$-fold cyclic covering (Proposition~\ref{prop:eucover}(3)), and the base of $\seif/(\Z_N)$ is $\base$.
\item If $\isoord{j}>1$ for some $j$, then $\seif\to\seif/(\Z_N)$ is a cyclic branched covering, branched along the exceptional fibres with $\isoord{j}>1$. As an orbifold, $\seif/(\Z_N)$ has isotropy $\Z_{\isoord{j}}$ along the images of these fibres, and the base of the Seifert fibration of (2) has order $\seifa_j/\isoord{j}<\seifa_j$ at their points $\seifx_j$.
\end{enumerate}
\end{proposition}
\begin{proof}
For (2) see also \cite[Prop.~2.5]{JankinsNeumannLectures}. We prove (1)--(4) for the action of Lemma~\ref{lem:seifertlocal}(2), and then reduce every other action to it.

(1) The isotropy in $S^1$ is $\Z_{\seifa_j}$ on the $j$-th exceptional fibre and trivial elsewhere (Lemma~\ref{lem:seifertlocal}(2), and for every action Proposition~\ref{prop:circleaction}(1)), and $\Z_{\seifa_j}\cap\Z_N=\Z_{\isoord{j}}$.

(2) Locally, $\seifproj^{-1}(\seifD_j)/(\Z_N)=(\tilde\seifD_j\times S^1)/(\Z_{\seifa_j}\times\Z_N)$. In the coordinate $\quotcoord=N\theta$ the generator is $g:(z,\quotcoord)\mapsto(\coneroot{j}z,\quotcoord+2\pi N\seifnu_j/\seifa_j)$, and $g^{\seifa_j/\isoord{j}}$ rotates $\tilde\seifD_j$ by $2\pi/\isoord{j}$ and fixes $\quotcoord$. Dividing by it, with $w=z^{\isoord{j}}$, leaves $\fibtorus{\seifa_j/\isoord{j}}{N\seifnu_j/\isoord{j}}$, free since $\gcd(N\seifnu_j/\isoord{j},\seifa_j/\isoord{j})=1$.

Globally, over $\basezero$ the quotient is $\basezero\times S^1$ in $\quotcoord$, with the same section. Let $\seifsec'_j$ and $\seiffib'$ be the section curves and the fibre class of the quotient. On $\partial\solid{j}$, $\seifsec_j\mapsto\seifsec'_j$ and $\seiffib\mapsto N\seiffib'$, so the meridian maps to $\isoord{j}\big(\frac{\seifa_j}{\isoord{j}}\seifsec'_j+\frac{N\seifb_j}{\isoord{j}}\seiffib'\big)$, null-homologous in the quotient solid torus. The primitive class in brackets is its meridian. This gives the model, and the Euler number follows from Definition~\ref{def:eu}(1).

(3) The action is free, so the quotient map is a fibrewise $N$-fold covering, and the cone orders are unchanged.

(4) Near a fibre with $\isoord{j}>1$ the map is $(z,\theta)\mapsto(z^{\isoord{j}},N\theta)$, branched of order $\isoord{j}$ along that fibre, with orbifold isotropy $\Z_{\isoord{j}}$.

It remains to treat every action as in Proposition~\ref{prop:circleaction}. The equivariant charts over the $\seifD_j$ in the proof of Lemma~\ref{lem:fixedbase}(2) and a section of its free part over $\basezero$ identify $\seif$, with this action, with a model $\seifmodel{\genus}{(\seifa_j,\seifb'_j)}$ with the action of Lemma~\ref{lem:seifertlocal}(2). At a point $\seifx_j$ with $\seifa_j=1$ the chart is a trivialization of the free part over $\seifD_j$. The meridians and the fibre class are those of $\seif$, and only the section changes, so $\seifb'_j=\seifb_j+t_j\seifa_j$ with $\sum_jt_j=0$ (Lemma~\ref{lem:fixedbase}(1)). Then $N\seifb'_j/\isoord{j}=N\seifb_j/\isoord{j}+Nt_j\,\seifa_j/\isoord{j}$, so the quotient models of (2) for the pairs $(\seifa_j,\seifb_j)$ and $(\seifa_j,\seifb'_j)$ are isomorphic, by Lemma~\ref{lem:fixedbase}(1) with the integers $Nt_j$, whose sum is $0$. Statements (1), (3) and (4) are local.

For Proposition~\ref{prop:signanchors}(4) with $q=1$: $\Z_p$ is the subgroup of order $p$ of the Hopf action on $S^3=\Mgp{0}{-1}=\seifmodel{0}{(1,1)}$, so $\lens{p}{1}=\seifmodel{0}{(1,p)}=\Mgp{0}{-p}$ (Definition~\ref{def:eu}(2)), and this is $-\Mgp{0}{p}$ (Proposition~\ref{prop:orientationreversal}(1)). For a branched example, $\brieskorn(2,7,9)=\seifmodel{0}{(1,-1),(2,1),(7,2),(9,2)}$ has $\eulernumber=-\frac1{126}$, and for $N=3$ the exceptional fibres, of orders $2,7,9$, have $\isoord{j}=1,1,3$. The quotient $\seifmodel{0}{(1,-3),(2,3),(7,6),(3,2)}$ over $\orbsphere{2,3,7}$ has $\eulernumber=-\frac1{42}$, and it is isomorphic to $\brieskorn(2,3,7)=\seifmodel{0}{(1,-2),(2,1),(3,2),(7,6)}$ (Proposition~\ref{prop:sigma237}(1),(2)).
\end{proof}

\begin{lemma}[Transverse surfaces; compare Scott \cite{Scott}]\label{lem:transverse}
Let $\seif=\seifmodel{\genus}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$, and let $\Sigma'\subset\seif$ be a nonempty closed topological surface transverse to the fibres: in the coordinates $(z,\theta)$ of $\basezero\times S^1$, and for its preimage in each chart $\tilde\seifD_j\times S^1$ of Lemma~\ref{lem:seifertlocal}(1), it is locally a graph $\theta=\sigma(z)$ of a continuous function $\sigma$. Let $m$ be the number of points in which $\Sigma'$ meets a regular fibre.
\begin{enumerate}
\item $\seifa_j$ divides $m$, and $\Sigma'$ meets the $j$-th exceptional fibre in $m/\seifa_j$ points.
\item With the smooth structure and the orientation pulled back from $\base$, $\seifproj|_{\Sigma'}:\Sigma'\to\base$ is an orbifold covering of degree $m$ (Definition~\ref{def:orbcover}).
\item $\eulernumber(\seif)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Smooth closed surfaces whose tangent planes are transverse to the fibres are examples, by the implicit function theorem. The topological case is used in Proposition~\ref{prop:offshell}. Compare \cite[Lemma~3.7]{Scott}, by which a finite cover is a trivial circle bundle if and only if $\eulernumber=0$.

The number $m$ is well defined. Over $\baseund\setminus\{\seifx_1,\dots,\seifx_\nexc\}$, $\seifproj|_{\Sigma'}$ is a proper local homeomorphism, since $\Sigma'$ is locally a graph and compact. So it is a covering, with a constant number $m\ge1$ of sheets, since $\baseund\setminus\{\seifx_1,\dots,\seifx_\nexc\}$ is connected and $\Sigma'$ does not lie in the exceptional fibres.

(1) The preimage of $\Sigma'\cap\seifproj^{-1}(\seifD_j)$ in $\tilde\seifD_j\times S^1$ (Lemma~\ref{lem:seifertlocal}(1)) is compact and locally a graph over $\tilde\seifD_j$, so its projection is a covering of the disc $\tilde\seifD_j$. It consists of $m$ disjoint graphs of continuous maps $\tilde\seifD_j\to S^1$, since for $z\neq0$ the circle $\{z\}\times S^1$ maps injectively onto a regular fibre. The generator permutes the graphs and acts freely on their $m$ points of $\{0\}\times S^1$, as the rotation by $2\pi\seifnu_j/\seifa_j$ with $\gcd(\seifnu_j,\seifa_j)=1$. So $\seifa_j$ divides $m$, and the exceptional fibre meets $\Sigma'$ in $m/\seifa_j$ points.

(2) By this freeness, each graph $\sigma$ maps injectively to $\Sigma'$, so $z\mapsto[z,\sigma(z)]$ is a chart of $\Sigma'$ at a point over $\seifx_j$ in which $\seifproj|_{\Sigma'}$ is $\orbchart{j}(z)=z^{\seifa_j}$. This is Definition~\ref{def:orbcover}(1) with $k=1$. Elsewhere the charts are pulled back by the local homeomorphism $\seifproj|_{\Sigma'}$. On overlaps both kinds are lifts of charts of $\base$, so they are smoothly compatible, and for a smooth $\Sigma'$ whose tangent planes are transverse to the fibres they give its own smooth structure. The orientation pulled back from $\base$ extends over the points over the $\seifx_j$, since $\orbchart{j}$ preserves orientation. The degree is $m$.

(3) Let $\Sigma'_1$ be a component of $\Sigma'$, with the structure of (2), and let $m_1\ge1$ be the degree of $\seifproj|_{\Sigma'_1}$. The pullback $(\seifproj|_{\Sigma'_1})^*\seif$ is a circle bundle over the closed surface $\Sigma'_1$ with Euler number $m_1\eulernumber(\seif)$ (Proposition~\ref{prop:eucover}(2)), and $y\mapsto(y,y)$ is a continuous section of it. A circle bundle over a closed surface with a continuous section has a smooth one, by approximation, so it is trivial, $\Mgp{\genus'}{0}$ with $\genus'$ the genus of $\Sigma'_1$, with Euler number $0$ (Definition~\ref{def:eu}(2), Theorem~\ref{thm:seifertclass}(5)). So $m_1\eulernumber(\seif)=0$.

For $\Sigma'$ of class $C^1$, Stokes' theorem gives (3) without Proposition~\ref{prop:eucover}: for an $S^1$-invariant connection form $\ehres$ (Lemma~\ref{lem:euler}), $0=\int_{\Sigma'}d\ehres=\int_{\Sigma'}\seifproj^*d\rotpart=m\int_\base d\rotpart=-2\pi m\,\eulernumber(\seif)$, by (2) and Lemma~\ref{lem:euler}(1).
\end{proof}

%% file: paper1/figs/fig_seifert.tex
\begin{tikzpicture}[>=Stealth,line cap=round,scale=1.1]
\fill[gray!13] (0,0) .. controls (0,1.6) and (2.2,1.8) .. (4,1.2) .. controls (5.8,1.8) and (8,1.6) .. (8,0)
  .. controls (8,-1.6) and (5.8,-1.8) .. (4,-1.2) .. controls (2.2,-1.8) and (0,-1.6) .. (0,0);
\draw[thick] (0,0) .. controls (0,1.6) and (2.2,1.8) .. (4,1.2) .. controls (5.8,1.8) and (8,1.6) .. (8,0)
  .. controls (8,-1.6) and (5.8,-1.8) .. (4,-1.2) .. controls (2.2,-1.8) and (0,-1.6) .. (0,0);
\draw (5.0,0.05) .. controls (5.4,-0.35) and (6.2,-0.35) .. (6.6,0.05);
\draw (5.2,-0.1) .. controls (5.5,0.2) and (6.1,0.2) .. (6.4,-0.1);
\node[gray!45!black] at (6.25,-0.95) {$\basezero$: $\rotpart=0$};
\foreach \c in {(2.3,-0.5),(4.0,0.3)} {
  \fill[white] \c circle (0.45);
  \draw[red!65!black,dashed] \c circle (0.45);
  \draw[red!70!black,thick] \c ++(-0.09,-0.09) -- ++(0.18,0.18);
  \draw[red!70!black,thick] \c ++(-0.09,0.09) -- ++(0.18,-0.18);
}
\node[red!65!black,left] at (1.82,-0.5) {$\seifD_1$};
\node[red!65!black,right] at (4.48,0.3) {$\seifD_2$};
\fill (0.9,0) circle (1.5pt);
\draw[thick] (0.9,0) -- (0.9,2.25);
\draw[thick] (0.9,2.65) ellipse (0.2 and 0.4);
\node[left] at (0.65,2.65) {regular fibre};
\draw[red!70!black,thick] (2.3,-0.5) -- (2.3,2.25);
\draw[red!70!black,thick] (2.3,2.65) ellipse (0.2 and 0.4);
\node[red!70!black,above] at (2.3,3.05) {$(\seifa_1,\seifb_1)$};
\draw[red!70!black,thick] (4.0,0.3) -- (4.0,2.25);
\draw[red!70!black,thick] (4.0,2.65) ellipse (0.2 and 0.4);
\node[red!70!black,above] at (4.0,3.05) {$(\seifa_2,\seifb_2)$};
\draw[red!65!black] (2.3,-0.95) -- (2.3,-1.95);
\node[red!70!black,below] at (2.3,-1.95) {$\int_{\seifD_1}d\rotpart=2\pi\seifb_1/\seifa_1$};
\draw[red!65!black] (4.26,-0.07) -- (5.75,-1.95);
\node[red!70!black,below] at (5.75,-1.95) {$\int_{\seifD_2}d\rotpart=2\pi\seifb_2/\seifa_2$};
\end{tikzpicture}

%% file: paper1/app_seifert2.tex
\subsection{Unit tangent bundles and their fibrewise covers}

The spaces of the Fuchsian solutions of Example~\ref{ex:fuchsian} are the fibrewise covers $\fibcov{N}$ of unit tangent bundles in Proposition~\ref{prop:XN}. They are defined by lifts of a cocompact Fuchsian group $\fuchs$ to the group $\HN_N$ of Proposition~\ref{prop:stab}(3).

\begin{example}[Unit tangent bundles; Jankins--Neumann \cite{JankinsNeumannLectures}]\label{ex:unittangent}
Let $\base$ be a closed oriented 2-orbifold of genus $\genus$ with cone points of orders $\seifa_1,\dots,\seifa_\nexc$, with a metric of Gauss curvature $\gausscurv$ and area form $\areaform$, and orient $\unitT\base$ by the base followed by the counterclockwise fibre.
\begin{enumerate}
\item The rotation of unit vectors is an effective, locally free circle action whose orbits are the oriented fibres (Proposition~\ref{prop:circleaction}), and the Levi-Civita connection gives an $S^1$-invariant connection form $d\theta+\rotpart$ (Lemma~\ref{lem:euler}) with $d\rotpart=-\gausscurv\,\areaform$.
\item $\eulernumber(\unitT\base)=\eulerchar^{\mathrm{orb}}(\base)$.
\item $\unitT\base=\seifmodel{\genus}{(1,2\genus-2),(\seifa_1,\seifa_1-1),\dots,(\seifa_\nexc,\seifa_\nexc-1)}$, and its local invariants (Lemma~\ref{lem:seifertlocal}) are $\seifnu_j=1$ for every $j$.
\item For a closed surface $\surf{\genus}$ of genus $\genus$, $\unitT\surf{\genus}=\Mgp{\genus}{2-2\genus}$.
\end{enumerate}
\end{example}
\begin{proof}
See \cite[Thm.~9.3]{JankinsNeumannLectures}.

(1) Write unit vectors as $\cos\theta\,e_1+\sin\theta\,e_2$ in an oriented orthonormal frame. Parallel transport is $d\theta+\rotpart=0$ with $\rotpart=\langle\nabla e_1,e_2\rangle$, so $d\theta+\rotpart$ is the $S^1$-invariant connection form, and $d\rotpart=-\gausscurv\,\areaform$ by the structure equation.

(2) By Lemma~\ref{lem:euler}(1) and Proposition~\ref{prop:gaussbonnet}(1), $-\eulernumber(\unitT\base)=\frac1{2\pi}\int_\base d\rotpart=-\frac1{2\pi}\int_\base\gausscurv\,\areaform=-\eulerchar^{\mathrm{orb}}(\base)$; see also \cite[pp.~466--467]{Scott}.

(3) The local group at a cone point of order $\seifa_j$ turns tangent vectors by $2\pi/\seifa_j$, so $\seifnu_j=1$ and $\seifb_j\equiv\seifa_j-1\pmod{\seifa_j}$ (Lemma~\ref{lem:seifertlocal}(1)). Then $\eulernumber=\eulerchar^{\mathrm{orb}}$ fixes the integral pair: $-\big(\seifb_0+\sum_j\frac{\seifa_j-1}{\seifa_j}\big)=2-2\genus-\sum_j\big(1-\frac1{\seifa_j}\big)$ if and only if $\seifb_0=2\genus-2$, and the model is determined by $\genus$, the $\seifb_j/\seifa_j\bmod1$ and $\eulernumber$ (Theorem~\ref{thm:seifertclass}(2)).

(4) With no cone points, $\seifmodel{\genus}{(1,2\genus-2)}=\Mgp{\genus}{2-2\genus}$ (Definition~\ref{def:eu}(2)).
\end{proof}

\begin{lemma}[Unit tangent bundles of hyperbolic orbifolds]\label{lem:gammapsl}
Let $\Hyp$ be the upper half plane, $z=x+iy$, with the metric $(dx^2+dy^2)/y^2$, let $\fuchs\subset\PSL$ be a cocompact Fuchsian group, and let $\base=\fuchs\backslash\Hyp$. For $z\in\Hyp$ let $\hypframe{z}=\big(\begin{smallmatrix}1&x\\0&1\end{smallmatrix}\big)\diag(y^{1/2},y^{-1/2})$, the upper triangular element of $\SL$ that maps $i$ to $z$, and let $(z,\theta)\in\Hyp\times\R/2\pi\Z$ denote the unit tangent vector at $z$ obtained by rotating the upward unit vector $y\,\partial_y$ counterclockwise by $\theta$.
\begin{enumerate}
\item The map $\PSL\to\unitT\Hyp$, $g\mapsto dg_i(\partial_y)$, is a diffeomorphism that intertwines left multiplication with the action of $\PSL$ on $\unitT\Hyp$ by differentials. Its inverse is $(z,\theta)\mapsto\pm\,\hypframe{z}\exp\big(\tfrac\theta2(\slE-\slF)\big)$, with $\slE-\slF=\big(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\big)$.
\item In the coordinates $(z,\theta)$, $\gamma=\pm\big(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\big)\in\PSL$ acts by $\gamma\cdot(z,\theta)=\big(\gamma z,\ \theta-2\arg(cz+d)\big)$.
\item The map of (1) sends the orbits of $\PSO$, acting on the right, onto the fibres of $\unitT\Hyp\to\Hyp$, and it induces a diffeomorphism $\fuchs\backslash\PSL\to\unitT\base$ of Seifert fibrations over $\base$.
\end{enumerate}
\end{lemma}
\begin{proof}
See \cite[\S4, pp.~462--467]{Scott}.

(1) $\PSL$ acts transitively on $\Hyp$ by isometries, with stabilizer $\PSO$ at $i$, and $\pm\exp(t(\slE-\slF))$ has derivative $e^{2it}$ at $i$, so $\PSO$ acts simply transitively on $\unitT_i\Hyp$. Hence $g\mapsto dg_i(\partial_y)$ is an equivariant bijection of homogeneous spaces, a diffeomorphism. For the inverse, $\hypframe{z}$ is $z'\mapsto x+yz'$, with derivative $y$, so $\hypframe{z}\exp(\frac\theta2(\slE-\slF))$ sends $\partial_y$ at $i$ to $y\,e^{i\theta}\partial_y$ at $z$, which is $(z,\theta)$.

(2) We have $\gamma'(z)=(cz+d)^{-2}$, so tangent vectors turn by $-2\arg(cz+d)$, and unit vectors stay unit since $\operatorname{Im}\gamma z=\operatorname{Im}z/|cz+d|^2$.

(3) For $k\in\PSO$, $d(gk)_i(\partial_y)=dg_i(dk_i\,\partial_y)$, so the right $\PSO$-orbits are the fibres, turned counterclockwise. $\fuchs$ acts freely on $\PSL$ on the left, $\unitT\base=\fuchs\backslash\unitT\Hyp$ is the orbifold unit tangent bundle (Definition~\ref{def:orbbundle}(2)), and the base map is $\fuchs\backslash\Hyp=\base$.
\end{proof}

\begin{lemma}[Lifting representations; (3) Goldman \cite{Goldman88}, (4) Hitchin \cite{Hitchin87}]\label{lem:lifting}
Let $\grpG$ be a group, $\psrep:\grpG\to\PSL$ a homomorphism and $N\ge1$. With the translations $\rtil_\vartheta$ of Definition~\ref{def:monodromy}(3) and the group $\HN_N$ of Proposition~\ref{prop:stab}(3), the maps $\Gcov\to\PSL$ and $\HN_N\to\PSL$ are central extensions with kernels $\Z=\langle\rtil_\pi\rangle$ and $\Z_N=\langle\rtil_\pi\rangle/\langle\rtil_{N\pi}\rangle$ (Proposition~\ref{prop:stab}(3)(a),(d)). Let $\eulerclass{\psrep}\in H^2(\grpG;\Z)$ be the pullback by $\psrep$ of the class of the first extension.
\begin{enumerate}
\item $\psrep$ lifts to a homomorphism $\grpG\to\Gcov$ if and only if $\eulerclass{\psrep}=0$, and the lifts then form a torsor under $\Hom(\grpG,\Z)$.
\item $\psrep$ lifts to $\HN_N$ if and only if the reduction of $\eulerclass{\psrep}$ modulo $N$ vanishes in $H^2(\grpG;\Z_N)$, and the lifts then form a torsor under $\Hom(\grpG,\Z_N)$, acting through the centre $\Z_N$ of $\HN_N$.
\item For $\grpG=\pi_1\surf{\genus}$ with $\genus\ge1$, $\psrep$ lifts to $\HN_N$ if and only if $N$ divides its Euler number $\eulernumber(\psrep)$ (Definition~\ref{def:euorbrep}).
\item For $\genus\ge2$, the lifts of a discrete faithful representation $\pi_1\surf{\genus}\to\PSL$ to $\HN_2\cong\SL$ correspond bijectively to the spin structures of $\surf{\genus}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Pulling back $1\to\langle\rtil_\pi\rangle\to\Gcov\to\PSL\to1$ by $\psrep$ gives a central extension of $\grpG$ by $\Z$ with class $\eulerclass{\psrep}$. Lifts of $\psrep$ are its splittings: they exist if and only if the class vanishes \cite[Thm.~IV.3.12]{Brown82}, and two differ by a homomorphism $\grpG\to\Z$.

(2) $\HN_N=\Gcov/\langle\rtil_{N\pi}\rangle$ (Proposition~\ref{prop:stab}(3)(a)), so its extension is the pushout of the first along $\Z\to\Z_N$, with class $\eulerclass{\psrep}\bmod N$. Then argue as in (1), with $\Hom(\grpG,\Z_N)$ acting through the centre (Proposition~\ref{prop:stab}(3)(d)).

(3) $\surf{\genus}$ is aspherical for $\genus\ge1$, so $H^2(\pi_1\surf{\genus};\Z)=H^2(\surf{\genus};\Z)\cong\Z$, and reduction modulo $N$ is $\Z\to\Z_N$. Moreover $\eulerclass{\psrep}[\surf{\genus}]=\pm\eulernumber(\psrep)$, since the Euler class of the suspension (Definition~\ref{def:euorbrep}(1),(3)) is the pullback of the extension class \cite[p.~568]{Goldman88}, with \cite[Thm.~IV.3.12]{Brown82}. For lifts to $\HN_N$ see also \cite[\S10.4, p.~604]{Goldman88}.

(4) The image is a cocompact Fuchsian group $\fuchs$ with $\fuchs\backslash\Hyp$ a closed surface of genus $\genus$, and the lifts of $\psrep$ to $\HN_2=\SL$ (Proposition~\ref{prop:stab}(3)(f)) are the lifts of $\fuchs$. Let $\tilde\fuchs$ be the preimage of $\fuchs$ in $\Gcov$, so that $\pi_1(\unitT(\fuchs\backslash\Hyp))=\tilde\fuchs$, with fibre class $\rtil_\pi$ (Lemma~\ref{lem:gammapsl}(3)). A spin structure is an index-two subgroup $\tilde\fuchs_2\subset\tilde\fuchs$ with $\rtil_\pi\notin\tilde\fuchs_2$. Then $\rtil_{2\pi}\in\tilde\fuchs_2$, and $\tilde\fuchs_2/\langle\rtil_{2\pi}\rangle\subset\SL$ maps isomorphically onto $\fuchs$, a lift. Every lift arises from exactly one such $\tilde\fuchs_2$, its preimage. Compare \cite[Ex.~(1.5), \S11]{Hitchin87}, where the lift is built from a choice of spinor bundle.
\end{proof}

\begin{proposition}[Fibrewise covers of unit tangent bundles]\label{prop:XN}
Let $\fuchs$, $\base=\fuchs\backslash\Hyp$ and the coordinates $(z,\theta)$ be as in Lemma~\ref{lem:gammapsl}, let $N\ge1$, and let $\HN_N$ be as in Lemma~\ref{lem:lifting}.
\begin{enumerate}
\item The action of $\PSL$ on $\unitT\Hyp=\Hyp\times\R/2\pi\Z$ by differentials lifts, along the $N$-fold covering $(z,\theta)\mapsto(z,N\theta)$, to an action of $\HN_N$ on $\Hyp\times\R/2\pi\Z$. This action commutes with the circle action $\theta\mapsto\theta+t$, and the centre $\Z_N$ of $\HN_N$ acts by the rotations $\theta\mapsto\theta+2\pi k/N$.
\item Let $\fuchs_N\subset\HN_N$ be a subgroup that $\HN_N\to\PSL$ maps isomorphically onto $\fuchs$ (a lift of $\fuchs$). Then $\fuchs_N$ acts freely, and $\fibcov{N}=\fuchs_N\backslash(\Hyp\times\R/2\pi\Z)$, fibred by the images of the circles $\{z\}\times\R/2\pi\Z$ and oriented by the base followed by the fibre, is a Seifert fibration over $\base$.
\item $(z,\theta)\mapsto(z,N\theta)$ induces a fibrewise $N$-fold cyclic cover $\fibcov{N}\to\unitT\base$. It is the quotient of $\fibcov{N}$ by the subgroup $\Z_N$ of the circle action induced by $\theta\mapsto\theta+t$, and $\eulernumber(\fibcov{N})=\eulerchar^{\mathrm{orb}}(\base)/N$.
\item The lifts $\fuchs_N$, when they exist, form a torsor under $\Hom(\fuchs,\Z_N)$ (Lemma~\ref{lem:lifting}(2)). Distinct lifts give inequivalent covers $\fibcov{N}\to\unitT\base$ in (3), and isomorphic Seifert fibrations $\fibcov{N}$. When a lift exists, $N$ is prime to every $\seifa_j$, and the local invariants of $\fibcov{N}$ (Lemma~\ref{lem:seifertlocal}) are $\seifnu_j\equiv N^{-1}\pmod{\seifa_j}$. If $\base$ has genus $0$ and the $\seifa_j$ are pairwise coprime, a lift exists if and only if $N$ divides the integer $\nteich$ of Proposition~\ref{prop:brieskornXN}.
\item If $\base=\surf{\genus}$ is a closed surface of genus $\genus\ge2$, then $\fuchs$ lifts to $\HN_N$ if and only if $N$ divides $2\genus-2$, and every $\fibcov{N}$ is $\Mgp{\genus}{(2-2\genus)/N}$.
\item For $\base=\surf{\genus}$ and $N=2$ the lifts correspond to the spin structures of $\surf{\genus}$, and $\fibcov{2}=\Mgp{\genus}{1-\genus}$ is the spin bundle, the fibrewise double cover of $\unitT\surf{\genus}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) $\unitT\Hyp\cong\PSL$ (Lemma~\ref{lem:gammapsl}(1)), so $(z,\theta)\mapsto(z,N\theta)$ is the connected $N$-fold cover of $\PSL$, which is $\HN_N$ (Proposition~\ref{prop:stab}(3)(b)), and $\HN_N$ acts by left multiplication, simply transitively. The circle action is right multiplication by the preimage of $\PSO$ (Lemma~\ref{lem:gammapsl}(3), Proposition~\ref{prop:stab}(3)(e)), so it commutes with $\HN_N$. The centre covers the identity of $\unitT\Hyp$, so it acts by the deck rotations $\theta\mapsto\theta+2\pi k/N$.

(2) $\fuchs_N$ is discrete and acts on $\HN_N$ by left multiplication, freely and properly discontinuously, with compact quotient. The circle action descends to $\fibcov{N}$. It is effective, and its isotropy is trivial except at the fibres over fixed points of elliptic elements. By Proposition~\ref{prop:circleaction}(1), $\fibcov{N}\to\fuchs\backslash\Hyp=\base$ is a Seifert fibration.

The stabilizer in $\fuchs$ of a point $z_j$ over $\seifx_j$ is cyclic of order $\seifa_j$ (Proposition~\ref{prop:orbcover}(2), Theorem~\ref{thm:uniformization}(2)), generated by the counterclockwise rotation by $2\pi/\seifa_j$ about $z_j$, which turns $\unitT_{z_j}\Hyp$ by $2\pi/\seifa_j$ (Lemma~\ref{lem:gammapsl}(2)). Its lifts to $\HN_N$ are the conjugates of $\rtil_{\pi/\seifa_j+k\pi}$, $k\in\Z$, since $\rtil_\vartheta$ turns $\unitT_i\Hyp$ by $2\vartheta$ (Lemma~\ref{lem:gammapsl}(1)), and they turn the fibre over $z_j$ by $2\pi(1+k\seifa_j)/(N\seifa_j)$. The $\seifa_j$-th power of such a lift is the central element $\rtil_{(1+k\seifa_j)\pi}$, which acts by $\theta\mapsto\theta+2\pi(1+k\seifa_j)/N$ and is trivial in $\HN_N$ if and only if $N\mid1+k\seifa_j$. The lift in $\fuchs_N\cong\fuchs$ has order $\seifa_j$, so $N\mid1+k\seifa_j$. Hence $\gcd(N,\seifa_j)=1$, and the divisibility $N\mid1+k\seifa_j$ determines $k$ modulo $N$. Put $\seifnu:=(1+k\seifa_j)/N$, so that $\seifnu\equiv N^{-1}\pmod{\seifa_j}$. In the Poincar\'e disc model centred at $z_j$, with angles of unit vectors measured from the real direction, the rotation multiplies points by $e^{2\pi i/\seifa_j}$ and adds $2\pi/\seifa_j$ to angles. Its lift in $\fuchs_N$ multiplies points by $e^{2\pi i/\seifa_j}$ and adds $2\pi\seifnu/\seifa_j$ to the angle coordinate of the $N$-fold cover, one $N$-th of the disc angle. This is the fibred solid torus $\fibtorus{\seifa_j}{\seifnu}$ of Definition~\ref{def:seifertfib}, with the orientations of (2). So the isotropy is $\Z_{\seifa_j}$ and $\seifnu_j\equiv\seifnu\equiv N^{-1}$ (Lemma~\ref{lem:seifertlocal}(1)).

(3) $(z,\theta)\mapsto(z,N\theta)$ is equivariant along $\HN_N\to\PSL$, so it induces $\fibcov{N}\to\fuchs\backslash\unitT\Hyp=\unitT\base$ (Lemma~\ref{lem:gammapsl}(3)), whose fibres are the $\Z_N$-orbits, since the preimage of $\fuchs$ in $\HN_N$ is $\fuchs_N\times\Z_N$. $\Z_N$ acts freely on $\fuchs_N\backslash\HN_N$, since a central element that fixes a coset $\fuchs_Nh$ lies in $\fuchs_N\cap\Z_N$, which is trivial as $\fuchs_N\to\fuchs$ is injective. So the cover is fibrewise $N$-fold, and $\eulernumber(\fibcov{N})=\eulerchar^{\mathrm{orb}}(\base)/N$ (Proposition~\ref{prop:eucover}(3), Example~\ref{ex:unittangent}(2)).

(4) A lift is a homomorphism $\fuchs\to\HN_N$ over the inclusion, which gives the torsor by Lemma~\ref{lem:lifting}(2). Every lift gives a Seifert fibration over the same $\base$ with $\seifnu_j\equiv N^{-1}$, by the computation in (2), and with $\eulernumber=\eulerchar^{\mathrm{orb}}(\base)/N$, by (3), hence isomorphic $\fibcov{N}$ (Theorem~\ref{thm:seifertclass}(1),(2)). Let $\tilde\fuchs\subset\Gcov$ be the preimage of $\fuchs$, so that $\unitT\base=\tilde\fuchs\backslash\Gcov$ and $\pi_1(\unitT\base)=\tilde\fuchs$, with fibre class $\rtil_\pi$ (Lemma~\ref{lem:gammapsl}(3)). Distinct lifts are distinct subgroups, so their preimages $\tilde\fuchs_N\subset\tilde\fuchs$ are distinct. Each preimage is normal in $\tilde\fuchs=\tilde\fuchs_N\langle\rtil_\pi\rangle$, since $\rtil_\pi$ is central, so they are not conjugate, and the covers $\fibcov{N}=\tilde\fuchs_N\backslash\Gcov\to\unitT\base$ are inequivalent. For $\genus=0$ a lift is unique if it exists, since $H_1(\fuchs)$ is a quotient of $\bigoplus_j\Z_{\seifa_j}$ and $\gcd(N,\seifa_j)=1$, so that $\Hom(\fuchs,\Z_N)=0$.

The last sentence of (4) is Proposition~\ref{prop:brieskornXN}(6). In general the condition $\gcd(N,\seifa_j)=1$ for every $j$ is necessary but not sufficient, since $\seifb_0$ must be an integer. For the $(2,3,7)$ triangle group and $N=5$, a Seifert fibration over $\orbsphere{2,3,7}$ with $\seifnu_j\equiv5^{-1}$ and $\eulernumber=\eulerchar^{\mathrm{orb}}/5=-\frac1{210}$ would need $\seifb_0=-\frac75$, so $\fuchs$ does not lift to $\HN_5$. For $\genus=2$, $\seifa=(5,7)$ and $N=3$ the same computation gives $\seifb_0=\frac13$.

(5)--(6) Let $\tilde\fuchs=\pi_1(\unitT\surf{\genus})$ be as in the proof of (4). The preimage $\tilde\fuchs_N\subset\tilde\fuchs$ of a lift $\fuchs_N$ satisfies $\tilde\fuchs_N\langle\rtil_\pi\rangle=\tilde\fuchs$ and $\tilde\fuchs_N\cap\langle\rtil_\pi\rangle=\langle\rtil_{N\pi}\rangle$, so it is the kernel of a homomorphism $\tilde\fuchs\to\Z_N$ that maps $\rtil_\pi$ to a generator. Conversely, the kernel of such a homomorphism contains $\rtil_{N\pi}$, and its image in $\HN_N$ is a lift (Proposition~\ref{prop:stab}(3)(a)). Such homomorphisms factor through $H_1(\unitT\surf{\genus};\Z)=\Z^{2\genus}\oplus\langle\rtil_\pi\rangle$, in which $\rtil_\pi$ has order $2\genus-2$: in the model $\seifmodel{\genus}{(1,2\genus-2)}$ of Example~\ref{ex:unittangent}(4), the relations in the proof of Proposition~\ref{prop:H1} are $\seifsec_1=0$ and $\seifsec_1+(2\genus-2)\seiffib=0$. So they exist if and only if $N$ divides $2\genus-2$. There are no exceptional fibres and $\eulernumber=(2-2\genus)/N$, so $\fibcov{N}=\Mgp{\genus}{(2-2\genus)/N}$ (Theorem~\ref{thm:seifertclass}(5)). For $N=2$, use Lemma~\ref{lem:lifting}(4). The spin bundle of a spin structure is its fibrewise double cover of $\unitT\surf{\genus}$, which is (3).
\end{proof}

\subsection{Fundamental group, homology, geometry}

The statements of this subsection are classical and are cited from \cite{JankinsNeumannLectures} and \cite{Scott}. Where the derivation from Lemma~\ref{lem:pi1} and Theorem~\ref{thm:seifertclass} is short, the proofs give it.

\begin{lemma}[Fundamental groups; Jankins--Neumann \cite{JankinsNeumannLectures}, Scott \cite{Scott}]\label{lem:pi1}
Let $\seif=\seifmodel{\genus}{(\seifa_1,\seifb_1),\allowbreak\dots,\allowbreak(\seifa_\nexc,\seifb_\nexc)}$ (Definition~\ref{def:seifert}) and $\basept\in\basezero$. Let $\gena{1},\genb{1},\allowbreak\dots,\allowbreak\gena{\genus},\genb{\genus},\allowbreak\coneloop{1},\allowbreak\dots,\allowbreak\coneloop{\nexc}$ be the loops of Lemma~\ref{lem:pi1orb}, which satisfy $\prod_i[\gena{i},\genb{i}]\,\coneloop{1}\cdots\coneloop{\nexc}=1$ in $\pi_1(\basezero,\basept)$. Write the same letters for their lifts to the section $\basezero\times\{0\}$, and let $\seiffib$ be the class of a regular fibre.
\begin{enumerate}
\item $\pi_1(\seif)=\big\langle\gena{i},\genb{i},\seifsec_j,\seiffib\ \big|\ \seiffib\ \text{central},\ \prod_{i=1}^\genus[\gena{i},\genb{i}]\,\seifsec_1\cdots\seifsec_\nexc=1,\ \seifsec_j^{\seifa_j}\seiffib^{\seifb_j}=1\ (1\le j\le\nexc)\big\rangle$.
\item The projection induces a central extension $1\to\langle\seiffib\rangle\to\pi_1(\seif)\to\piorb{\base,\basept}\to1$.
\item Let $\core{j}$ be the generator of $\pi_1(\solid{j})\cong\Z$ represented by the core of the solid torus $\solid{j}$, oriented as a fibre. The inclusion $\partial\solid{j}\to\solid{j}$ maps the fibre $\seiffib\subset\partial\solid{j}$ to $\core{j}^{\seifa_j}$ and the section curve $\seifsec_j=\partial\seifD_j\times\{0\}$ to $\core{j}^{-\seifb_j}$.
\end{enumerate}
\end{lemma}
\begin{proof}
See \cite[Thm.~6.1, Cor.~6.3]{JankinsNeumannLectures} and \cite[Lem.~3.2]{Scott}.

(1) By van Kampen, $\pi_1(\basezero\times S^1)=\pi_1(\basezero)\times\langle\seiffib\rangle$, with
\[
\pi_1(\basezero)=\Big\langle\gena{i},\genb{i},\seifsec_j\ \Big|\ \prod_i[\gena{i},\genb{i}]\,\seifsec_1\cdots\seifsec_\nexc=1\Big\rangle .
\]
Gluing $\solid{j}$ kills its meridian $\seifa_j\seifsec_j+\seifb_j\seiffib$ (Definition~\ref{def:seifert}), that is, imposes $\seifsec_j^{\seifa_j}\seiffib^{\seifb_j}=1$.

(2) The quotient by the central subgroup $\langle\seiffib\rangle$ is the presentation of Lemma~\ref{lem:pi1orb}.

(3) $H_1(\partial\solid{j})\to H_1(\solid{j})=\Z\core{j}$ is onto, with kernel spanned by the meridian $\seifa_j\seifsec_j+\seifb_j\seiffib$. Since $\gcd(\seifa_j,\seifb_j)=1$, $(\seifsec_j,\seiffib)\mapsto\pm(-\seifb_j,\seifa_j)$. The sign is $+$, since a regular fibre near the core winds $\seifa_j$ times around it in the direction of the fibres (Lemma~\ref{lem:seifertlocal}(1)).
\end{proof}

\begin{proposition}[First homology; Jankins--Neumann \cite{JankinsNeumannLectures}]\label{prop:H1}
Let $\seif=\seifmodel{\genus}{(\seifa_1,\seifb_1),\allowbreak\dots,\allowbreak(\seifa_\nexc,\seifb_\nexc)}$, with $\seiffib$ and $\seifsec_j$ as in Lemma~\ref{lem:pi1}.
\begin{enumerate}
\item $H_1(\seif;\Z)\cong\Z^{2\genus}\oplus A$, where $A$ is the subgroup generated by the images of $\seifsec_1,\dots,\seifsec_\nexc$ and $\seiffib$.
\item If $\eulernumber(\seif)\neq0$, then $A$ is finite of order $|\eulernumber(\seif)|\,\seifa_1\cdots\seifa_\nexc$, and $\seiffib$ has finite order in $H_1(\seif;\Z)$.
\item If $\eulernumber(\seif)=0$, then $A$ has rank one, and $\seiffib$ has infinite order in $H_1(\seif;\Z)$.
\item $H_1(\seif;\Z)$ has rank $2\genus+1$ if $\eulernumber(\seif)=0$, and rank $2\genus$ otherwise.
\end{enumerate}
\end{proposition}
\begin{proof}
See \cite[Cor.~6.2]{JankinsNeumannLectures}. Abelianize Lemma~\ref{lem:pi1}(1). The $\gena{i},\genb{i}$ span a free summand $\Z^{2\genus}$, and $A$ is presented by $\sum_j\seifsec_j=0$ and $\seifa_j\seifsec_j+\seifb_j\seiffib=0$, a square matrix of size $\nexc+1$ with determinant $\pm\seifa_1\cdots\seifa_\nexc\,\eulernumber(\seif)$ (expand along the first row).

(2) If the determinant is nonzero, $A$ is finite, of order the absolute value of the determinant.

(3) If the determinant is zero, the last $\nexc$ rows are independent, so $A$ has rank one, and $A/\langle\seiffib\rangle=\big(\bigoplus_j\Z_{\seifa_j}\big)/\langle\sum_j\seifsec_j\rangle$ is finite, so $\seiffib$ has infinite order.

(4) This follows from (1)--(3).
\end{proof}

\begin{proposition}[Seifert homology spheres; Jankins--Neumann \cite{JankinsNeumannLectures}]\label{prop:homologysphere}
Let $\seif$ be a Seifert fibration over a base of genus $\genus$ whose exceptional fibres have orders $\seifa_1,\dots,\seifa_\nexc\ge2$ (Definition~\ref{def:seifert}), and let $\seifL=\seifa_1\cdots\seifa_\nexc$.
\begin{enumerate}
\item $\seif$ is an integral homology sphere if and only if $\genus=0$, the $\seifa_j$ are pairwise coprime, and $|\eulernumber(\seif)|\,\seifL=1$.
\item For pairwise coprime $\seifa_1,\dots,\seifa_\nexc\ge2$ and each sign $\pm$, there is, up to isomorphism of oriented Seifert fibrations, exactly one Seifert fibration over $\orbsphere{\seifa_1,\dots,\seifa_\nexc}$ whose total space is an integral homology sphere and whose Euler number is $\pm1/\seifL$.
\item For the Euler number $-1/\seifL$ its normal form is $\seifmodel{0}{(1,\seifb_0),(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$, where $0<\seifb_j<\seifa_j$ is determined by $\seifb_j\seifL/\seifa_j\equiv1\pmod{\seifa_j}$ and $\seifb_0=\big(1-\sum_j\seifb_j\seifL/\seifa_j\big)/\seifL$.
\item The fibration with Euler number $1/\seifL$ is the one with Euler number $-1/\seifL$ with its orientation reversed.
\end{enumerate}
\end{proposition}
\begin{proof}
This is \cite[Thm.~6.4]{JankinsNeumannLectures}; see also \cite[pp.~36--37]{JankinsNeumannLectures}.

(1) $H_1=\Z^{2\genus}\oplus A$ (Proposition~\ref{prop:H1}) vanishes if and only if $\genus=0$, $\eulernumber\neq0$ and $|\eulernumber|\seifL=1$. If a prime $p$ divides two of the $\seifa_j$, it divides $\seifL$ and every $\seifL/\seifa_j$, hence also $\seifL\,\eulernumber=-(\seifb_0\seifL+\sum_j\seifb_j\seifL/\seifa_j)$, so $|\eulernumber|\seifL=1$ forces pairwise coprime orders.

(2)--(3) Over $\orbsphere{\seifa_1,\dots,\seifa_\nexc}$ a fibration is determined by $\eulernumber$ and the $\seifb_j\bmod\seifa_j$ (Theorem~\ref{thm:seifertclass}(2)). The equation $\eulernumber=\pm1/\seifL$ reads $\seifb_0\seifL+\sum_j\seifb_j\seifL/\seifa_j=\mp1$. Modulo $\seifa_j$ it reads $\seifb_j\seifL/\seifa_j\equiv\mp1$, which determines $\seifb_j$ modulo $\seifa_j$, since $\seifL/\seifa_j$ is invertible modulo $\seifa_j$. For $0<\seifb_j<\seifa_j$ the equation then determines $\seifb_0$. For existence, these congruences give $\sum_j\seifb_j\seifL/\seifa_j\equiv\mp1\pmod{\seifL}$ by the Chinese remainder theorem, so $\seifb_0\in\Z$. For $\eulernumber=-1/\seifL$ this gives (3).

(4) This follows from Proposition~\ref{prop:orientationreversal}(1), which gives $\eulernumber(-\seif)=-\eulernumber(\seif)$, and the uniqueness in (2).
\end{proof}

\begin{lemma}[Universal covers and asphericity; Scott \cite{Scott}]\label{lem:aspherical}
Let $\seif\to\base$ be a closed Seifert fibration over an orientable base, with $\seiffib$ the class of a regular fibre.
\begin{enumerate}
\item The universal cover of $\seif$ is $S^3$, $S^2\times\R$ or $\R^3$.
\item $\pi_1(\seif)$ is finite if and only if $\eulernumber(\seif)\neq0$ and $\eulerchar^{\mathrm{orb}}(\base)>0$.
\item If $\piorb{\base}$ is infinite, then the universal cover of $\seif$ is $\R^3$, $\seif$ is aspherical, $\seiffib$ has infinite order in $\pi_1(\seif)$, and $H^k(\pi_1(\seif);\Z)=H^k(\seif;\Z)$ for every $k$.
\end{enumerate}
\end{lemma}
\begin{proof}
See \cite[Lem.~3.1, pp.~431--432]{Scott}.

(1) For a good base the universal cover of $\seif$ fibres over the universal orbifold cover $S^2$, $\Eucl{2}$ or $\Hyp$ (Theorem~\ref{thm:uniformization}(1)), with fibre $\R$ or $S^1$. Over the bad bases (Theorem~\ref{thm:badorbifolds}(1)) $\seif$ is a lens space, see (2).

(2) Over a good base, the universal cover is compact if and only if it is a circle bundle over $S^2$ with total space $S^3$, that is, if and only if $\eulerchar^{\mathrm{orb}}>0$ and $\eulernumber\neq0$ \cite[Lem.~3.1, p.~431, Thm.~5.3(ii), and the table on p.~478]{Scott}. Over a bad base, $\eulerchar^{\mathrm{orb}}>0$, and $\eulernumber\neq0$ \cite[p.~438]{Scott}, since the fractional parts of $\seifb_1/\seifa_1$ and $\seifb_2/\seifa_2$ cannot add up to an integer when $\seifa_1\neq\seifa_2$. There $\seif$ is a union of two fibred solid tori, hence a lens space. Its fundamental group is a quotient of that of one solid torus, hence cyclic, and it has finite order $|\eulernumber|\prod_j\seifa_j$ (Proposition~\ref{prop:H1}(2)).

(3) If $\piorb{\base}$ is infinite, then $\eulerchar^{\mathrm{orb}}(\base)\le0$ and $\base$ is good (Theorem~\ref{thm:badorbifolds}(3),(4)). So its universal orbifold cover $\baseuniv$ is $\Eucl{2}$ or $\Hyp$ (Theorem~\ref{thm:uniformization}(1)), which is contractible. The fibre product $\baseuniv\times_\base\seif$, formed in the orbifold charts as in Proposition~\ref{prop:eucover}(2), is a covering space of $\seif$: over a chart $\tilde\seifD_j\to\seifD_j$ it is the quotient map $\tilde\seifD_j\times S^1\to(\tilde\seifD_j\times S^1)/\Z_{\seifa_j}$ of Lemma~\ref{lem:seifertlocal}(1). It is a principal $S^1$-bundle over the contractible $\baseuniv$, hence $\baseuniv\times S^1$, and the fibre generates its fundamental group $\Z$. A covering map is injective on $\pi_1$, so $\seiffib$ has infinite order in $\pi_1(\seif)$ (compare \cite[Lem.~3.2]{Scott}), and the universal cover of $\seif$ is $\baseuniv\times\R\cong\R^3$. Then $\seif$ is a $K(\pi_1(\seif),1)$, which gives the statement on cohomology.
\end{proof}

\begin{proposition}[Geometries; Scott \cite{Scott}, Neumann \cite{JankinsNeumannLectures}]\label{prop:geometry}
Let $\seif\to\base$ be a closed Seifert fibration over an orientable base.
\begin{enumerate}
\item If $\eulernumber(\seif)=0$, the geometry of $\seif$ is $S^2\times\R$, $\Eucl{3}$ or $\Hyp\times\R$ according as $\eulerchar^{\mathrm{orb}}(\base)>0$, $=0$ or $<0$.
\item If $\eulernumber(\seif)\neq0$, the geometry of $\seif$ is $S^3$, $\Nil$ or $\Gcov$ according as $\eulerchar^{\mathrm{orb}}(\base)>0$, $=0$ or $<0$.
\end{enumerate}
\end{proposition}
\begin{proof}
See \cite[Thm.~5.3(ii) and the table on pp.~477--478]{Scott} and Neumann's appendix to \cite{JankinsNeumannLectures}, p.~A13.
\end{proof}
Table~\ref{tab:geometry} lists the six geometries, with examples.

\begin{table}[htb]\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{llll}\toprule
 & $\eulerchar^{\mathrm{orb}}>0$ & $\eulerchar^{\mathrm{orb}}=0$ & $\eulerchar^{\mathrm{orb}}<0$\\\midrule
$\eulernumber=0$ & $S^2\times\R$ & $\Eucl{3}$ & $\Hyp\times\R$\\
example & $S^2\times S^1$ & $T^3$ & $\surf{\genus}\times S^1$\\\midrule
$\eulernumber\neq0$ & $S^3$ & $\Nil$ & $\Gcov$\\
examples & $S^3=\Mgp{0}{-1}$, $\pm\brieskorn(2,3,5)$ & $\Mgp{1}{p}$ & $\unitT\surf{2}$, $\brieskorn(2,3,7)$\\\bottomrule
\end{tabular}
\caption{The geometries of Proposition~\ref{prop:geometry}, with examples ($\genus\ge2$ and $p\neq0$).}
\label{tab:geometry}
\end{table}

\begin{proposition}[Uniqueness of the Seifert fibration; Jankins--Neumann \cite{JankinsNeumannLectures}]\label{prop:uniqueness}
Let $\seif$ be a closed oriented 3-manifold with a Seifert fibration over an orientable base orbifold with $\eulernumber\neq0$. If $\seif$ is not a lens space ($S^3$ included), then every Seifert fibration of $\seif$ over an orientable base orbifold is isomorphic to this one by a fibre-preserving diffeomorphism of $\seif$.
\end{proposition}
\begin{proof}
See \cite[Thm.~5.1(1),(2)]{JankinsNeumannLectures} and \cite[Thm.~3.8, p.~439, and p.~456]{Scott}. Lens spaces, $S^3$ included, are excluded because they have infinitely many fibrations \cite[\S4]{JankinsNeumannLectures}.
\end{proof}

\begin{example}[Lens spaces and Nil manifolds; (1), (2) Jankins--Neumann \cite{JankinsNeumannLectures}, (4) Scott \cite{Scott}]\label{ex:lensnil}
\leavevmode
\begin{enumerate}
\item $\seifmodel{0}{(\seifa_1,\seifb_1),(\seifa_2,\seifb_2)}$ with $\eulernumber\neq0$ is a lens space ($S^3$ included), with $|H_1|=|\seifa_1\seifb_2+\seifa_2\seifb_1|$. Every lens space arises in this way, and in infinitely many ways.
\item $\lens{p}{q}$ and $\lens{p}{q'}$ are diffeomorphic by an orientation-preserving diffeomorphism if and only if $q'\equiv q^{\pm1}\pmod p$, and $-\lens{p}{q}=\lens{p}{-q}$.
\item $\unitT S^2=\Mgp{0}{2}=\R P^3$, and $\Mgp{0}{1}$, which is $S^3$, is its fibrewise double cover.
\item For $p\neq0$, $\Mgp{1}{p}$ has $\eulerchar^{\mathrm{orb}}=0$, $\eulernumber=p$ and $\Nil$ geometry.
\end{enumerate}
\end{example}
\begin{proof}
(1) $|H_1|=|\eulernumber|\seifa_1\seifa_2=|\seifa_1\seifb_2+\seifa_2\seifb_1|$ (Proposition~\ref{prop:H1}(2)). The base is two discs, so $\seif$ is two fibred solid tori glued along their boundary, a lens space. Every lens space arises, in infinitely many ways \cite[\S4, Thms.~4.2--4.4]{JankinsNeumannLectures}.

(2) See \cite[\S4, properties 1--7]{JankinsNeumannLectures}. Complex conjugation of $z_2$ reverses the orientation of $S^3$ and maps $\lens{p}{q}$ to $\lens{p}{-q}$.

(3) We have $\unitT S^2=\Mgp{0}{2}$ (Example~\ref{ex:unittangent}(4)) and $\Mgp{0}{2}=-\lens{2}{1}$ (Proposition~\ref{prop:signanchors}(4)), and $-\lens{2}{1}=\lens{2}{-1}=\lens{2}{1}=\R P^3$ by (2). Further, $\Mgp{0}{1}=-\Mgp{0}{-1}$ (Proposition~\ref{prop:orientationreversal}(1)) is $S^3$ with the Hopf fibres reversed, and $\Mgp{0}{1}/(\Z_2)=\seifmodel{0}{(1,-2)}=\Mgp{0}{2}$, a free quotient (Proposition~\ref{prop:fibrequotient}(2),(3)).

(4) $\eulerchar^{\mathrm{orb}}=\eulerchar(T^2)=0$, $\eulernumber(\Mgp{1}{p})=p$ (Definition~\ref{def:eu}(2)), and the geometry is $\Nil$ by Proposition~\ref{prop:geometry}(2); see \cite[Thm.~5.3]{Scott}.
\end{proof}

\begin{remark}[Seifert volume; Neumann \cite{JankinsNeumannLectures}]\label{rem:seifertvolumeformula}
If $\eulernumber(\seif)\neq0$ and $\eulerchar^{\mathrm{orb}}(\base)<0$, then $\seif$ has $\Gcov$ geometry (Proposition~\ref{prop:geometry}), and its volume, for the metric normalized as in Neumann's appendix to Jankins--Neumann \cite[p.~A14, Rem.~4]{JankinsNeumannLectures}, is $4\pi^2\eulerchar^{\mathrm{orb}}(\base)^2/|\eulernumber(\seif)|$.
\end{remark}
\begin{proof}
The formula is \cite[p.~A14, Rem.~4]{JankinsNeumannLectures}. For $\unitT\base=\fuchs\backslash\PSL$, with $\eulernumber=\eulerchar^{\mathrm{orb}}$, it gives $4\pi^2|\eulerchar^{\mathrm{orb}}|=2\pi\cdot\operatorname{area}(\base)$ (Proposition~\ref{prop:gaussbonnet}(2)), the volume for fibres of length $2\pi$. For the $N$-fold cover $\fibcov{N}$, with $\eulernumber=\eulerchar^{\mathrm{orb}}/N$ (Proposition~\ref{prop:XN}(3)), it gives $N$ times this volume.
\end{proof}

\subsection{Brieskorn spheres and Seifert homology spheres}

\begin{proposition}[Links of Brieskorn complete intersections; Jankins--Neumann \cite{JankinsNeumannLectures}, Neumann \cite{Neumann77}, Milnor \cite{Milnor75}]\label{prop:links}
Let $\nexc\ge3$, let $\seifa_1,\dots,\seifa_\nexc\ge2$ be pairwise coprime, and let $\seifL=\seifa_1\cdots\seifa_\nexc$.
\begin{enumerate}
\item For a generic complex $(\nexc-2)\times\nexc$ matrix $(a_{ik})$, let $V=\{z\in\C^\nexc:\sum_ka_{ik}z_k^{\seifa_k}=0,\ 1\le i\le\nexc-2\}$. Its link $\brieskorn(\seifa_1,\dots,\seifa_\nexc)=V\cap S^{2\nexc-1}$, oriented as the link of the singularity of $V$ at $0$, is an integral homology sphere. For $\nexc=3$ it is $\{z_1^{\seifa_1}+z_2^{\seifa_2}+z_3^{\seifa_3}=0\}\cap S^5$.
\item The action $t\cdot z=(t^{\seifL/\seifa_1}z_1,\dots,t^{\seifL/\seifa_\nexc}z_\nexc)$ of $\C^*$ preserves $V$, and its restriction to $S^1\subset\C^*$ makes $\brieskorn(\seifa_1,\dots,\seifa_\nexc)$ a Seifert fibration over $\orbsphere{\seifa_1,\dots,\seifa_\nexc}$ with $\eulernumber=-1/\seifL$.
\item $\brieskorn(\seifa_1,\dots,\seifa_\nexc)$, oriented as a link, is the Seifert homology sphere of Proposition~\ref{prop:homologysphere}(2) with Euler number $-1/\seifL$, and $-\brieskorn(\seifa_1,\dots,\seifa_\nexc)$ is the one with Euler number $1/\seifL$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1)--(3) are \cite[Thms.~7.2, 8.2]{JankinsNeumannLectures}; see also \cite{Milnor75,Neumann77}.

(2) We have $\sum_ka_{ik}(t^{\seifL/\seifa_k}z_k)^{\seifa_k}=t^{\seifL}\sum_ka_{ik}z_k^{\seifa_k}$, so $\C^*$ preserves $V$. For generic $(a_{ik})$ at most one coordinate vanishes on $V\setminus0$, and $\{z_k=0\}$ is one orbit, with isotropy $\{t:t^{\seifL/\seifa_l}=1,\ l\neq k\}=\Z_{\seifa_k}$, since the orders are pairwise coprime. This gives one exceptional fibre of order $\seifa_k$ for each $k$. The link is a homology sphere by (1), so $\genus=0$ and $|\eulernumber|\seifL=1$ (Proposition~\ref{prop:homologysphere}(1)), and $\eulernumber<0$ for links (Proposition~\ref{prop:signanchors}(2)).

(3) This follows from (1), (2) and Proposition~\ref{prop:homologysphere}(2),(4).
\end{proof}

{\setlength{\emergencystretch}{1em}%
\begin{proposition}[Seifert homology spheres as fibrewise covers of unit tangent bundles; Milnor \cite{Milnor75}, Neumann \cite{Neumann77}]\label{prop:brieskornXN}
Let $\nexc\ge3$, let $\seifa_1,\dots,\seifa_\nexc\ge2$ be pairwise coprime with $\eulerchar^{\mathrm{orb}}(\orbsphere{\seifa_1,\dots,\seifa_\nexc})<0$, and let $\seifL=\seifa_1\cdots\seifa_\nexc$. Let $\fuchs\subset\PSL$ be a Fuchsian group with $\fuchs\backslash\Hyp=\orbsphere{\seifa_1,\dots,\seifa_\nexc}$, and let $\nteich=-\seifL\eulerchar^{\mathrm{orb}}(\orbsphere{\seifa_1,\dots,\seifa_\nexc})=\seifL\big(\nexc-2-\sum_j1/\seifa_j\big)$.
\begin{enumerate}
\item $\fuchs$ lifts to a subgroup $\fuchs_{\nteich}\subset\HN_{\nteich}$ (Proposition~\ref{prop:XN}(2)), and the lift is unique.
\item The fibrewise cover $\fibcov{\nteich}$ of Proposition~\ref{prop:XN} is $\brieskorn(\seifa_1,\dots,\seifa_\nexc)$, oriented as a link (Proposition~\ref{prop:links}).
\item $\brieskorn(\seifa_1,\dots,\seifa_\nexc)$ is the fibrewise $\nteich$-fold cyclic cover of $\unitT\orbsphere{\seifa_1,\dots,\seifa_\nexc}$, and
\[
\unitT\orbsphere{\seifa_1,\dots,\seifa_\nexc}=\brieskorn(\seifa_1,\dots,\seifa_\nexc)/(\Z_{\nteich}),
\]
the quotient by the subgroup $\Z_{\nteich}$ of the circle action of Proposition~\ref{prop:XN}(3).
\item $H_1(\unitT\orbsphere{\seifa_1,\dots,\seifa_\nexc};\Z)$ is cyclic of order $\nteich$, and the cover of (3) is the universal abelian cover of $\unitT\orbsphere{\seifa_1,\dots,\seifa_\nexc}$.
\item Let $\tilde\fuchs\subset\Gcov$ be the preimage of $\fuchs$ and $\tilde\fuchs'$ its commutator subgroup. Then $\brieskorn(\seifa_1,\allowbreak\dots,\allowbreak\seifa_\nexc)=\tilde\fuchs'\backslash\Gcov$.
\item Let $N\ge1$. Then $\fuchs$ lifts to a subgroup $\fuchs_N\subset\HN_N$ (Proposition~\ref{prop:XN}(2)) if and only if $N$ divides $\nteich$.
\end{enumerate}
\end{proposition}}
\begin{proof}
Write $\orbsphere{\seifa}=\orbsphere{\seifa_1,\dots,\seifa_\nexc}$ and $\brieskorn(\seifa)=\brieskorn(\seifa_1,\dots,\seifa_\nexc)$. (5) is \cite[Thm.~1, p.~286]{Neumann77}, and for $\nexc=3$ it is \cite{Milnor75}.

By Theorem~\ref{thm:uniformization}(2), $\fuchs\cong\piorb{\orbsphere{\seifa}}$, with generators $\coneloop{j}$ and relations $\coneloop{1}\cdots\coneloop{\nexc}=1$ and $\coneloop{j}^{\seifa_j}=1$ (Lemma~\ref{lem:pi1orb}). Hence $H_1(\fuchs)=\big(\bigoplus_j\Z_{\seifa_j}\big)/\langle\sum_j\coneloop{j}\rangle=0$, since $\sum_j\coneloop{j}$ generates $\bigoplus_j\Z_{\seifa_j}\cong\Z_{\seifL}$. So $\Hom(\fuchs,\Z_{\nteich})=0$.

We have $\unitT\orbsphere{\seifa}=\fuchs\backslash\PSL=\tilde\fuchs\backslash\Gcov$ (Lemma~\ref{lem:gammapsl}(3)), so $\pi_1(\unitT\orbsphere{\seifa})=\tilde\fuchs$, with fibre class $\rtil_\pi$, since the right $\PSO$-orbit lifts to $t\mapsto\tilde g\,\rtil_t$, $0\le t\le\pi$. As $H_1(\fuchs)=0$, $H_1(\tilde\fuchs)$ is generated by $\rtil_\pi$, and its order is $|\eulerchar^{\mathrm{orb}}|\seifL=\nteich$ (Proposition~\ref{prop:H1}(2), Example~\ref{ex:unittangent}(2)). This is the first half of (4).

(1) We have $\tilde\fuchs'\cap\langle\rtil_\pi\rangle=\langle\rtil_{\nteich\pi}\rangle$ and $\tilde\fuchs'\langle\rtil_\pi\rangle=\tilde\fuchs$, so $\fuchs_{\nteich}=\tilde\fuchs'/\langle\rtil_{\nteich\pi}\rangle\subset\HN_{\nteich}$ (Proposition~\ref{prop:stab}(3)(a)) maps isomorphically onto $\fuchs$. It is the only lift, by Lemma~\ref{lem:lifting}(2), since $\Hom(\fuchs,\Z_{\nteich})=0$.

(4)--(5) $\HN_{\nteich}$ acts simply transitively on $\Hyp\times\R/2\pi\Z$ (proof of Proposition~\ref{prop:XN}(1)), so $\fibcov{\nteich}=\fuchs_{\nteich}\backslash\HN_{\nteich}=\tilde\fuchs'\backslash\Gcov$, the cover of $\unitT\orbsphere{\seifa}$ belonging to $\tilde\fuchs'$, which is the universal abelian cover.

(2)--(3) $\fibcov{\nteich}$ is fibred over $\orbsphere{\seifa}$ with $\eulernumber=\eulerchar^{\mathrm{orb}}/\nteich=-1/\seifL$ (Proposition~\ref{prop:XN}(2),(3)). It is a homology sphere (Proposition~\ref{prop:homologysphere}(1)), hence $\brieskorn(\seifa)$ oriented as a link (Proposition~\ref{prop:homologysphere}(2), Proposition~\ref{prop:links}(3)). (3) is Proposition~\ref{prop:XN}(3) with $N=\nteich$.

(6) If $N\mid\nteich$, then $\langle\rtil_{\nteich\pi}\rangle\subset\langle\rtil_{N\pi}\rangle$, so $\HN_{\nteich}\to\HN_N$ is a homomorphism over $\PSL$ (Proposition~\ref{prop:stab}(3)(a)), and it maps the lift $\fuchs_{\nteich}$ of (1) isomorphically onto a lift of $\fuchs$. Conversely, let $\fuchs_N\subset\HN_N$ be a lift and $\tilde\fuchs_N\subset\tilde\fuchs$ its preimage. Since $\fuchs_N$ maps onto $\fuchs$ and meets the kernel $\langle\rtil_\pi\rangle/\langle\rtil_{N\pi}\rangle$ of $\HN_N\to\PSL$ trivially, $\tilde\fuchs_N\langle\rtil_\pi\rangle=\tilde\fuchs$ and $\tilde\fuchs_N\cap\langle\rtil_\pi\rangle=\langle\rtil_{N\pi}\rangle$, so $\tilde\fuchs/\tilde\fuchs_N\cong\Z_N$, generated by $\rtil_\pi$. This quotient is abelian, so it is a quotient of $H_1(\tilde\fuchs)=\Z_{\nteich}$, which $\rtil_\pi$ generates, and $N\mid\nteich$.
\end{proof}

\begin{proposition}[$\brieskorn(2,3,7)$ as a unit tangent bundle; Klein, Milnor \cite{Milnor75}]\label{prop:sigma237}
Let $\fuchs=\trigp{2,3,7}$ be the $(2,3,7)$ triangle group (Theorem~\ref{thm:uniformization}(3)).
\begin{enumerate}
\item $\unitT\orbsphere{2,3,7}$, oriented as in Example~\ref{ex:unittangent}, is
\[
\seifmodel{0}{(1,-2),(2,1),(3,2),(7,6)}=\seifmodel{0}{(2,1),(3,-1),(7,-1)},
\]
with $\eulernumber=\eulerchar^{\mathrm{orb}}=-\frac1{42}$ and $|H_1|=1$.
\item $\unitT\orbsphere{2,3,7}$ is isomorphic, as an oriented Seifert fibration, to $\brieskorn(2,3,7)$ oriented as a link.
\item $\brieskorn(2,3,7)=\unitT\orbsphere{2,3,7}=\fuchs\backslash\PSL$, with the fibres the orbits of $\PSO$ acting on the right (Lemma~\ref{lem:gammapsl}).
\item For $\brieskorn(2,3,7)$, the integer $\nteich$ of Proposition~\ref{prop:brieskornXN} is $1$.
\end{enumerate}
\end{proposition}
\begin{proof}
The result is due to Klein, and Milnor generalized it to all $\brieskorn(\seifa_1,\seifa_2,\seifa_3)$ \cite[p.~A2]{JankinsNeumannLectures}.

(1) By Example~\ref{ex:unittangent}(3) with $\genus=0$, the pairs are $(1,-2),(2,1),(3,2),(7,6)$, and $\eulernumber=-\big(-2+\frac12+\frac23+\frac67\big)=-\frac1{42}=\eulerchar^{\mathrm{orb}}$. The moves $t=(2,0,-1,-1)$ (Theorem~\ref{thm:seifertclass}(3)) give $(1,0),(2,1),(3,-1),(7,-1)$. Finally $|H_1|=\frac1{42}\cdot42=1$ (Proposition~\ref{prop:H1}(2)).

(2) By (1), $\unitT\orbsphere{2,3,7}$ is a homology sphere over $\orbsphere{2,3,7}$ with $\eulernumber<0$, hence $\brieskorn(2,3,7)$ oriented as a link (Proposition~\ref{prop:homologysphere}(2), Proposition~\ref{prop:links}(3)).

(3) This follows from (2) and Lemma~\ref{lem:gammapsl}(3); see \cite{Milnor75}.

(4) $\nteich=-42\cdot\big(-\frac1{42}\big)=1$.
\end{proof}

\begin{example}[$\brieskorn(2,3,5)$ and its unit tangent bundle; (3) Klein, Milnor \cite{Milnor75}, Thurston \cite{ThurstonNotes}]\label{ex:sigma235}
\leavevmode
\begin{enumerate}
\item $\brieskorn(2,3,5)$, oriented as a link, is $\seifmodel{0}{(1,-1),(2,1),(3,1),(5,1)}=\seifmodel{0}{(2,1),(3,1),(5,-4)}$, with $\eulernumber=-\frac1{30}$, over $\orbsphere{2,3,5}$, with $\eulerchar^{\mathrm{orb}}=\frac1{30}$.
\item $\unitT\orbsphere{2,3,5}=\seifmodel{0}{(1,-2),(2,1),(3,2),(5,4)}$, with $\eulernumber=\frac1{30}$, is $-\brieskorn(2,3,5)$.
\item $\pi_1(\brieskorn(2,3,5))$ is the binary icosahedral group, of order $120$, and $\brieskorn(2,3,5)$ has $S^3$ geometry.
\end{enumerate}
\end{example}
\begin{proof}
(1) Proposition~\ref{prop:homologysphere}(3) with $\seifL=30$: the congruences $15\seifb_1\equiv10\seifb_2\equiv6\seifb_3\equiv1$, modulo $2$, $3$ and $5$, give $\seifb=(1,1,1)$, and $\seifb_0=(1-31)/30=-1$, so $\eulernumber=-\big(-1+\frac{31}{30}\big)=-\frac1{30}$. The moves $t=(1,0,0,-1)$ give $(5,-4)$. Further, $\eulerchar^{\mathrm{orb}}=2-\big(\frac12+\frac23+\frac45\big)=\frac1{30}$. This is the form of \cite[p.~37]{JankinsNeumannLectures}.

(2) By Example~\ref{ex:unittangent}(3) the pairs are $(1,-2),(2,1),(3,2),(5,4)$, with $\eulernumber=\frac1{30}$ and $|H_1|=1$ (Proposition~\ref{prop:H1}(2)), so this is $-\brieskorn(2,3,5)$ (Proposition~\ref{prop:homologysphere}(2),(4), Proposition~\ref{prop:links}(3)). This is the form of \cite[p.~10]{JankinsNeumannLectures}.

(3) As $\eulerchar^{\mathrm{orb}}>0$ and $\eulernumber\neq0$, $\pi_1$ is finite and the geometry is $S^3$ (Lemma~\ref{lem:aspherical}(2), Proposition~\ref{prop:geometry}(2)). By (2), $\pi_1$ is that of $\unitT\orbsphere{2,3,5}$, the quotient of $S^3$ by the binary icosahedral group \cite[Prop.~13.4.2 and its proof]{ThurstonNotes}, which has order $120$ \cite[p.~A2]{JankinsNeumannLectures}.
\end{proof}

\begin{example}[The invariants of $\brieskorn(2,3,5)$, $\brieskorn(2,3,7)$ and $\brieskorn(2,3,11)$]\label{ex:brieskorninvariants}
Each of the Seifert fibrations $\brieskorn(2,3,5)$, $\brieskorn(2,3,7)$ and $\brieskorn(2,3,11)$, oriented as a link, has $\eulernumber=-1/\seifL$, where $\seifL$ is the product of the orders of its exceptional fibres (Proposition~\ref{prop:links}(2)). Let $(\seifnu_1,\seifnu_2,\seifnu_3)$ be its local invariants (Lemma~\ref{lem:seifertlocal}) and, if $\eulerchar^{\mathrm{orb}}<0$, let $\nteich$ be the integer of Proposition~\ref{prop:brieskornXN}.
\begin{enumerate}
\item $\brieskorn(2,3,5)$ has $(\seifnu_1,\seifnu_2,\seifnu_3)=(1,2,4)$. Its normal form and $\eulerchar^{\mathrm{orb}}$ are in Example~\ref{ex:sigma235}(1).
\item $\brieskorn(2,3,7)$ has $(\seifnu_1,\seifnu_2,\seifnu_3)=(1,1,1)$. For its normal form, $\eulerchar^{\mathrm{orb}}$ and $\nteich$ see Proposition~\ref{prop:sigma237}(1),(4).
\item $\brieskorn(2,3,11)=\seifmodel{0}{(1,-1),(2,1),(3,1),(11,2)}=\seifmodel{0}{(2,1),(3,1),(11,-9)}$: $\seifL=66$, $\eulerchar^{\mathrm{orb}}=-\frac5{66}$, $(\seifnu_1,\seifnu_2,\seifnu_3)=(1,2,9)$, $\nteich=5$.
\end{enumerate}
\end{example}
\begin{proof}
The local invariants come from Lemma~\ref{lem:seifertlocal}(1), and the normal form in (3) from the congruences of Proposition~\ref{prop:homologysphere}(3) \cite[Thm.~6.4]{JankinsNeumannLectures}.

(1) The pairs are $\seifb=(1,1,1)$ (proof of Example~\ref{ex:sigma235}(1)), so $\seifnu=(1,2,4)$.

(2) $\brieskorn(2,3,7)$ is a unit tangent bundle (Proposition~\ref{prop:sigma237}(2)), so $\seifnu_j=1$ for every $j$ (Example~\ref{ex:unittangent}(3)).

(3) $\seifL=66$: the congruences $33\seifb_1\equiv22\seifb_2\equiv6\seifb_3\equiv1$, modulo $2$, $3$ and $11$, give $\seifb=(1,1,2)$, so $\seifb_0=(1-67)/66=-1$, $\seifnu=(1,2,9)$, $\eulerchar^{\mathrm{orb}}=2-\frac{137}{66}=-\frac5{66}$ and $\nteich=5$.
\end{proof}

\begin{table}[htb]\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lcccllc@{}}
\toprule
$\seif$ & $(\seifb_0,\seifb_1,\dots,\seifb_\nexc)$ & $\eulernumber$ & $\eulerchar^{\mathrm{orb}}$ & $H_1(\seif;\Z)$ & Geometry & $\nteich$\\
\midrule
$\Mgp{0}{p}$, $p\ne0$ & $(-p)$ & $p$ & $2$ & $\Z_{|p|}$ & $S^3$ & ---\\
$\Mgp{1}{p}$, $p\ne0$ & $(-p)$ & $p$ & $0$ & $\Z^2\oplus\Z_{|p|}$ & $\Nil$ & ---\\
$\unitT\surf{2}$ & $(2)$ & $-2$ & $-2$ & $\Z^4\oplus\Z_2$ & $\Gcov$ & ---\\
$\Mgp{2}{-1}$ & $(1)$ & $-1$ & $-2$ & $\Z^4$ & $\Gcov$ & ---\\
$\Mgp{3}{\pm1}$ & $(\mp1)$ & $\pm1$ & $-4$ & $\Z^6$ & $\Gcov$ & ---\\
\midrule
$S^2\times S^1$ & $(0)$ & $0$ & $2$ & $\Z$ & $S^2\times\R$ & ---\\
$T^3$ & $(0)$ & $0$ & $0$ & $\Z^3$ & $\Eucl{3}$ & ---\\
$\surf{\genus}\times S^1$, $\genus\ge2$ & $(0)$ & $0$ & $2-2\genus$ & $\Z^{2\genus+1}$ & $\Hyp\times\R$ & ---\\
\midrule
$\brieskorn(2,3,5)$ & $(-1,1,1,1)$ & $-1/30$ & $1/30$ & $0$ & $S^3$ & ---\\
$-\brieskorn(2,3,5)$ & $(-2,1,2,4)$ & $1/30$ & $1/30$ & $0$ & $S^3$ & ---\\
$\brieskorn(2,3,7)$ & $(-2,1,2,6)$ & $-1/42$ & $-1/42$ & $0$ & $\Gcov$ & $1$\\
$\brieskorn(2,3,11)$ & $(-1,1,1,2)$ & $-1/66$ & $-5/66$ & $0$ & $\Gcov$ & $5$\\
$\brieskorn(2,3,5,7)$ & $(-2,1,1,3,4)$ & $-1/210$ & $-173/210$ & $0$ & $\Gcov$ & $173$\\
$\brieskorn(2,5,7,9)$ & $(-2,1,1,6,4)$ & $-1/630$ & $-659/630$ & $0$ & $\Gcov$ & $659$\\
\bottomrule
\end{tabular}
\caption{Seifert invariants of the examples in Section~\ref{sec:examples} and Example~\ref{ex:brieskorninvariants}. The second column gives the coefficients in normal form (Definition~\ref{def:eu}), with the exceptional orders in the order displayed. The first row includes $S^3$ for $|p|=1$ and the circle fibrations of lens spaces. Homology and geometry follow from Propositions~\ref{prop:H1} and~\ref{prop:geometry}. The last column gives the degree of the cover in Proposition~\ref{prop:brieskornXN} when it applies.}
\label{tab:checkpoint0}
\end{table}

\subsection{Transverse foliations and representations}

Let $\base$ be a good closed oriented 2-orbifold. Foliations of a Seifert fibration over $\base$ transverse to the fibres are studied through their holonomy, a homomorphism from $\piorb{\base}$ to the group $\Homeo$ of orientation-preserving homeomorphisms of $S^1$ (Proposition~\ref{prop:suspension}).

\begin{proposition}[Suspensions and holonomy; Ehresmann \cite{EhresmannBourbaki}, Eisenbud--Hirsch--Neumann \cite{EHN}]\label{prop:suspension}
Let $\base$ be a good closed oriented 2-orbifold with cone points of orders $\seifa_1,\dots,\seifa_\nexc$ and universal orbifold cover $\baseuniv$, let $\basept\in\base$ be a regular point, let $\coneloop{j}$ be the generators of Lemma~\ref{lem:pi1orb}, and let $\holrep:\piorb{\base,\basept}\to\Homeo$ be a homomorphism. Let $\susp{\holrep}$ be its suspension (Definition~\ref{def:holrep}(2), with $\Homeo$ in place of $\Diff$), with the foliation $\foln_\holrep$ by the images of the $\baseuniv\times\{\theta\}$.
\begin{enumerate}
\item $\piorb{\base,\basept}$ acts freely on $\baseuniv\times S^1$ if and only if, for each $j$, $\holrep(\coneloop{j})$ is conjugate to the rotation by $2\pi\seifnu/\seifa_j$ for an integer $\seifnu$ prime to $\seifa_j$.
\item In that case $\susp{\holrep}\to\base$ is a Seifert fibration, $\foln_\holrep$ is a foliation transverse to the fibres whose holonomy is $\holrep$ in the convention of Definition~\ref{def:holrep}(1), and $\holrep(\coneloop{j})$ is conjugate to the rotation by $2\pi\seifnu_j/\seifa_j$, where $\seifnu_j\equiv-\seifb_j\pmod{\seifa_j}$ are the local invariants of $\susp{\holrep}$ (Lemma~\ref{lem:seifertlocal}). For $\Homeo$-valued $\holrep$ it is a topological Seifert fibration, homeomorphic over $\mathrm{id}_\base$ to a model $\seifmodel{\genus}{(\seifa_j,\seifb_j)}$ by a homeomorphism that maps oriented fibres to oriented fibres, and its Euler number is that of the model.
\item Every foliation of a Seifert fibration $\seif\to\base$ transverse to the fibres is the image of $\foln_\holrep$, for its holonomy $\holrep$, under a fibre-preserving homeomorphism $\susp{\holrep}\to\seif$ covering the identity of $\base$. Its holonomy is determined up to conjugation in $\Homeo$, and up to conjugation in $\Diff$ when the foliation is smooth.
\end{enumerate}
\end{proposition}
\begin{proof}
See \cite[\S3, pp.~157--159]{EhresmannBourbaki} and \cite[\S3, pp.~650--653]{EHN}.

(1) The stabilizer of a point of $\baseuniv$ over $\seifx_j$ is generated by a conjugate of $\coneloop{j}$, of order $\seifa_j$ (Proposition~\ref{prop:orbcover}(2)). The action on $\baseuniv\times S^1$ is free if and only if no $\holrep(\coneloop{j}^k)$, $0<k<\seifa_j$, has a fixed point. A finite-order element of $\Homeo$ is conjugate to a rotation \cite[Prop.~4.1, p.~339]{Ghys01}, so this is the stated condition. The underlying space of the quotient is a $3$-manifold even when the action is not free. For trivial $\holrep$ it is $\baseund\times S^1$, fibred over a different orbifold.

(2) Near $\seifx_j$ the quotient is $(\tilde\seifD_j\times S^1)/\Z_{\seifa_j}$ with generator $(z,\theta)\mapsto(\coneroot{j}z,\holrep(\coneloop{j})\theta)$. Conjugating $\holrep(\coneloop{j})$ to the rotation by $2\pi\seifnu/\seifa_j$ identifies this quotient with $\fibtorus{\seifa_j}{\seifnu}$ (Definition~\ref{def:seifertfib}), so $\seifnu=\seifnu_j$ (Lemma~\ref{lem:seifertlocal}(1)). The generator is the deck transformation of $\coneloop{j}$, since in the chart $z\mapsto z^{\seifa_j}$ a loop once around $\seifx_j$ lifts to an arc from $z$ to $\coneroot{j}z$. The images of the $\baseuniv\times\{\theta\}$ are transverse, with holonomy $\holrep$ in the convention of Definition~\ref{def:holrep}(1). For $\Homeo$-valued $\holrep$, conjugating each $\holrep(\coneloop{j})$ to a rotation by a homeomorphism reduces the structure group to the rotations near the exceptional fibres. The quotient of $\Homeo$ by the rotations is homeomorphic to the group of the homeomorphisms that fix $0$. Their lifts to $\R$ that fix $0$ form a convex set, so the quotient is contractible (compare \cite[Prop.~4.2, p.~339]{Ghys01}), and the reduction extends over $\basezero$. If $\nexc=0$, first remove a disc about a regular point. A section over $\basezero$ then gives the homeomorphism to a model. Its Euler number does not depend on the model: a homeomorphism over $\mathrm{id}_\base$ between two models that preserves the oriented fibres changes the section over $\basezero$ by degrees $t_j$ with $\sum_jt_j=0$ and maps meridians to meridians, so $\seifb'_j=\seifb_j+t_j\seifa_j$ as in Lemma~\ref{lem:fixedbase}(1).

(3) Pull a transverse foliation back to the circle bundle over $\baseuniv$. Its leaves are coverings of the simply connected $\baseuniv$, hence sections, and they identify that bundle with $\baseuniv\times S^1$, with $\piorb{\base}$ acting by deck transformations times the holonomy \cite[\S3, pp.~157--159]{EhresmannBourbaki}. Another identification of the fibre over the base point with $S^1$ conjugates $\holrep$, by a homeomorphism, or by a diffeomorphism when the foliation is smooth.
\end{proof}

\begin{definition}[The Euler number of a representation of an orbifold group]\label{def:euorbrep}
Let $\base$ be a good closed oriented 2-orbifold (Definition~\ref{def:orbcover}(2)), let $\basept\in\base$ be a point that is not a cone point, and let $\holrep:\piorb{\base,\basept}\to\Homeo$ be a homomorphism.
\begin{enumerate}
\item If $\base$ is a closed oriented surface, the Euler number $\eulernumber(\holrep)\in\Z$ is the Euler number of the suspension of $\holrep$ (Definition~\ref{def:holrep}(2), with $\Homeo$ in place of $\Diff$), an oriented circle bundle over $\base$ (Definition~\ref{def:eu}(2), Theorem~\ref{thm:seifertclass}(5)).
\item In general, let $\orbcov:\base'\to\base$ be an orbifold covering of finite degree $m$ by a closed connected oriented surface $\base'$ (Theorem~\ref{thm:badorbifolds}(2)), let $\basept'\in\orbcov^{-1}(\basept)$, and let $\orbcov_*:\pi_1(\base',\basept')\to\piorb{\base,\basept}$ be the induced homomorphism. The Euler number of $\holrep$ is $\eulernumber(\holrep)=\eulernumber(\holrep\circ\orbcov_*)/m\in\Q$. It does not depend on the choice of $\orbcov$ and $\basept'$, and for a surface $\base$ it is the Euler number of (1).
\item The Euler number of a homomorphism $\psrep:\piorb{\base,\basept}\to\PSL$ is that of its composite with the action of $\PSL=\HN_1$ on $S^1$ (Proposition~\ref{prop:stab}(3)(f)).
\end{enumerate}
\end{definition}
\begin{proof}[Proof of the independence in (2)]
Covers $\orbcov$ exist by Theorem~\ref{thm:badorbifolds}(2). Let $\orbcov_k:\base_k\to\base$, $k=1,2$, be two of them, of degrees $m_k$. The subgroup $\orbcov_{1*}\pi_1(\base_1)\cap\orbcov_{2*}\pi_1(\base_2)$ of $\piorb{\base,\basept}$ is torsion-free and of finite index $m_3$. So it acts freely on the universal orbifold cover $\baseuniv$, whose stabilizers are finite (Proposition~\ref{prop:orbcover}(2)), and its quotient is a closed surface $\base_3$ with a cover $\orbcov_3:\base_3\to\base$ of degree $m_3$ that factors as $\orbcov_k\circ p_k$, with $p_k:\base_3\to\base_k$ a covering of degree $m_3/m_k$ (Proposition~\ref{prop:orbcover}(3)).

For a covering $p:S'\to S$ of closed surfaces, of degree $d$, and a homomorphism $\psi:\pi_1(S)\to\Homeo$, the suspension of $\psi\circ p_*$ is the pullback by $p$ of the suspension of $\psi$, so $\eulernumber(\psi\circ p_*)=d\,\eulernumber(\psi)$ (Proposition~\ref{prop:eucover}(2)). For $\Homeo$-valued $\psi$ these suspensions are topological circle bundles. Each is isomorphic to a smooth one, unique up to isomorphism, since the inclusion of the rotations into $\Homeo$ is a homotopy equivalence \cite[Prop.~4.2, p.~339]{Ghys01}, and pullback by $p$ multiplies its Euler number by $d$, by naturality of the Euler class. With $\psi=\holrep\circ\orbcov_{k*}$ and $p=p_k$ this gives
\[
\eulernumber(\holrep\circ\orbcov_{1*})/m_1=\eulernumber(\holrep\circ\orbcov_{3*})/m_3=\eulernumber(\holrep\circ\orbcov_{2*})/m_2 .
\]
For a surface $\base$ and $\orbcov_1=\mathrm{id}$, this is the agreement with (1). Another base point $\basept'$ changes $\holrep\circ\orbcov_*$ by a change of base point in $\base'$ and a conjugation in $\Homeo$, which do not change the suspension up to isomorphism.

The definition covers suspensions that are not Seifert fibrations over $\base$, with cone images of order a proper divisor of $\seifa_j$, as for $\holrepbar$ in Proposition~\ref{prop:strataorb}.
\end{proof}

\begin{proposition}[Euler numbers of orbifold representations; Jankins--Neumann \cite{JankinsNeumannFuchsian}, Eisenbud--Hirsch--Neumann \cite{EHN}]\label{prop:eurepclassical}
Let $\base$ be a good closed oriented 2-orbifold with cone points of orders $\seifa_1,\dots,\seifa_\nexc$, and let $\holrep:\piorb{\base,\basept}\to\Homeo$ be a homomorphism with rational Euler number $\eulernumber(\holrep)$ (Definition~\ref{def:euorbrep}). Each $\holrep(\coneloop{j})$ has order dividing $\seifa_j$ and is conjugate to a rotation. Let $\stratrot{j}\in[0,1)$ be its rotation number, an element of $\frac1{\seifa_j}\Z$.
\begin{enumerate}
\item If $\holrep$ is $\Diff$-valued, then $\eulernumber(\holrep)\equiv\sum_j\stratrot{j}\pmod{\Z}$.
\item If the suspension of $\holrep$ is a Seifert fibration $\seif$ (Proposition~\ref{prop:suspension}(1)), then $\eulernumber(\holrep)=\eulernumber(\seif)$.
\item If $\orbcov:\base'\to\base$ is an orbifold covering of finite degree $m$ by a closed connected oriented 2-orbifold $\base'$, then $\eulernumber(\holrep\circ\orbcov_*)=m\,\eulernumber(\holrep)$.
\item If $\piorb{\base}$ is finite, then $\eulernumber(\holrep)=0$.
\item Let $\holrep$ be $\Diff$-valued, let $\seifa'_j$ be the order of $\holrep(\coneloop{j})$, and let $\base'$ be the orbifold with the underlying surface of $\base$ and the order $\seifa'_j$ at $\seifx_j$, a regular point if $\seifa'_j=1$. Then $\base'$ is good, $\holrep$ factors through a homomorphism $\holrep':\piorb{\base',\basept}\to\Diff$, and $\eulernumber(\holrep)=\eulernumber(\holrep')$.
\end{enumerate}
\end{proposition}
\begin{proof}
We have $\holrep(\coneloop{j})^{\seifa_j}=1$, and finite-order elements of $\Homeo$ are conjugate to rotations \cite[Prop.~4.1, p.~339]{Ghys01}, so $\stratrot{j}\in\frac1{\seifa_j}\Z$.

(1) Compare \cite[\S2, p.~489]{JankinsNeumannFuchsian} and \cite[\S3, p.~651]{EHN}. By (5), whose proof uses (2), we may assume that every $\holrep(\coneloop{j})$ has order $\seifa_j$. Then the suspension is a Seifert fibration $\seif$ (Proposition~\ref{prop:suspension}(1)), $\stratrot{j}\equiv\seifnu_j/\seifa_j\equiv-\seifb_j/\seifa_j$ (Proposition~\ref{prop:suspension}(2)) and $\eulernumber(\holrep)=\eulernumber(\seif)=-\sum_j\seifb_j/\seifa_j$ ((2), Definition~\ref{def:eu}(1)), the integral pair dropping out modulo $\Z$. For $\PSL$-valued $\holrep$, (1) is the integrality of the exponent in Proposition~\ref{prop:liftedproduct}.

(2) Let $\orbcov:\base'\to\base$ be a finite manifold cover of degree $m$ (Definition~\ref{def:euorbrep}(2)). The suspension of $\holrep\circ\orbcov_*$ is the pullback $\orbcov^*\seif$, so $\eulernumber(\holrep\circ\orbcov_*)=m\,\eulernumber(\seif)$ (Proposition~\ref{prop:eucover}(2)), and $\eulernumber(\holrep)=\eulernumber(\seif)$.

(3) $\base'$ is good, since a finite manifold cover of $\base$ and $\orbcov$ have a common finite manifold cover, as in the proof after Definition~\ref{def:euorbrep}. For a finite manifold cover $\orbcov':\base''\to\base'$ of degree $m'$, $\orbcov\circ\orbcov'$ is one of $\base$, of degree $mm'$, so Definition~\ref{def:euorbrep}(2), applied on $\base'$ and on $\base$, gives $\eulernumber(\holrep\circ\orbcov_*)=\eulernumber(\holrep\circ\orbcov_*\circ\orbcov'_*)/m'=m\,\eulernumber(\holrep)$.

(4) Apply Definition~\ref{def:euorbrep}(2) to the universal cover $\orbcov:S^2\to\base$, of degree $|\piorb{\base}|$. Then $\holrep\circ\orbcov_*$ is trivial, with suspension $S^2\times S^1$ and $\eulernumber=0$.

(5) The factorization is Lemma~\ref{lem:pi1orb}. If $\base'$ were bad, it would be a sphere with one cone point, where the generator is trivial, or with two cone points of different orders, where the generators are inverse to each other and their images have the same order (Theorem~\ref{thm:badorbifolds}(1), Lemma~\ref{lem:pi1orb}). Both contradict the choice of the $\seifa'_j$.

The suspension $Y$ of $\holrep'$ is a Seifert fibration over $\base'$ (Proposition~\ref{prop:suspension}(1),(2)), so $\eulernumber(\holrep')=\eulernumber(Y)$ by (2). Let $\ehres$ be an invariant connection form of a circle action on $Y$ as in Lemma~\ref{lem:euler}, with $d\ehres$ the pullback of the $2$-form $d\rotpart$ on $\base'$. Let $\orbcov:S\to\base$ be a finite manifold cover of degree $m$, and let $Y_S$ be the suspension of $\holrep\circ\orbcov_*$. In orbifold charts at $\seifx_j$ the identity of $\baseund$ is the smooth map $z\mapsto z^{\seifa_j/\seifa'_j}$. It lifts to a smooth map $F$ from the universal orbifold cover of $\base$ to that of $\base'$, equivariant along $\piorb{\base,\basept}\to\piorb{\base',\basept}$. The product $F\times\mathrm{id}_{S^1}$ induces a smooth map $\Phi:Y_S\to Y$ over $\orbcov:S\to\baseund$ that is a diffeomorphism on the fibres over the regular points. The circle action of $Y$ lifts to a circle action on the product of the universal orbifold cover of $\base'$ with $S^1$, which commutes with $\piorb{\base',\basept}$. Its pullback along $F\times\mathrm{id}_{S^1}$ descends to $Y_S$, and $\Phi^*\ehres$ is an invariant connection form for it. By Lemma~\ref{lem:euler}(1),
\[
\eulernumber(Y_S)=-\frac1{2\pi}\int_S\orbcov^*d\rotpart=-\frac m{2\pi}\int_{\base'}d\rotpart=m\,\eulernumber(Y).
\]
So $\eulernumber(\holrep)=\eulernumber(Y_S)/m=\eulernumber(\holrep')$ (Definition~\ref{def:euorbrep}(2)).
\end{proof}

\begin{proposition}[The lifted product formula; Eisenbud--Hirsch--Neumann \cite{EHN}, Jankins--Neumann \cite{JankinsNeumannFuchsian}]\label{prop:liftedproduct}
Let $\base$ be a good closed oriented 2-orbifold of genus $\genus$ with cone points of orders $\seifa_1,\dots,\seifa_\nexc$, let $\gena{i},\genb{i},\coneloop{j}$ be the generators of $\piorb{\base,\basept}$ of Lemma~\ref{lem:pi1orb}, and let $\psrep:\piorb{\base,\basept}\to\PSL$ be a homomorphism, with Euler number $\eulernumber(\psrep)$ (Definition~\ref{def:euorbrep}(3)). Let $\tilde u_i,\tilde v_i\in\Gcov$ be lifts of $\psrep(\gena{i}),\psrep(\genb{i})$, and for each $j$ let $\tilde g_j\in\Gcov$ be the lift of $\psrep(\coneloop{j})$ whose translation number $\stratrot{j}=\transl(\tilde g_j)$ (Definition~\ref{def:monodromy}(3)) lies in $[0,1)$. Then
\[
\prod_{i=1}^\genus[\tilde u_i,\tilde v_i]\,\tilde g_1\cdots\tilde g_\nexc=\rtil_\pi^{\,\sum_j\stratrot{j}-\eulernumber(\psrep)}.
\]
Here $\stratrot{j}$ is the rotation number of $\psrep(\coneloop{j})$ on $S^1$, an element of $\frac1{\seifa_j}\Z$.
\end{proposition}
\begin{proof}
Compare \cite[\S2, p.~489]{JankinsNeumannFuchsian} for $\genus=0$ and \cite[\S3, p.~651]{EHN} for $\genus\ge1$. By Proposition~\ref{prop:eurepclassical}(5) we may assume that every $\psrep(\coneloop{j})$ has order $\seifa_j$, where $\seifa_j=1$ is allowed. Replacing the cone orders by the orders of the $\psrep(\coneloop{j})$, with the same points $\seifx_j$, changes neither $\eulernumber(\psrep)$ nor the $\stratrot{j}$, and $\basezero$ and the relation of Lemma~\ref{lem:pi1orb} in $\pi_1(\basezero,\basept)$ stay the same. The left side of the formula is well defined. The lifts of $\psrep(\coneloop{j})$ are the $\tilde g\,\rtil_\pi^k$, $k\in\Z$, with $\transl(\tilde g\,\rtil_\pi^k)=\transl(\tilde g)+k$, as $\rtil_\pi$ is central, so exactly one has $\transl\in[0,1)$. Central changes of $\tilde u_i,\tilde v_i$ do not change $[\tilde u_i,\tilde v_i]$. The product lifts $\prod_i[\gena{i},\genb{i}]\,\coneloop{1}\cdots\coneloop{\nexc}=1$ (Lemma~\ref{lem:pi1orb}), so it lies in the centre $\langle\rtil_\pi\rangle$ (Lemma~\ref{lem:lifting}).

The element $\tilde g_j^{\seifa_j}$ lifts $\psrep(\coneloop{j})^{\seifa_j}=1$, so it is some $\rtil_\pi^k$, and $\seifa_j\stratrot{j}=\transl(\tilde g_j^{\seifa_j})=k$. The action of $\tilde g_j$ on $\R$ covers that of $\psrep(\coneloop{j})$ on $S^1$ through $\theta=2\ucoord$ (Proposition~\ref{prop:stab}(3)(f)), and $\rtil_\pi$ is one full turn, so $\stratrot{j}$ is the rotation number.

As every $\psrep(\coneloop{j})$ has order $\seifa_j$, $\susp{\psrep}\to\base$ is a Seifert fibration (Proposition~\ref{prop:suspension}(1),(2)). A section over $\basezero$ identifies it with a model $\seifmodel{\genus}{(\seifa_j,\seifb_j)}$ over $\mathrm{id}_\base$ (for $\nexc=0$, with one pair $(1,\seifb_0)$ at a point in the interior of the disc $\seifD_0$ of Lemma~\ref{lem:pi1orb}, for which $\stratrot{0}=0$ and $\tilde g_0=1$ in what follows), and $\eulernumber(\psrep)=\eulernumber(\susp{\psrep})$ (Proposition~\ref{prop:eurepclassical}(2)). The universal cover of $\susp{\psrep}$ is $\baseuniv\times\R$, with $\R\to S^1$, $\ucoord\mapsto\theta=2\ucoord$. Its deck group consists of the pairs $(\gamma,\tilde g)$ of $\gamma\in\piorb{\base,\basept}$ and a lift $\tilde g\in\Gcov$ of $\psrep(\gamma)$. In it the fibre class $\seiffib$ is $(1,\rtil_\pi)$ and the lift of $\coneloop{j}$ to the section is a pair $(\coneloop{j},\tilde g'_j)$. The lifts of $\gena{i},\genb{i}$ are pairs whose second entries are lifts of $\psrep(\gena{i}),\psrep(\genb{i})$. The relations $\seifsec_j^{\seifa_j}\seiffib^{\seifb_j}=1$ and $\prod_i[\gena{i},\genb{i}]\,\seifsec_1\cdots\seifsec_\nexc=1$ of Lemma~\ref{lem:pi1}(1) give $\transl(\tilde g'_j)=-\seifb_j/\seifa_j$ and $\prod_i[\tilde u_i,\tilde v_i]\,\tilde g'_1\cdots\tilde g'_\nexc=1$. As $\tilde g_j=\tilde g'_j\,\rtil_\pi^{\,\stratrot{j}+\seifb_j/\seifa_j}$, the product of the statement is $\rtil_\pi^{\,\sum_j\stratrot{j}+\sum_j\seifb_j/\seifa_j}=\rtil_\pi^{\,\sum_j\stratrot{j}-\eulernumber(\psrep)}$. This is the argument of \cite[\S3, p.~651]{EHN}, whose elements $d_i$ are the $\tilde g'_j$.
\end{proof}

\begin{theorem}[Milnor--Wood inequality; Milnor \cite{Milnor58}, Wood \cite{Wood71}]\label{thm:milnorwood}
\leavevmode
\begin{enumerate}
\item For $\genus\ge1$ and every homomorphism $\holrep:\pi_1\surf{\genus}\to\Homeo$, $|\eulernumber(\holrep)|\le2\genus-2$.
\item Let $\base$ be a closed oriented 2-orbifold with $\piorb{\base}$ infinite. For every homomorphism $\holrep:\piorb{\base}\to\Homeo$, the Euler number of Definition~\ref{def:euorbrep} satisfies $|\eulernumber(\holrep)|\le-\eulerchar^{\mathrm{orb}}(\base)$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) is \cite[Thm.~1.1, p.~257]{Wood71}. For homomorphisms into $\PSL$ that lift to $\SL$ it follows from \cite[Thm.~1, p.~215]{Milnor58}, since the suspension of such a homomorphism is the bundle of lines of a flat plane bundle, whose Euler number is, in absolute value, twice that of the plane bundle (see \cite[Thm.~1.2, p.~258]{Wood71}).

(2) As $\piorb{\base}$ is infinite, $\base$ is good, since the bad orbifolds have finite $\piorb{\base}$ (Theorem~\ref{thm:badorbifolds}(1), Lemma~\ref{lem:pi1orb}), and $\eulerchar^{\mathrm{orb}}(\base)\le0$ (Theorem~\ref{thm:badorbifolds}(3)). It has an orbifold cover $\orbcov:\surf{\genus'}\to\base$ of finite degree $m$ by a closed surface (Theorem~\ref{thm:badorbifolds}(2)). Then $2-2\genus'=m\,\eulerchar^{\mathrm{orb}}(\base)\le0$ (Proposition~\ref{prop:orbcover}(1)), so $\genus'\ge1$, and $\eulernumber(\holrep\circ\orbcov_*)=m\,\eulernumber(\holrep)$ by Definition~\ref{def:euorbrep}(2). Now (1) on $\surf{\genus'}$ gives $m|\eulernumber(\holrep)|\le2\genus'-2=-m\,\eulerchar^{\mathrm{orb}}(\base)$.
\end{proof}

\begin{theorem}[Representations of triangle groups; Jankins--Neumann \cite{JankinsNeumannFuchsian}]\label{thm:triangle}
Let $\seifa_1,\allowbreak\seifa_2,\allowbreak\seifa_3\ge2$ with $\sum_j1/\seifa_j<1$, let $\fuchs=\piorb{\orbsphere{\seifa_1,\seifa_2,\seifa_3}}$ be the triangle group with generators $\coneloop{1},\coneloop{2},\coneloop{3}$ (Lemma~\ref{lem:pi1orb}), let $\stratrot{j}\in(0,1)$ with $\seifa_j\stratrot{j}\in\Z$, and let $e<0$ be rational.
\begin{enumerate}
\item There is a homomorphism $\psrep:\fuchs\to\PSL$ with $\psrep(\coneloop{j})$ conjugate to the rotation by $2\pi\stratrot{j}$ for each $j$ and $\eulernumber(\psrep)=e$ if and only if $\stratrot{1}+\stratrot{2}+\stratrot{3}=1+e$.
\item Such a $\psrep$ is unique up to conjugation in $\PSL$. Its image is generated by the rotations by $2\pi\stratrot{j}$ about the vertices of a hyperbolic triangle with angles $\pi\stratrot{1},\pi\stratrot{2},\pi\stratrot{3}$.
\item For $\stratrot{j}=1/\seifa_j$ it is the Fuchsian representation, with $\eulernumber=\eulerchar^{\mathrm{orb}}(\orbsphere{\seifa_1,\seifa_2,\seifa_3})$.
\end{enumerate}
\end{theorem}
\begin{proof}
This is \cite[Thm.~1, pp.~480--481, and p.~489]{JankinsNeumannFuchsian}. For pairwise coprime orders it is also in the presentation of \cite[Thm.~2.5, Lem.~2.8]{KitanoYamaguchi}.

(3) Let $\psrep$ be the inclusion of the triangle group of Theorem~\ref{thm:uniformization}(3). The unit tangent bundle of $\orbsphere{\seifa_1,\seifa_2,\seifa_3}$ is the suspension of $\psrep$ (Example~\ref{ex:fuchsian}(2), Proposition~\ref{prop:suspension}(3)). Its local invariants are $\seifnu_j=1$, and its Euler number is $\eulerchar^{\mathrm{orb}}(\orbsphere{\seifa_1,\seifa_2,\seifa_3})=\sum_j1/\seifa_j-1$ (Example~\ref{ex:unittangent}(2),(3)). So $\psrep(\coneloop{j})$ is conjugate to the rotation by $2\pi/\seifa_j$ (Proposition~\ref{prop:suspension}(2)), $\eulernumber(\psrep)=\sum_j1/\seifa_j-1$ (Proposition~\ref{prop:eurepclassical}(2)), and the uniqueness in (2) applies.

For the ``if'' in (1) and the image in (2): the triangle exists since its angle sum $\pi(\stratrot{1}+\stratrot{2}+\stratrot{3})=\pi(1+e)$ is less than $\pi$. Label its vertices $v_1,v_2,v_3$ counterclockwise, with the angle $\pi\stratrot{j}$ at $v_j$. The rotations by $2\pi\stratrot{1}$, $2\pi\stratrot{2}$, $2\pi\stratrot{3}$ about $v_1$, $v_2$, $v_3$ then have product $1$ in this order. Let $\tilde g_j\in\Gcov$ be the lifts of these rotations with translation numbers $\stratrot{j}$. The $\tilde g_j$ depend continuously on the triangle, and their product is central, so it is constant when the triangle is deformed. Shrink the triangle to a point, so that its angles tend to positive numbers with sum $\pi$. The lifts then tend to lifts of rotations about one point whose translation numbers have sum $1$, so the product is $\rtil_\pi$. By Proposition~\ref{prop:liftedproduct}, $\stratrot{1}+\stratrot{2}+\stratrot{3}-\eulernumber(\psrep)=1$.

For the uniqueness in (2), let $\tilde g_j$ be the lifts of $\psrep(\coneloop{j})$ with translation numbers $\stratrot{j}$. By Proposition~\ref{prop:liftedproduct} and (1), $\tilde g_1\tilde g_2\tilde g_3=\rtil_\pi$, whose image in $\SL$ is $-I$. Let $d$ be the distance between the fixed points of $\psrep(\coneloop{1})$ and $\psrep(\coneloop{2})$ in $\Hyp$. The traces of the images in $\SL$ give
\[
\cosh d\,\sin\pi\stratrot{1}\,\sin\pi\stratrot{2}=\cos\pi\stratrot{1}\,\cos\pi\stratrot{2}+\cos\pi\stratrot{3},
\]
so $d$ is determined. $\PSL$ acts transitively on the ordered pairs of points at distance $d$. So the pair $\psrep(\coneloop{1}),\psrep(\coneloop{2})$ is determined modulo conjugation, and $\psrep(\coneloop{3})$ is the inverse of its product.
\end{proof}

\begin{lemma}[Finite subgroups and fibre holonomy]\label{lem:centralfibre}
\leavevmode
\begin{enumerate}
\item Every finite subgroup of $\SL$ is cyclic and conjugate into $\mathrm{SO}(2)$, and every finite subgroup of $\PSL$ is cyclic and conjugate into $\PSO$.
\item Let $\seif\to\base$ be a Seifert fibration with fibre class $\seiffib$ (Lemma~\ref{lem:pi1}), and let $\holrep:\pi_1(\seif)\to\SL$ be a homomorphism with non-abelian image. Then $\holrep(\seiffib)=\pm I$, and the image of $\holrep$ in $\PSL$ factors through $\piorb{\base}$.
\item If $\eulernumber(\seif)\neq0$ and $\holrep:\pi_1(\seif)\to\SL$ has abelian image, then $\holrep(\seiffib)$ has finite order.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) A finite subgroup of $\SL$ preserves an inner product on $\R^2$, obtained by averaging, so it lies in a conjugate of $\mathrm{SO}(2)\cong S^1$, whose finite subgroups are cyclic. A finite subgroup of $\PSL$ has finite preimage in $\SL$, so it lies in a conjugate of $\PSO$.

(2) $\seiffib$ is central in $\pi_1(\seif)$ (Lemma~\ref{lem:pi1}(1)), so $\holrep(\seiffib)$ commutes with the non-abelian image. The centralizer in $\SL$ of any $A\neq\pm I$ is abelian: it is the diagonal, rotation or $\pm$unipotent one-parameter subgroup through $A$, times $\pm I$. So $\holrep(\seiffib)=\pm I$, and the image in $\PSL$ factors through $\pi_1(\seif)/\langle\seiffib\rangle=\piorb{\base}$ (Lemma~\ref{lem:pi1}(2)).

(3) An abelian image factors through $H_1(\seif;\Z)$, in which $\seiffib$ has finite order when $\eulernumber(\seif)\neq0$ (Proposition~\ref{prop:H1}(2)).

The conclusion of (2) can fail when the image is abelian. On $\Mgp{\genus}{p}=\seifmodel{\genus}{(1,-p)}$, Lemma~\ref{lem:pi1}(1) gives $\seifsec_1=\seiffib^p$ and $\prod_i[\gena{i},\genb{i}]=\seiffib^{-p}$, so $H_1=\Z^{2\genus}\oplus\Z_{|p|}$ with $\seiffib$ a generator of the torsion. The homomorphism $\holrep$ with $\gena{i},\genb{i}\mapsto I$ and $\seiffib\mapsto\exp\big(\frac{2\pi}p(\slE-\slF)\big)$ has $\holrep(\seiffib)\neq\pm I$ for $|p|\ge3$. A homomorphism that is irreducible over $\C$ has non-abelian image, since commuting matrices have a common eigenvector, so (2) applies to it. Irreducibility over $\R$ is not enough: the example above has no real invariant line.
\end{proof}

\begin{theorem}[Components of surface group representations; Goldman \cite{Goldman80,Goldman84,Goldman88}, Hitchin \cite{Hitchin87}]\label{thm:goldman}
Let $\genus\ge2$, and for $e\in\Z$ let $\Homeu{e}{\pi_1\surf{\genus}}$ be the set of homomorphisms of Euler number $e$ (Definition~\ref{def:euorbrep}).
\begin{enumerate}
\item $\Homeu{e}{\pi_1\surf{\genus}}$ is nonempty if and only if $|e|\le2\genus-2$.
\item For $0<|e|\le2\genus-2$, $\Homeu{e}{\pi_1\surf{\genus}}/\PSL$ is a connected smooth manifold of dimension $6\genus-6$.
\item For $0<|e|\le2\genus-2$, it is diffeomorphic to a complex vector bundle of rank $\genus-1+|e|$ over the symmetric product $\Sym^{2\genus-2-|e|}(\surf{\genus})$.
\item For $|e|=2\genus-2$, it consists of discrete faithful representations and is diffeomorphic to the Teichm\"uller space $\Teich_\genus$, a cell of dimension $6\genus-6$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) and the connectedness in (2) are \cite[Thm.~B(i), p.~558]{Goldman88}, and the ``only if'' of (1) is also Theorem~\ref{thm:milnorwood}(1). The smooth structure and the dimension in (2) are \cite[\S1.3, p.~205]{Goldman84}, whose hypotheses, a discrete centralizer and an image in no parabolic subgroup, hold for $e\neq0$. Let $\psrep$ have Euler number $e\neq0$. If its image fixed a point of $\Hyp$, it would lie in a conjugate of $\PSO$, whose rotations preserve $d\theta$. The suspension would then have a closed $S^1$-invariant connection form, and $e=0$ (Lemma~\ref{lem:euler}(1)). If it fixed a point of $\R P^1$ or preserved a pair of points, these would sweep out a closed surface transverse to the fibres, and $e=0$ (Lemma~\ref{lem:transverse}(3)). So the image is non-abelian, since an abelian subgroup of $\PSL$ lies in the centralizer of one of its elements, which fixes a point of $\Hyp$ or of $\R P^1$. Its centralizer is then trivial (proof of Lemma~\ref{lem:centralfibre}(2)).

(3) is \cite[Thm.~(10.8), p.~117]{Hitchin87}.

(4) That maximal Euler number implies discrete and faithful is \cite[Introduction, Thm.~A, p.~3]{Goldman80} (see also \cite[Cor.~C, p.~558]{Goldman88}), and $\Homeu{e}{\pi_1\surf{\genus}}$ with $|e|=2\genus-2$ is the Teichm\"uller component by \cite[Thm.~B(i), p.~558]{Goldman88}.
\end{proof}

\begin{proposition}[Weil's dimension formula; Weil \cite{Weil64}]\label{prop:weil}
Let $\base$ be a closed oriented 2-orbifold of genus $\genus$ with cone points of orders $\seifa_1,\dots,\seifa_\nexc$, and let $\psrep:\piorb{\base}\to\PSL$ be a homomorphism whose image has trivial centralizer. Near $[\psrep]$, $\Hom(\piorb{\base},\PSL)/\PSL$ is a smooth manifold of dimension $3(2\genus-2)+\sum_j\big(3-\dim\centr{}{\psrep(\coneloop{j})}\big)$, where $Z$ denotes the centralizer in $\PSL$. This dimension is $6\genus-6+2\stratn$, where $\stratn$ is the number of $j$ with $\psrep(\coneloop{j})\neq1$.
\end{proposition}
\begin{proof}
By \cite{Weil64} the local dimension is $\dim H^1(\piorb{\base};\sltwo)$, given by the stated count when the centralizer is trivial. The element $\psrep(\coneloop{j})$ has finite order, so it is elliptic or $1$. An elliptic element has as centralizer a conjugate of $\PSO$, of dimension $1$, and contributes $2$, and the identity contributes $0$. The total is $6\genus-6+2\stratn$.

The quotient is a manifold near $[\psrep]$. The centralizer in $\PSL$ of an element $g\neq1$ is the image of the centralizer in $\SL$ of a lift of $g$, since a conjugate $BAB^{-1}=-A$ would change the trace, or for $\operatorname{tr}A=0$ the direction of rotation. So it is abelian (proof of Lemma~\ref{lem:centralfibre}(2)). Hence the image of $\psrep$ is non-abelian, and so are the images of the homomorphisms near $\psrep$, whose stabilizers are therefore trivial. For properness, let $\psrep_n\to\psrep'$ and $g_n\psrep_ng_n^{-1}\to\psrep''$ with $g_n\to\infty$ in $\PSL$. Write $g_n=k_n\diag(e^{t_n},e^{-t_n})k'_n$ with $k_n,k'_n\in\PSO$ and $t_n\to\infty$, and pass to a subsequence with $k_n\to k$, $k'_n\to k'$. Conjugation by $\diag(e^t,e^{-t})$ multiplies the upper right entry by $e^{2t}$ and the lower left entry by $e^{-2t}$. So $k'\psrep'k'^{-1}$ is lower triangular, $k^{-1}\psrep''k$ is upper triangular, and they have the same diagonal entries. Hence $\psrep'$ and $\psrep''$ fix points of $\R P^1$, with inverse eigenvalues on the fixed lines. For $\psrep',\psrep''$ near the orbit of $\psrep$ this is impossible. If $\psrep$ fixes no point of $\R P^1$, neither does a homomorphism near its orbit. If it fixes one, it fixes only that one, and its eigenvalues there are not all $\pm1$, as its image is non-abelian, while those of $\psrep'$ and $\psrep''$ are close to them. So $\PSL$ acts freely and properly near the orbit of $\psrep$, whose dimension is $3$, and the quotient is a smooth manifold near $[\psrep]$, of dimension $\dim H^1(\piorb{\base};\sltwo)$.
\end{proof}

\begin{theorem}[Rigidity at maximal Euler number; Matsumoto \cite{Matsumoto87}, Ghys \cite{Ghys93}]\label{thm:rigidity}
Let $\genus\ge2$ and let $\holrep:\pi_1\surf{\genus}\to\Homeo$ be a homomorphism with $|\eulernumber(\holrep)|=2\genus-2$.
\begin{enumerate}
\item $\holrep$ is semi-conjugate to a discrete faithful representation into $\PSL$.
\item If $\holrep$ takes values in $\Diff$, then $\holrep$ is conjugate in $\Diff$ to a discrete faithful representation into $\PSL=\HN_1\subset\Diff$ (Proposition~\ref{prop:stab}(3)).
\end{enumerate}
\end{theorem}
\begin{proof}
(1) is \cite[Thm.~1.1, p.~344]{Matsumoto87} and (2) is \cite[Thm.~principal, p.~163]{Ghys93}, with $\PSL=\HN_1$ by Proposition~\ref{prop:stab}(3)(f).
\end{proof}

\begin{theorem}[Representation spaces with elliptic cone images; Mondello \cite{Mondello}, Nasatyr--Steer \cite{NasatyrSteer}, Deroin--Tholozan \cite{DeroinTholozan}, Benedetto--Goldman \cite{BenedettoGoldman}]\label{thm:relreps}
Let $\genus\ge0$ and $\stratn\ge0$ with $2\genus-2+\stratn>0$, let $\stratrot{1},\dots,\stratrot{\stratn}\in(0,1)$ be rational, and let $\base$ be the closed orbifold with underlying surface $\surf{\genus}$ whose cone points $\seifx_1,\dots,\seifx_{\stratn}$ have as orders the denominators $\seifa_1,\dots,\seifa_{\stratn}$ of the $\stratrot{j}$. Let $\Rep{\base}{r}$ be the set of homomorphisms $\psrep:\piorb{\base}\to\PSL$ with $\psrep(\coneloop{j})$ conjugate to the rotation by $2\pi\stratrot{j}$ for every $j$, modulo conjugation, where $\coneloop{j}$ is the generator of Lemma~\ref{lem:pi1orb} around $\seifx_j$. For $\psrep$ in it, $\stratm(\psrep)=\sum_j\stratrot{j}-\eulernumber(\psrep)$ is an integer (Proposition~\ref{prop:eurepclassical}(1)). For an integer $\stratm>\sum_j\stratrot{j}$, equivalently $\eulernumber(\psrep)<0$, let $\Rep[\stratm]{\base}{r}$ be the subset with $\stratm(\psrep)=\stratm$.
\begin{enumerate}
\item $\Rep[\stratm]{\base}{r}$ is nonempty if and only if $\stratm\le2\genus-2+\stratn$.
\item If it is nonempty, $\Rep[\stratm]{\base}{r}$ is a connected smooth manifold of dimension $6\genus-6+2\stratn$, diffeomorphic to a holomorphic affine bundle of complex rank $\genus-1+\stratm$ over $\Sym^{2\genus-2+\stratn-\stratm}(\surf{\genus})$.
\item A nonempty $\Rep[\stratm]{\base}{r}$ is compact if and only if $\genus=0$ and $\stratm=1$. With its Goldman symplectic form it is then symplectomorphic to $\C P^{\stratn-3}$ with a multiple of the Fubini--Study form.
\item In the compact case, every homotopically non-trivial simple closed curve in $S^2\setminus\{\seifx_1,\dots,\seifx_{\stratn}\}$ has elliptic image. After reversing the orientation ($\stratrot{j}\mapsto1-\stratrot{j}$), these are the supra-maximal components of Deroin--Tholozan \cite{DeroinTholozan}.
\item If $\eulerchar^{\mathrm{orb}}(\base)<0$, $\stratrot{j}=1/\seifa_j$ for every $j$ and $\stratm=2\genus-2+\stratn$, then $\eulernumber(\psrep)=\eulerchar^{\mathrm{orb}}(\base)$, and $\Rep[\stratm]{\base}{r}$ is the Teichm\"uller space of $\base$, consisting of the discrete faithful representations, a cell of dimension $6\genus-6+2\stratn$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1)--(2) are \cite[Thm.~2.19(b),(c)]{Mondello}. The Euler number of \cite{Mondello} is $-\eulernumber(\psrep)$, and the integer $m$ of \cite[Thm.~2.19(c)]{Mondello} is $2\genus-2+\stratn-\stratm$. (3) is \cite[Cor.~3.20, Cors.~4.15--4.17]{Mondello} and \cite[Thms.~1, 4, pp.~1308--1310]{DeroinTholozan}. (5) is \cite[Prop.~6.13, pp.~638--639, Cor.~6.14, p.~639, Thm.~6.16, p.~640]{NasatyrSteer}. The compact component for $\stratn=4$ is also in \cite{BenedettoGoldman}. For $\stratn=0$ the theorem is Theorem~\ref{thm:goldman}(1)--(4), with $\stratm=|e|$, and $\genus=0$, $\stratn=3$ forces $\stratm=1$ and a point, as in Theorem~\ref{thm:triangle}. In (5), $\eulernumber(\psrep)=\sum_j\stratrot{j}-\stratm=\sum_j1/\seifa_j-(2\genus-2+\stratn)=\eulerchar^{\mathrm{orb}}(\base)$. This fixes the sign convention, and the opposite convention gives the mirror components.

For (4), let $\genus=0$ and $\stratm=1$. Number the cone points so that $\seifx_1,\dots,\seifx_k$, $1\le k<\stratn$, are those on one side of the curve. For the loops constructed in the proof of Lemma~\ref{lem:pi1orb}, $\coneloop{1}\cdots\coneloop{k}$ is freely homotopic to the boundary of a disc that contains these $k$ cone points and no other. An orientation-preserving homeomorphism of $S^2$ that fixes the cone points maps this boundary to the curve, and the images of the loops also have the properties of Lemma~\ref{lem:pi1orb}. So we may assume that $\coneloop{1}\cdots\coneloop{k}$ is freely homotopic to the curve or to its inverse. Let $\tilde g_j\in\Gcov$ be the lift of $\psrep(\coneloop{j})$ with translation number $\stratrot{j}\in(0,1)$. It is conjugate to a translation, so $\tilde g_j(\ucoord)>\ucoord$ for every $\ucoord\in\R$. Put $\tilde g=\tilde g_1\cdots\tilde g_k$ and $\tilde g'=\tilde g_{k+1}\cdots\tilde g_{\stratn}$. By Proposition~\ref{prop:liftedproduct}, $\tilde g\,\tilde g'=\rtil_\pi^{\,\stratm}=\rtil_\pi$. Hence
\[
\ucoord<\tilde g(\ucoord)=\tilde g'^{-1}(\ucoord)+\pi<\ucoord+\pi\qquad(\ucoord\in\R),
\]
so $\psrep(\coneloop{1}\cdots\coneloop{k})$ has no fixed point on $\R P^1=\R/\pi\Z$, and it is elliptic. For the second sentence of (4), the integer $\stratm(\psrep)$ is the relative Euler class of \cite[Def.~0.2, p.~1307]{DeroinTholozan}, by the argument of \cite[Lemma~1.2, p.~1312]{DeroinTholozan}, which is written there for $\stratn=3$. Reversing the orientation replaces it by $\stratn-\stratm(\psrep)=\stratn-1$ \cite[(8), p.~1312]{DeroinTholozan}, the value that defines the nontrivial supra-maximal representations \cite[Def.~0.3, p.~1308]{DeroinTholozan}.
\end{proof}

\begin{remark}[Cone metrics; Mondello \cite{Mondello}]\label{rem:conemetrics}
Suppose $\stratm=2\genus-2+\stratn$ and all $\stratrot{j}<\frac12$. By an argument that is sketched in \cite[\S2.7.1]{Mondello}, every point of $\Rep[\stratm]{\base}{r}$ (Theorem~\ref{thm:relreps}) is the holonomy of a hyperbolic cone metric with cone angles $2\pi\stratrot{j}$ and no additional branch points. For $\stratn=0$ this is the closed-surface uniformization component (Theorem~\ref{thm:goldman}(4)). For general $\stratm$, if a representation is realized by such a metric with additional branch points of total multiplicity $k$, then $k=2\genus-2+\stratn-\stratm$. Not every representation admits such a branched realization. For $\genus=3$, $\stratn=0$ and $\stratm=2$ there is one that does not.
\end{remark}
\begin{proof}[Proof of the count and the obstruction]
At a branch point of multiplicity $k_i$, the developing map has local degree $k_i+1$ and the cone angle is $2\pi(k_i+1)$. On a finite manifold cover of $\base$, the rational cone angles also become integral multiples of $2\pi$, and the developing map extends smoothly across every branch point. Its pullback of $T\Hyp$ descends to the oriented plane bundle associated to the holonomy, whose unit-circle bundle is identified with the boundary-circle bundle by the endpoint of a geodesic. The pulled-back Levi--Civita connection has Euler form minus the pulled-back hyperbolic area divided by $2\pi$. Integrating and dividing by the covering degree gives $\eulernumber(\psrep)=-\mathrm{Area}/2\pi$ (Definition~\ref{def:euorbrep}). Gauss--Bonnet gives $-\mathrm{Area}/2\pi=2-2\genus-\stratn+\sum_j\stratrot{j}+k$. Comparing with $\eulernumber(\psrep)=\sum_j\stratrot{j}-\stratm$ proves the count.

For the obstruction, let $f:\surf{3}\to\surf{2}$ collapse one handle and have degree $1$, and let $\psrep_2$ be a uniformizing representation of $\surf{2}$. Then $\psrep=\psrep_2\circ f_*$ has Euler number $-2$ and belongs to the non-compact component with $\genus=3$, $\stratn=0$ and $\stratm=2$. A branched hyperbolic metric with this holonomy would give a branched covering $\surf{3}\to\psrep_2(\pi_1\surf{2})\backslash\Hyp=\surf{2}$ by its developing map. It induces $f_*$ and has degree $1$, because $\surf{2}$ is aspherical. A degree-one branched covering is a homeomorphism, contradicting the genera.
\end{proof}

\begin{remark}[The realization problem; Eisenbud--Hirsch--Neumann \cite{EHN}, Jankins--Neumann \cite{JankinsNeumann}, Naimi \cite{Naimi}]\label{rem:realization}
Let $\seif=\seifmodel{\genus}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$ be a Seifert fibration over a good base $\base$, with local invariants $\seifnu_j$ (Lemma~\ref{lem:seifertlocal}). The fibration $\seif$ has a foliation transverse to the fibres if and only if there is a homomorphism $\holrep:\piorb{\base}\to\Homeo$ with $\holrep(\coneloop{j})$ conjugate to the rotation by $2\pi\seifnu_j/\seifa_j$ for every $j$ and $\eulernumber(\holrep)=\eulernumber(\seif)$. Which data are realized was decided by Eisenbud--Hirsch--Neumann \cite[Thm.~3.2, p.~649]{EHN} for $\genus\ge1$, and by Jankins--Neumann \cite[Thms.~2, 3, p.~385]{JankinsNeumann}, who left a part of one case open, and Naimi \cite[Thm.~1, p.~158]{Naimi} for $\genus=0$. For $\PSL$-valued $\holrep$ with $\eulernumber(\holrep)\neq0$ and $2\genus-2+\stratn>0$, with $\stratn$ the number of nontrivial cone images, the representation spaces are described in Theorem~\ref{thm:relreps}, for $\eulernumber(\holrep)>0$ after reversing the orientation.
\end{remark}
\begin{proof}
A transverse foliation is the image of $\foln_\holrep$ for its holonomy $\holrep$, with $\susp{\holrep}\cong\seif$ (Proposition~\ref{prop:suspension}(3)). So $\holrep(\coneloop{j})$ is conjugate to the rotation by $2\pi\seifnu_j/\seifa_j$ (Proposition~\ref{prop:suspension}(2)), and $\eulernumber(\holrep)=\eulernumber(\seif)$ (Proposition~\ref{prop:eurepclassical}(2)). Conversely, $\susp{\holrep}$ has the local invariants $\seifnu_j$ and Euler number $\eulernumber(\seif)$, so $\susp{\holrep}\cong\seif$ (Theorem~\ref{thm:seifertclass}(2)), and the image of $\foln_\holrep$ is a transverse foliation of $\seif$.
\end{proof}

\subsection{Cutting, gluing and framings}\label{app:cutting}

This subsection is classical topology, and leads to Atiyah's canonical $2$-framing of a Seifert fibration in the form of Freed--Gompf (Proposition~\ref{prop:canonicalframing}). The rest of the paper uses only the vertical tori of Definition~\ref{def:pieces}(2).

\begin{definition}[Pieces and vertical tori]\label{def:pieces}
\leavevmode
\begin{enumerate}
\item Let $\base'$ be a compact oriented surface, possibly with boundary, with interior points $\seifx_1,\dots,\seifx_\nexc$, disjoint closed discs $\seifD_j\ni\seifx_j$ in its interior, and $\base'_0=\base'\setminus\bigcup_j\mathrm{int}\,\seifD_j$. For coprime pairs $(\seifa_j,\seifb_j)$ with $\seifa_j\ge1$, the piece $\piece{\base'}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$ is obtained from $\base'_0\times S^1$ by gluing solid tori $\solid{j}$ as in Definition~\ref{def:seifert}. It is a Seifert fibration over the orbifold with underlying surface $\base'$ and a cone point of order $\seifa_j$ at each $\seifx_j$ with $\seifa_j\ge2$, with boundary tori $\partial\base'\times S^1$ and sections $\partial\base'\times\{0\}$ over them.
\item For an embedded oriented circle $\gamma$ in the base avoiding the cone points, the vertical torus over $\gamma$ is $\vtorus_\gamma=\seifproj^{-1}(\gamma)$, oriented by $\gamma$ followed by the fibre. For a section $\torsec{\gamma}$ of $\vtorus_\gamma\to\gamma$, the classes $(\seiffib,\torsec{\gamma})$ form a basis of $H_1(\vtorus_\gamma;\Z)$.
\end{enumerate}
\end{definition}
\begin{proof}[Proof of the basis in (2)]
$\vtorus_\gamma\to\gamma$ is an oriented circle bundle over a circle, hence trivial, and $\seiffib$ meets a section $\torsec{\gamma}$ once. For the pieces of (1) see \cite[pp.~10--11]{JankinsNeumannLectures}.
\end{proof}

\begin{lemma}[Cutting along vertical tori]\label{lem:cutting}
Let $\seif=\seifmodel{\genus}{(\seifa_1,\seifb_1),\allowbreak\dots,\allowbreak(\seifa_\nexc,\seifb_\nexc)}$ and let $\gamma_1,\allowbreak\dots,\allowbreak\gamma_m$ be disjoint embedded circles in the interior of $\basezero$. Cutting $\seif$ along $\vtorus_{\gamma_1},\dots,\vtorus_{\gamma_m}$ gives the pieces $\piece{\base'_i}{\dots}$ over the components $\base'_i$ of the base cut along the $\gamma_k$, each with the pairs $(\seifa_j,\seifb_j)$ of the points $\seifx_j$ that it contains, and with the sections over the $\gamma_k$ given by $\basezero\times\{0\}$. $\seif$ is recovered by gluing the boundary tori in pairs by the maps that preserve the fibre class $\seiffib$ and the sections.
\end{lemma}
\begin{proof}
See \cite[pp.~10--11]{JankinsNeumannLectures}. The $\gamma_k$ lie in $\basezero$, so cutting along the $\vtorus_{\gamma_k}$ cuts only $\basezero\times S^1$, into the products over the components of $\basezero$ cut along the $\gamma_k$. Each $\solid{j}$ stays glued to the product that contains $\partial\seifD_j$, with the same meridian $\seifa_j\seifsec_j+\seifb_j\seiffib$ (Definition~\ref{def:seifert}). This is the piece $\piece{\base'_i}{\dots}$ of Definition~\ref{def:pieces}(1), with sections over the $\gamma_k$ from $\basezero\times\{0\}$. Regluing the two copies of each $\gamma_k\times S^1$ by the identity, which preserves $\seiffib$ and the sections, recovers $\seif$.
\end{proof}

\begin{lemma}[Sections and vertical Dehn twists]\label{lem:dehntwist}
Let $\gamma$ be an embedded oriented circle in the base avoiding the cone points, and let $(\varphi,\theta)\in(\R/2\pi\Z)^2$ be coordinates on $\vtorus_\gamma$ in which $\varphi$ is an angle along $\gamma$, increasing in the direction of $\gamma$, the fibres are the circles $\{\varphi=\mathrm{const}\}$, oriented by $\theta$, and $\{\theta=0\}$ is a section. For $t\in\Z$ the vertical Dehn twist of degree $t$ is $\vtwist{t}(\varphi,\theta)=(\varphi,\theta+t\varphi)$.
\begin{enumerate}
\item $\vtwist{t}$ acts on $H_1(\vtorus_\gamma;\Z)$ by $\torsec{\gamma}\mapsto\torsec{\gamma}+t\,\seiffib$ and $\seiffib\mapsto\seiffib$, and any two sections of $\vtorus_\gamma\to\gamma$ differ, up to a fibre-preserving isotopy, by some $\vtwist{t}$.
\item Changing the section over $\basezero$ changes the pairs $(\seifa_j,\seifb_j)$ to $(\seifa_j,\seifb_j+t_j\seifa_j)$ with $\sum_jt_j=0$, and changes neither $\seif$ nor $\eulernumber(\seif)$. Changing the section over one circle $\gamma$ in the interior of $\basezero$ by $\vtwist{t}$ adds the pair $(1,-t)$ on the side of which $\gamma$ is the oriented boundary and the pair $(1,t)$ on the other side.
\item Let $\gamma$ separate the base into $\base_1$ and $\base_2$, and orient $\gamma$ as the boundary of $\base_1$. Regluing $\seif$ along $\vtorus_\gamma$ by $\vtwist{t}$, from the coordinates of the $\base_1$ side to those of the $\base_2$ side, gives $\seifmodel{\genus}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc),(1,t)}$, whose Euler number is $\eulernumber(\seif)-t$.
\item Regluing the solid torus over a disc $\seifD$ about a regular point by $\vtwist{t}$, with $\gamma=\partial\seifD$ oriented as the boundary of $\seifD$, is the case $\base_1=\seifD$ of (3): it adds the pair $(1,t)$.
\end{enumerate}
\end{lemma}
\begin{proof}
See \cite[Thm.~1.5(b), pp.~10--12]{JankinsNeumannLectures}.

(1) $\vtwist{t}$ fixes the fibres and maps $\{\theta=0\}$ to $\{\theta=t\varphi\}$, of class $\torsec{\gamma}+t\seiffib$. A section is $\theta=u(\varphi)$ with $u:\gamma\to S^1$ of some degree $t$, and it is fibrewise isotopic to $\theta=t\varphi$.

(2) A new section over $\basezero$ is the graph $\theta=u$ of a map $u:\basezero\to S^1$, of degree $d_j$ along $\partial\seifD_j$, with $\sum_jd_j=0$. The map $(x,\theta)\mapsto(x,\theta-u(x))$ sends this section to $\basezero\times\{0\}$. By Lemma~\ref{lem:fixedbase}(1) with $t_j=-d_j$ it extends to an isomorphism from $\seif$ onto the model with the pairs $(\seifa_j,\seifb_j+t_j\seifa_j)$, and $\eulernumber$ changes by $-\sum_jt_j=0$.

For the second sentence, put pairs $(1,0)$ at discs $\seifD_1$, $\seifD_2$ about regular points in a collar of $\gamma$, one on each side, with $\seifD_1$ on the side of which $\gamma$ is the oriented boundary. Take $u$ of degree $t$ along $\gamma$ and constant outside the collar. The degree sums over the two halves of the collar give degree $t$ along $\partial\seifD_1$ and $-t$ along $\partial\seifD_2$, so by the first sentence the new pairs are $(1,-t)$ at $\seifD_1$ and $(1,t)$ at $\seifD_2$.

(3) After regluing, the sections of the two sides no longer match over $\gamma$. On the $\base_1$ side, replace the section by one equal to $\vtwist{t}^{-1}\{\theta=0\}=\{\theta=-t\varphi\}$ over $\gamma$, compensated at a disc $\seifD\subset\base_1$ about a regular point. This is a vertical rotation over $\base_1\setminus\seifD$. By the computation of (2) the pair at $\seifD$ becomes $(1,t)$, and $\eulernumber$ changes by $-t$ (Definition~\ref{def:eu}(1)).

(4) The meridian $\{\theta=0\}$ of the solid torus over $\seifD$ is glued to $\{\theta=t\varphi\}=\torsec{\gamma}+t\seiffib$, which is the pair $(1,t)$ of Definition~\ref{def:seifert}.
\end{proof}

\begin{definition}[The boundary torus of a solid torus; completions]\label{def:completion}
Let $\seifD$ be a disc in the base about a point $\seifx$, a cone point of order $\seifa$ or a regular point ($\seifa=1$), let $V=\seifproj^{-1}(\seifD)$, and let $\seifsec=\partial\seifD\times\{0\}$ be the section over $\partial\seifD$, oriented as the boundary of $\seifD$. The classes $(\seiffib,\seifsec)$ form a basis of $H_1(\partial V;\Z)$.
\begin{enumerate}
\item $\SLZ$ acts on $H_1(\partial V;\Z)$ on column vectors, $(a,b)^T\leftrightarrow a\,\seiffib+b\,\seifsec$. $\modT=\big(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\big)$ is the vertical Dehn twist $\vtwist{1}$ of Lemma~\ref{lem:dehntwist}, with $\seifsec\mapsto\seifsec+\seiffib$ and $\seiffib\mapsto\seiffib$, and $\modS=\big(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\big)$ maps $\seiffib$ to $\seifsec$ and $\seifsec$ to $-\seiffib$.
\item A completion of a Seifert pair $(\seifa,\seifb)$ is a matrix $\cmpl{}=\big(\begin{smallmatrix}\seifb&u\\\seifa&d\end{smallmatrix}\big)\in\SLZ$. Let $\solid{\cmpl{}}=D^2\times S^1$, glued by the map whose matrix is $\cmpl{}$ from the basis (meridian $\partial D^2\times\{1\}$, longitude $\{1\}\times S^1$) of $H_1(\partial\solid{\cmpl{}};\Z)$ to $(\seiffib,\seifsec)$. It sends the meridian to $\seifb\seiffib+\seifa\seifsec$, as in Definition~\ref{def:seifert}, and the longitude to $u\,\seiffib+d\,\seifsec$, a framing of the core of $\solid{\cmpl{}}$. With the product orientation of $\solid{\cmpl{}}$ this gluing does not extend the orientation of the complement of $V$, since $(\seiffib,\seifsec)$ is a negative basis for the boundary orientation of $V$. The gluing that does extend it reverses the longitude, and in the positive basis $(\seifsec,\seiffib)$ its matrix is $\big(\begin{smallmatrix}\seifa&-d\\\seifb&-u\end{smallmatrix}\big)$, the matrix $B_j$ of the proof of Proposition~\ref{prop:canonicalframing}.
\item The completions of $(\seifa,\seifb)$ are the $\cmpl{}\modT^t$, $t\in\Z$, and $\cmpl{}\modT^t$ adds $t$ meridians to the longitude.
\item For $\seifa=1$, $\modT^{\seifb}\modS$ is a completion of $(1,\seifb)$.
\end{enumerate}
\end{definition}
\begin{proof}[Proof of (3) and (4)]
These conventions agree with \cite[(2.1), (2.2), p.~89]{FreedGompf} and \cite[(6)--(8), pp.~639--640]{Hansen} after the change of basis in (2): both write gluing matrices in the positive basis $(\seifsec,\seiffib)$, in which the matrix for the pair $(\seifa,\seifb)$ is the second matrix of (2). If $\cmpl{}'$ has first column $(\seifb,\seifa)^T$, then $\cmpl{}^{-1}\cmpl{}'$ fixes $(1,0)^T$, so $\cmpl{}'=\cmpl{}\modT^t$, and $\cmpl{}\modT^t(0,1)^T=(u,d)^T+t(\seifb,\seifa)^T$. For (4), $\modT^{\seifb}\modS=\big(\begin{smallmatrix}\seifb&-1\\1&0\end{smallmatrix}\big)$.
\end{proof}

\begin{lemma}[Dehn filling]\label{lem:dehnfilling}
Let $Y$ be a piece (Definition~\ref{def:pieces}), let $\gamma$ be a boundary circle of its base, oriented as the boundary of a disc $\seifD$ glued to the base along $\gamma$, with the section of Definition~\ref{def:pieces}(1) over it, and let $\cmpl{}$ be a completion of a Seifert pair $(\seifa,\seifb)$ (Definition~\ref{def:completion}).
\begin{enumerate}
\item Gluing $\solid{\cmpl{}}$ to $Y$ along $\vtorus_\gamma$ by $\cmpl{}$, with the longitude of $\solid{\cmpl{}}$ reversed as in Definition~\ref{def:completion}(2), gives the piece over the base with $\seifD$ added, with the pairs of $Y$ together with $(\seifa,\seifb)$ at the centre of $\seifD$. It depends only on the first column of $\cmpl{}$.
\item The core of $\solid{\cmpl{}}$ is an exceptional fibre of order $\seifa$ (a regular fibre if $\seifa=1$), and the second column of $\cmpl{}$ is a framing of it, a parallel copy of the core with the orientation opposite to that of the fibres.
\item Let $\cmpl{1},\cmpl{2}$ be completions of $(\seifa_1,\seifb_1)$ and $(\seifa_2,\seifb_2)$. Gluing $\solid{\cmpl{1}}$ and $\solid{\cmpl{2}}$ by (1) to the two boundary tori of the piece $Y(S^1\times[0,1])=T^2\times[0,1]$ over an annulus gives $\seifmodel{0}{(\seifa_1,\seifb_1),\allowbreak(\seifa_2,\seifb_2)}$.
\end{enumerate}
\end{lemma}
\begin{proof}
See \cite[pp.~10--11]{JankinsNeumannLectures}.

(1) $\cmpl{}$ sends the meridian of $\solid{\cmpl{}}$ to $\seifb\seiffib+\seifa\gamma$ (Definition~\ref{def:completion}(2)), which is the gluing of Definition~\ref{def:seifert} and Definition~\ref{def:pieces}(1) for the pair $(\seifa,\seifb)$ at the centre of $\seifD$. A solid torus is attached, up to fibre-preserving diffeomorphism, by the image of its meridian alone: its self-maps act on the longitude by $l\mapsto l+tm$, that is, $\cmpl{}\mapsto\cmpl{}\modT^t$ (Definition~\ref{def:completion}(3)).

(2) By (1) and Lemma~\ref{lem:seifertlocal}(1) the filled solid torus is $\fibtorus{\seifa}{\seifnu}$, whose core is the fibre over the centre of $\seifD$, exceptional of order $\seifa$ (regular if $\seifa=1$). The second column of $\cmpl{}=\big(\begin{smallmatrix}\seifb&u\\\seifa&d\end{smallmatrix}\big)$ is the image of the longitude $\{1\}\times S^1$, a parallel copy of the core. By Lemma~\ref{lem:pi1}(3) the class $u\,\seiffib+d\,\seifsec$ is $\core{}^{u\seifa-d\seifb}=\core{}^{-1}$, with $\core{}$ the class of the core, oriented as a fibre.

(3) Apply (1) twice, the second disc being glued along the other boundary circle of the annulus, oriented as the boundary of that disc. The base becomes $S^2$ with the two pairs.
\end{proof}

\begin{proposition}[Surgery and plumbing; Montesinos \cite{Montesinos87}, Hansen \cite{Hansen}, Neumann \cite{Neumann81}, Neumann--Raymond \cite{NeumannRaymond}]\label{prop:plumbing}
\leavevmode
\begin{enumerate}
\item $\seifmodel{\genus}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$ is obtained from $\surf{\genus}\times S^1$ by Dehn surgery on the fibres $\{\seifx_j\}\times S^1$ with coefficients $\seifa_j/\seifb_j$ relative to the product framing, with meridian $\seifsec_j$ and longitude $\seiffib$.
\item $\surf{\genus}\times S^1$ is $0$-surgery on a link $K_0\cup K_1\cup\dots\cup K_{2\genus}\subset S^3$, in which $K_0$ is an unknot and, for $1\le i\le\genus$, $K_{2i-1}\cup K_{2i}$ is a Bing double of a meridian of $K_0$. Each $K_0\cup K_{2i-1}\cup K_{2i}$ is a copy of the Borromean rings, and any two components of the link have linking number $0$. The fibres $\{\seifx_j\}\times S^1$ are $0$-framed meridians $\mu_j$ of $K_0$ in a ball disjoint from $K_1,\dots,K_{2\genus}$. $\seifmodel{\genus}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$ is surgery on $K_0\cup\dots\cup K_{2\genus}\cup\mu_1\cup\dots\cup\mu_\nexc$, with coefficient $0$ on $K_0,\dots,K_{2\genus}$ and $\seifa_j/\seifb_j$ on $\mu_j$. For $\genus=0$ the link is the unknot $K_0$.
\item Let $a_1,\dots,a_m$ be integers and $B=\modT^{a_m}\modS\cdots\modT^{a_1}\modS\in\SLZ$, with first column $(x,y)^T$. If $y\neq0$ and the continued fraction is defined, $x/y=a_m-1/(a_{m-1}-1/(\cdots-1/a_1))$. If $y\ge1$, $B$ is a completion of the Seifert pair $(y,x)$.
\item Let $\genus=0$ and $e_0\in\Z$, and for each $j$ let $0<\omega_j<\seifa_j$ be prime to $\seifa_j$, with continued fraction $\seifa_j/\omega_j=k_{j,1}-1/\allowbreak(k_{j,2}-\cdots-1/k_{j,s_j})$, all $k_{j,i}\ge2$. Then $\seifmodel{0}{(1,-e_0),\allowbreak(\seifa_1,-\omega_1),\allowbreak\dots,\allowbreak(\seifa_\nexc,-\omega_\nexc)}$, of Euler number $e_0+\sum_j\omega_j/\seifa_j$, is the oriented boundary of the plumbing of disc bundles over $2$-spheres along the star-shaped tree with a central vertex of weight $e_0$ and, for each $j$, a chain of vertices of weights $-k_{j,1},\dots,-k_{j,s_j}$, with $-k_{j,1}$ adjacent to the centre.
\item The plumbing of (4) is negative definite if and only if $e_0+\sum_j\omega_j/\seifa_j<0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Regluing $\solid{j}$ with meridian $\seifa_j\seifsec_j+\seifb_j\seiffib$ (Definition~\ref{def:seifert}) is $\seifa_j/\seifb_j$ surgery on the fibre $\{\seifx_j\}\times S^1$.

(2) This is \cite[\S2, Fig.~1 with central coefficient $0$, p.~633]{Hansen}, after \cite[Fig.~12, p.~146]{Montesinos87}, where the pairs $K_{2i-1}\cup K_{2i}$ are drawn as Bing doubles of meridians of $K_0$. Without the $\mu_j$ the link presents $\surf{\genus}\times S^1$, whose first homology $\Z^{2\genus+1}$ is the cokernel of the linking matrix of the $2\genus+1$ components, so that matrix is zero. For $\genus=0$, $\nexc=1$ and the pair $(1,-p)$ a slam-dunk turns the link into the unknot with coefficient $p$, whose surgery is the boundary of the disc bundle of Euler number $p$ over $S^2$, that is $\Mgp{0}{p}$ (Lemma~\ref{lem:euler}(3)).

(3) $\modT^a\modS(x,y)^T=(ax-y,x)^T$, so by induction $x_m/y_m=a_m-1/(x_{m-1}/y_{m-1})$, starting from $\modT^{a_1}\modS(1,0)^T=(a_1,1)^T$. A matrix $B\in\SLZ$ with first column $(x,y)^T$, $y\ge1$, is a completion of $(y,x)$ in the basis $(\seiffib,\seifsec)$ of Definition~\ref{def:completion}(2). In \cite[(2.2), p.~89]{FreedGompf} and \cite[(7)]{Hansen}, whose basis is $(\seifsec,\seiffib)$, the same chain glues in the pair $(x,y)$.

(4) follows from (2) by slam-dunks. See also \cite{Neumann81} and \cite{NeumannRaymond}. For example, $e_0=-2$ with chains of weights $(-2)$, $(-2,-2)$ and $(-2,-2,-2,-2)$ is the $E_8$ plumbing, with oriented boundary $\brieskorn(2,3,5)$ as a link, of Euler number $-2+\frac12+\frac23+\frac45=-\frac1{30}$.

(5) The chains are negative definite, since all $k_{j,i}\ge2$. The Schur complement of the chains at the central vertex is $e_0+\sum_j\omega_j/\seifa_j$, so the plumbing is negative definite if and only if this number is negative.
\end{proof}

\begin{definition}[Two-framings; Atiyah \cite{Atiyah90}, Freed--Gompf \cite{FreedGompf}]\label{def:twoframing}
Let $M$ be a closed connected oriented 3-manifold.
\begin{enumerate}
\item A $2$-framing of $M$ is a homotopy class of trivializations of $TM\oplus TM$ as a $\mathrm{Spin}(6)$-bundle. The $2$-framings of $M$ form a torsor under $\Z$. For a $2$-framing $\twofr{}$ and a compact oriented 4-manifold $\fourmfd$ with $\partial\fourmfd=M$, let $\signature{\fourmfd}$ be the signature of $\fourmfd$ and $p_1(2T\fourmfd,\twofr{})$ the first Pontryagin number of $T\fourmfd\oplus T\fourmfd$ relative to $\twofr{}$ on the boundary. The integer $3\signature{\fourmfd}-\frac12p_1(2T\fourmfd,\twofr{})$ does not depend on $\fourmfd$, and it changes by $\pm1$ under a generator. One unit is the change that lowers it by $1$ \cite[pp.~90--91]{FreedGompf}.
\item The canonical $2$-framing $\twofr{M}$ is the unique $2$-framing such that $\signature{\fourmfd}=\frac16p_1(2T\fourmfd,\twofr{M})$ for every compact oriented 4-manifold $\fourmfd$ with $\partial\fourmfd=M$.
\end{enumerate}
\end{definition}
\begin{proof}[Proof of the claims in (1) and (2)]
(1) Two $2$-framings differ by a map $M\to\mathrm{Spin}(6)\cong\mathrm{SU}(4)$, and $\mathrm{Spin}(6)$ is $2$-connected, so the differences are classified by the degree in $H^3(M;\pi_3(\mathrm{Spin}(6)))\cong\Z$. For two $2$-framings $\twofr{}$ and $\twofr{}'$, the difference $p_1(2T\fourmfd,\twofr{})-p_1(2T\fourmfd,\twofr{}')$ is the relative Pontryagin number of $M\times[0,1]$ with $\twofr{}$ and $\twofr{}'$ at its ends, which does not involve $\fourmfd$. The integer of (1) vanishes for $\twofr{M}$ by (2), so it does not depend on $\fourmfd$. That it changes by $\pm1$ under a generator, and the direction of one unit, are \cite[pp.~90--91]{FreedGompf}.

(2) Existence and uniqueness of $\twofr{M}$ are \cite{Atiyah90}, in the form of \cite[\S1, (1.3), p.~82]{FreedGompf}.
\end{proof}

\begin{definition}[Dedekind sums and the Rademacher function]\label{def:rademacher}
\leavevmode
\begin{enumerate}
\item For coprime integers $h$ and $k\ge1$, the Dedekind sum is $\dedekind{h}{k}=\sum_{r=1}^{k-1}\saw{\frac rk}\saw{\frac{hr}k}$, where $\saw{y}=y-\lfloor y\rfloor-\frac12$ for $y\notin\Z$ and $\saw{y}=0$ for $y\in\Z$.
\item For $\cmpl{}=\big(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\big)\in\SLZ$, the Rademacher function is $\PhiR(\cmpl{})=\frac{a+d}c-12\sgn(c)\,\dedekind{d}{|c|}$ if $c\neq0$, and $\PhiR(\cmpl{})=b/d$ if $c=0$.
\end{enumerate}
\end{definition}
\begin{proof}[Proof that (2) is well defined]
For $\cmpl{}\in\SLZ$, $\gcd(d,c)=1$. If $c=0$ then $d=\pm1$ and $\cmpl{}=d\,\modT^{b/d}$, so $\PhiR(\cmpl{})$ is the translation $b/d$ for either sign. The conventions are those of \cite[Rem.~4.3, (17)--(19), p.~650]{Hansen}, and (2) is \cite[(17)]{Hansen}.
\end{proof}

\begin{lemma}[Properties of Dedekind sums and of $\PhiR$]\label{lem:rademacher}
Let $h,k$ be coprime integers with $k\ge1$.
\begin{enumerate}
\item $\dedekind{h}{k}=\frac1{4k}\sum_{r=1}^{k-1}\cot\frac{\pi r}k\,\cot\frac{\pi hr}k$.
\item $\dedekind{h}{k}$ depends only on $h$ modulo $k$, $\dedekind{-h}{k}=-\dedekind{h}{k}$, $\dedekind{\bar h}{k}=\dedekind{h}{k}$ when $h\bar h\equiv1\pmod k$, and $\dedekind{1}{k}=\frac{(k-1)(k-2)}{12k}$.
\item For $h,k\ge1$, $\dedekind{h}{k}+\dedekind{k}{h}=-\frac14+\frac1{12}\big(\frac hk+\frac kh+\frac1{hk}\big)$.
\item For $\cmpl{}\in\SLZ$, $\PhiR(\cmpl{}\modT)=\PhiR(\modT\cmpl{})=\PhiR(\cmpl{})+1$ and $\PhiR(-\cmpl{})=\PhiR(\cmpl{})$, and $\PhiR(\modT^{\seifb}\modS)=\seifb$ for $\seifb\in\Z$.
\item For $A_1,A_2\in\SLZ$ with lower left entries $c_1$, $c_2$, and $c_3$ that of $A_1A_2$, $\PhiR(A_1A_2)=\PhiR(A_1)+\PhiR(A_2)-3\sgn(c_1c_2c_3)$, with $\sgn(0)=0$.
\item For a completion $\cmpl{}=\big(\begin{smallmatrix}\seifb&u\\\seifa&d\end{smallmatrix}\big)$ of a Seifert pair $(\seifa,\seifb)$ (Definition~\ref{def:completion}), $\PhiR(\cmpl{})=\frac{\seifb+d}{\seifa}-12\,\dedekind{\seifb}{\seifa}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1), (3) and (5) are cited from \cite{RademacherGrosswald}, Ch.~2--4, and (1) and (5) are also \cite[Rem.~4.3, (18), p.~650, and (47), p.~676]{Hansen}.

(2) This follows from the definition. The function $\saw{\cdot}$ is odd and depends only on $y\bmod1$. Substituting $r\mapsto hr$ in $\dedekind{\bar h}{k}$ permutes the nonzero residues modulo $k$ and gives $\dedekind{h}{k}$. Finally, $\dedekind{1}{k}=\sum_{r=1}^{k-1}\big(\frac rk-\frac12\big)^2=\frac{(k-1)(k-2)}{12k}$.

(4) $\cmpl{}\modT$ and $\modT\cmpl{}$ have the same $c$, trace $a+d+c$, and lower right entry $c+d$ or $d$, the same modulo $c$, so the first term gains $1$ and the Dedekind sum is unchanged. For $c=0$, $b/d$ gains $1$. Both terms of $\PhiR$ are invariant under $\cmpl{}\mapsto-\cmpl{}$, since $\dedekind{h}{k}$ is odd in $h$. Finally $\modT^{\seifb}\modS=\big(\begin{smallmatrix}\seifb&-1\\1&0\end{smallmatrix}\big)$ gives $\seifb-12\,\dedekind{0}{1}=\seifb$.

(6) Here $c=\seifa>0$ and $a=\seifb$, so $\PhiR(\cmpl{})=\frac{\seifb+d}{\seifa}-12\,\dedekind{d}{\seifa}$, and $\dedekind{d}{\seifa}=\dedekind{\seifb}{\seifa}$ by (2), since $\seifb d\equiv1\pmod{\seifa}$ as $\det\cmpl{}=1$.
\end{proof}

\begin{proposition}[Two-framings of surgeries; Freed--Gompf \cite{FreedGompf}]\label{prop:freedgompf}
\leavevmode
\begin{enumerate}
\item Let $L\subset S^3$ be a link with integer surgery coefficients $p_i$, let $M$ be the result of the surgery, glued by the matrices $\modT^{p_i}\modS$, and let $\fourmfd_L$ be the 4-manifold obtained from the 4-ball by attaching 2-handles along $L$, with $\partial\fourmfd_L=M$ and signature $\signature{\fourmfd_L}$ that of the linking matrix of $L$. The $2$-framing of $M$ induced by the surgery exceeds the canonical $2$-framing $\twofr{M}$ (Definition~\ref{def:twoframing}) by $-3\signature{\fourmfd_L}+\sum_ip_i$.
\item Replacing a completion $\cmpl{}$ (Definition~\ref{def:completion}) by $\cmpl{}\modT$ leaves the 3-manifold unchanged and lowers the induced $2$-framing by one unit.
\item A rational coefficient reduces to integer coefficients on a chain of unknots through a continued fraction $(a_1,\dots,a_m)$, and the gluing matrix of the chain is $\modT^{a_m}\modS\cdots\modT^{a_1}\modS$ (Proposition~\ref{prop:plumbing}(3)).
\end{enumerate}
\end{proposition}
\begin{proof}
(1) is \cite[Thm.~2.3, (2.4), p.~90]{FreedGompf}, and (3) is \cite[(2.1), (2.2), p.~89]{FreedGompf}.

(2) In the positive basis $(\seifsec,\seiffib)$, $\cmpl{}$ and $\cmpl{}\modT$ glue by $B$ and $B\modT^{-1}$ (Definition~\ref{def:completion}(2)). As $B\modT^{-1}=-B\,\modT^{-1}\modS\,\modT^0\modS$, gluing by $B\modT^{-1}$ is, up to sign, gluing by the chain of $B$ (see (3)) with two more unknots, of coefficients $-1$ and $0$. They add the block $\big(\begin{smallmatrix}-1&1\\1&0\end{smallmatrix}\big)$ to the linking matrix, of signature $0$ and with zero Schur complement on the rest, and they add $-1$ to $\sum_ip_i$, so by (1) the $2$-framing is lowered by one unit. This agrees with \cite[p.~91 and App.~B, p.~115]{FreedGompf}, where right multiplication of their matrices, written in the basis $(\seifsec,\seiffib)$, by $\modT$ raises it by one unit.
\end{proof}

\begin{proposition}[The canonical 2-framing of a Seifert fibration; Freed--Gompf \cite{FreedGompf}]\label{prop:canonicalframing}
Let $\seif=\seifmodel{\genus}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$, let $\cmpl{j}$ be a completion of $(\seifa_j,\seifb_j)$ for each $j$ (Definition~\ref{def:completion}), let $\cmpl{}=(\cmpl{1},\dots,\cmpl{\nexc})$, and let $\twofr{\cmpl{}}$ be the $2$-framing of $\seif$ induced by gluing the $\solid{\cmpl{j}}$ in the surgery description of Proposition~\ref{prop:plumbing}(2) (Proposition~\ref{prop:freedgompf}). Put
\[
\fr(\seif;\cmpl{})=-3\sgn\eulernumber(\seif)-\sum_j\PhiR(\cmpl{j}),
\]
with $\sgn(0)=0$.
\begin{enumerate}
\item $\twofr{\cmpl{}}$ exceeds the canonical $2$-framing $\twofr{\seif}$ by $\fr(\seif;\cmpl{})$ units.
\item Replacing $\cmpl{j}$ by $\cmpl{j}\modT^t$ changes $\fr(\seif;\cmpl{})$ by $-t$ and $\twofr{\cmpl{}}$ by $-t$ units.
\end{enumerate}
\end{proposition}
\begin{proof}
For a completion $\cmpl{j}=\big(\begin{smallmatrix}\seifb_j&-q_j\\\seifa_j&-p_j\end{smallmatrix}\big)$, let $B_j=\big(\begin{smallmatrix}\seifa_j&p_j\\\seifb_j&q_j\end{smallmatrix}\big)$, a gluing matrix in the basis $(\seifsec_j,\seiffib)$ of meridian and longitude of $\mu_j$ (Proposition~\ref{prop:plumbing}(1)). It has the meridian and the framing of $\solid{\cmpl{j}}$: passing from $(\seiffib,\seifsec_j)$ to $(\seifsec_j,\seiffib)$ reverses the orientation of the torus, which changes the sign of the longitude. Up to sign, $B_j=\modT^{a_m}\modS\cdots\modT^{a_1}\modS$, with $m$ and the $a_k$ depending on $j$. So $\twofr{\cmpl{}}$ is the surgery $2$-framing of the link with coefficient $0$ on $K_0,\dots,K_{2\genus}$ and the chain $a_m,\dots,a_1$ on $\mu_j$ (Proposition~\ref{prop:freedgompf}(3), Proposition~\ref{prop:plumbing}(2),(3)).

(2) Appending to the $j$-th chain two unknots with coefficients $t,0$ replaces $B_j$ by $-B_j\modT^t$, that is, $\cmpl{j}$ by $\cmpl{j}\modT^{-t}$. The linking matrix gains the block $\big(\begin{smallmatrix}t&1\\1&0\end{smallmatrix}\big)$, of signature $0$ and with zero Schur complement on the rest, so Proposition~\ref{prop:freedgompf}(1) raises the $2$-framing by $t$ units. Since $\PhiR(\cmpl{j}\modT^t)=\PhiR(\cmpl{j})+t$ (Lemma~\ref{lem:rademacher}(4)), this is (2).

(1) By (2) it suffices to take, for each $j$ with $\seifb_j\neq0$, the chain of the continued fraction of $\seifa_j/\seifb_j$, and for each pair $(1,0)$ the completion $\modS$, whose matrix $B_j$ is the identity, so that these pairs can be dropped. Let $(x_k,y_k)^T$ be the first column of $\modT^{a_k}\modS\cdots\modT^{a_1}\modS$, so that $y_{k+1}=x_k$ and $y_k\neq0$. The components $K_1,\dots,K_{2\genus}$ have coefficient $0$ and linking number $0$ with every other component, the chains included, since the chains lie in the ball of Proposition~\ref{prop:plumbing}(2). So they add $2\genus$ zero rows and columns to the linking matrix and change neither $\signature{\fourmfd_L}$ nor $\sum_ip_i$. The Schur complement at $K_0$ is $-\sum_j\seifb_j/\seifa_j=\eulernumber(\seif)$, so $\signature{\fourmfd_L}=\sgn\eulernumber(\seif)+\sum_j\sigma_j$, with $\sigma_j$ the signature of the $j$-th chain. Eliminating from the far end of the chain, the pivots are the $x_k/y_k$, so $\sigma_j=\sum_{k<m}\sgn(y_ky_{k+1})+\sgn(\seifa_j\seifb_j)$. By Lemma~\ref{lem:rademacher}(4),(5), $\PhiR(B_j)=\sum_ka_k-3\sum_{k<m}\sgn(y_ky_{k+1})$. Hence $\sum_ka_k-3\sigma_j=\PhiR(B_j)-3\sgn(\seifa_j\seifb_j)$, and by Lemma~\ref{lem:rademacher}(2),(3),(6) and $\seifa_jq_j-\seifb_jp_j=1$ this is $-\PhiR(\cmpl{j})$. By Proposition~\ref{prop:freedgompf}(1), $\twofr{\cmpl{}}$ exceeds $\twofr{\seif}$ by
\[
-3\signature{\fourmfd_L}+\sum_j\sum_ka_k=-3\sgn\eulernumber(\seif)-\sum_j\PhiR(\cmpl{j})=\fr(\seif;\cmpl{}).\qedhere
\]
\end{proof}

\begin{remark}[$\eta$-invariants of lens spaces; Atiyah--Patodi--Singer \cite{APS2}]\label{rem:lenseta}
Give $\lens{\seifa}{\seifb}$ the orientation of Proposition~\ref{prop:signanchors}(4) and the metric induced from the round $S^3$. The $\eta$-invariant of its odd signature operator, the operator (2.1) of \cite{APS2}, is $-4\,\dedekind{\seifb}{\seifa}$.
\end{remark}
\begin{proof}
By \cite[Prop.~(2.12), p.~412]{APS2} with $m=\seifa$, $n=2$, $\theta_1=2\pi/\seifa$ and $\theta_2=2\pi\seifb/\seifa$, it is $-\frac1\seifa\sum_{k=1}^{\seifa-1}\cot\frac{\pi k}\seifa\cot\frac{\pi k\seifb}\seifa$, for the orientation of $S^3/\Z_\seifa$ as a quotient of $S^3=\partial B^4$, which is that of Proposition~\ref{prop:signanchors}(4). Lemma~\ref{lem:rademacher}(1) gives $-4\,\dedekind{\seifb}{\seifa}$.
\end{proof}